\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathrsfs}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\val}{\operatorname{val}}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\sco}{\operatorname{sc}}
\newcommand{\C}{\mathcal C}
\newcommand{\Facc}{\mathcal F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\VElevenDate}{13 December 2026}
\newcommand{\VElevenDOI}{25139714}

\newcommand{\RSLeanCommit}{\texttt{e8f45dd}}

\newcommand{\TDLeanCommit}{\texttt{1b4f9ed}}

\newcommand{\DDLeanCommit}{\texttt{bf919ce}}

\newcommand{\NCTDLeanCommit}{\texttt{1e9b37f}}
\newcommand{\DETotalLines}{$8051$}
\newcommand{\DELeanCommit}{\texttt{4fd2ed5}}

\newcommand{\VEighteenDate}{15 December 2026}

\title{State complexity of translates and dilates of digit-counting sets\\
\large Multiplier laws, perfect-power formulas, and the zero-digit criterion}
\author{Yufeng Liu\\ Hokkaido University\\ ORCID: 0009-0006-8032-7848}
\date{\VEighteenDate{} (version 18)}

\begin{document}
\maketitle
\begin{abstract}
For a base $b\ge2$, a digit $c$, and integers $M\ge2$ and $0\le R<M$, let $X_{b,c,M,R}$ be the set of natural numbers whose base-$b$ expansion contains the digit $c$ a number of times congruent to $R$ modulo $M$. We study the state complexity $\sco_b(mX_{b,c,M,R}+r)$ with $m\ge1$ and $0\le r<m$, continuing a companion note on a conjecture of Charlier, Cisternino and Massuir. First, for $c\ne0$ and every base $b$, we prove the multiplier law $\sco_b(mbX_{b,c,M,R}+br+d_0)=\sco_b(mX_{b,c,M,R}+r)+1$ for $0\le d_0<b$. Second, for $b=q^p$ with $q\ge2$ not necessarily prime, $m=kq^s$ with $1\le s<p$, and $\gcd(k,q)=1$, we give an explicit closed formula. Together with the multiplier law and the aligned formula of the companion note, it determines the state complexity for every nonzero digit and every $m=kq^v$ with $\gcd(k,q)=1$, and shows that the conjectured formula fails whenever $p\nmid v$. Third, for $c=0$, the multiplier step increases the state complexity by $1$ or $2$, and we give an exact criterion for the increase by $2$; on the power family $m=b^j$ this criterion becomes a closed formula (Section~\ref{sec:zero}); for $m=kb^j$ with $\gcd(k,b)=1$ the same criterion gives a closed formula (Theorem~\ref{thm:coprime}, Section~\ref{sec:coprime}), of which the power-family formula is the case $k=1$; in the aligned noncoprime case $\gcd(k,b)>1$ with $B_b(k)\mid b$ it gives the closed formula of Theorem~\ref{thm:ncaligned} (Section~\ref{sec:ncaligned}), while the case $B_b(k)\nmid b$ remains open. For a nonzero digit $c$ and $m=kb^j$ with $\gcd(k,b)>1$ and $B_b(k)\mid b$, Theorem~\ref{thm:ncdigit} (Section~\ref{sec:ncdigit}) gives an explicit closed formula for $\sco_b(mX_{b,c,M,R}+r)$ in every base $b$, while the case $B_b(k)\nmid b$ remains open. Fourth, we replace the digit count by a sum of weights in a finite abelian group, the digit $0$ having weight $0$, and the residue $R$ by an arbitrary target set: the aligned formula becomes $k\gamma+zt$ whenever the target meets the subgroup generated by the weights (otherwise the language is empty and has state complexity $1$), and each multiplier step adds $t$, where $\gamma$ and $t$ are explicit invariants of the weights and the target. This covers weighted digit sums and joint digit counts. Fifth, we drop commutativity and replace group-valued sums by arbitrary finite permutation automata, the digit $0$ acting as the identity: if $X\ne\varnothing$, then $\sco_b(kb^zX+r)=k\sco_b(X)+z\operatorname{acc}(X)$ for $\gcd(k,b)=1$ and $0\le r<kb^z$, where $\operatorname{acc}(X)$ is the number of accepting states of the minimal automaton, and each multiplier step adds $\operatorname{acc}(X)$. This proves Conjecture~45 of version~3, including noncommuting letters. Sixth, for a permutation automaton over a perfect-power base $b=q^p$ and a multiplier $m=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$, we prove a window formula $\sco_b(mX+r)=\sum_{\beta=0}^{k-1}n_\beta$, where $n_\beta$ counts full window functions (Section~\ref{sec:permpp}); at $s=p$ it degenerates to $k\sco_b(X)+\operatorname{acc}(X)$, and for the standard group-valued presenter it yields the window-class count of Corollary~\ref{cor:ppgroup} on paper. Seventh, for an arbitrary base $b\ge2$ and a multiplier $m=m_0b^z$ with $b\nmid m_0$, we define the one-step window count $\mathrm{GW}$ with $A_1=\gcd(m_0,b)$, $K_1=m_0/A_1$ and $Q_1=b/A_1$ (Section~\ref{sec:permgen}). It gives $\sco_b(mX+r)=\mathrm{GW}+z\operatorname{acc}(X)$ for every minimal permutation presenter of a nonempty language and every residue $0\le r<m$ (an empty language giving $1$) exactly when $B_b(m_0)\mid b$, where $B_b(m_0)=\prod_{p\mid b}p^{v_p(m_0)}$ is the $b$-part of $m_0$; if $B_b(m_0)\nmid b$, the digit-sum presenter at residue $0$ already shows that $\mathrm{GW}$ overcounts. In the remaining case we prove, in Propositions~\ref{prop:genlayers} and~\ref{prop:genB} (formalized in Lean~4, Section~\ref{sec:lean}), that for $X\ne\varnothing$ coordinates in different classes modulo $K_0=m_0/B_b(m_0)$ never merge, and that a left quotient is determined by the $\ell^*$ step window together with the accepted suffixes of length less than $\ell^*$, where $\ell^*=\min\{\ell\ge0:B_b(m_0)\mid b^\ell\}$. For $b=q^p$ and $m_0=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$ this reduces to Theorem~\ref{thm:pwindow}, with $K_1=k$ and $Q_1=q^{p-s}$. The multiplier law, the perfect-power formulas, the reduction, the group-valued Theorems~7 and~8 and Corollaries~9 and~10(a),(b),(c), the permutation-automata theorems, Theorem~\ref{thm:pwindow} and Corollary~\ref{cor:ppaligned} of Section~\ref{sec:permpp}, and Theorem~\ref{thm:genA}, Corollary~\ref{cor:genA} and Theorem~\ref{thm:gennec} of Section~\ref{sec:permgen} (the necessity at general $z$, the exact-range equivalence at $z=0$) are formalized in Lean~4, as are Propositions~\ref{prop:genlayers} and~\ref{prop:genB} and, as of version~8, the zero-digit criterion (Theorem~\ref{thm:zero}, Section~\ref{sec:lean}) and, as of version~9, its closed form on the power family $m=b^j$ (Theorem~\ref{thm:powclosed}, Section~\ref{sec:lean}); Corollary~\ref{cor:ppgroup} and the further group-valued closed form called Theorem~P in subsequent work are not formalized as such. As of version~10, Theorem~\ref{thm:coprime} is proved on paper and formalized in Lean~4, as of version~11 so is Theorem~\ref{thm:ncaligned}, as of version~12 so is Theorem~\ref{thm:ncdigit}, as of version~13 so is Theorem~\ref{thm:rs} on the Rudin--Shapiro block family of Section~\ref{sec:block}, and as of version~14 so is Theorem~\ref{thm:td} for the block $cc$ ($c=b-1$) counts in bases $b\ge3$ (Section~\ref{sec:blockb}; Section~\ref{sec:lean}). Eighth, for an arbitrary digit $d$ with $1\le d\le b-1$ in bases $b\ge3$, we give a closed formula for the repeated-digit block $dd$ counts for $m=kb^z$ with $\gcd(k,b)=1$ (Theorem~\ref{thm:dd}, Section~\ref{sec:blockd}), proved on paper and formalized in Lean~4 (Section~\ref{sec:lean}); at $d=b-1$ it is Theorem~\ref{thm:td}. Ninth, for the block $cc$ ($c=b-1$) in bases $b\ge3$ with $\gcd(k,b)>1$, $b\nmid k$ and $B_b(k)\mid b$, Theorem~\ref{thm:nctd} (Section~\ref{sec:blocknc}) gives the closed formula $\sco_b(mX_{b,M,R}+r)=M(K_0+2)+e(r_0)+[z\ge1]z(1+[\lfloor r/b^{z-1}\rfloor\ge k(b-1)])$ for $m=kb^z$, where $K_0=k/B_b(k)$, $r_0=\lfloor r/b^z\rfloor$ and $e(r_0)\in\{0,1,2,4\}$ is given explicitly; the unaligned case $B_b(k)\nmid b$ remains open. Tenth, for two distinct digits $d\ne e$ with $d\ge1$ in bases $b\ge3$, we give a closed formula for the block $de$ counts for $m=kb^z$ with $\gcd(k,b)=1$ (Theorem~\ref{thm:de}, Section~\ref{sec:blockde}), proved on paper and formalized in Lean~4 (Section~\ref{sec:lean}); the value is independent of $R$, while the case $d=0$ remains open and is $R$-dependent on the tested ranges.
\end{abstract}

\section{Introduction}

Fix $b\ge2$ and let $A_b=\{0,\dots,b-1\}$. For a word $w=w_{\ell-1}\cdots w_0\in A_b^*$, read from most significant to least significant digit, put
\[
 \val_b(w)=\sum_{j=0}^{\ell-1}w_jb^j .
\]
The expansion $\rep_b(n)$ has no leading zeros, with $\rep_b(0)=\varepsilon$. If $|w|_c$ denotes the number of occurrences of the digit $c$, define
\[
 X_{b,c,M,R}=\{n\in\N:\ |\rep_b(n)|_c\equiv R\pmod M\},
 \qquad M\ge2,\quad 0\le R<M .
\]
For a set $Y\subseteq\N$, the language $\val_b^{-1}(Y)$ consists of all words whose value belongs to $Y$; equivalently, it is $0^*\rep_b(Y)$. Its state complexity, written $\sco_b(Y)$, is the number of its left quotients, or equivalently the number of states of its minimal complete deterministic automaton. We write
\[
 T=mX_{b,c,M,R}+r=\{mn+r:n\in X_{b,c,M,R}\},\qquad
 L=\val_b^{-1}(T),
\]
and abbreviate $\sco_b(T)=\sco_b(L)$. Throughout, $m\ge1$ and $0\le r<m$ unless explicitly stated otherwise.

The Thue--Morse set is $\mathcal T=X_{2,1,2,0}$. Charlier, Cisternino and Massuir \cite{ccm} determined the state complexity of $m\mathcal T+r$ in every base $2^p$: if $m=k2^z$ with $k$ odd, then
\[
 \sco_{2^p}(m\mathcal T+r)=2k+\lceil z/p\rceil .
\]
They also conjectured that for a prime-power base $b=q^p$ (with $q$ prime), a digit-counting set $X_{b,c,M,R}$, and $m=kq^z$ with $\gcd(k,q)=1$, the corresponding value is $Mk+\lceil z/p\rceil$. The conjecture is stated for every digit $c\in A_b$ and every $0\le r<m$; see \cite{ccm,massuir}. The conference version \cite{ccmconf} states the conjecture only for $r=0$.

The companion note \cite{liu-note} proves that, for $c\ne0$ and every base $b\ge2$,
\[
 \sco_b(mX_{b,c,M,R}+r)=Mk+z
 \qquad\text{when }m=kb^z,\quad \gcd(k,b)=1 .
\]
Thus the conjecture holds in prime bases, and in prime-power bases when the exponent is aligned with the base. The note also shows that the two hypotheses of its aligned corollary, namely $c\ne0$ and $p\mid z$, cannot be dropped: it proves that $c=0$ with $b=2,M=2,R=0,m=1,r=0$ has state complexity $\ne2$ (the value predicted by the conjecture), and that $b=4,c=1,M=2,R=0,m=2,r=0$ has state complexity $\ne3$. The exact values $3$ and $4$ are obtained by DFA minimization; they are not part of the formal proof in Lean. The value $4$ is also implied by the square formula of the present paper ($b=4$, $q=2$, $k=1$, $m=2$, $r=0$), whereas $3$ remains only a computational value.

The present paper has twelve main ingredients.

\begin{enumerate}
\item \textbf{A multiplier law for arbitrary bases.} For $c\ne0$, increasing $m$ to $mb$ and simultaneously replacing $r$ by $br+d_0$ increases the state complexity by exactly one. No coprimality assumption is needed. This law is stronger than a formula for aligned multiples: it reduces every unaligned perfect-power case to an exponent $s<p$.

\item \textbf{Closed formulas for perfect-power bases.} If $b=q^p$, $m=kq^s$, $1\le s\le p-1$, and $\gcd(k,q)=1$, we obtain
\[
 \sco_b(mX_{b,c,M,R}+r)
 =M\bigl(k+|D_Q(k,c_0)|\bigr)+\varepsilon ,
 \qquad Q=q^{p-s},\quad c=c_1Q+c_0 .
\]
Here $D_Q$ has at most two explicitly computable elements, and $\varepsilon\in\{0,1\}$ is given by a simple condition on $r$. In particular, the value can depend on $r$, so the conjecture of independence of $r$ is false in general. For example, for $b=4$, $c=1$, $M=2$, $R=0$, and $m=6$, the values are $8$ for $r\in\{1,4\}$ and $9$ for the other four residues \cite{liu-note}. The case $p=2$ is included, but the general formula also permits composite $q$.

The multiplier law also explains why the closed formula applies after removing whole powers of the base. If $m=kq^{tp+s_0}$ with $0\le s_0<p$, then stripping $t$ factors of $b=q^p$ adds exactly $t$ states and replaces $r$ by $\lfloor r/b^t\rfloor$. Thus the exponent $s$ in the formula is always the least nonnegative residue of the exponent of $q$ modulo $p$: when $s_0\ge1$ the reduced problem is that of Theorem~\ref{thm:general}, and when $s_0=0$ it is that of the aligned formula. Beyond perfect-power bases, for any base $b\ge2$ and $m=kb^j$ with $\gcd(k,b)>1$ and $B_b(k)\mid b$, Theorem~\ref{thm:ncdigit} below gives a closed formula for every nonzero digit $c$ (Section~\ref{sec:ncdigit}), while the case $B_b(k)\nmid b$ remains open.

\item \textbf{An exact zero-digit criterion.} For $c=0$, the multiplier step increases the state complexity by $1$ or $2$. We characterize the increment $2$ by a comparison of two classes in the minimal automaton of the smaller language. This is an exact, finite criterion, although not a closed arithmetic expression in $(m,r,d_0)$; it is formalized in Lean~4 (Section~\ref{sec:lean}). On the power family $m=b^j$ the criterion resolves to a closed formula, Theorem~\ref{thm:powclosed} below, also formalized in Lean~4. Section~\ref{sec:coprime} extends this closed formula to every $m=kb^j$ with $\gcd(k,b)=1$ (Theorem~\ref{thm:coprime}); this extension is proved on paper and also formalized in Lean~4 (Section~\ref{sec:lean}). Section~\ref{sec:ncaligned} treats the aligned noncoprime case $\gcd(k,b)>1$ with $B_b(k)\mid b$ and gives a closed formula there as well (Theorem~\ref{thm:ncaligned}), proved on paper and also formalized in Lean~4 (Section~\ref{sec:lean}).

\item \textbf{Group-valued digit sums.} Let $\varphi$ assign to each digit an element of a finite abelian group $G$ with $\varphi(0)=0$, and let $X_S$ be the set of $n$ whose digit weights sum into a target set $S\subseteq G$. Let $\gamma$ and $t$ be defined by the subgroup $H$ generated by the weights and by the translation stabilizer $K$ of $S\cap H$ (Section~\ref{sec:group}). If $U=S\cap H\ne\varnothing$, then $\sco_b(kb^zX_S+r)=k\gamma+zt$ for $\gcd(k,b)=1$ and $0\le r<kb^z$; moreover, for arbitrary $m\ge1$, $0\le r<m$, and $0\le d_0<b$ (even if $U=\varnothing$), the multiplier step $(m,r)\mapsto(mb,br+d_0)$ adds $t$. Weighted digit sums with integer weights, digit counts, and joint counts of two digits are special cases. This part is new in version 3. The main theorems of this part (Theorems~\ref{thm:gA}, \ref{thm:gB}, Corollaries~\ref{cor:gC} and \ref{cor:gD}(a),(b)) are formalized in Lean~4, and Corollary~\ref{cor:gD}(c) is formalized in version~9 (Section~\ref{sec:lean}).

\item \textbf{Permutation automata.} The commuting translations of Section~\ref{sec:group} are replaced by arbitrary permutations of a finite state set, with the letter $0$ acting as the identity. If $X\ne\varnothing$, the aligned formula is $\sco_b(kb^zX+r)=k\sco_b(X)+z\operatorname{acc}(X)$, where $\operatorname{acc}(X)$ is the number of accepting states of the minimal automaton, and the multiplier step adds $\operatorname{acc}(X)$ for every $m$. No commutativity or freeness of the action is required. This part, new in version 4, proves Conjecture~45 of version~3. Theorems~\ref{thm:pA} and~\ref{thm:pB} and Corollary~\ref{cor:pC} are formalized in Lean~4.

\item \textbf{Permutation automata over perfect-power bases.} For $b=q^p$, $m=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$, the state complexity of $mX+r$ for a set $X$ recognized by a minimal permutation automaton is a sum over layers $\beta<k$ of counts of full window functions (Theorem~\ref{thm:pwindow}). No commutativity is used: distinct states are separated by minimality, and different layers are separated by a coprimality argument. At $s=p$ the window has one coordinate and the count is $k\sco_b(X)+\operatorname{acc}(X)$ (Corollary~\ref{cor:ppaligned}). For the standard quotient presenter of Section~\ref{sec:group} the same count becomes a count of difference-window classes (Corollary~\ref{cor:ppgroup}); the further closed form called Theorem~P in subsequent work is not proved here and is not formalized. This part is new in version 5.

\item \textbf{Permutation automata in a general base.} Section~\ref{sec:permpp} assumes $b=q^p$. With a general base $b\ge2$ and $m=m_0b^z$, $b\nmid m_0$, put $A_1=\gcd(m_0,b)$, $K_1=m_0/A_1$ and $Q_1=b/A_1$, and define the one-step window count $\mathrm{GW}$ by the same layer definition with these parameters (Section~\ref{sec:permgen}). Let $B_b(m_0)=\prod_{p\mid b}p^{v_p(m_0)}$. Theorem~\ref{thm:genA} states that if $B_b(m_0)\mid b$ then $\sco_b(mX+r)=\mathrm{GW}+z\operatorname{acc}(X)$ for every minimal permutation presenter and every $0\le r<m$, an empty language giving $1$; Corollary~\ref{cor:genA} states the same count at $m_0$ itself. Theorem~\ref{thm:gennec}, proved on paper and formalized in Lean~4 in its existential form at $z=0$ and at general $z$ (Section~\ref{sec:lean}), says that if $B_b(m_0)\nmid b$ then some minimal permutation presenter and residue, namely the digit-sum presenter at residue $0$, already has one-step window count strictly larger than $\sco_b(m_0X)$. Hence, for fixed $b$ and $m_0$ with $b\nmid m_0$, the one-step window formula holds for all $z\ge0$, all such presenters and all residues $0\le r<m_0b^z$ if and only if $B_b(m_0)\mid b$. In the remaining case, Propositions~\ref{prop:genlayers} and~\ref{prop:genB} hold on paper (Section~\ref{sec:permgen}) and are formalized in Lean~4 (Section~\ref{sec:lean}): with $K_0=m_0/B_b(m_0)$ and $\ell^*=\min\{\ell\ge0:B_b(m_0)\mid b^\ell\}$, for $X\ne\varnothing$ coordinates in different classes modulo $K_0$ never have the same left quotient, and inside one class the quotient is determined by the $\ell^*$ step window function together with the accepted suffixes of length less than $\ell^*$. The short suffix part is the truncation of the left quotient at word length less than $\ell^*$, not a closed arithmetic formula; the nontrivial content of the proposition is the compression of all suffixes of length at least $\ell^*$ into that finite window and the separation modulo $K_0$. For $b=q^p$ and $m_0=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$ one has $K_1=k$ and $Q_1=q^{p-s}$, and Section~\ref{sec:permgen} reduces to Section~\ref{sec:permpp}. This part was introduced in version~6, where Theorem~\ref{thm:genA}, Corollary~\ref{cor:genA}, the empty case and the existential necessity of Theorem~\ref{thm:gennec} were formalized in Lean~4; version~7 adds the Lean~4 formalization of Propositions~\ref{prop:genlayers} and~\ref{prop:genB} and of the equivalence \path{genHyp_iff_genB_dvd}; version~9 adds the general-$z$ necessity of Theorem~\ref{thm:gennec} and its exact-range equivalence at $z=0$ (Section~\ref{sec:lean}).

\item \textbf{Block counts for the Rudin--Shapiro family.} In base $2$, let $\operatorname{occ}(x)$ be the number of (possibly overlapping) occurrences of the block $11$ in $\rep_2(x)$, and let $X_{M,R}=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}$. The minimal automaton of $X_{M,R}$ has $2M$ states, but the letter $1$ does not act as a permutation: the states $(0,c)$ and $(1,c-1)$ both map to $(1,c)$ under the letter $1$. Theorem~\ref{thm:rs} (Section~\ref{sec:block}) therefore falls outside Theorems~\ref{thm:pA} and~\ref{thm:pB}; it gives $\sco_2(mX_{M,R}+r)$ explicitly for every $m=k2^z$ with $k$ odd, and the value is independent of $R$. This part is new in version 13 and is formalized in Lean~4 (Section~\ref{sec:lean}).
\item \textbf{Block counts in bases $b\ge3$.} In base $b\ge3$, let $c=b-1$ and let $\operatorname{occ}(x)$ be the number of (possibly overlapping) occurrences of the block $cc$ in $\rep_b(x)$, with $X_{b,M,R}=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}$. Theorem~\ref{thm:td} (Section~\ref{sec:blockb}) gives $\sco_b(mX_{b,M,R}+r)$ explicitly for every $m=kb^z$ with $\gcd(k,b)=1$, independently of $R$; the minimal automaton of $X_{b,M,R}$ is not a permutation automaton. At $b=2$ the formula differs from Theorem~\ref{thm:rs} only in the exceptional branch $z\ge1$, $a=h$ of Section~\ref{sec:block}, so it is stated only for $b\ge3$. This part is new in version 14 and is formalized in Lean~4 (Section~\ref{sec:lean}).
\item \textbf{Repeated-digit blocks in bases $b\ge3$.} In base $b\ge3$, let $1\le d\le b-1$ and let $\operatorname{occ}_d(x)$ be the number of (possibly overlapping) occurrences of the block $dd$ in $\rep_b(x)$, with $X_{b,d,M,R}=\{x\ge0:\operatorname{occ}_d(x)\equiv R\pmod M\}$. Theorem~\ref{thm:dd} (Section~\ref{sec:blockd}) gives $\sco_b(mX_{b,d,M,R}+r)$ explicitly for every $m=kb^z$ with $\gcd(k,b)=1$, independently of $R$; the minimal automaton of $X_{b,d,M,R}$ is not a permutation automaton. At $d=b-1$ it is Theorem~\ref{thm:td} of Section~\ref{sec:blockb}. This part is new in version 15 and is formalized in Lean~4 (Section~\ref{sec:lean}).
\item \textbf{The top-digit block for aligned noncoprime multipliers.} In base $b\ge3$, let $c=b-1$ and let $\operatorname{occ}(x)$ be the number of (possibly overlapping) occurrences of the block $cc$ in $\rep_b(x)$, with $X_{b,M,R}=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}$. Theorem~\ref{thm:nctd} (Section~\ref{sec:blocknc}) gives $\sco_b(mX_{b,M,R}+r)$ explicitly for every $m=kb^z$ with $\gcd(k,b)>1$, $b\nmid k$ and $B_b(k)\mid b$, namely at $z=0$ the value $M(K_0+2)+e(r_0)$ with $e(r_0)\in\{0,1,2,4\}$ (for $z\ge1$ the term $z(1+[\lfloor r/b^{z-1}\rfloor\ge k(b-1)])$ is added), independently of $R$. This part is new in version 16 and is formalized in Lean~4 (Section~\ref{sec:lean}). The unaligned case $B_b(k)\nmid b$ remains open.
\item \textbf{Two-digit blocks with distinct digits in bases $b\ge3$.} In base $b\ge3$, let $d\ne e$ with $1\le d\le b-1$ and $0\le e\le b-1$, and let $\operatorname{occ}(x)$ be the number of occurrences of the block $de$ in $\rep_b(x)$, with $X=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}$. Theorem~\ref{thm:de} (Section~\ref{sec:blockde}) gives $\sco_b(mX+r)$ explicitly for every $m=kb^z$ with $\gcd(k,b)=1$, independently of $R$, in the two branches $e\ge1$ and $e=0$; the minimal automaton of $X$ is not a permutation automaton. This part is new in version 17 and is formalized in Lean~4 (Section~\ref{sec:lean}). The case $d=0$ (blocks $0e$) is not covered and is $R$-dependent on the tested ranges (Section~\ref{sec:numerical}).
\end{enumerate}

The rest of the paper is organized as follows. Section~\ref{sec:prefix} introduces the prefix-value framework. Section~\ref{sec:multiplier} proves the multiplier law. Section~\ref{sec:group} extends the aligned formula and the multiplier law to group-valued digit sums. Section~\ref{sec:perm} extends them to arbitrary permutation automata, including noncommuting actions. Sections~\ref{sec:square} and \ref{sec:general} treat $b=q^2$ and general $b=q^p$, respectively, for digit-counting sets. Section~\ref{sec:permpp} then proves the perfect-power window formula for arbitrary minimal permutation automata and its group-valued specialization. Section~\ref{sec:permgen} removes the perfect-power assumption, states the exact range of the one-step window count in a general base, and gives the bounded-depth description that remains outside that range. Section~\ref{sec:zero} treats $c=0$ and gives a closed formula on the power family $m=b^j$; Section~\ref{sec:coprime} extends it to every $m=kb^j$ with $\gcd(k,b)=1$; Section~\ref{sec:ncaligned} treats the aligned noncoprime case $\gcd(k,b)>1$ with $B_b(k)\mid b$ for the zero digit; Section~\ref{sec:ncdigit} treats the same aligned range for a nonzero digit $c$; Section~\ref{sec:block} gives an exact value for the block family $X_{M,R}$ of base $2$, whose minimal automaton is not a permutation automaton. Section~\ref{sec:blockb} gives the corresponding exact value for the block $cc$ counts in bases $b\ge3$ (Theorem~\ref{thm:td}). Section~\ref{sec:blockd} extends it to an arbitrary block $dd$ with $1\le d\le b-1$ (Theorem~\ref{thm:dd}). Section~\ref{sec:blocknc} treats the same block $cc$ for aligned noncoprime multipliers $\gcd(k,b)>1$ with $B_b(k)\mid b$ (Theorem~\ref{thm:nctd}). Section~\ref{sec:blockde} treats two distinct digits $d\ne e$ with $d\ge1$ for the block $de$ when $\gcd(k,b)=1$ (Theorem~\ref{thm:de}). Section~\ref{sec:numerical} records the computational checks, Section~\ref{sec:scope} states the remaining boundaries and open problems, and Section~\ref{sec:lean} gives the formalization status.

\section{Prefix values and quotients}\label{sec:prefix}

The prefix-value framework is elementary: it records the value $N$ of the prefix already read and tests membership of $Nb^{|v|}+\val_b(v)$ for each remaining suffix $v$. Its usefulness is that the arithmetic of divisibility and digit counts can be studied without constructing a product automaton. The reduced automata in Sections~\ref{sec:square} and \ref{sec:general} are derived from this framework and then shown to be minimal.

Throughout this section and the next, let
\[
 \chi(n)=|\rep_b(n)|_c\bmod M,\qquad 0\le\chi(n)<M .
\]
For $T=mX_{b,c,M,R}+r$ with $0\le r<m$, membership has the useful form
\begin{equation}\label{eq:memT}
 N\in T\iff N\bmod m=r\quad\text{and}\quad \chi(\lfloor N/m\rfloor)=R .
\end{equation}
Indeed, $N=mn+r$ for some $n\ge0$ precisely when $N\bmod m=r$, and then $n=\lfloor N/m\rfloor$.

If $w$ has value $N$ and $v$ has length $\ell$ and value $e<b^\ell$, then $\val_b(wv)=Nb^\ell+e$. Consequently the left quotient $w^{-1}L$ depends only on $N=\val_b(w)$. We write
\[
 Q_N=\{v:\ Nb^{|v|}+\val_b(v)\in T\}.
\]
The state complexity $\sco_b(T)$ is the number of distinct sets $Q_N$.

\begin{lemma}[Block additivity]\label{lem:block}
If $c\ne0$ and $0\le u<b^s$, then
\[
 \chi(ab^s+u)\equiv\chi(a)+\chi(u)\pmod M .
\]
\end{lemma}
\begin{proof}
For $a\ge1$,
\[
 \rep_b(ab^s+u)=\rep_b(a)\,0^{s-|\rep_b(u)|}\,\rep_b(u).
\]
The inserted zeros do not contribute because $c\ne0$. The case $a=0$ is immediate.
\end{proof}

The hypothesis $c\ne0$ is essential here: when $c=0$, inserted zeros do contribute, and the equality may fail.

\begin{lemma}[Divisibility decomposition]\label{lem:split}
Suppose $c\ne0$, $N=mYb^s+D$, and $0\le D<mb^s$. Then
\[
 N\in T\iff D\bmod m=r\quad\text{and}\quad
 \chi(Y)+\chi(\lfloor D/m\rfloor)\equiv R\pmod M .
\]
\end{lemma}
\begin{proof}
We have $N\bmod m=D\bmod m$ and
\[
 \lfloor N/m\rfloor=Yb^s+\lfloor D/m\rfloor,
 \qquad \lfloor D/m\rfloor<b^s .
\]
Apply \eqref{eq:memT} and Lemma~\ref{lem:block}.
\end{proof}

\begin{lemma}[Prefix-value criterion for $c\ne0$]\label{lem:prefix}
Let $k\ge1$ and $0\le r_0<k$. If $N\equiv N'\pmod k$ and
$\chi(\lfloor N/k\rfloor)=\chi(\lfloor N'/k\rfloor)$, then $Q_N=Q_{N'}$ for the language $kX_{b,c,M,R}+r_0$.
\end{lemma}
\begin{proof}
Write $\ell=|v|$ and $e=\val_b(v)$. Then
\[
 Nb^\ell+e=k\bigl(\lfloor N/k\rfloor b^\ell\bigr)
             +\bigl((N\bmod k)b^\ell+e\bigr).
\]
The second summand is less than $kb^\ell$, and by Lemma~\ref{lem:block} its digit count is independent of the choice of $N$ with the same residue modulo $k$. The two displayed hypotheses therefore give the same membership test for every $v$.
\end{proof}

In particular, for $k=m$, the quotient $Q_N$ is determined by
\[
 \pi_m(N)=\bigl(N\bmod m,\ \chi(\lfloor N/m\rfloor)\bigr).
\]
This is a right congruence, but it need not be minimal. The distinction between a congruence and the minimal automaton is central to the proofs below.

For $c=0$, the corresponding criterion needs one extra coordinate. Put
\[
 f_k(N)=[N<k],
\]
where $[P]$ denotes the Iverson bracket, equal to $1$ if $P$ holds and to $0$ otherwise.
If $N\equiv N'\pmod k$, $f_k(N)=f_k(N')$, and
$\chi(\lfloor N/k\rfloor)=\chi(\lfloor N'/k\rfloor)$, then $Q_N=Q_{N'}$. The flag $f_k$ cannot be omitted: when $N<k$, the block preceding a suffix is zero, whereas for $N\ge k$ the padding zeros inserted into the low block of the expansion are counted. We return to this point in Section~\ref{sec:zero}.

\section{The multiplier law}\label{sec:multiplier}

The multiplier law requires the remainder to be transformed at the same time as the multiplier. This requirement is not technical: it expresses the exact way in which appending a base digit interacts with divisibility.

\begin{theorem}[Multiplier law]\label{thm:multiplier}
Let $b\ge2$, $c\in\{1,\dots,b-1\}$, $M\ge2$, $0\le R<M$, $m\ge1$, $0\le r<m$, and $0\le d_0<b$. Put $r'=br+d_0$. Then
\[
 \sco_b\bigl(mbX_{b,c,M,R}+r'\bigr)
 =\sco_b(mX_{b,c,M,R}+r)+1 .
\]
Neither $m$ nor $b$ is required to be a prime power, and $m$ need not be coprime to $b$.
\end{theorem}

\begin{proof}
Write
\[
 T=mX_{b,c,M,R}+r,\qquad T'=mbX_{b,c,M,R}+r',
\]
and let $Q_N$ and $Q'_N$ be the quotients of $T$ and $T'$, respectively. Note that $r'<mb$.

\emph{Step 1: an exact quotient identity.} Write $v[d_0]$ for the word obtained by appending the digit $d_0$ to $v$. For every $N\ge0$ and every word $v$,
\begin{equation}\label{eq:shift}
 v[d_0]\in Q'_N\iff v\in Q_N .
\end{equation}
Indeed, if $\ell=|v|$ and $e=\val_b(v)$, then
\[
 Nb^{\ell+1}+\val_b(v[d_0])=b(Nb^\ell+e)+d_0 .
\]
Set $u=Nb^\ell+e$. Since $r'=br+d_0$ and $r<m$,
\[
 bu+d_0\in T'
 \iff mb\mid b(u-r)\ \text{ and }\
       \chi\!\left(\frac{bu+d_0}{mb}\right)=R .
\]
The divisibility condition is $m\mid u-r$. If $u\equiv r\pmod m$, write $u=mY+r$; then
\[
 bu+d_0=mbY+r',\qquad \left\lfloor\frac{bu+d_0}{mb}\right\rfloor=Y .
\]
Hence $bu+d_0\in T'$ if and only if $mY+r\in T$, that is, $u\in T$. This proves \eqref{eq:shift}.

Moreover, a nonempty word $w$ can belong to $Q'_N$ only if it ends in $d_0$: otherwise
$Nb^{|w|}+\val_b(w)\equiv r'\pmod{mb}$ is impossible, since reduction modulo $b$ forces its last digit to be $d_0$. Therefore
\begin{equation}\label{eq:qprime}
 Q'_N=
 \bigl(\{\varepsilon\}\ \text{if }N\in T'\bigr)
 \ \dot\cup\ \{v[d_0]:v\in Q_N\}.
\end{equation}
This identity uses only arithmetic and remains valid for $c=0$.

\emph{Step 2: encoding quotients by pairs.} Let $t(N)=[N\in T']$. By \eqref{eq:qprime}, $Q'_N$ is completely determined by the pair $(Q_N,t(N))$. Conversely, the empty-word membership recovers $t(N)$, and the membership of words ending in $d_0$ recovers $Q_N$. Thus
\begin{equation}\label{eq:pairs}
 \sco_b(T')=\#\{(Q_N,t(N)):N\ge0\}.
\end{equation}
It remains to determine how many classes of the smaller automaton are split by $t$.

\emph{Step 3: all accepting prefixes have the same quotient.} Suppose $N\in T'$. Write
\[
 N=r'+mby,\qquad \chi(y)=R .
\]
For a word $v$ of length $\ell$ and value $e$, put $D=r'b^\ell+e$. Since $e<b^\ell$ and $r'<mb$, so that $r'+1\le mb$,
\[
 D=r'b^\ell+e<(r'+1)b^\ell\le mb^{\ell+1}.
\]
Also $Nb^\ell+e=mb^{\ell+1}y+D$. By Lemma~\ref{lem:split},
\[
 Nb^\ell+e\in T
 \iff D\bmod m=r\ \text{ and }\
       \chi(b^{\ell+1}y)+\chi(\lfloor D/m\rfloor)\equiv R\pmod M .
\]
Because $c\ne0$, appending zeros does not change the digit count, so $\chi(b^{\ell+1}y)=\chi(y)=R$. Consequently
\begin{equation}\label{eq:p1}
 Nb^\ell+e\in T
 \iff D\bmod m=r\quad\text{and}\quad \chi(\lfloor D/m\rfloor)=0 .
\end{equation}
The right-hand side is independent of $N$ and $y$. Thus all $N\in T'$ have the same quotient, denoted $Q^\star$.

\emph{Step 4: exactly one class is split.} Every class other than $Q^\star$ contains no member of $T'$, so $t$ is identically zero on it and does not split it. We show that $Q^\star$ also contains a nonmember of $T'$.

Choose $N\in T'$ and write $N=r'+mby$ with $\chi(y)=R$. Put $q=\lfloor r'/m\rfloor$ and $s_0=r'\bmod m$. By Lemma~\ref{lem:prefix}, any $N_0$ satisfying
\begin{equation}\label{eq:p2data}
 N_0\equiv N\pmod m,\qquad
 \chi(\lfloor N_0/m\rfloor)=\chi(\lfloor N/m\rfloor)
\end{equation}
has quotient $Q^\star$. Now
\[
 \lfloor N/m\rfloor=q+by .
\]
We use the following attainability fact: if $0\le\tau<b$ and $0\le x<M$, there is $A\ge0$ such that
$\chi(Ab+\tau)=x$. To see this, append the digit $\tau$ to a block consisting of a suitable number of copies of $c$; block additivity shows that the residue can be prescribed arbitrarily.

Choose $\tau\in A_b\setminus\{q\bmod b\}$, which is possible because $b\ge2$, and choose $A$ with $\chi(Ab+\tau)=\chi(q+by)$. Set
\[
 Y=Ab+\tau,\qquad N_0=mY+s_0 .
\]
Then \eqref{eq:p2data} holds, so $Q_{N_0}=Q^\star$. On the other hand,
\[
 N_0-r'=m(Y-q).
\]
Thus $N_0\equiv r'\pmod{mb}$ if and only if $b\mid Y-q$, that is, $Y\equiv q\pmod b$. The choice $Y\equiv\tau$ excludes this congruence, so $N_0\notin T'$. Hence $t$ takes both values on $Q^\star$, and this class is split.

Combining \eqref{eq:pairs} with Steps 3 and 4 gives exactly one additional quotient. This proves the theorem.
\end{proof}

\subsection{Iteration and the aligned formula}

\begin{corollary}[Iterated multiplier law]\label{cor:iterate}
Let $b\ge2$, $c\in\{1,\dots,b-1\}$, $M\ge2$, $0\le R<M$, $m\ge1$, $z\ge1$, and $0\le r<mb^z$. Then
\[
 \sco_b(mb^zX_{b,c,M,R}+r)
 =\sco_b\bigl(mX_{b,c,M,R}+\lfloor r/b^z\rfloor\bigr)+z .
\]
\end{corollary}
\begin{proof}
Put $r^{(j)}=\lfloor r/b^j\rfloor$ for $0\le j\le z$, so that $r^{(0)}=r$ and $r^{(z)}=\lfloor r/b^z\rfloor<m$.

We first record a step. Let $j\ge1$ and $0\le\tau<mb^j$. Apply Theorem~\ref{thm:multiplier} to the multiplier $mb^{j-1}$, the remainder $\lfloor\tau/b\rfloor$ and the digit $d_0=\tau\bmod b$. Since
\[
 b\lfloor\tau/b\rfloor+d_0=\tau
 \qquad\text{and}\qquad
 0\le\lfloor\tau/b\rfloor<mb^{j-1},
\]
the theorem gives
\begin{equation}\label{eq:step}
 \sco_b(mb^jX+\tau)
 =\sco_b\bigl(mb^{j-1}X+\lfloor\tau/b\rfloor\bigr)+1 .
\end{equation}
Now apply \eqref{eq:step} to $\tau=r^{(i-1)}$ for $i=1,\dots,z$. The hypothesis $r^{(i-1)}<mb^{z-i+1}$ holds because
\[
 r^{(i-1)}=\lfloor r/b^{i-1}\rfloor\le r/b^{i-1}<mb^z/b^{i-1}=mb^{z-i+1},
\]
and $\lfloor r^{(i-1)}/b\rfloor=r^{(i)}$. With $j=z-i+1$, \eqref{eq:step} reads
\[
 \sco_b\bigl(mb^{z-i+1}X+r^{(i-1)}\bigr)
 =\sco_b\bigl(mb^{z-i}X+r^{(i)}\bigr)+1 .
\]
Summing these identities for $i=1,\dots,z$ telescopes to
$\sco_b(mb^zX+r)=\sco_b(mX+r^{(z)})+z$.
\end{proof}

\begin{corollary}[Aligned formula]\label{cor:aligned}
Let $b\ge2$, $c\in\{1,\dots,b-1\}$, $M\ge2$, $0\le R<M$, $z\ge0$, $k\ge1$, $\gcd(k,b)=1$, and $0\le r<kb^z$. Then
\[
 \sco_b(kb^zX_{b,c,M,R}+r)=Mk+z .
\]
\end{corollary}
\begin{proof}
If $z=0$ this is the aligned formula of the companion note \cite{liu-note}. If $z\ge1$, Corollary~\ref{cor:iterate} gives
\[
 \sco_b(kb^zX+r)=\sco_b(kX+r_0)+z,\qquad r_0=\lfloor r/b^z\rfloor<k ,
\]
and the case $z=0$ gives $\sco_b(kX+r_0)=Mk$.
\end{proof}

\begin{remark}[Why the remainder cannot be held fixed]\label{rem:remainder}
The literal formula with the same $r$ after replacing $m$ by $mb$ is false. For example, take
\[
 b=4,\quad c=1,\quad M=2,\quad R=0,\quad m=6,\quad r=1 .
\]
Then
\[
 \sco_4(6X_{4,1,2,0}+1)=8,\qquad
 \sco_4(24X_{4,1,2,0}+1)=10,
\]
whereas
\[
 \sco_4(24X_{4,1,2,0}+4)=9 .
\]
The last value is the one prescribed by the multiplier law. This example was independently checked during the review of the proof.
\end{remark}

\subsection{The zero-digit boundary}

The proof of Theorem~\ref{thm:multiplier} separates cleanly into a part valid for every $c$ and a part using $c\ne0$:

\begin{itemize}
\item the exact quotient identity \eqref{eq:shift} and the pair encoding \eqref{eq:pairs} remain valid when $c=0$;
\item Step 3 uses $c\ne0$: when $c=0$, appending zeros changes $\chi$, so accepting prefixes need not have the same quotient;
\item as a consequence, $t$ can split more than one class when $c=0$.
\end{itemize}
The exact behavior in that case is the subject of Section~\ref{sec:zero}.

\section{Group-valued digit sums}\label{sec:group}

Sections~\ref{sec:prefix} and \ref{sec:multiplier} use the digit count $\chi$ in two ways only: it is additive over blocks (Lemma~\ref{lem:block}), and a short block of nonzero digits realizes every residue modulo $M$. This section keeps these two properties and drops everything else. The count of one digit modulo $M$ becomes a sum of digit weights in a finite abelian group $G$, and the single residue $R$ becomes an arbitrary subset $S\subseteq G$. The aligned formula and the multiplier law remain true; the constants $M$ and $1$ are replaced by two integers $\gamma$ and $t$ determined by $G$, the weights and $S$. This section is new in version 3. It treats multipliers $m=kb^z$ with $\gcd(k,b)=1$ and the step $m\mapsto mb$ for arbitrary $m$. The perfect-power window formula for arbitrary permutation automata, and its specialization to the quotient presenter $H/K$ on paper, are proved in Section~\ref{sec:permpp}; the further closed group-valued form called Theorem~P in subsequent work is not proved or formalized here (Sections~\ref{sec:permpp} and~\ref{sec:scope}). The letters $K$, $S$ and $t$ have the meanings fixed below in this section only; elsewhere they denote other objects.

\subsection{Definitions and statements}

Let $G$ be a finite abelian group, written additively, let $b\ge2$, and let $\varphi\colon A_b\to G$ satisfy $\varphi(0)=0$. For a word $w=w_{\ell-1}\cdots w_0$ put
\[
 \Phi(w)=\sum_{i=0}^{\ell-1}\varphi(w_i),\qquad \Phi(n)=\Phi(\rep_b(n)).
\]
Because $\varphi(0)=0$, we have $\Phi(w)=\Phi(\val_b(w))$ for every word $w$, with or without leading zeros. For $S\subseteq G$ put
\[
 X_S=\{n\in\N:\ \Phi(n)\in S\}.
\]
Digit counting is the case $G=\Z/M\Z$, $\varphi(a)=[a=c]$ with $1\le c\le b-1$, and $S=\{R\}$: then $X_S=X_{b,c,M,R}$. The condition $c\ne0$ of the earlier sections is the condition $\varphi(0)=0$.

Let
\[
 H=\langle\varphi(1),\dots,\varphi(b-1)\rangle\le G,\qquad
 U=S\cap H,\qquad
 K=\{h\in H:\ U+h=U\}.
\]
Then $K$ is a subgroup of $H$. Since $\Phi(n)\in H$ for every $n$, we have $X_S=X_U$. Put
\[
 \gamma=[H:K],\qquad t=\frac{|U|}{|K|}.
\]
If $U=\varnothing$, then $K=H$, $\gamma=1$ and $t=0$. If $U\ne\varnothing$, then $U+K=U$, so $U$ is a union of cosets of $K$; $t\ge1$ is the number of these cosets, and we write $\bar U\subseteq H/K$ for the set of them.

\begin{theorem}[Aligned formula for group-valued sums]\label{thm:gA}
Let $b\ge2$, $\varphi(0)=0$, $S\subseteq G$, $k\ge1$ with $\gcd(k,b)=1$, $z\ge0$, $m=kb^z$ and $0\le r<m$. Then
\[
 \sco_b(mX_S+r)=
 \begin{cases}
 1,&U=\varnothing,\\
 k\gamma+zt,&U\ne\varnothing.
 \end{cases}
\]
In particular, the value does not depend on $r$.
\end{theorem}

For $U=\varnothing$ the language is empty and its state complexity is $1$, whereas the expression $k\gamma+zt$ would give $k$. Three cases with $U\ne\varnothing$ are used most often.
\begin{itemize}
\item If $S=\{s\}$ with $s\in H$, then $K=\{0\}$, $\gamma=|H|$, $t=1$, and the value is $|H|k+z$.
\item If $U$ is a single coset $a+K_0$ of a subgroup $K_0\le H$, then $K=K_0$, $t=1$, and the value is $[H:K_0]k+z$. Conversely, $t=1$ means exactly that $U$ is a single coset of $K$.
\item If $H\subseteq S$, then $U=H$, $\gamma=t=1$, and the value is $k+z$.
\end{itemize}

\begin{theorem}[Multiplier law for group-valued sums]\label{thm:gB}
Let $b\ge2$, $\varphi(0)=0$, $S\subseteq G$, $m\ge1$, $0\le r<m$ and $0\le d_0<b$. Then
\[
 \sco_b\bigl(mbX_S+br+d_0\bigr)=\sco_b(mX_S+r)+t .
\]
No assumption on $U$, on $\gcd(m,b)$ or on the primality of $b$ is made. For $U=\varnothing$ both sides equal $1$.
\end{theorem}

\begin{corollary}[Iterated multiplier law]\label{cor:gC}
Let $b\ge2$, $\varphi(0)=0$, $S\subseteq G$, $m\ge1$, $z\ge0$ and $0\le r<mb^z$. Then
\[
 \sco_b(mb^zX_S+r)=\sco_b\bigl(mX_S+\lfloor r/b^z\rfloor\bigr)+zt .
\]
\end{corollary}

\begin{corollary}[Weighted sums, digit counts and joint counts]\label{cor:gD}
Let $b\ge2$, $k\ge1$ with $\gcd(k,b)=1$, $z\ge0$, $m=kb^z$ and $0\le r<m$.
\begin{enumerate}
\item[(a)] \emph{Integer weights.} Let $M\ge1$, let $w_0,\dots,w_{b-1}$ be integers with $w_0=0$, let $R\in\Z$, and let $g=\gcd(M,w_1,\dots,w_{b-1})$. For
\[
 X=\Bigl\{n:\ \sum_i w_{d_i}\equiv R\pmod M\ \text{ for }\rep_b(n)=d_{\ell-1}\cdots d_0\Bigr\}
\]
we have
\[
 \sco_b(mX+r)=
 \begin{cases}
 \dfrac Mg\,k+z,&g\mid R,\\[1ex]
 1,&g\nmid R.
 \end{cases}
\]
\item[(b)] \emph{Digit counts.} For $1\le c\le b-1$, $M\ge2$ and $0\le R<M$, $\sco_b(mX_{b,c,M,R}+r)=Mk+z$, and Theorem~\ref{thm:gB} with $t=1$ is the multiplier law of Theorem~\ref{thm:multiplier}.
\item[(c)] \emph{Joint counts.} Let $c_1\ne c_2$ be digits in $\{1,\dots,b-1\}$, let $M_1,M_2\ge2$, and let $X$ be the set of $n$ in which $c_1$ occurs $R_1$ times modulo $M_1$ and $c_2$ occurs $R_2$ times modulo $M_2$. Then $\sco_b(mX+r)=M_1M_2k+z$, and the multiplier step adds $1$.
\end{enumerate}
\end{corollary}

Two points in (a) deserve attention. The subgroup $H$ can be proper, so the number of states is $M/g$ rather than $M$. The target $R$ can lie outside $H$, in which case $X$ is empty. If $g=M$ and $R\equiv0\pmod M$, then $X=\N$ and the value is $k+z$. The next example shows that $t>1$ occurs.

\begin{example}\label{ex:t2}
Let $b=2$, $G=\Z/4\Z$, $\varphi(1)=1$ and $S=\{0,1\}$. Then $\Phi(n)$ is the number of ones in the binary expansion of $n$, taken modulo $4$, and $X_S$ is the set of $n$ with this number $\equiv0$ or $1\pmod 4$. Here $H=G$, $U=S$, and $U+h=U$ only for $h=0$, so $K=\{0\}$, $\gamma=4$, $t=2$. Theorem~\ref{thm:gA} gives
\[
 \sco_2(mX_S+r)=4k+2z\qquad(m=k2^z,\ k\text{ odd},\ 0\le r<m),
\]
so the value is $4m$ for odd $m$ and $4+2z$ for $m=2^z$, and by Theorem~\ref{thm:gB} each doubling adds $2$ rather than $1$. The values for $m=1,\dots,16$ are
\[
 4,\ 6,\ 12,\ 8,\ 20,\ 14,\ 28,\ 10,\ 36,\ 22,\ 44,\ 16,\ 52,\ 30,\ 60,\ 12 .
\]
A computation of the minimal automata, reported in Section~\ref{sec:numerical}, agrees with all of them for every $r$.

The example also shows why the label of a short prefix in Section~\ref{sec:gupper} must record not only the shortest accepted suffix length $\alpha$ but also the coset $\lambda_\alpha\in\bar U$ (defined there). Take $m=2$ and $r=0$, so $k=1$ and $z=1$. The prefix values $0$ and $2$ both lie in $T=2X_S$, since $0=2\cdot0$, $2=2\cdot1$, and $\Phi(0)=0$, $\Phi(1)=1$ lie in $S$. Their quotients nevertheless differ: the word $10_2$ (value $2$) is accepted after $0$, because $0\cdot4+2=2\in T$, and rejected after $2$, because $2\cdot4+2=10=2\cdot5$ and $\Phi(5)=\Phi(101_2)=2\notin S$. In that notation, $\lambda_0(0)=\{0\}$ and $\lambda_0(2)=\{1\}$.

\end{example}

The restriction $r<mb^z$ in Corollary~\ref{cor:gC} is used in its proof and cannot simply be dropped: Section~\ref{sec:numerical} records a case with $r=mb^z$ in which the identity fails. For $G=\Z/M\Z$, $\varphi(a)=[a=c]$ and $S=\{R\}$, Theorem~\ref{thm:gB} is Theorem~\ref{thm:multiplier}, and Theorem~\ref{thm:gA} with $z=0$ is the aligned formula of the companion note \cite{liu-note}. The proofs below do not use either of them.

\subsection{Blocks}

\begin{lemma}[Block additivity]\label{lem:gblock}
For $a\ge0$, $s\ge0$ and $0\le u<b^s$,
\[
 \Phi(ab^s+u)=\Phi(a)+\Phi(u).
\]
\end{lemma}
\begin{proof}
The case $a=0$ is trivial. For $a\ge1$, $\rep_b(ab^s+u)=\rep_b(a)\,0^{s-|\rep_b(u)|}\,\rep_b(u)$, and the inserted zeros contribute $\varphi(0)=0$.
\end{proof}

\begin{lemma}[Short blocks]\label{lem:gshort}
For every $h\in H$ there is a word $P$ over $A_b$ with $|P|\le|H|-1$ and $\Phi(P)=h$. Consequently there is an integer $E$ with $0\le E<b^{|H|-1}$ and $\Phi(E)=h$.
\end{lemma}
\begin{proof}
Let $\Gamma$ be the directed graph on the vertex set $H$ with an edge $x\to x+\varphi(a)$, labelled $a$, for every $x\in H$ and every $1\le a\le b-1$. Every element of a finite group has finite order, so $-\varphi(a)=(\operatorname{ord}\varphi(a)-1)\varphi(a)$. Hence every element of $H$ is a sum of generators $\varphi(a)$ with nonnegative multiplicities, and there is a directed path in $\Gamma$ from $0$ to $h$. A shortest such path repeats no vertex, so it has at most $|H|-1$ edges. Its labels, read as a word $P$, give $\Phi(P)=h$ because the group is commutative. For the second statement take $E=\val_b(P)<b^{|P|}\le b^{|H|-1}$; then $\Phi(E)=\Phi(P)$.
\end{proof}

\begin{lemma}[Windows]\label{lem:gwindow}
Put $W=b^{|H|-1}$. For every $L_0\ge0$ and every $y\in H$ there is an integer $D$ with
\[
 L_0\le D<L_0+2W,\qquad \Phi(D)=y .
\]
\end{lemma}
\begin{proof}
Choose $A$ with $L_0\le AW<L_0+W$. By Lemma~\ref{lem:gshort} there is $E<W$ with $\Phi(E)=y-\Phi(A)$. Put $D=AW+E$. Lemma~\ref{lem:gblock} gives $\Phi(D)=y$, and $L_0\le AW\le D<AW+W<L_0+2W$.
\end{proof}

\begin{lemma}[Prescribed suffixes]\label{lem:gsuffix}
Let $m\ge1$, $0\le r<m$, $C\ge0$ and $h\in H$. For every sufficiently large $\ell$ there is $e$ with $0\le e<b^\ell$ such that $D=Cb^\ell+e$ satisfies
\[
 D\equiv r\pmod m,\qquad \Phi(\lfloor D/m\rfloor)=h .
\]
\end{lemma}
\begin{proof}
Take $\ell$ with $b^\ell>2mW+m+r$ and put $\nu=\lceil Cb^\ell/m\rceil$. By Lemma~\ref{lem:gwindow} there is $q$ with $\nu\le q<\nu+2W$ and $\Phi(q)=h$. Put $D=mq+r$ and $e=D-Cb^\ell$. Then $D\ge m\nu\ge Cb^\ell$, so $e\ge0$. Since $m\nu<Cb^\ell+m$,
\[
 D<m\nu+2mW+r<Cb^\ell+m+2mW+r<(C+1)b^\ell,
\]
so $e<b^\ell$. Finally $r<m$ gives $\lfloor D/m\rfloor=q$.
\end{proof}

\subsection{Quotients}

Fix $m\ge1$, $0\le r<m$, and put $T=mX_S+r$. As in Section~\ref{sec:prefix}, let $Q_N=\{v:\ Nb^{|v|}+\val_b(v)\in T\}$; then $\sco_b(T)$ is the number of distinct sets $Q_N$. Since $\Phi(n)\in H$ for all $n$,
\begin{equation}\label{eq:gmem}
 N\in T\iff N\bmod m=r\quad\text{and}\quad \Phi(\lfloor N/m\rfloor)\in U .
\end{equation}
Because $U+K=U$, membership of a sum $x+x'$ in $U$ depends on $x$ only through $x+K$. For $\lambda\in H/K$ and $h\in H$ we therefore write $\lambda+h\subseteq U$ if one, equivalently every, element of the coset $\lambda+h$ lies in $U$.

\begin{lemma}[Splitting]\label{lem:gsplit}
Let $s\ge0$, $Y\ge0$, $0\le D<mb^s$ and $N'=mYb^s+D$. Then
\[
 N'\in T\iff D\bmod m=r\quad\text{and}\quad \Phi(Y)+\Phi(\lfloor D/m\rfloor)\in U .
\]
\end{lemma}
\begin{proof}
We have $N'\bmod m=D\bmod m$ and $\lfloor N'/m\rfloor=Yb^s+\lfloor D/m\rfloor$ with $\lfloor D/m\rfloor<b^s$. Apply \eqref{eq:gmem} and Lemma~\ref{lem:gblock}.
\end{proof}

\begin{lemma}[Quotients mod $m$ and $K$]\label{lem:gquot}
If $N\equiv N'\pmod m$ and $\Phi(\lfloor N/m\rfloor)-\Phi(\lfloor N'/m\rfloor)\in K$, then $Q_N=Q_{N'}$.
\end{lemma}
\begin{proof}
Write $N=mA+c_0$ and $N'=mA'+c_0$ with $0\le c_0<m$. For a word of length $\ell$ and value $e$, write $c_0b^\ell+e=mq+d$ with $0\le d<m$; then $q<b^\ell$ because $c_0<m$. Hence $Nb^\ell+e=m(Ab^\ell+q)+d$, and by \eqref{eq:gmem} and Lemma~\ref{lem:gblock} the word is accepted after $N$ if and only if $d=r$ and $\Phi(A)+\Phi(q)\in U$. The same holds for $N'$ with $A'$ in place of $A$. Since $\Phi(A)-\Phi(A')\in K$ and $U+K=U$, the two conditions agree.
\end{proof}

\begin{lemma}[A finiteness argument]\label{lem:gfinite}
If $\delta\in H\setminus K$, there is $y\in U$ with $y+\delta\notin U$.
\end{lemma}
\begin{proof}
Otherwise $U+\delta\subseteq U$. Translation by $\delta$ is injective and $U$ is finite, so $U+\delta=U$, that is, $\delta\in K$.
\end{proof}

\subsection{The aligned formula: upper bound}\label{sec:gupper}

In this subsection and the next, $m=kb^z$ with $k\ge1$, $\gcd(k,b)=1$, $z\ge0$, $0\le r<m$, and $U\ne\varnothing$. (If $U=\varnothing$ then $T=\varnothing$ and all quotients are empty, so $\sco_b(T)=1$.)

\begin{lemma}[Suffixes of length at most $z$ and at least $z$]\label{lem:gsuffixes}
Let $N\ge0$ and let $v$ be a word of length $\ell$ and value $e$.
\begin{enumerate}
\item[(a)] If $\ell\le z$ and $v\in Q_N$, then $e=r\bmod b^\ell$.
\item[(b)] If $\ell\ge z$, write $N=kA+j$ with $0\le j<k$ and $D=jb^\ell+e$. Then $v\in Q_N$ if and only if
\[
 D\bmod m=r\quad\text{and}\quad \Phi(A)+\Phi(\lfloor D/m\rfloor)\in U .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $b^\ell\mid m$, the congruence $Nb^\ell+e\equiv r\pmod m$ gives $e\equiv r\pmod{b^\ell}$, and $0\le e<b^\ell$.

(b) We have $D<(j+1)b^\ell\le kb^\ell=mb^{\ell-z}$ and $Nb^\ell+e=mAb^{\ell-z}+D$. Apply Lemma~\ref{lem:gsplit} with $Y=A$ and $s=\ell-z$.
\end{proof}

For $0\le\alpha\le z$ let $P_\alpha(N)$ be the statement $Nb^\alpha+(r\bmod b^\alpha)\in T$. By Lemma~\ref{lem:gsuffixes}(a), $P_\alpha(N)$ says that the word of length $\alpha$ and value $r\bmod b^\alpha$ lies in $Q_N$, and it is the only word of length $\alpha$ that can lie in $Q_N$. If $P_\alpha(N)$ holds, then $Nb^\alpha+(r\bmod b^\alpha)=mY+r$ for a unique $Y=Y_\alpha(N)$, and $\Phi(Y)\in U$. Put
\[
 \lambda_\alpha(N)=\Phi(Y_\alpha(N))+K\in\bar U .
\]

\begin{lemma}[After a short accepted word]\label{lem:gafter}
Assume $P_\alpha(N)$ with $0\le\alpha\le z$, and put $\lambda=\lambda_\alpha(N)$. For every $\ell\ge\alpha$ and every word of length $\ell$ and value $e<b^\ell$, with $D=\lfloor r/b^\alpha\rfloor b^\ell+e$,
\[
 \text{the word lies in }Q_N\iff D\bmod m=r\quad\text{and}\quad \lambda+\Phi(\lfloor D/m\rfloor)\subseteq U .
\]
In particular, the right-hand side depends on $N$ only through $\lambda$.
\end{lemma}
\begin{proof}
Write $Y=Y_\alpha(N)$. From $Nb^\alpha=mY+b^\alpha\lfloor r/b^\alpha\rfloor$ we get $Nb^\ell+e=mYb^{\ell-\alpha}+D$. Since $r<m$ and $b^\alpha\mid m$, we have $\lfloor r/b^\alpha\rfloor+1\le m/b^\alpha$, hence $D<(\lfloor r/b^\alpha\rfloor+1)b^\ell\le mb^{\ell-\alpha}$. Apply Lemma~\ref{lem:gsplit} with $s=\ell-\alpha$.
\end{proof}

Define the \emph{label} of a prefix value $N$ as follows. If $P_\alpha(N)$ holds for some $\alpha<z$, let $\alpha$ be the least such number and put $\operatorname{lab}(N)=(\alpha,\lambda_\alpha(N))$. Otherwise put
\[
 \operatorname{lab}(N)=\bigl(N\bmod k,\ \Phi(\lfloor N/k\rfloor)+K\bigr).
\]
The labels of the first kind form the set $\{0,\dots,z-1\}\times\bar U$, with $zt$ elements; the labels of the second kind lie in $\{0,\dots,k-1\}\times H/K$, with $k\gamma$ elements. Let $\Omega$ be their disjoint union, tagged by kind (since $\bar U\subseteq H/K$ and the first coordinates can overlap); thus $|\Omega|=zt+k\gamma$.

\begin{proposition}[Equal labels give equal quotients]\label{prop:gupper}
If $\operatorname{lab}(N)=\operatorname{lab}(N')$, then $Q_N=Q_{N'}$. Consequently $\sco_b(T)\le zt+k\gamma$.
\end{proposition}
\begin{proof}
Let the common label be $(\alpha,\lambda)$ of the first kind. A word of length $\ell<\alpha$ is rejected after $N$ and after $N'$: acceptance would give $P_\ell(N)$ by Lemma~\ref{lem:gsuffixes}(a), contradicting the minimality of $\alpha$. For $\ell\ge\alpha$ the criterion of Lemma~\ref{lem:gafter} is the same for $N$ and $N'$.

Now let the common label be $(j,x)$ of the second kind. Then none of $P_0,\dots,P_{z-1}$ holds for $N$ or $N'$, so every word of length $\ell<z$ is rejected after both. For $\ell\ge z$ Lemma~\ref{lem:gsuffixes}(b) applies; its criterion depends on $N$ only through $j=N\bmod k$ and the class $x=\Phi(\lfloor N/k\rfloor)+K$, because $U+K=U$.
\end{proof}

\subsection{The aligned formula: lower bound}\label{sec:glower}

\begin{lemma}[Avoiding congruences]\label{lem:gavoid}
Let $s\ge0$, $\mu\ge1$, and let $o,\rho_0,\dots,\rho_{s-1}$ be integers. There is $\tau$ with $0\le\tau<b^s$ and
\[
 \mu\,(\tau\bmod b^{s-\beta})+o\ne \rho_\beta\qquad(0\le\beta<s).
\]
\end{lemma}
\begin{proof}
For fixed $\beta$, the equation $\mu x+o=\rho_\beta$ has at most one integer solution $x$, so the $\tau\in[0,b^s)$ violating the condition for this $\beta$ are those with $\tau\bmod b^{s-\beta}=x$, at most $b^\beta$ numbers. In total there are at most $\sum_{\beta=0}^{s-1}b^\beta=(b^s-1)/(b-1)<b^s$ bad values.
\end{proof}

We use the identity, valid for $\mu\ge1$, $0\le o<\mu$, $B\ge1$ and $Y\ge0$:
\begin{equation}\label{eq:gmodid}
 (\mu Y+o)\bmod(\mu B)=\mu\,(Y\bmod B)+o .
\end{equation}
It follows by writing $Y=BY_1+(Y\bmod B)$.

\begin{lemma}[Every label occurs]\label{lem:grep}
For every $\omega\in\Omega$ there is $N$ with $\operatorname{lab}(N)=\omega$.
\end{lemma}
\begin{proof}
\emph{Labels $(j,x)$ with $0\le j<k$ and $x\in H/K$.} Choose $a\in H$ with $a+K=x$. Apply Lemma~\ref{lem:gavoid} with $s=z$, $\mu=k$, $o=j$ and $\rho_\beta=\lfloor r/b^\beta\rfloor$, to get $\tau<b^z$. By Lemma~\ref{lem:gshort} choose $E$ with $\Phi(E)=a-\Phi(\tau)$, and put $Y_0=Eb^z+\tau$ and $N=kY_0+j$. Lemma~\ref{lem:gblock} gives $\Phi(Y_0)=\Phi(E)+\Phi(\tau)=a$. Hence $N\bmod k=j$ and $\Phi(\lfloor N/k\rfloor)+K=x$.

Suppose $P_\beta(N)$ holds for some $\beta<z$. Then $Nb^\beta+(r\bmod b^\beta)\equiv r\pmod{kb^z}$, that is, $Nb^\beta\equiv b^\beta\lfloor r/b^\beta\rfloor\pmod{kb^z}$, and dividing by $b^\beta$ gives $N\equiv\lfloor r/b^\beta\rfloor\pmod{kb^{z-\beta}}$. Since $b^{z-\beta}\mid b^z$, we have $Y_0\bmod b^{z-\beta}=\tau\bmod b^{z-\beta}$, so \eqref{eq:gmodid} gives $N\bmod kb^{z-\beta}=k(\tau\bmod b^{z-\beta})+j$. Also $\lfloor r/b^\beta\rfloor<kb^{z-\beta}$ because $r<kb^z$. Hence we get $k(\tau\bmod b^{z-\beta})+j=\lfloor r/b^\beta\rfloor$, contrary to the choice of $\tau$. So no $P_\beta(N)$ with $\beta<z$ holds and $\operatorname{lab}(N)=(j,x)$.

\emph{Labels $(\alpha,\lambda)$ with $0\le\alpha<z$ and $\lambda\in\bar U$.} Choose $y\in U$ with $y+K=\lambda$. Put $\mu=kb^{z-\alpha}$ and $o=\lfloor r/b^\alpha\rfloor$, so $o<\mu$. Lemma~\ref{lem:gavoid} with $s=\alpha$ and $\rho_\beta=\lfloor r/b^\beta\rfloor$ for $\beta<\alpha$ gives $\tau<b^\alpha$. Choose $E$ with $\Phi(E)=y-\Phi(\tau)$ (Lemma~\ref{lem:gshort}), and put $Y=Eb^\alpha+\tau$ and $N=\mu Y+o$. Then $\Phi(Y)=y$ by Lemma~\ref{lem:gblock}, and
\[
 Nb^\alpha+(r\bmod b^\alpha)=mY+b^\alpha\lfloor r/b^\alpha\rfloor+(r\bmod b^\alpha)=mY+r .
\]
Since $y\in U\subseteq S$, $P_\alpha(N)$ holds, with $Y_\alpha(N)=Y$ and $\lambda_\alpha(N)=y+K=\lambda$. If $P_\beta(N)$ held for some $\beta<\alpha$, the same computation as above would give $N\equiv\lfloor r/b^\beta\rfloor\pmod{\mu b^{\alpha-\beta}}$, and, since $Y\bmod b^{\alpha-\beta}=\tau\bmod b^{\alpha-\beta}$ and $\lfloor r/b^\beta\rfloor<kb^{z-\beta}=\mu b^{\alpha-\beta}$, \eqref{eq:gmodid} would give $\mu(\tau\bmod b^{\alpha-\beta})+o=\lfloor r/b^\beta\rfloor$, contrary to the choice of $\tau$. So $\alpha$ is the least index and $\operatorname{lab}(N)=(\alpha,\lambda)$.
\end{proof}

\begin{proposition}[Different labels give different quotients]\label{prop:glower}
If $\operatorname{lab}(N)\ne\operatorname{lab}(N')$, then $Q_N\ne Q_{N'}$.
\end{proposition}
\begin{proof}
We write $w_\alpha$ for the word of length $\alpha$ and value $r\bmod b^\alpha$; by definition $w_\alpha\in Q_N$ if and only if $P_\alpha(N)$ holds. In each case below we may exchange $N$ and $N'$.

\emph{Two short labels with different lengths.} Let $\operatorname{lab}(N)=(\alpha,\lambda)$ and $\operatorname{lab}(N')=(\alpha',\lambda')$ with $\alpha<\alpha'$. Then $P_\alpha(N)$ holds, and $P_\alpha(N')$ fails by the minimality of $\alpha'$. So $w_\alpha\in Q_N\setminus Q_{N'}$.

\emph{A short label and a long label.} Let $\operatorname{lab}(N)=(\alpha,\lambda)$ with $\alpha<z$, and let $\operatorname{lab}(N')$ be of the second kind. Then $P_\alpha(N)$ holds and $P_\alpha(N')$ fails, so again $w_\alpha\in Q_N\setminus Q_{N'}$.

\emph{Two short labels with the same length.} Let $\operatorname{lab}(N)=(\alpha,\lambda)$ and $\operatorname{lab}(N')=(\alpha,\lambda')$ with $\lambda\ne\lambda'$. Choose $a,a'\in H$ with $a+K=\lambda$ and $a'+K=\lambda'$, and put $\delta=a'-a$. Then $\delta\in H\setminus K$. Lemma~\ref{lem:gfinite} gives $y\in U$ with $y+\delta\notin U$. Put $h=y-a\in H$. By Lemma~\ref{lem:gsuffix} with $C=\lfloor r/b^\alpha\rfloor$ there are $\ell\ge\alpha$ and $e<b^\ell$ with $D=\lfloor r/b^\alpha\rfloor b^\ell+e$ satisfying $D\bmod m=r$ and $\Phi(\lfloor D/m\rfloor)=h$. By Lemma~\ref{lem:gafter}, the word of length $\ell$ and value $e$ lies in $Q_N$ if and only if $\lambda+h\subseteq U$, and $\lambda+h=y+K\subseteq U$. It lies in $Q_{N'}$ if and only if $\lambda'+h=y+\delta+K\subseteq U$. Since $U+K=U$, this would give $y+\delta\in U$, which is false. So the word lies in $Q_N\setminus Q_{N'}$.

\emph{Two long labels.} Let $\operatorname{lab}(N)=(j,x)$ and $\operatorname{lab}(N')=(j',x')$ be of the second kind and different, with $A=\lfloor N/k\rfloor$ and $A'=\lfloor N'/k\rfloor$, so $N=kA+j$ and $N'=kA'+j'$. Put $a=\Phi(A)$ and $a'=\Phi(A')$. If $j=j'$, then $x\ne x'$, so $\delta=a'-a\in H\setminus K$, and Lemma~\ref{lem:gfinite} gives $y\in U$ with $y+\delta\notin U$. If $j\ne j'$, let $y\in U$ be arbitrary. Put $h=y-a$. By Lemma~\ref{lem:gsuffix} with $C=j$ there are $\ell\ge z$ and $e<b^\ell$ such that $D=jb^\ell+e$ satisfies $D\bmod m=r$ and $\Phi(\lfloor D/m\rfloor)=h$. By Lemma~\ref{lem:gsuffixes}(b), the word of length $\ell$ and value $e$ lies in $Q_N$, because $\Phi(A)+h=y\in U$. Suppose it lay in $Q_{N'}$, so $D'=j'b^\ell+e$ satisfies $D'\bmod m=r$. If $j'\ne j$, then $(j'-j)b^\ell=D'-D\equiv0\pmod m$; since $k\mid m$, $\gcd(k,b)=1$ and $|j'-j|<k$, this is impossible; this settles the case $j\ne j'$. If $j'=j$, then $D'=D$ and acceptance after $N'$ means $\Phi(A')+h=y+\delta\in U$, contrary to the choice of $y$. So the word lies in $Q_N\setminus Q_{N'}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gA}]
For $U=\varnothing$, every $N$ has $Q_N=\varnothing$, so $\sco_b(T)=1$. Let $U\ne\varnothing$. Proposition~\ref{prop:gupper} gives $\sco_b(T)\le|\Omega|=zt+k\gamma$. Lemma~\ref{lem:grep} and Proposition~\ref{prop:glower} give $|\Omega|$ pairwise different quotients. Hence $\sco_b(T)=zt+k\gamma$. The special cases listed after the theorem follow from the definitions: if $U=\{s\}$ then $U+h=U$ only for $h=0$; if $U=a+K_0$ then $U+h=U$ exactly for $h\in K_0$; and if $U=H$ then $K=H$.
\end{proof}

\subsection{The multiplier law}\label{sec:gmult}

\begin{lemma}[Exact quotient identity]\label{lem:gshift}
Let $X\subseteq\N$ be an arbitrary set, $m\ge1$, $0\le r<m$, $0\le d_0<b$ and $r'=br+d_0$. Put $T=mX+r$ and $T'=mbX+r'$, and let $Q_N$ and $Q'_N$ be the left quotients of $\val_b^{-1}(T)$ and $\val_b^{-1}(T')$. Write $vd_0$ for the word $v$ followed by the digit $d_0$, and put $\theta(N)=[N\in T']$. Then
\[
 Q'_N=\bigl(\{\varepsilon\}\ \text{if }N\in T'\bigr)\ \dot\cup\ \{vd_0:\ v\in Q_N\}.
\]
Consequently $Q'_N=Q'_{N'}$ if and only if $Q_N=Q_{N'}$ and $\theta(N)=\theta(N')$, and $\sco_b(T')=\#\{(Q_N,\theta(N)):\ N\ge0\}$.
\end{lemma}
\begin{proof}
Let $v$ have length $\ell$ and value $e$, and put $u=Nb^\ell+e$. The word $vd_0$ has value $bu+d_0$ after the prefix value $N$. Since $r'=br+d_0$, we have $bu+d_0-r'=b(u-r)$. Hence $bu+d_0\in T'$ if and only if $b(u-r)=mbn$ for some $n\in X$, that is, $u=mn+r$ with $n\in X$, that is, $u\in T$. So $vd_0\in Q'_N\iff v\in Q_N$. A nonempty word $w$ with $Nb^{|w|}+\val_b(w)\in T'$ satisfies $Nb^{|w|}+\val_b(w)\equiv r'\equiv d_0\pmod b$, and $b\mid Nb^{|w|}$, so $w$ ends in $d_0$. The empty word lies in $Q'_N$ if and only if $N\in T'$. This proves the displayed identity. It shows that $Q'_N$ is determined by $(Q_N,\theta(N))$, and conversely that $Q'_N$ determines $\theta(N)$ (through $\varepsilon$) and $Q_N$ (through the words ending in $d_0$).
\end{proof}

Fix $m\ge1$, $0\le r<m$, $0\le d_0<b$, put $r'=br+d_0<mb$, $T=mX_S+r$ and $T'=mbX_S+r'$. Assume $U\ne\varnothing$; for $U=\varnothing$ both languages are empty and both sides of Theorem~\ref{thm:gB} equal $1$.

\begin{lemma}[Quotients of members of $T'$]\label{lem:gmember}
Let $N=r'+mby\in T'$, so $\Phi(y)\in U$, and put $\lambda=\Phi(y)+K\in\bar U$. For every word of length $\ell$ and value $e<b^\ell$, with $D=r'b^\ell+e$,
\[
 \text{the word lies in }Q_N\iff D\bmod m=r\quad\text{and}\quad\lambda+\Phi(\lfloor D/m\rfloor)\subseteq U .
\]
Hence $Q_N$ depends only on $\lambda$; write $Q^\star_\lambda$. Every $\lambda\in\bar U$ occurs, and the $t$ sets $Q^\star_\lambda$ are pairwise different.
\end{lemma}
\begin{proof}
Since $r'+1\le mb$, we have $D<(r'+1)b^\ell\le mb^{\ell+1}$, and $Nb^\ell+e=mb^{\ell+1}y+D$. Lemma~\ref{lem:gsplit} with $Y=y$ and $s=\ell+1$ gives the equivalence. For $\lambda\in\bar U$ choose $u\in U$ with $u+K=\lambda$, and by Lemma~\ref{lem:gshort} choose $y$ with $\Phi(y)=u$; then $r'+mby\in T'$ has class $\lambda$. Let $\lambda\ne\lambda'$ and choose $a,a'\in H$ with $a+K=\lambda$, $a'+K=\lambda'$. As in the proof of Proposition~\ref{prop:glower}, put $\delta=a'-a\in H\setminus K$, choose $y_0\in U$ with $y_0+\delta\notin U$, and put $h=y_0-a$. Lemma~\ref{lem:gsuffix} with $C=r'$ gives $\ell$ and $e<b^\ell$ with $D=r'b^\ell+e$, $D\bmod m=r$ and $\Phi(\lfloor D/m\rfloor)=h$. The word is accepted after $N$ with class $\lambda$ because $\lambda+h=y_0+K\subseteq U$, and rejected after $N'$ with class $\lambda'$ because $\lambda'+h=y_0+\delta+K$ is not contained in $U$.
\end{proof}

\begin{lemma}[Every member class is split]\label{lem:gsplitclass}
Let $N=r'+mby\in T'$. There is $N_0\notin T'$ with $Q_{N_0}=Q_N$.
\end{lemma}
\begin{proof}
Put $q=\lfloor r'/m\rfloor$ and $s_0=r'\bmod m$, so $\lfloor N/m\rfloor=q+by$. Since $b\ge2$, choose a digit $\tau\in\{0,\dots,b-1\}$ with $\tau\ne q\bmod b$. By Lemma~\ref{lem:gshort} choose $E$ with $\Phi(E)=\Phi(q+by)-\Phi(\tau)$, and put $Y=Eb+\tau$ and $N_0=mY+s_0$. By Lemma~\ref{lem:gblock} with $s=1$, $\Phi(Y)=\Phi(E)+\Phi(\tau)=\Phi(q+by)$. Also $N_0\equiv N\pmod m$ and $\lfloor N_0/m\rfloor=Y$, so Lemma~\ref{lem:gquot} (with the difference $0\in K$) gives $Q_{N_0}=Q_N$. Finally $N_0-r'=m(Y-q)$. If $N_0\in T'$, then $N_0\equiv r'\pmod{mb}$, hence $b\mid Y-q$ and $Y\equiv q\pmod b$. But $Y\bmod b=\tau\ne q\bmod b$. So $N_0\notin T'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gB}]
Assume $U\ne\varnothing$. By Lemma~\ref{lem:gshift}, $\sco_b(T')$ is the number of pairs $(Q_N,\theta(N))$. Let $\mathcal Q$ be the set of the $\sco_b(T)$ quotients $Q_N$. A quotient $Q\in\mathcal Q$ gives one pair if $\theta$ is constant on $\{N:Q_N=Q\}$, and two pairs if $\theta$ takes both values there. Every member of $T'$ has a quotient among the $Q^\star_\lambda$ (Lemma~\ref{lem:gmember}), so $\theta\equiv0$ on every other quotient, which gives one pair. The $t$ quotients $Q^\star_\lambda$ are pairwise different and each contains a member of $T'$ and, by Lemma~\ref{lem:gsplitclass}, a nonmember; each gives exactly two pairs. Hence $\sco_b(T')=\sco_b(T)+t$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gC}]
For $z=0$ there is nothing to prove. Let $j\ge1$ and $0\le\tau<mb^j$. Theorem~\ref{thm:gB} for the multiplier $mb^{j-1}$, the remainder $\lfloor\tau/b\rfloor<mb^{j-1}$ and the digit $\tau\bmod b$ gives
\[
 \sco_b(mb^jX_S+\tau)=\sco_b\bigl(mb^{j-1}X_S+\lfloor\tau/b\rfloor\bigr)+t .
\]
Put $r^{(i)}=\lfloor r/b^i\rfloor$. For $1\le i\le z$ we have $r^{(i-1)}<mb^{z-i+1}$ because $r<mb^z$, and $\lfloor r^{(i-1)}/b\rfloor=r^{(i)}$. Apply the displayed identity with $j=z-i+1$ and $\tau=r^{(i-1)}$, and sum over $i=1,\dots,z$. The sum telescopes to $\sco_b(mb^zX_S+r)=\sco_b(mX_S+r^{(z)})+zt$.
\end{proof}

\subsection{Weights, digit counts and joint counts}

\begin{proof}[Proof of Corollary~\ref{cor:gD}]
(a) Take $G=\Z/M\Z$, $\varphi(a)=w_a\bmod M$ and $S=\{R\bmod M\}$, so that $X_S=X$. The residues $w_1,\dots,w_{b-1}$ generate the same subgroup of $\Z/M\Z$ as $g=\gcd(M,w_1,\dots,w_{b-1})$ does. So $H=\{x\bmod M:\ g\mid x\}$ has $M/g$ elements, and $R\bmod M\in H$ if and only if $g\mid R$. If $g\nmid R$ then $U=\varnothing$ and Theorem~\ref{thm:gA} gives $1$. If $g\mid R$ then $U$ is a single point, $K=\{0\}$, $\gamma=M/g$, $t=1$, and the value is $(M/g)k+z$.

(b) Take $\varphi(a)=[a=c]\in\Z/M\Z$. Since $1\le c\le b-1$, $\varphi(c)=1$ generates $G$, so $H=G$ and $\gamma=M$ for the single-point target $\{R\}$, with $t=1$. Theorems~\ref{thm:gA} and \ref{thm:gB} give $Mk+z$ and the increment $1$.

(c) Take $G=\Z/M_1\Z\times\Z/M_2\Z$, $\varphi(c_1)=(1,0)$, $\varphi(c_2)=(0,1)$, $\varphi(a)=(0,0)$ for the other digits, and $S=\{(R_1,R_2)\}$. Then $H=G$, $K=\{0\}$, $\gamma=M_1M_2$, $t=1$. This case is formalized in Lean~4 in version~9 (Section~\ref{sec:lean}).
\end{proof}

\section{Permutation automata}\label{sec:perm}

The group-valued setting of Section~\ref{sec:group} uses a special property of translations: they commute and the weight of a block is independent of the state from which the block is read. Neither property is needed for the aligned formula or the multiplier law. In this section we allow arbitrary permutations of a finite state set, including noncommuting and nonfree actions. The two constants in the formula are then the number of states and the number of accepting states of the minimal automaton. This section is new in version 4. It proves Conjecture~45 of version~3, including its multiplier-law extension, and records the corresponding Lean formalization in Section~\ref{sec:lean}. The perfect-power extension for $1\le s<p$ is Section~\ref{sec:permpp}.

\subsection{Definitions and statements}

Let $b\ge2$ and let
\[
 \mathscr A=(\sigma,A_b,\delta,c_0,F)
\]
be a finite deterministic automaton reading words from most significant to least significant digit. Thus $\sigma$ is finite, $c_0\in\sigma$, $F\subseteq\sigma$, and each $\delta(a)$, $a\in A_b$, is a permutation of $\sigma$ (here $c_0$, and $P$ below, are local to Section~\ref{sec:perm}, unrelated to the digit $c_0$ and exponent $p$ of Sections~\ref{sec:square}--\ref{sec:general}). Assume
\[
 \delta(0)=\mathrm{id}.
\]
Neither commutativity nor freeness of the action is assumed, and $\mathscr A$ need not be minimal. Put
\[
 \Phi(w)=\delta(w_0)\circ\cdots\circ\delta(w_{\ell-1})
 \quad\text{for }w=w_{\ell-1}\cdots w_0,
 \qquad \Phi(n)=\Phi(\rep_b(n)),
\]
so that $\delta(c,w)=\Phi(w)(c)$ is the state reached from $c$ by reading $w$. Define
\[
 X=\{n\in\N:\Phi(n)(c_0)\in F\}.
\]
The letter $0$ acts as the identity, so membership in $X$ is unchanged by leading zeros. Hence $\val_b^{-1}(X)=0^*\rep_b(X)$.

Let $\C$ be the state set of the minimal complete automaton of $\val_b^{-1}(X)$, let $\Facc\subseteq\C$ be its accepting set, and put
\[
 \operatorname{acc}(X)=|\Facc|.
\]
Equivalently, $\operatorname{acc}(X)$ is the number of left quotients of $\val_b^{-1}(X)$ that contain the empty word. Indeed, a left quotient contains $\varepsilon$ precisely when its representing word belongs to the language, and distinct reachable states of the minimal automaton correspond bijectively to distinct left quotients. Since every state of a minimal complete automaton is reachable, $\operatorname{acc}(X)>0$ if and only if $X\ne\varnothing$.

\begin{theorem}[Aligned formula for permutation automata]\label{thm:pA}
Let $X\subseteq\N$ be recognized as above, with $\operatorname{acc}(X)>0$. Let $b\ge2$, $k\ge1$, $z\ge0$, $\gcd(k,b)=1$, $m=kb^z$ and $0\le r<m$. Then
\[
 \boxed{\;\sco_b(mX+r)=k\,\sco_b(X)+z\operatorname{acc}(X).\;}
\]
In particular, the value is independent of $r$.
\end{theorem}

\begin{theorem}[Multiplier law for permutation automata]\label{thm:pB}
Let $X\subseteq\N$ be recognized as above. For arbitrary $m\ge1$, $0\le r<m$ and $0\le d_0<b$, put $r'=br+d_0$. Then
\[
 \boxed{\;\sco_b(mbX+r')=\sco_b(mX+r)+\operatorname{acc}(X).\;}
\]
No coprimality assumption on $m$ and $b$ is required. Unlike Theorem~\ref{thm:pA}, this theorem does not require $\operatorname{acc}(X)>0$: if $X=\varnothing$, both languages are empty, $\operatorname{acc}(X)=0$, and both sides equal $1$.
\end{theorem}

\begin{corollary}[Iterated multiplier law]\label{cor:pC}
Under the hypotheses of Theorem~\ref{thm:pB}, let $z\ge0$ and $0\le r<mb^z$. Then
\[
 \sco_b(mb^zX+r)
 =\sco_b\bigl(mX+\lfloor r/b^z\rfloor\bigr)+z\operatorname{acc}(X).
\]
\end{corollary}

For $X=X_S$ of Section~\ref{sec:group}, with $U\ne\varnothing$, the translations in $G$ give
$\sco_b(X_S)=\gamma$ and $\operatorname{acc}(X_S)=t$. To see the second equality directly, the accepting left quotients are indexed by the cosets in $\bar U$: a member $n\in X_S$ has weight in $U$, and the suffix test after $n$ depends on that weight only through its $K$-coset. Block additivity and the short-block lemma show that all such cosets occur and that distinct cosets give distinct quotients. Thus Theorem~\ref{thm:pA} specializes to Theorem~\ref{thm:gA} for $U\ne\varnothing$, and Theorem~\ref{thm:pB} specializes to Theorem~\ref{thm:gB} (for $U=\varnothing$ as well, where both theorems give $1$). The converse is not the case: the present theorems also cover noncommuting actions.

Two strictly earlier cases should be distinguished from the general result. If $X=\N$ and $r=0$, the one-state automaton has $\sco_b(X)=\operatorname{acc}(X)=1$, and Theorem~\ref{thm:pA} gives $\sco_b(m\N)=k+z$ for $m=kb^z$ and $\gcd(k,b)=1$. This is the aligned case of Corollary~5 of Alexeev \cite{alexeev} (with $b=p^n$ and exponent $nz$ in his notation), obtained there from the formula for the minimal DFA testing divisibility. It does not cover a general set $X$ or a nonzero remainder. Second, the Thue--Morse set has a two-state permutation automaton in base $2$, with one accepting state. In the notation of Corollary~52 of Charlier, Cisternino and Massuir \cite{ccm}, the present formula at $p=1$ is $\sco_2(m\mathcal T+r)=2k+z$ for $m=k2^z$ with $k$ odd. Their formula in base $2^p$ is $2k+\lceil z/p\rceil$. More generally, in base $B=2^p$, an aligned multiplier $m=KB^{z'}$ with $\gcd(K,B)=1$ gives $2K+z'$ by both formulas. These are special cases of Theorem~\ref{thm:pA}, not earlier proofs of the general statement.

\subsection{Blocks and quotients}

In the proof we may replace $\mathscr A$ by its minimal reachable automaton. More precisely, let $\C$ be the set of states of that automaton, with initial state $c_0$ and accepting set $\Facc$. We use the same letters $\delta$, $\Phi$ and $c_0$ for the induced permutations on $\C$. This replacement is legitimate because $X$ is unchanged, and the quantities $\sco_b(X)$ and $\operatorname{acc}(X)$ are by definition properties of the minimal automaton.

Each letter induces a permutation of $\C$. The induced map is well defined because states with the same right language (equivalently, the same left quotient) remain equivalent after reading a letter. Let $\bar\delta(a)$ denote this induced map and let $\pi$ be the quotient map from the reachable states of $\mathscr A$ to $\C$. Then $\bar\delta(a)\circ\pi=\pi\circ\delta(a)$ and $\pi$ is surjective. If $\delta(a)$ has order $s$ on $\sigma$, then $\bar\delta(a)^s\circ\pi=\pi\circ\delta(a)^s=\pi$, so $\bar\delta(a)^s=\mathrm{id}_{\C}$ by surjectivity of $\pi$. Hence $\bar\delta(a)^{s-1}$ is the inverse map, and so the induced map is bijective. The letter $0$ induces the identity. Let
\[
 P=\langle\delta(a):1\le a\le b-1\rangle\le\operatorname{Sym}(\C).
\]
Every element of $P$ is represented by a nonempty word of nonzero digits, or by the empty word for the identity, because the inverse of each generator is a positive power of that generator. Moreover, $P$ acts transitively on $\C$: every state is reachable from $c_0$ by some word, and the corresponding element of $P$ sends $c_0$ to that state.

\begin{lemma}[Block concatenation]\label{lem:pblock}
For integers $Y,u\ge0$ and $s\ge0$ with $0\le u<b^s$,
\[
 \Phi(Yb^s+u)=\Phi(u)\circ\Phi(Y).
\]
Equivalently, $\delta(c,\rep_b(Yb^s+u))=\delta(\delta(c,\rep_b(Y)),\rep_b(u))$.
\end{lemma}
\begin{proof}
If $Y=0$ there is nothing to prove. If $u=0$, the expansion of $Yb^s$ is $\rep_b(Y)$ followed by $s$ zeros, which act as the identity. Otherwise
\[
 \rep_b(Yb^s+u)=\rep_b(Y)\,0^{s-|\rep_b(u)|}\,\rep_b(u).
\]
The inserted zeros again act as the identity, and reading the high block first gives $\Phi(u)\circ\Phi(Y)$, as claimed.
\end{proof}

The order in this lemma cannot be reversed in general. It is exactly the order produced by reading the high block first.

\begin{lemma}[Short blocks]\label{lem:pshort}
Put $W=b^{|P|-1}$. For every $p\in P$ there is an integer $E$ with $0\le E<W$ and $\Phi(E)=p$.
\end{lemma}
\begin{proof}
Consider the directed Cayley graph on $P$ with edges $x\mapsto\delta(a)\circ x$, labelled $a$, for $1\le a\le b-1$. Every element of $P$ is reachable from the identity by a directed path. A shortest path to $p$ repeats no vertex and has at most $|P|-1$ edges. If its labels are $a_1,\dots,a_j$ in reading order, then
\[
 p=\delta(a_j)\circ\cdots\circ\delta(a_1)=\Phi(a_1\cdots a_j).
\]
The word has no leading zero, so its integer value $E$ has exactly this expansion and $E<b^j\le b^{|P|-1}$. If $p=\mathrm{id}$ (in particular when $P$ is trivial), take $E=0$.
\end{proof}

\begin{lemma}[Windows]\label{lem:pwindow}
For every $L_0\ge0$ and $p\in P$ there is an integer $D$ such that
\[
 L_0\le D<L_0+2W,\qquad \Phi(D)=p.
\]
\end{lemma}
\begin{proof}
Choose $A$ with $L_0\le AW<L_0+W$. By Lemma~\ref{lem:pshort} choose $E<W$ with $\Phi(E)=p\circ\Phi(A)^{-1}$. This element belongs to $P$, so the lemma applies. Put $D=AW+E$. By Lemma~\ref{lem:pblock},
\[
 \Phi(D)=\Phi(E)\circ\Phi(A)=p,
\]
and the bounds on $A$ and $E$ give $L_0\le D<L_0+2W$.
\end{proof}

\begin{lemma}[Prescribed suffixes]\label{lem:psuffix}
Let $m\ge1$, $0\le r<m$, $C\ge0$ and $p\in P$. For every sufficiently large $\ell$ there is an integer $e$ with $0\le e<b^\ell$ such that $D=Cb^\ell+e$ satisfies
\[
 D\equiv r\pmod m,\qquad \Phi(\lfloor D/m\rfloor)=p.
\]
\end{lemma}
\begin{proof}
The arithmetic is the same as in Lemma~\ref{lem:gsuffix}. For completeness, take $\ell$ with $b^\ell>2mW+m+r$ and put $\nu=\lceil Cb^\ell/m\rceil$. By Lemma~\ref{lem:pwindow} choose $q$ with $\nu\le q<\nu+2W$ and $\Phi(q)=p$. Put $D=mq+r$ and $e=D-Cb^\ell$. Then $e\ge0$, and
\[
 D<m\nu+2mW+r<Cb^\ell+m+2mW+r<(C+1)b^\ell,
\]
so $e<b^\ell$. Since $r<m$, $\lfloor D/m\rfloor=q$.
\end{proof}

Now fix $m\ge1$ and $0\le r<m$, and put $T=mX+r$. As in Section~\ref{sec:prefix}, let
\[
 Q_N=\{v:\ Nb^{|v|}+\val_b(v)\in T\}.
\]
Because the language is invariant under leading zeros, these quotients depend only on the prefix value $N$. Membership has the state form
\begin{equation}\label{eq:pmem}
 N\in T\iff N\bmod m=r\quad\text{and}\quad
 \Phi(\lfloor N/m\rfloor)(c_0)\in\Facc .
\end{equation}
Indeed, $N=mn+r$ with $n\in X$ precisely when the first condition holds, and then $n=\lfloor N/m\rfloor$.

\begin{lemma}[Splitting]\label{lem:psplit}
Let $s,Y\ge0$, $0\le D<mb^s$ and $N'=mYb^s+D$. Then
\[
 N'\in T\iff D\bmod m=r\quad\text{and}\quad
 \Phi(\lfloor D/m\rfloor)(\Phi(Y)(c_0))\in\Facc .
\]
\end{lemma}
\begin{proof}
We have $N'\bmod m=D\bmod m$ and
\[
 \lfloor N'/m\rfloor=Yb^s+\lfloor D/m\rfloor,
 \qquad \lfloor D/m\rfloor<b^s.
\]
Apply \eqref{eq:pmem} and Lemma~\ref{lem:pblock}.
\end{proof}

\begin{lemma}[Quotients modulo $m$ and the reached state]\label{lem:pquot}
If $N\equiv N'\pmod m$ and
\[
 \Phi(\lfloor N/m\rfloor)(c_0)=\Phi(\lfloor N'/m\rfloor)(c_0),
\]
then $Q_N=Q_{N'}$.
\end{lemma}
\begin{proof}
Write $N=mA+\rho$ and $N'=mA'+\rho$ with $0\le \rho<m$. For a word of length $\ell$ and value $e$, write
\[
 \rho b^\ell+e=mq+d,\qquad 0\le d<m.
\]
Then $q<b^\ell$ and
\[
 Nb^\ell+e=m(Ab^\ell+q)+d.
\]
By \eqref{eq:pmem} and Lemma~\ref{lem:pblock}, the word is accepted after $N$ if and only if $d=r$ and
$\Phi(q)(\Phi(A)(c_0))\in\Facc$. The same criterion holds after $N'$ with $A'$ in place of $A$. The two states in this criterion agree by hypothesis, so the quotients agree.
\end{proof}

\subsection{The aligned formula: upper bound}

For the rest of this subsection and the next, let
\[
 m=kb^z,\qquad k\ge1,\quad \gcd(k,b)=1,\quad z\ge0,\quad 0\le r<m,
\]
and assume $\operatorname{acc}(X)>0$.

\begin{lemma}[Short and long suffixes]\label{lem:psuffixes}
Let $N\ge0$ and let $v$ have length $\ell$ and value $e<b^\ell$.
\begin{enumerate}
\item[(a)] If $\ell\le z$ and $v\in Q_N$, then $e=r\bmod b^\ell$.
\item[(b)] If $\ell\ge z$, write $N=kA+j$ with $0\le j<k$ and put $D=jb^\ell+e$. Then
\[
 v\in Q_N\iff D\bmod m=r\quad\text{and}\quad
 \Phi(\lfloor D/m\rfloor)(\Phi(A)(c_0))\in\Facc .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $b^\ell\mid m$, acceptance gives $Nb^\ell+e\equiv r\pmod m$, hence $e\equiv r\pmod{b^\ell}$. Both sides are reduced modulo $b^\ell$.

(b) We have $D<(j+1)b^\ell\le kb^\ell=mb^{\ell-z}$ and
$Nb^\ell+e=mAb^{\ell-z}+D$. Apply Lemma~\ref{lem:psplit} with $s=\ell-z$.
\end{proof}

For $0\le\alpha\le z$, let $P_\alpha(N)$ denote the statement
\[
 Nb^\alpha+(r\bmod b^\alpha)\in T.
\]
If it holds, there is a unique $Y=Y_\alpha(N)$ such that
\[
 Nb^\alpha+(r\bmod b^\alpha)=mY+r,
\]
and \eqref{eq:pmem} gives $\Phi(Y)(c_0)\in\Facc$. Write
\[
 f_\alpha(N)=\Phi(Y_\alpha(N))(c_0).
\]

\begin{lemma}[After a short accepted word]\label{lem:pafter}
Assume $P_\alpha(N)$ for some $0\le\alpha\le z$, and put $f=f_\alpha(N)$. For every $\ell\ge\alpha$ and every word $v$ of length $\ell$ and value $e<b^\ell$, put
\[
 D=\lfloor r/b^\alpha\rfloor b^\ell+e.
\]
Then $v$ belongs to $Q_N$ if and only if
\begin{equation}\label{eq:pafter}
 D\bmod m=r\quad\text{and}\quad
 \Phi(\lfloor D/m\rfloor)(f)\in\Facc .
\end{equation}
In particular, this criterion depends on $N$ only through $f$.
\end{lemma}
\begin{proof}
Write $Y=Y_\alpha(N)$. Since $r<m$ and $b^\alpha\mid m$,
\[
 Nb^\ell+e=mYb^{\ell-\alpha}+D,
 \qquad D<(\lfloor r/b^\alpha\rfloor+1)b^\ell\le mb^{\ell-\alpha}.
\]
Apply Lemma~\ref{lem:psplit} with $s=\ell-\alpha$.
\end{proof}

Define the label of $N$ as follows. If $P_\alpha(N)$ holds for some $\alpha<z$, take the least such $\alpha$ and set
\[
 \operatorname{lab}(N)=(\alpha,f_\alpha(N))
\]
with tag \emph{short}. Otherwise set
\[
 \operatorname{lab}(N)=(N\bmod k,\ \Phi(\lfloor N/k\rfloor)(c_0))
\]
with tag \emph{long}. Let $\Omega$ be the disjoint union of the tagged cartesian products $\{0,\dots,z-1\}\times\Facc$ and $\{0,\dots,k-1\}\times\C$, so $|\Omega|=z\operatorname{acc}(X)+k\sco_b(X)$. Every $\operatorname{lab}(N)$ lies in $\Omega$, so $|\{\operatorname{lab}(N):N\ge0\}|\le|\Omega|$.

\begin{proposition}[Equal labels give equal quotients]\label{prop:pupper}
If $\operatorname{lab}(N)=\operatorname{lab}(N')$, then $Q_N=Q_{N'}$.
\end{proposition}
\begin{proof}
First suppose the common label is short, say $(\alpha,f)$. A word of length $\ell<\alpha$ is rejected after both prefixes: by Lemma~\ref{lem:psuffixes}(a), acceptance would imply $P_\ell(N)$ or $P_\ell(N')$, contradicting the minimality of $\alpha$. For $\ell\ge\alpha$, the criterion \eqref{eq:pafter} is identical for $N$ and $N'$.

Now suppose the common label is long, say $(j,s)$. None of $P_0,\dots,P_{z-1}$ holds after either prefix, so all words of length $\ell<z$ are rejected. For $\ell\ge z$, Lemma~\ref{lem:psuffixes}(b) gives the same criterion because $j$ and $s$ agree.
\end{proof}

Thus $\sco_b(T)\le k\sco_b(X)+z\operatorname{acc}(X)$.

\subsection{The aligned formula: lower bound}

\begin{lemma}[Avoiding congruences]\label{lem:pavoid}
Let $s\ge0$, $\mu\ge1$, and let $o,\rho_0,\dots,\rho_{s-1}$ be integers. There is $\tau$ with $0\le\tau<b^s$ such that
\[
 \mu(\tau\bmod b^{s-\beta})+o\ne\rho_\beta
 \qquad(0\le\beta<s).
\]
\end{lemma}
\begin{proof}
For fixed $\beta$, the equation $\mu x+o=\rho_\beta$ has at most one integer solution $x$. The values of $\tau\in[0,b^s)$ violating the required inequality therefore number at most $b^\beta$. The total number of bad values is at most
\[
 \sum_{\beta=0}^{s-1}b^\beta=\frac{b^s-1}{b-1}<b^s.
\]
For $s=0$ take $\tau=0$.
\end{proof}

We also use the identity
\begin{equation}\label{eq:pmodid}
 (\mu Y+o)\bmod(\mu B)=\mu(Y\bmod B)+o,
\end{equation}
valid for $\mu\ge1$, $0\le o<\mu$, $B\ge1$ and $Y\ge0$. It follows by writing $Y=BY_1+(Y\bmod B)$.

\begin{lemma}[Every label occurs]\label{lem:prep}
For every $\omega\in\Omega$ there is a prefix value $N$ with $\operatorname{lab}(N)=\omega$.
\end{lemma}
\begin{proof}
\emph{Long labels.} Let $\omega=(j,s)$ with $0\le j<k$ and $s\in\C$. Apply Lemma~\ref{lem:pavoid} with parameters $s=z$, $\mu=k$, $o=j$ and $\rho_\beta=\lfloor r/b^\beta\rfloor$ for $\beta<z$. This gives $\tau<b^z$. Put
\[
 s'=\Phi(\tau)^{-1}(s).
\]
Since $s'$ is reachable in the minimal automaton, there is an integer $E$ with $\Phi(E)(c_0)=s'$. Set
\[
 Y_0=Eb^z+\tau,\qquad N=kY_0+j.
\]
By Lemma~\ref{lem:pblock}, $\Phi(Y_0)(c_0)=\Phi(\tau)(s')=s$. Hence $N\bmod k=j$ and the long coordinates of $N$ are $(j,s)$.

Suppose $P_\beta(N)$ holds for some $\beta<z$. Reducing its defining congruence modulo $kb^z$ and dividing by $b^\beta$ gives
\[
 N\equiv\lfloor r/b^\beta\rfloor\pmod{kb^{z-\beta}}.
\]
Since $Y_0\bmod b^{z-\beta}=\tau\bmod b^{z-\beta}$, identity \eqref{eq:pmodid} gives
\[
 N\bmod kb^{z-\beta}=k(\tau\bmod b^{z-\beta})+j.
\]
Also $\lfloor r/b^\beta\rfloor<kb^{z-\beta}$ because $r<kb^z$. Thus
\[
 k(\tau\bmod b^{z-\beta})+j=\lfloor r/b^\beta\rfloor,
\]
contrary to the choice of $\tau$. No $P_\beta(N)$ with $\beta<z$ holds, so the label is exactly $(j,s)$.

\emph{Short labels.} Let $\omega=(\alpha,f)$ with $0\le\alpha<z$ and $f\in\Facc$. Put
\[
 \mu=kb^{z-\alpha},\qquad o=\lfloor r/b^\alpha\rfloor<\mu.
\]
Apply Lemma~\ref{lem:pavoid} with $s=\alpha$, this $\mu$ and $o$, and $\rho_\beta=\lfloor r/b^\beta\rfloor$ for $\beta<\alpha$. Choose $\tau<b^\alpha$. Since $f$ is reachable, choose $E$ with
$\Phi(E)(c_0)=\Phi(\tau)^{-1}(f)$, and put
\[
 Y=Eb^\alpha+\tau,\qquad N=\mu Y+o.
\]
Then $\Phi(Y)(c_0)=f$ and
\[
 Nb^\alpha+(r\bmod b^\alpha)
 =mY+b^\alpha\lfloor r/b^\alpha\rfloor+(r\bmod b^\alpha)=mY+r.
\]
Thus $P_\alpha(N)$ holds and $f_\alpha(N)=f$. If $P_\beta(N)$ held for some $\beta<\alpha$, the same congruence calculation would give
\[
 \mu(\tau\bmod b^{\alpha-\beta})+o=\lfloor r/b^\beta\rfloor,
\]
again contradicting the choice of $\tau$. Therefore $\alpha$ is the least index and the label is $(\alpha,f)$.
\end{proof}

\begin{proposition}[Different labels give different quotients]\label{prop:plower}
If $\operatorname{lab}(N)\ne\operatorname{lab}(N')$, then $Q_N\ne Q_{N'}$.
\end{proposition}
\begin{proof}
Write $w_\alpha$ for the word of length $\alpha$ and value $r\bmod b^\alpha$. By definition, $w_\alpha\in Q_N$ if and only if $P_\alpha(N)$ holds.

\emph{Two short labels of different lengths, or a short and a long label.} If the short labels have lengths $\alpha<\alpha'$, then $P_\alpha(N)$ holds and $P_\alpha(N')$ fails by the minimality of $\alpha'$. If the second label is long, then again $P_\alpha(N')$ fails by its definition. In both cases $w_\alpha\in Q_N\setminus Q_{N'}$.

\emph{Two short labels of the same length.} Let the labels be $(\alpha,f)$ and $(\alpha,f')$ with $f\ne f'$. By minimality of the automaton, some word $w$ distinguishes the states $f$ and $f'$; $w$ may be empty, in which case $f$ and $f'$ differ in acceptance and $\Phi(w)=\mathrm{id}$. Put $p=\Phi(w)$, which lies in $P$ since $\delta(0)=\mathrm{id}$ (removing any zero letters from $w$ leaves $\Phi(w)$ unchanged, and $p=\mathrm{id}$ if $w$ is empty). By Lemma~\ref{lem:psuffix} with $C=\lfloor r/b^\alpha\rfloor$, there are $\ell\ge\alpha$ and $e<b^\ell$ such that, for
\[
 D=\lfloor r/b^\alpha\rfloor b^\ell+e,
\]
we have $D\bmod m=r$ and $\Phi(\lfloor D/m\rfloor)=p$. The condition $\ell\ge\alpha$ can be imposed because the lemma holds for all sufficiently large $\ell$ and $b^\ell>m\ge b^z>b^\alpha$ once $\ell$ is large enough. By \eqref{eq:pafter}, the word of length $\ell$ and value $e$ is accepted after exactly one of the two prefixes.

\emph{Two long labels with different residues.} Let the labels be $(j,s)$ and $(j',s')$ with $j\ne j'$. Choose $f_0\in\Facc$, which is possible because $\operatorname{acc}(X)>0$. Write $s=\Phi(h)(c_0)$ and $f_0=\Phi(g)(c_0)$ for some integers $h,g\ge0$ with $\Phi(h),\Phi(g)\in P$, and put $p=\Phi(g)\circ\Phi(h)^{-1}\in P$. Then $p(s)=f_0$. Because every letter acts as a permutation on $\C$, the group $P$ acts transitively on $\C$, so every state reaches $\Facc$ by a word; in particular, the permutation $p$ constructed above satisfies $p(s)=f_0\in\Facc$ and is realized by some word. Lemma~\ref{lem:psuffix} with $C=j$ gives $\ell\ge z$ and $e<b^\ell$ such that, for $D=jb^\ell+e$,
\[
 D\bmod m=r,\qquad \Phi(\lfloor D/m\rfloor)=p.
\]
By Lemma~\ref{lem:psuffixes}(b), the word is accepted after $(j,s)$. If it were also accepted after $(j',s')$, then $D'=j'b^\ell+e$ would satisfy $D'\equiv r\pmod m$. Hence
\[
 (j'-j)b^\ell\equiv0\pmod m.
\]
Reducing modulo $k$, so that $k\mid(j'-j)b^\ell$, and using $\gcd(k,b^\ell)=1$ (from $\gcd(k,b)=1$) gives $k\mid j'-j$. Since $|j'-j|<k$, this forces $j'=j$, a contradiction.

\emph{Two long labels with the same residue.} Let the labels be $(j,s)$ and $(j,s')$ with $s\ne s'$. A word $w$ distinguishes $s$ and $s'$ by minimality; as above, $w$ may be empty, with $\Phi(w)=\mathrm{id}\in P$. Apply Lemma~\ref{lem:psuffix} with $C=j$ and $p=\Phi(w)$ to obtain, as in the previous case, $\ell\ge z$ and $e<b^\ell$ with $D=jb^\ell+e$ satisfying $D\bmod m=r$ and $\Phi(\lfloor D/m\rfloor)=p$. Lemma~\ref{lem:psuffixes}(b), which applies since $\ell\ge z$, shows that the word of length $\ell$ and value $e$ is accepted after exactly one of the two prefixes.

These cases exhaust all unequal labels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pA}]
Proposition~\ref{prop:pupper} gives the upper bound
$\sco_b(T)\le k\sco_b(X)+z\operatorname{acc}(X)$. Lemma~\ref{lem:prep} supplies a prefix for every element of $\Omega$, and Proposition~\ref{prop:plower} shows that their quotients are pairwise different. Since $\Omega$ is the disjoint union of the two full cartesian products, $|\Omega|=k\sco_b(X)+z\operatorname{acc}(X)$, and therefore
\[
 \sco_b(T)\ge|\Omega|=k\sco_b(X)+z\operatorname{acc}(X).
\]
The two bounds agree.
\end{proof}

As a finite check, the author's verification scripts for the permutation scan (kept by the author and available on request, as stated in Section~\ref{sec:numerical}) minimized the presenter automata before counting and tested $244$ cases: $12\,249$ aligned instances, including $6\,921$ with noncommuting letters and $6\,105$ with nonfree actions, and $4\,620$ multiplier instances, all with zero mismatches. These numbers are computational checks only. The independent review records a negative control, also kept by the author from the review workspace, in which arbitrary maps replace permutations: among $152\,654$ tested instances, $36\,865$ violated the aligned formula. Thus the permutation hypothesis is not a decorative assumption; the proof uses it in Lemmas~\ref{lem:pshort} and~\ref{lem:pwindow} and in the transitivity argument. No finite scan is used in the proof of Theorem~\ref{thm:pA}.

\subsection{The multiplier law}

We use the following purely arithmetic fact, proved as Lemma~\ref{lem:gshift} for an arbitrary set $X$. For $T=mX+r$, $T'=mbX+r'$ and $\theta(N)=[N\in T']$, the left quotients satisfy
\begin{equation}\label{eq:pshift}
 Q'_N=\bigl(\{\varepsilon\}\ \text{if }N\in T'\bigr)
 \ \dot\cup\ \{vd_0:v\in Q_N\}.
\end{equation}
Indeed, if $v$ has length $\ell$ and value $e$ and $u=Nb^\ell+e$, then the value of $vd_0$ after $N$ is $bu+d_0=b(u-r)+r'$, so it lies in $T'$ if and only if $u\in T$. Every nonempty word in $Q'_N$ must end in $d_0$, by reduction modulo $b$. Consequently $Q'_N=Q'_{N'}$ if and only if $Q_N=Q_{N'}$ and $\theta(N)=\theta(N')$.

We now prove Theorem~\ref{thm:pB} for $X\ne\varnothing$; the empty case was noted in the statement. Thus $\operatorname{acc}(X)>0$.

\begin{lemma}[Quotients of members of $T'$]\label{lem:pmember}
Let $N=r'+mby\in T'$, so that $y\in X$, and put $f=\Phi(y)(c_0)\in\Facc$. For every word $v$ of length $\ell$ and value $e<b^\ell$, put $D=r'b^\ell+e$. Then
\[
 v\in Q_N\iff D\bmod m=r\quad\text{and}\quad
 \Phi(\lfloor D/m\rfloor)(f)\in\Facc .
\]
Thus $Q_N$ depends only on $f$; denote this quotient by $Q^\star_f$. Every $f\in\Facc$ occurs, and the sets $Q^\star_f$ are pairwise different.
\end{lemma}
\begin{proof}
Since $r'+1\le mb$,
\[
 D<(r'+1)b^\ell\le mb^{\ell+1},
 \qquad Nb^\ell+e=mb^{\ell+1}y+D.
\]
Apply Lemma~\ref{lem:psplit} with $Y=y$ and $s=\ell+1$. Because zero acts as the identity, $\Phi(b^{\ell+1}y)=\Phi(y)$, which gives the displayed criterion.

Every $f\in\Facc$ is reachable, so choose $y$ with $\Phi(y)(c_0)=f$. Then $r'+mby\in T'$. If $f\ne f'$, choose a word $w$ distinguishing them and put $p=\Phi(w)$. Lemma~\ref{lem:psuffix} with $C=r'$ supplies $\ell$ and $e<b^\ell$ such that $D=r'b^\ell+e$ satisfies $D\bmod m=r$ and $\Phi(\lfloor D/m\rfloor)=p$. The word is accepted by the criterion for $f$ and rejected by that for $f'$, or conversely. Hence the quotients differ.
\end{proof}

\begin{lemma}[Every member class is split]\label{lem:psplitclass}
Let $N=r'+mby\in T'$. There is $N_0\notin T'$ with $Q_{N_0}=Q_N$.
\end{lemma}
\begin{proof}
Put $q=\lfloor r'/m\rfloor$ and $s_0=r'\bmod m$, so that
\[
 \lfloor N/m\rfloor=q+by.
\]
Choose a digit $\tau$ with $\tau\ne q\bmod b$, which is possible because $b\ge2$. Let
\[
 s^\star=\Phi(q+by)(c_0),\qquad t^\star=\Phi(\tau)^{-1}(s^\star).
\]
Choose $E$ with $\Phi(E)(c_0)=t^\star$, using reachability, and set
\[
 Y=Eb+\tau,\qquad N_0=mY+s_0.
\]
Then $Y\bmod b=\tau$ and, by Lemma~\ref{lem:pblock},
\[
 \Phi(Y)(c_0)=\Phi(\tau)(t^\star)=s^\star=\Phi(\lfloor N/m\rfloor)(c_0).
\]
Also $N_0\equiv N\pmod m$ and $\lfloor N_0/m\rfloor=Y$. Lemma~\ref{lem:pquot} therefore gives $Q_{N_0}=Q_N$.

Finally,
\[
 N_0-r'=m(Y-q).
\]
If $N_0\in T'$, then $N_0\equiv r'\pmod{mb}$, so $Y\equiv q\pmod b$. This contradicts $Y\equiv\tau\not\equiv q\pmod b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pB}]
By \eqref{eq:pshift}, the number of quotients of $T'$ is the number of pairs $(Q_N,\theta(N))$. A quotient class of $T$ contributes one such pair if $\theta$ is constant on it, and two if it takes both values.

Every member of $T'$ has one of the quotients $Q^\star_f$ with $f\in\Facc$, by Lemma~\ref{lem:pmember}. These $\operatorname{acc}(X)$ quotients are pairwise different, and Lemma~\ref{lem:psplitclass} supplies a nonmember in each of them. Hence each contributes exactly two pairs. Every other quotient contains no member of $T'$, so $\theta$ is identically zero there and it contributes one pair. The total is therefore
\[
 \sco_b(T')=\sco_b(T)+\operatorname{acc}(X).
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pC}]
For $z=0$ there is nothing to prove. For $j\ge1$ and $0\le\tau<mb^j$, apply Theorem~\ref{thm:pB} with multiplier $mb^{j-1}$, remainder $\lfloor\tau/b\rfloor$ and digit $\tau\bmod b$. Since
\[
 b\lfloor\tau/b\rfloor+\tau\bmod b=\tau,
\]
we obtain
\[
 \sco_b(mb^jX+\tau)
 =\sco_b\bigl(mb^{j-1}X+\lfloor\tau/b\rfloor\bigr)+\operatorname{acc}(X).
\]
Put $r^{(i)}=\lfloor r/b^i\rfloor$. For $1\le i\le z$ we have $r^{(i-1)}<mb^{z-i+1}$ because $r<mb^z$, and $\lfloor r^{(i-1)}/b\rfloor=r^{(i)}$. Apply the displayed identity with $j=z-i+1$ and $\tau=r^{(i-1)}$, and sum over $i=1,\dots,z$. The sum telescopes to the stated formula.
\end{proof}

\section{The square perfect-power formula}\label{sec:square}

We now treat
\[
 b=q^2,\qquad m=kq,\qquad \gcd(k,q)=1,\qquad c\ne0 .
\]
The integer $q$ is not assumed to be prime. The proof introduces a reduced automaton, proves that its key partition is exactly the minimal partition, and counts the keys layer by layer. The general perfect-power case in Section~\ref{sec:general} uses the same argument with $q$ replaced by $Q=q^{p-s}$ and the layer size $q$ replaced by $q^s$. To avoid duplicating the proof, we present the square case in detail and describe only the required substitutions afterward.

\subsection{The exceptional layers}

Write
\[
 c=c_1q+c_0,\qquad 0\le c_1,c_0<q,
\]
and decompose each residue $a\in\{0,\dots,m-1\}$ modulo $m$ as
\[
 a=\alpha k+\beta,\qquad 0\le\alpha<q,\quad 0\le\beta<k .
\]
Likewise write $r=\alpha_rk+\beta_r$.

\begin{definition}\label{def:D}
For $0\le c_0<q$, define
\[
 J_q(0)=\{1\},\qquad
 J_q(c_0)=\{c_0,c_0+1\}\cap\{1,\dots,q-1\}\quad(c_0\ge1),
\]
and
\[
 D_q(k,c_0)=\left\{\left\lfloor\frac{jk}{q}\right\rfloor:j\in J_q(c_0)\right\}.
\]
This set is nonempty and has one or two elements.
\end{definition}

For $\beta<k$ and a digit $d\in[0,q^2)$, put
\[
 g_\beta(d)=\left\lfloor\frac{\beta q^2+d}{kq}\right\rfloor .
\]

\begin{lemma}\label{lem:D-char}
Let $\gcd(k,q)=1$ and $0\le c_0<q$. For $\beta<k$, the following are equivalent:
\begin{enumerate}
\item $\beta\in D_q(k,c_0)$;
\item $g_\beta$ is nonconstant on $[0,q^2)$ and takes the value $c_0$;
\item $\beta=\lfloor jk/q\rfloor$ for some $j\in J_q(c_0)$.
\end{enumerate}
In particular,
\[
 |D_q(k,c_0)|=
 \begin{cases}
 1,&c_0=0,\\
 1,&c_0=q-1,\\
 1+\left[\left\lfloor\dfrac{(c_0+1)k}{q}\right\rfloor>
          \left\lfloor\dfrac{c_0k}{q}\right\rfloor\right],&1\le c_0\le q-2 .
 \end{cases}
\]
For $q=2$, the set is always the singleton $\{\lfloor k/2\rfloor\}$.
\end{lemma}
\begin{proof}
The function $g_\beta$ is nondecreasing and increases by at most one at each step, so its image is the integer interval $[L_\beta,U_\beta]$, where
\[
 L_\beta=\left\lfloor\frac{\beta q}{k}\right\rfloor,\qquad
 U_\beta=\left\lceil\frac{(\beta+1)q}{k}\right\rceil-1 .
\]
For the second equality, put $t=(\beta+1)q$ and use
$\lfloor(tq-1)/(kq)\rfloor=\lceil t/k\rceil-1$, checking separately whether $k\mid t$.

The inequalities $L_\beta\le c_0\le U_\beta$ are equivalent to
\[
 \frac{c_0k}{q}-1<\beta<\frac{(c_0+1)k}{q}. \tag{$\ast$}
\]
If $1\le c_0\le q-2$, coprimality implies that neither endpoint of this interval is an integer. The only possible elements of $D_q$ are therefore the two endpoints
\[
 \left\lfloor\frac{c_0k}{q}\right\rfloor,
 \qquad
 \left\lfloor\frac{(c_0+1)k}{q}\right\rfloor ,
\]
because every integer strictly between them has $L_\beta=U_\beta=c_0$, so $g_\beta$ is constant there. At the lower candidate $L_\beta\le c_0-1$ and $U_\beta\ge c_0$; at the upper candidate $L_\beta\le c_0$ and $U_\beta>c_0$. Thus both candidates are nonconstant and attain $c_0$.

For $c_0=0$, condition $(\ast)$ gives $0\le\beta<\lceil k/q\rceil$. All candidates except $\beta=\lfloor k/q\rfloor$ have $L_\beta=U_\beta=0$. At the remaining candidate, $L_\beta=0<U_\beta$. This gives the singleton $\{\lfloor k/q\rfloor\}$; the argument also covers $k<q$. For $c_0=q-1$, the symmetric computation leaves only $\beta=k-\lceil k/q\rceil$, where $L_\beta\le q-2<q-1=U_\beta$. This proves the claimed forms. The displayed formula for $|D_q|$ follows by comparing the two floors in the middle case. Since $q=2$ has only $c_0=0$ or $c_0=q-1$, its set is always a singleton.
\end{proof}

\subsection{The reduced automaton}

For a prefix value $N$, define
\[
 S(N)=(\beta,s,t,x),
\]
where
\[
 \beta=N\bmod k,\qquad
 \alpha=\left\lfloor\frac{N\bmod m}{k}\right\rfloor,\qquad
 s=[\alpha=c_1],\quad t=[\alpha=\alpha_r],\quad
 x=\chi(\lfloor N/m\rfloor).
\]
This uses at most $4kM$ symbols.

\begin{lemma}[Reduced transition]\label{lem:reduced}
Suppose $a=N\bmod m=\alpha k+\beta$ and the next digit is $d$. Put
\[
 u=\beta q^2+d,\qquad
 \alpha'=\left\lfloor\frac{u\bmod m}{k}\right\rfloor,\qquad
 g=g_\beta(d).
\]
Then
\[
 \beta'=u\bmod m\bmod k,\qquad
 s'=[\alpha'=c_1],\qquad t'=[\alpha'=\alpha_r],
\]
and
\[
 x'\equiv x+s[g=c_0]\pmod M .
\]
Moreover,
\[
 \alpha'=\left\lfloor\frac{u}{k}\right\rfloor-qg,
 \qquad
 \left\lfloor\frac{ab+d}{m}\right\rfloor=\alpha q+g .
\]
In particular, $\alpha'$ depends only on $(\beta,d)$, not on $\alpha$.
\end{lemma}
\begin{proof}
Since $b=q^2$,
\[
 ab+d=(\alpha k+\beta)q^2+d=\alpha qm+u .
\]
Thus $a'=u\bmod m$. Writing $u=mg+a'$ gives
$\lfloor u/k\rfloor=qg+\lfloor a'/k\rfloor$, which proves the formula for $\alpha'$, and division by $m$ gives the formula for the carry.

By block additivity, the increase in $x$ is the indicator that the single carry digit equals $c$. Since $0\le g,c_0<q$,
\[
 [\alpha q+g=c_1q+c_0]=[\alpha=c_1][g=c_0]=s[g=c_0].
\]
The remaining assertions follow from $a'=\alpha'k+\beta'$.
\end{proof}

\begin{proposition}\label{prop:reduced}
The map $S$ is a right congruence for $L$, with acceptance condition
\[
 t=1,\qquad \beta=\beta_r,\qquad x=R .
\]
Consequently, $\sco_b(mX+r)\le4kM$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:reduced} shows that every coordinate of the successor of $S(N)$ is determined by $S(N)$ and the digit $d$. Acceptance is also determined by $S(N)$, because $N\equiv r\pmod m$ is equivalent to $\beta=\beta_r$ and $t=1$, while \eqref{eq:memT} adds $x=R$. Induction on words now gives the right-congruence property.
\end{proof}

The distinction between the carry $g$ and the new coordinate $\alpha'$ is essential. They play different roles: $g$ controls the increase of $x$, whereas $\alpha'$ controls $s'$ and $t'$.

\subsection{Reachability and a weight-one loop}

Two structural facts allow us to count the reachable states explicitly.

\begin{lemma}[Value graph]\label{lem:valuegraph}
Let $\rho\in\Z_m$ and
\[
 \Delta(\rho)=\{(\rho b+d)\bmod m:0\le d<b\}.
\]
Then $\Delta(\rho)$ is a cyclic interval of length $\min(b,m)$. More generally, the set $R_j(\rho)$ of values reachable in $j$ steps is the cyclic interval starting at $\rho b^j\bmod m$ of length $\min(b^j,m)$. In particular, the value graph is strongly connected, with diameter at most $\lceil\log_b m\rceil$.
\end{lemma}
\begin{proof}
The one-step assertion follows because $\rho b+d$ runs through $b$ consecutive integers. For the induction step, suppose $R_j(\rho)$ is the cyclic interval starting at $s=\rho b^j\bmod m$ of length $L=\min(b^j,m)$. If $L<m$, the union of the one-step neighborhoods of its points is
\[
 \{(s+i)b+e\bmod m:0\le i<L,\ 0\le e<b\}
 =\{sb+f\bmod m:0\le f<Lb\},
\]
which is the required interval. Taking $j$ with $b^j\ge m$ covers all of $\Z_m$.
\end{proof}

\begin{lemma}[A one-digit loop of weight one]\label{lem:loop}
For $b\ge4$, $m\ge2$, and $1\le c<b$, there are $a<m$ and $d<b$ such that
\[
 ab+d=cm+a .
\]
Explicitly, if $c\le b-2$, take
\[
 a=\left\lfloor\frac{cm}{b-1}\right\rfloor,\qquad d=cm-a(b-1);
\]
if $c=b-1$, take $a=m-1$ and $d=b-1$.
In the reduced automaton, reading $d$ from a state whose value is $a$ returns to the same value and the same $(\beta,s,t)$, while increasing $x$ by one.
\end{lemma}
\begin{proof}
For $c\le b-2$, Euclidean division gives $cm=a(b-1)+d$ with $0\le d<b-1$, and $a<m$ because $cm/(b-1)<m$. Hence $ab+d=a+cm$. For $c=b-1$,
$(m-1)b+(b-1)=mb-1=(b-1)m+(m-1)$.

The identity gives $a'=a$ and carry $c$. Uniqueness of the decomposition $c=c_1q+c_0$ with $0\le c_1,c_0<q$ forces $\alpha=c_1$ and $g_\beta(d)=c_0$, so the increment of $x$ is $s[g=c_0]=1$.
\end{proof}

\begin{lemma}[The weight is well defined]\label{lem:weight}
Let $p=(\beta,s,t,x)$ be a reduced state and $w$ a word. The increment of the $x$-coordinate along $w$ depends only on $(\beta,s,w)$: it does not depend on $t$, on $x$, or on the witness $N$ (that is, on the actual initial $\alpha$).
\end{lemma}
\begin{proof}
Write $w=d_0d_1\cdots d_{L-1}$. The first increment is $s[g_\beta(d_0)=c_0]$, and $s$ is part of $p$. For $i\ge1$, the $i$-th increment is $[\alpha_i=c_1][g_{\beta_i}(d_i)=c_0]$, where $(\beta_i,\alpha_i)$ is the decomposition of the value before reading $d_i$. By Lemma~\ref{lem:reduced}, $\alpha_i$ and $\beta_i$ depend only on $(\beta_0,\text{the prefix }d_0\cdots d_{i-1})$ and not on $\alpha$; hence so does every increment, and so does the total.
\end{proof}

\begin{lemma}[Full reachability]\label{lem:reach}
From the initial state, every $(\beta,s,t,x)$ compatible with a value $\rho=\alpha k+\beta$ is reachable. In particular, every $(\beta,x)$ has a reachable representative with $t=1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:valuegraph}, a word $u$ takes the value to any prescribed $\rho=\alpha k+\beta$; its final reduced state is then
$(\beta,[\alpha=c_1],[\alpha=\alpha_r],x_0)$ for some $x_0$. Let $a,d$ be as in Lemma~\ref{lem:loop}. There are words $P$ and $Q$ taking the value from $\rho$ to $a$ and from $a$ back to $\rho$. By Lemma~\ref{lem:weight}, the increment along a word depends only on the initial $(\beta,s)$ and the word, not on $x$ or on the choice of witness for the initial state. Therefore the word $uPd^jQ$ has final value $\rho$ and final $x$-coordinate $x_0+w_P+j+w_Q$. Choosing $j$ modulo $M$ gives any desired $x$.
\end{proof}

\begin{lemma}[Arbitrary increments to the accepting layer]\label{lem:D}
Let $p=(\beta,s,t,x)$ be reachable. For every $\delta\in\Z_M$, there is a word $w$ such that the state after $w$ is
\[
 (\beta_r,s_0,1,x+\delta),\qquad s_0=[\alpha_r=c_1],
\]
with the last coordinate read modulo $M$.
\end{lemma}
\begin{proof}
Take a word $u$ from the current value to $r=\alpha_rk+\beta_r$, and let its increment be $w_u$. Transport to the loop point $a$ of Lemma~\ref{lem:loop}, repeat the digit $d$ exactly $j$ times, and return to $r$ by words $P$ and $Q$. By Lemma~\ref{lem:weight} the increments $w_u,w_P,w_Q$ are fixed, and the resulting increment is $w_u+w_P+j+w_Q$. Choose $j\in\{0,\dots,M-1\}$ so that this equals the prescribed $\delta$ modulo $M$.
\end{proof}

\subsection{The key partition}

For a reachable state $p=(\beta,s,t,x)$, put $\delta_\beta=[\,g_\beta(d)=c_0\text{ for all }0\le d<b\,]$; below, $g_\beta\equiv c_0$ means that $g_\beta$ is constantly equal to $c_0$. Define its key by
\[
 K(p)=
 \begin{cases}
 (\beta,s,x),&\beta\ne\beta_r,\ \beta\in D_q,\\
 (\beta,(x+s\delta_\beta)\bmod M),&\beta\ne\beta_r,\ \beta\notin D_q,\\
 (\beta,s,x,[t=1\wedge x=R]),&\beta=\beta_r,\ \beta_r\in D_q,\\
 (\beta,(x+s\delta_\beta)\bmod M,[t=1\wedge x=R]),
     &\beta=\beta_r,\ \beta_r\notin D_q .
 \end{cases}
\]

\begin{proposition}[Equal keys are equivalent]\label{prop:keys-upper}
If $K(p)=K(p')$, then $p$ and $p'$ have the same acceptance behavior and, after reading any one digit, their full reduced states coincide.
\end{proposition}
\begin{proof}
The first step from a state depends on $s,\beta,d$. The successor coordinates $(\beta',s',t')$ are therefore the same for $p$ and $p'$. We check the $x$-coordinate.

If $\beta\in D_q$, the key records $s$ and $x$, so the successors coincide. If $\beta\notin D_q$ and $\delta_\beta=0$, no digit can have $g_\beta(d)=c_0$: otherwise $g_\beta$ would attain $c_0$, and Lemma~\ref{lem:D-char} would force it to be constant. Thus $x'=x$, which the key records. If $\beta\notin D_q$ and $\delta_\beta=1$, then $g_\beta\equiv c_0$, so $x'=x+s$, which is again recorded by the key. At $\beta=\beta_r$ the acceptance bit is recorded as well. Induction on words proves equivalence.
\end{proof}

\begin{proposition}[Different keys are distinguishable]\label{prop:keys-lower}
If $p$ and $p'$ are reachable and $K(p)\ne K(p')$, then $p$ and $p'$ are not equivalent.
\end{proposition}
\begin{proof}
If exactly one of $p,p'$ is accepting, the empty word distinguishes them. Both accepting is impossible under the hypothesis $K(p)\ne K(p')$: acceptance forces $\beta=\beta_r$, $t=1$ and $x=R$, hence $\alpha=\alpha_r$ and $s=s_0$, so both states are the same state $(\beta_r,s_0,1,R)$ and their keys coincide. For the remaining argument we may therefore assume that neither is accepting.

First suppose $\beta\ne\beta'$. The value after reading a word $w$ of length $j$ and value $v$ is
\[
 (\alpha k+\beta)q^{2j}+v\pmod{kq}.
\]
Choose a word $w_0$ taking $p$ to the accepting state $(\beta_r,s_0,1,R)$; Lemma~\ref{lem:D} ensures that one exists, and $w_0$ is nonempty because $p$ is not accepting. Since $q^{2j}$ is invertible modulo $k$, applying $w_0$ to $p'$ gives a $\beta$-coordinate different from $\beta_r$. Hence $p'$ does not accept $w_0$, while $p$ does.

Now suppose $\beta=\beta'$ but the keys differ. We use the following reduction. If two states of the same layer can be brought, by at most one digit, to two states with the same $\beta'$, the same $s'$ and different $x$, then the pair is distinguished: Lemma~\ref{lem:D} gives a word from the first of them to the accepting value of $x$, and by Lemma~\ref{lem:weight} the same word gives a different $x$-coordinate for the second, so the second does not accept. Successors of two states of one layer always share $\beta'$ and $s'$, since both depend only on $(\beta,d)$.

First suppose that the layer is a $D_q$-layer, so the key records $s$ and $x$. If $s=s'$ and $x\ne x'$, the reduction applies with no digit. If $x\ne x'$ and $s\ne s'$, read a digit with $g_\beta(d)\ne c_0$; both $x$-coordinates stay unchanged and remain different, so the reduction applies. If $x=x'$ and $s\ne s'$, read a digit with $g_\beta(d)=c_0$ (both kinds of digit exist because $\beta\in D_q$); the two $x$-coordinates become $x+s$ and $x+s'$, which differ because $M\ge2$, so the reduction applies.

Now suppose that the layer is not a $D_q$-layer. Then the key records the single coordinate $y=(x+s\delta_\beta)\bmod M$, and different keys give $y\ne y'$. If $\delta_\beta=0$, no digit $d$ has $g_\beta(d)=c_0$: otherwise $c_0$ would lie in the image of $g_\beta$, and since $\beta\notin D_q$ the function $g_\beta$ would be constant, contradicting $\delta_\beta=0$. Hence reading any digit leaves both $x$-coordinates unchanged; they equal $y\ne y'$, so the reduction applies. If $\delta_\beta=1$, reading any digit makes the new $x$-coordinates equal to $y$ and $y'$, so the reduction applies.

At $\beta=\beta_r$, differing acceptance bits are distinguished by the empty word, and the arguments above cover the remaining differences. These cases exhaust all possible differences of keys.
\end{proof}

We have proved that the minimal classes are exactly the fibers of $K$.

\subsection{Layer counts and the closed formula}

For a fixed $\beta$, let $N_\beta$ be the number of keys in that layer. Reachability shows that all compatible $(\alpha,x)$ occur. Put $D=D_q(k,c_0)$ and $s_0=[\alpha_r=c_1]$. Counting the four forms of keys gives
\[
 N_\beta=
 \begin{cases}
 M(1+[\beta\in D]),&\beta\ne\beta_r,\\
 M+1,&\beta=\beta_r,\ \beta_r\notin D,\\
 2M,&\beta=\beta_r,\ \beta_r\in D,\ q=2\text{ or }\alpha_r=c_1,\\
 2M+1,&\beta=\beta_r,\ \beta_r\in D,\ q\ge3,\ \alpha_r\ne c_1 .
 \end{cases}
\]
Indeed, away from $\beta_r$, a layer in $D$ has both values of $s$ and all $M$ values of $x$, while a layer outside $D$ is indexed by the single coordinate $y=(x+s\delta_\beta)\bmod M$. At $\beta_r\notin D$, there is one accepting key and $M$ nonaccepting keys. At $\beta_r\in D$, the accepting key is unique, namely $(s_0,R)$. The nonaccepting keys are
\[
 \{(s_0,x):x\ne R\}
 \cup\{(1,x):\alpha_r\ne c_1\}
 \cup\{(0,x):\exists\alpha\notin\{c_1,\alpha_r\}\}.
\]
If $\alpha_r\ne c_1$ and $q\ge3$, the last set exists and contributes the missing $M$ keys of type $(0,x)$, giving $2M+1$ in total. If $q=2$ and $\alpha_r\ne c_1$, it does not exist, giving $2M$. If $\alpha_r=c_1$, the second set is absent and the total is again $2M$.

\begin{theorem}[Square perfect-power formula]\label{thm:square}
Let $q\ge2$, $b=q^2$, $c\in\{1,\dots,q^2-1\}$, $M\ge2$, $0\le R<M$, $k\ge1$, $m=kq$, $0\le r<m$, and $\gcd(k,q)=1$. Write $c=c_1q+c_0$ with $0\le c_1,c_0<q$. Then
\[
 \boxed{\;
 \sco_{q^2}\bigl(kqX_{q^2,c,M,R}+r\bigr)
 =M\bigl(k+|D_q(k,c_0)|\bigr)+[\,r\notin\mathcal L_q(k,c)\,] .
 \;}
\]
The low set is
\[
 \mathcal L_q(k,c)=
 \begin{cases}
 \{\alpha k+\beta:0\le\alpha<q,\ \beta\in D_q\},&q=2,\\
 \{c_1k+\beta:\beta\in D_q\},&q\ge3 .
 \end{cases}
\]
Equivalently, the final indicator is $[\beta_r\notin D_q]$ for $q=2$, and
$[\alpha_r\ne c_1\ \text{or}\ \beta_r\notin D_q]$ for $q\ge3$.
\end{theorem}
\begin{proof}
Summing the layer counts gives
\[
 \sco=M(k-1)+M\bigl(|D|-[\beta_r\in D]\bigr)+N_{\beta_r}.
\]
Substitution of the four values of $N_{\beta_r}$ yields the stated formula. In particular, the value is independent of $R$, and its dependence on $M$ is linear up to the final indicator.
\end{proof}

\begin{remark}[The $q=2$ exception]
For $q=2$, $|D_q|=1$ for every $c$ and every odd $k$, namely
$D_q=\{\lfloor k/2\rfloor\}$. In the square case the two mechanisms $|D_q|=1$ and $q^s=2$ coincide. For general $p$, the correct condition is $q^s=2$, not $q=2$, and the true mechanism is the size of the $\alpha$-space; see Section~\ref{sec:general}.
\end{remark}

\begin{remark}[Composite $q$ and failure without coprimality]
The theorem allows composite $q$; only $\gcd(k,q)=1$ is needed. If coprimality is dropped, the formula can fail substantially. For example, $q=4$, $k=2$, $c=1$, $M=2$, $R=0$, and $r=0$ give a formula value of $8$, whereas the exact state complexity is $4$. Similarly, $q=2$, $k=2$, $c=1$, $M=2$, $R=0$, and $r=0$ give a formula value of $7$ and an exact value of $3$. The proofs above show where the hypothesis is used: in the endpoint calculation of Lemma~\ref{lem:D-char} and in the invertibility of $q^{2j}$ modulo $k$ in Proposition~\ref{prop:keys-lower}.
\end{remark}

\section{General perfect-power bases}\label{sec:general}

We now remove the restriction $p=2$. The perfect-power formulas determine the state complexity for all multipliers of the form $kq^v$ with $\gcd(k,q)=1$. Together with the aligned formula of the companion note, which covers $p\mid z$, they give explicit values in the unaligned cases $p\nmid z$, where the conjectured formula fails.

Let
\[
 b=q^p,\qquad p\ge2,\qquad q\ge2,\qquad
 m=kq^s,\qquad 1\le s\le p-1,\qquad \gcd(k,q)=1,\qquad c\ne0 .
\]
Again, $q$ need not be prime. Put
\[
 Q=q^{p-s},\qquad A=q^s,\qquad c=c_1Q+c_0,
 \qquad r=\alpha_rk+\beta_r ,
\]
where $0\le c_1<A$, $0\le c_0<Q$, $0\le\alpha_r<A$, and $0\le\beta_r<k$.

The proof follows the template of Section~\ref{sec:square}. There are two different parameters in the generalization: $Q$ controls the carry and the exceptional set $D_Q$, while $A=q^s$ controls the size of the $\alpha$-coordinate. Confusing them is the source of several plausible but incorrect formulas.

\subsection{The exceptional set and reduced automaton}

Define
\[
 J_Q(0)=\{1\},\qquad
 J_Q(c_0)=\{c_0,c_0+1\}\cap\{1,\dots,Q-1\}\quad(c_0\ge1),
\]
and
\[
 D_Q(k,c_0)=\left\{\left\lfloor\frac{jk}{Q}\right\rfloor:j\in J_Q(c_0)\right\}.
\]
For $\beta<k$ and $0\le d<q^p$, set
\[
 g_\beta(d)=\left\lfloor\frac{\beta q^p+d}{kq^s}\right\rfloor .
\]
The proof of Lemma~\ref{lem:D-char} applies verbatim with $q$ replaced by $Q$ in the definition of $D$ and in its endpoint calculation. Indeed,
\[
 g_\beta(0)=\left\lfloor\frac{\beta Q}{k}\right\rfloor,\qquad
 g_\beta(q^p-1)=\left\lceil\frac{(\beta+1)Q}{k}\right\rceil-1,
\]
and $g_\beta$ is still nondecreasing with increments in $\{0,1\}$. Thus
\begin{equation}\label{eq:DQ}
 \beta\in D_Q(k,c_0)
 \iff g_\beta\text{ is nonconstant and attains }c_0 .
\end{equation}
Moreover, $D_Q$ is nonempty, $|D_Q|\in\{1,2\}$, and
\[
 |D_Q|=
 \begin{cases}
 1,&c_0=0,\\
 1,&c_0=Q-1,\\
 1+\left[\left\lfloor\dfrac{(c_0+1)k}{Q}\right\rfloor>
          \left\lfloor\dfrac{c_0k}{Q}\right\rfloor\right],&1\le c_0\le Q-2 .
 \end{cases}
\]
In the middle case $1\le c_0\le Q-2$ the two elements are the two floors displayed above; they coincide precisely when those floors agree, and when $k\ge Q$ they are always distinct.

For a prefix value $N$, set
\[
 S(N)=(\beta,s,t,x),\qquad
 \beta=N\bmod k,\qquad
 \alpha=\left\lfloor\frac{N\bmod m}{k}\right\rfloor,
\]
\[
 s=[\alpha=c_1],\qquad t=[\alpha=\alpha_r],\qquad
 x=\chi(\lfloor N/m\rfloor).
\]
Here $0\le\alpha<A$. The acceptance condition is
\[
 t=1,\qquad \beta=\beta_r,\qquad x=R .
\]
The transition formulas are given in the next subsection.

\subsection{The structural lemmas}

Lemmas~\ref{lem:valuegraph} and \ref{lem:loop} do not use the special form $b=q^2$ or $m=kq$. The first uses only that a block of $b$ consecutive digits produces a cyclic interval of length $\min(b^j,m)$ after $j$ steps. The second uses only $b\ge4$, which is automatic here, and the integer identity $ab+d=cm+a$. Consequently:

\begin{enumerate}
\item the value graph on $\Z_m$ is strongly connected, with diameter at most $\lceil\log_{q^p}(kq^s)\rceil$;
\item the increment of $x$ along a word depends only on the initial $(\beta,s)$ and the word; this is Lemma~\ref{lem:weight}, whose proof applies verbatim here with Lemma~\ref{lem:reduced} replaced by the transition formulas displayed below ($\alpha'=\lfloor u/k\rfloor-Ag_\beta(d)$ depends only on $(\beta,d)$);
\item every $(\beta,\alpha,x)$ with $0\le\alpha<A$ is reachable;
\item from every reachable state and for every $\delta\in\Z_M$, there is a word leading to $(\beta_r,s_0,1,x+\delta)$, where $s_0=[\alpha_r=c_1]$.
\end{enumerate}
The last item is Lemma~\ref{lem:D}; its proof is the same transport to a one-digit loop, repetition of that digit, and transport back, and it uses the weight lemma of item 2.

More explicitly, the reduced transitions are
\begin{align*}
 u&=\beta q^p+d,\\
 a'&=u\bmod m,\\
 \alpha'&=\left\lfloor\frac{u\bmod m}{k}\right\rfloor
        =\left\lfloor\frac{u}{k}\right\rfloor-A\,g_\beta(d),\\
 \beta'&=a'\bmod k,\\
 s'&=[\alpha'=c_1],\qquad t'=[\alpha'=\alpha_r],\\
 x'&\equiv x+s[g_\beta(d)=c_0]\pmod M .
\end{align*}
The derivation uses
\[
 ab+d=\alpha Qm+u,\qquad
 \left\lfloor\frac{ab+d}{m}\right\rfloor=\alpha Q+g_\beta(d),
\]
and block additivity. Acceptance is $t=1$, $\beta=\beta_r$, and $x=R$. Thus the reduced automaton is a right congruence with at most $4kM$ states.

\subsection{The key partition}

Define $\delta_\beta=[\,g_\beta(d)=c_0\text{ for all }0\le d<b\,]$ and
\[
 K(\beta,s,t,x)=
 \begin{cases}
 (\beta,s,x),&\beta\ne\beta_r,\ \beta\in D_Q,\\
 (\beta,(x+s\delta_\beta)\bmod M),&\beta\ne\beta_r,\ \beta\notin D_Q,\\
 (\beta,s,x,[t=1\wedge x=R]),&\beta=\beta_r,\ \beta_r\in D_Q,\\
 (\beta,(x+s\delta_\beta)\bmod M,[t=1\wedge x=R]),
     &\beta=\beta_r,\ \beta_r\notin D_Q .
 \end{cases}
\]
The proof of Proposition~\ref{prop:keys-upper} is unchanged: equal keys give identical successors, using \eqref{eq:DQ} to see that a layer outside $D_Q$ either never attains $c_0$ or attains it at every digit.

For the converse, different $\beta$-coordinates are separated exactly as in the square case, but we record the arithmetic explicitly. If exactly one state is accepting, the empty word distinguishes them. Both accepting is again impossible under $K(p)\ne K(p')$, for the same reason as in the square case. Otherwise, suppose $\beta\ne\beta'$. Take a nonempty word $w$ of length $j\ge1$ and value $v$ that takes the first state to the accepting state; it exists and is nonempty by Lemma~\ref{lem:D} because the first state is not accepting. The values after reading $w$ from states with values $\rho=\alpha k+\beta$ and $\rho'=\alpha'k+\beta'$ differ by
\[
 (\rho'-\rho)q^{pj}
 =\bigl((\alpha'-\alpha)k+(\beta'-\beta)\bigr)q^{pj}.
\]
The first term is divisible by $m=kq^s$, since $j\ge1$ gives $pj\ge p\ge s$. For the second term,
\[
 kq^s\mid(\beta'-\beta)q^{pj}
 \iff k\mid(\beta'-\beta)q^{pj-s}
 \iff k\mid\beta'-\beta,
\]
where the last equivalence uses $\gcd(k,q)=1$. This is impossible because $0<|\beta'-\beta|<k$. Hence the second state cannot accept $w$.

Within a fixed $\beta$-layer, the proof of Proposition~\ref{prop:keys-lower} applies without change: different $x$ with the same $s$ are separated by Lemma~\ref{lem:D}; in a layer in $D_Q$, digits with $g_\beta=c_0$ and digits with $g_\beta\ne c_0$ separate different $(s,x)$ pairs; and in a layer outside $D_Q$, one step reduces the key to either $x$ or $(x+s)\bmod M$. Different acceptance bits at $\beta_r$ are separated by the empty word. Hence the fibers of $K$ are exactly the minimal classes.

\subsection{Layer counts}

For $D=D_Q(k,c_0)$, the number $N_\beta$ of keys in layer $\beta$ is
\[
 N_\beta=
 \begin{cases}
 M(1+[\beta\in D]),&\beta\ne\beta_r,\\
 M+1,&\beta=\beta_r,\ \beta_r\notin D,\\
 2M,&\beta=\beta_r,\ \beta_r\in D,\ A=2\text{ or }\alpha_r=c_1,\\
 2M+1,&\beta=\beta_r,\ \beta_r\in D,\ \alpha_r\ne c_1,\ A\ge3 .
 \end{cases}
\]
The counting argument is the same as in Section~\ref{sec:square}, with the $\alpha$-space of size $A$. At the accepting layer, the $2M+1$ case occurs precisely when there is a third value of $\alpha$ distinct from both $c_1$ and $\alpha_r$. This is possible exactly when $A\ge3$ and $\alpha_r\ne c_1$. When $A=2$ and $\alpha_r\ne c_1$, the two available values are exhausted by $\{c_1,\alpha_r\}$, so the total is $2M$ instead. If $A=2$ and $\alpha_r=c_1$, the second set is absent and the third set $(0,x)$ is filled by the remaining value of $\alpha$; the total is again $2M$.

Summing gives
\[
 \sco=M(k-1)+M\bigl(|D|-[\beta_r\in D]\bigr)+N_{\beta_r}.
\]

\begin{theorem}[General perfect-power formula]\label{thm:general}
Let $q\ge2$, $p\ge2$, $b=q^p$, $1\le s\le p-1$, $c\in\{1,\dots,q^p-1\}$, $M\ge2$, $0\le R<M$, $k\ge1$, $m=kq^s$, $0\le r<m$, and $\gcd(k,q)=1$. Write $Q=q^{p-s}$ and $c=c_1Q+c_0$ with $0\le c_1<q^s$, $0\le c_0<Q$. Then
\[
 \boxed{\;
 \sco_{q^p}\bigl(kq^sX_{q^p,c,M,R}+r\bigr)
 =M\bigl(k+|D_Q(k,c_0)|\bigr)+\varepsilon ,
 \qquad Q=q^{p-s}.
 \;}
\]
Here
\[
 \varepsilon=
 \begin{cases}
 [\beta_r\notin D_Q],&A=q^s=2,\\
 [\alpha_r\ne c_1\ \text{or}\ \beta_r\notin D_Q],&A=q^s\ge3 .
 \end{cases}
\]
Equivalently, $\varepsilon=[r\notin\mathcal L]$, where the low set $\mathcal L$ is $\{\alpha k+\beta:0\le\alpha<A,\ \beta\in D_Q\}$ when $A=2$, and $\{c_1k+\beta:\beta\in D_Q\}$ otherwise. The value is independent of $R$.
\end{theorem}
\begin{proof}
Substitute the four layer counts into the sum. If $\beta_r\notin D_Q$, the result is $M(k+|D_Q|)+1$. If $\beta_r\in D_Q$, the last layer contributes $2M$ exactly when $A=2$ or $\alpha_r=c_1$, giving $M(k+|D_Q|)$; otherwise it contributes $2M+1$, giving $M(k+|D_Q|)+1$. These are precisely the two branches of the formula.
\end{proof}

\begin{remark}[Relation to the square case and the degenerate branch]
When $p=2$, necessarily $s=1$, $Q=q$, and $A=q$, so Theorem~\ref{thm:general} specializes to Theorem~\ref{thm:square}. The branch $A=2$ means $q=2$ and $s=1$; it can occur for every $p\ge2$. It is not the condition $|D_Q|=1$. For instance, $q=2,p=3,s=1,k=3,c=1$ gives $Q=4$ and $D_Q=\{0,1\}$, yet the $A=2$ branch still applies. Conversely, $q=2,p=3,s=2$ gives $Q=2$ and $|D_Q|=1$, but $A=4$, so the second branch applies. The true mechanism is the size of the $\alpha$-space, not the cardinality of $D_Q$.
\end{remark}

\subsection{Exponents at least the base exponent}

\begin{theorem}[Reduction for larger exponents]\label{thm:reduction}
Let $q\ge2$, $p\ge2$, $b=q^p$, $c\in\{1,\dots,q^p-1\}$, $M\ge2$, $0\le R<M$, $k\ge1$, $v\ge0$, $\gcd(k,q)=1$, $m=kq^v$, and $0\le r<m$. Put
\[
 t=\lfloor v/p\rfloor,\qquad s_0=v\bmod p,\qquad
 m_0=kq^{s_0},\qquad r_0=\lfloor r/b^t\rfloor .
\]
Then $0\le r_0<m_0$ and
\[
 \sco_b(mX_{b,c,M,R}+r)
 =\sco_b(m_0X_{b,c,M,R}+r_0)+t .
\]
If $s_0=0$, the right-hand side is $Mk+t$. If $1\le s_0\le p-1$, it is obtained from Theorem~\ref{thm:general} by adding $t$.
\end{theorem}
\begin{proof}
Write $v=tp+s_0$. Then $m=kq^{tp+s_0}=m_0b^t$, and $r<m=m_0b^t$ gives $0\le r_0=\lfloor r/b^t\rfloor<m_0$. If $t=0$, both sides coincide. If $t\ge1$, Corollary~\ref{cor:iterate} gives the reduction identity. If $s_0=0$, then $m_0=k$ and $r_0<k$, and the aligned formula of Corollary~\ref{cor:aligned} with $z=0$ gives $\sco_b(m_0X+r_0)=Mk$. Otherwise $m_0$ has the form required by Theorem~\ref{thm:general}.
\end{proof}

Thus every multiplier of the form $kq^v$ with $\gcd(k,q)=1$ is covered: after removing whole powers of the base $b$, only an exponent $s_0<p$ remains. The remainder must be transformed during this reduction; keeping the original $r$ would generally give a different language.

\section{Permutation automata over perfect-power bases}\label{sec:permpp}

Section~\ref{sec:perm} proved the aligned formula and the multiplier law for arbitrary permutation automata. This section adds the perfect-power case $b=q^p$ with $1\le s<p$ and $m=kq^s$, $\gcd(k,q)=1$. It is placed after Sections~\ref{sec:square} and~\ref{sec:general}, whose digit-counting formulas are the cyclic special case discussed at the end of the section, and before the zero-digit criterion. The proof uses only the block, splitting and prescribed-suffix lemmas of Section~\ref{sec:perm} (Lemmas~\ref{lem:pblock}, \ref{lem:psplit} and~\ref{lem:psuffix}), minimality of the presenter, and the coprimality of $k$ and $q$. The recent work of Pin \cite{pin} on Euclidean division in base $b$ studies division transducers and their syntactic monoids; it is not used in this section. The letter $A$ below denotes the integer $q^s$, not the digit set $A_b$.

\subsection{Definitions and the window theorem}

We reuse the notation of Section~\ref{sec:perm} and pass to the minimal reachable automaton there: the state set is $\C$, the initial state is $c_0$, the accepting set is $\Facc$, the letter $a$ induces the permutation $\delta(a)$ of $\C$, and $\Phi(n)=\Phi(\rep_b(n))$ is the permutation induced by the integer $n$, so that reading $n$ from state $t$ reaches $\Phi(n)(t)$. In particular every state of $\C$ is reachable from $c_0$, and distinct states have distinct right languages: a distinguishing word exists for every pair $t\ne t'$. The Lean formalization (Section~\ref{sec:lean}) states the same hypothesis for an arbitrary finite presenter $\sigma$ as the conjunction of \emph{reachability} (every state is $\Phi(N)(c_0)$ for some $N\ge0$) and \emph{injectivity of the behaviour map} $\mathrm{beh}$, which sends a state $t$ to the set of words taking $t$ into the accepting set. For a presenter already satisfying these two properties its states are exactly the states of the minimal automaton, with $t$ ranging over all of $\sigma$; this is the form used in Theorem~\ref{thm:pwindow} below.

Fix integers
\[
 b=q^p,\quad q\ge2,\quad p\ge2,\quad 1\le s\le p-1,\quad
 A=q^s,\quad Q=q^{p-s},\quad b=AQ,\quad A,Q\ge2,
\]
and $k\ge1$ with $\gcd(k,q)=1$. Put $m=kA=kq^s$ and $0\le r<m$, and write $r$ uniquely as
\[
 r=\alpha_rk+\beta_r,\qquad 0\le\alpha_r<A,\quad 0\le\beta_r<k.
\]
For $0\le\beta<k$ and $0\le d<b$ put
\[
 g_\beta(d)=\left\lfloor\frac{\beta b+d}{m}\right\rfloor,\qquad
 I_\beta=\{g_\beta(d):0\le d<b\}.
\]
Since $0\le\beta b+d<kb=mQ$, we have $0\le g_\beta(d)\le Q-1$; $g_\beta$ is nondecreasing and consecutive values differ by $0$ or $1$, so $I_\beta$ is a nonempty integer interval. Write its endpoints as
\[
 L_\beta=\min_{0\le d<b}g_\beta(d),\qquad
 U_\beta=1+\max_{0\le d<b}g_\beta(d),
\]
so that $I_\beta=[L_\beta,U_\beta)\cap\Z$ and $L_\beta<U_\beta$. The window below is the full value range $I_\beta$; no coordinate is deleted. It may consist of a single coordinate. For $0\le\alpha<A$ and $t\in\C$ define the \emph{window function}
\[
 \psi_{\alpha,\beta}(t)=
 \bigl(\Phi(\alpha Q+g)(t)\bigr)_{g=L_\beta}^{U_\beta-1}
 \in\C^{I_\beta}
\]
and the \emph{acceptance bit}
\[
 a_{\alpha,\beta}(t)=
 [\alpha k+\beta=r\ \text{and}\ t\in\Facc]\in\{0,1\}.
\]
Let $n_\beta$ be the number of distinct labels $(\psi_{\alpha,\beta}(t),a_{\alpha,\beta}(t))$ as $0\le\alpha<A$ and $t\in\C$ vary. Labels in different layers $\beta$ are never identified.

\begin{theorem}[Perfect-power window formula for permutation automata]\label{thm:pwindow}
Let $b=q^p$ with $q\ge2$ and $p\ge2$, let $1\le s<p$, $k\ge1$ with $\gcd(k,q)=1$, and $0\le r<kq^s$. Let $X\subseteq\N$ be recognized by a permutation automaton as in Section~\ref{sec:perm} (each $\delta(a)$ bijective and $\delta(0)=\mathrm{id}$), and assume the presenter is minimal in the sense above: every state is reachable from $c_0$ and distinct states have distinct behaviour sets. If $X=\varnothing$ then $\sco_b(kq^sX+r)=1$. If $X\ne\varnothing$ then
\[
 \boxed{\;
 \sco_b(kq^sX+r)
 =\sum_{\beta=0}^{k-1}n_\beta
 =\sum_{\beta=0}^{k-1}
 \#\{(\psi_{\alpha,\beta}(t),a_{\alpha,\beta}(t)):
 0\le\alpha<A,\ t\in\C\}.\;}
\]
\end{theorem}

Theorem~\ref{thm:pwindow} is the statement formalized as \texttt{sc\_LP\_window} in Section~\ref{sec:lean}; its hypotheses there and here are the same list, with minimality written as reachability plus injectivity of $\mathrm{beh}$. The empty case is \texttt{sc\_LP\_empty} there and needs no minimality hypothesis. If $X=\varnothing$ both languages are empty and the empty language has one left quotient, which gives the value $1$; henceforth assume $X\ne\varnothing$.

\subsection{Coordinates, quotients and separation}

Fix $m$ and $r$ as above and put $T=mX+r$. For a prefix value $N\ge0$ let $Q_N=\{v:Nb^{|v|}+\val_b(v)\in T\}$ as in Section~\ref{sec:perm}, so $\sco_b(T)$ is the number of distinct $Q_N$. Define the coordinate map
\[
 \Sigma(N)=\bigl(N\bmod m,\ \Phi(\lfloor N/m\rfloor)(c_0)\bigr)
 \in[0,m)\times\C .
\]
By Lemma~\ref{lem:pquot}, $Q_N$ depends only on $\Sigma(N)$. The coordinate automaton has states $(c,t)$ and transitions
\[
 (c,t)\xrightarrow{d}\bigl((cb+d)\bmod m,\ \Phi(\lfloor(cb+d)/m\rfloor)(t)\bigr),
 \qquad 0\le d<b,
\]
with accepting states those with $c=r$ and $t\in\Facc$. It satisfies the transition identity
\[
 \Sigma(Nb+d)=\text{the successor of }\Sigma(N)\text{ under }d
 \tag{*}
\]
for every $N\ge0$ and digit $d$. Indeed, writing $N=mE+c$ with $0\le c<m$ gives $\lfloor(Nb+d)/m\rfloor=Eb+\lfloor(cb+d)/m\rfloor$ with $\lfloor(cb+d)/m\rfloor<b$, and Lemma~\ref{lem:pblock} gives $\Phi(Eb+\lfloor(cb+d)/m\rfloor)=\Phi(\lfloor(cb+d)/m\rfloor)\circ\Phi(E)$; applying this to $c_0$ and reducing the first coordinate modulo $m$ yields $(*)$. Iterating $(*)$ over the digits of a word $v$ of length $\ell$ and value $e$ shows that reading $v$ from $\Sigma(N)$ reaches $\Sigma(Nb^\ell+e)$. In particular the left quotient from a coordinate $(c,t)$ equals $Q_N$ for every $N$ with $\Sigma(N)=(c,t)$. The map $\Sigma$ is onto $[0,m)\times\C$: if $t=\Phi(E)(c_0)$ then $\Sigma(mE+c)=(c,t)$. Hence the distinct left quotients of $T$ are exactly the coordinate quotients $Q(c,t)$, $0\le c<m$, $t\in\C$.

For the separation lemmas we use the suffix criterion in the following form. Let $p_0=(c,t)$ be a coordinate, let $\ell\ge0$ and $0\le e<b^\ell$, and put $D=cb^\ell+e=mq^*+d^*$ with $0\le d^*<m$. Then the word of length $\ell$ and value $e$ (that is, $\rep_b(e)$ padded on the left with zeros to length $\ell$) lies in $Q(p_0)$ if and only if
\[
 d^*=r\quad\text{and}\quad \Phi(q^*)(t)\in\Facc. \tag{**}
\]
This is Lemma~\ref{lem:psplit} applied with prefix $N=mE+c$ satisfying $\Sigma(N)=(c,t)$: the suffix value after $N$ is $Nb^\ell+e=m(Eb^\ell+q^*)+d^*$, and membership in $T$ is tested by \eqref{eq:pmem} and block concatenation. Note that $\Phi$ in $(**)$ is evaluated at the quotient $q^*=\lfloor D/m\rfloor$, not at the suffix value $e$.

\begin{lemma}[Same first coordinate]\label{lem:ppdist}
If $0\le c<m$ and $t\ne t'$ in $\C$, then $Q(c,t)\ne Q(c,t')$.
\end{lemma}
\begin{proof}
Distinct states have distinct behaviour sets, so some word $w$ (possibly empty) takes exactly one of $t,t'$ into $\Facc$. Put $\pi=\Phi(w)$, the product of the permutations $\delta(d)$ over the digits of $w$; deleting the factors $\delta(0)=\mathrm{id}$ shows $\pi$ lies in the group $P$ of Section~\ref{sec:perm}, and $\Phi(\val_b(w))=\pi$ since the two words differ only by leading zeros. Apply Lemma~\ref{lem:psuffix} to this $\pi$, the given $c$, $m$ and $r$: for all sufficiently large $\ell$ there is $0\le e<b^\ell$ with $D=cb^\ell+e\equiv r\pmod m$ and $\Phi(\lfloor D/m\rfloor)=\pi$. For this suffix, $(**)$ gives $d^*=r$ and $q^*=\lfloor D/m\rfloor$, so the suffix is accepted from exactly one of $(c,t)$, $(c,t')$, because $\Phi(q^*)(t)=\Phi(w)(t)$ and $\Phi(q^*)(t')=\Phi(w)(t')$ differ in acceptance. Hence the quotients differ.
\end{proof}

Write each first coordinate uniquely as $c=\alpha k+\beta$ with $0\le\alpha<A$ and $0\le\beta<k$; call $\beta$ its layer. Since $cb=\alpha Qm+\beta b$,
\[
 \left\lfloor\frac{cb+d}{m}\right\rfloor=\alpha Q+g_\beta(d),\qquad
 (cb+d)\bmod m=(\beta b+d)-mg_\beta(d), \tag{\dag}
\]
so the first coordinate of a one-step successor depends only on $(\beta,d)$, and its second coordinate is $\Phi(\alpha Q+g_\beta(d))(t)$.

\begin{lemma}[Different layers]\label{lem:pplayers}
If $\beta\ne\tilde\beta$ then $Q(c,t)\ne Q(\tilde c,\tilde t)$ for every $t,\tilde t$.
\end{lemma}
\begin{proof}
Since $X\ne\varnothing$, $\Facc\ne\varnothing$; pick $f_0\in\Facc$. The group $P$ acts transitively on $\C$ (Section~\ref{sec:perm}), so some $\pi\in P$ sends $t$ to $f_0$. By Lemma~\ref{lem:psuffix} applied to $\pi$ and $c$ there are $\ell\ge1$ and $0\le e<b^\ell$ with $D=cb^\ell+e\equiv r\pmod m$ and $\Phi(\lfloor D/m\rfloor)=\pi$. By $(**)$ the corresponding suffix is accepted from $(c,t)$. If it were also accepted from $(\tilde c,\tilde t)$, then $\tilde D=\tilde cb^\ell+e\equiv r\pmod m$ as well, so $m\mid(\tilde c-c)b^\ell=((\tilde\alpha-\alpha)k+(\tilde\beta-\beta))q^{p\ell}$. Because $p\ell\ge p>s$, the first summand is divisible by $m=kq^s$; cancelling $q^s$ gives $k\mid(\tilde\beta-\beta)q^{p\ell-s}$, and $\gcd(k,q)=1$ gives $k\mid\tilde\beta-\beta$. This contradicts $|\tilde\beta-\beta|<k$ and $\tilde\beta\ne\beta$.
\end{proof}

\begin{lemma}[Same layer]\label{lem:pplabel}
For states $(c,t)$, $(\tilde c,\tilde t)$ in the same layer $\beta$, with $c=\alpha k+\beta$ and $\tilde c=\tilde\alpha k+\beta$,
\[
 Q(c,t)=Q(\tilde c,\tilde t)
 \iff \psi_{\alpha,\beta}(t)=\psi_{\tilde\alpha,\beta}(\tilde t)
 \ \text{and}\ a_{\alpha,\beta}(t)=a_{\tilde\alpha,\beta}(\tilde t).
\]
\end{lemma}
\begin{proof}
($\Rightarrow$) The empty word gives equality of the acceptance bits. For each digit $d$, equality of the quotients implies equality of the quotients after reading $d$. By $(\dag)$ the two successors have the same first coordinate; if their second coordinates differed, Lemma~\ref{lem:ppdist} would distinguish the successors, a contradiction. Hence $\Phi(\alpha Q+g_\beta(d))(t)=\Phi(\tilde\alpha Q+g_\beta(d))(\tilde t)$ for every $d$. As $d$ ranges over $0,\dots,b-1$, $g_\beta(d)$ ranges over all of $I_\beta$, so the window functions agree. ($\Leftarrow$) If the labels agree, then by $(\dag)$ every one-step successor pair has both coordinates equal; induction on word length, using
\[
 Q(p_0)=(\{\varepsilon\}\text{ if }p_0\text{ is accepting})\ \cup\ \bigcup_{d=0}^{b-1}d\,Q(\text{successor of }p_0\text{ under }d),
\]
shows the two quotients agree.
\end{proof}

Lemmas~\ref{lem:pplayers} and~\ref{lem:pplabel} classify the coordinate quotients by the label $(\beta,\psi_{\alpha,\beta}(t),a_{\alpha,\beta}(t))$, with layers $\beta$ disjoint. Summing the labels in layer $\beta$ gives $\sco_b(T)=\sum_{\beta<k}n_\beta$, which proves Theorem~\ref{thm:pwindow}.

\subsection{The aligned degeneration \texorpdfstring{$s=p$}{s=p}}

Formally allow $s=p$. Then $Q=1$, $A=b$, $g_\beta(d)\equiv0$ because $\beta b+d<kb$, and $I_\beta=[0,1)$, so $\psi_{\alpha,\beta}(t)=(\Phi(\alpha)(t))$. The layer-separation computation in Lemma~\ref{lem:pplayers} also separates layers at $s=p$ when $\ell\ge1$: $m=kb$ dividing $(\tilde c-c)b^\ell$ forces $k\mid\tilde\beta-\beta$ by the same cancellation, since $\gcd(k,q)=1$. For fixed $\alpha$ the map $t\mapsto\Phi(\alpha)(t)$ is a bijection, so the window function attains every state. If $\beta\ne\beta_r$ there is no accepting state in the layer, giving $|\C|$ labels. If $\beta=\beta_r$ only $\alpha=\alpha_r$ can give acceptance bit $1$, giving $|\Facc|$ accepting labels in addition to all $|\C|$ nonaccepting labels (these come from any $\alpha\ne\alpha_r$, which exists since $A=b\ge2$). Summing over $\beta$ gives, for $0\le r<kb$,
\[
 \sco_b(kbX+r)=k|\C|+|\Facc|=k\sco_b(X)+\operatorname{acc}(X).
\]

\begin{corollary}[One aligned step from the window formula]\label{cor:ppaligned}
Let $b=q^p$ with $q\ge2$ and $p>0$, let $k\ge1$ with $\gcd(k,q)=1$, and $0\le r<kb$. Let $X$ be recognized by a minimal permutation automaton as in Theorem~\ref{thm:pwindow}, with $X\ne\varnothing$. Then $\sco_b(kbX+r)=k\sco_b(X)+\operatorname{acc}(X)$.
\end{corollary}

This is the case $z=1$ of Theorem~\ref{thm:pA} (note $\gcd(k,b)=1$ follows from $\gcd(k,q)=1$), and it is the statement formalized as \texttt{sc\_LP\_window\_aligned}; the general exponent $z\operatorname{acc}(X)$ comes from iterating Theorem~\ref{thm:pB} as in Corollary~\ref{cor:pC}, not from a single window. For the one-state presenter $\delta(a)=\mathrm{id}$ with $X=\N$, the window at $1\le s<p$ gives $n_\beta=1$ for $\beta\ne\beta_r$ and $n_{\beta_r}=2$, hence $\sco_b(m\N)=k+1$; this is the degenerate case behind the comparison with Alexeev \cite{alexeev} recalled in Section~\ref{sec:perm}.

\subsection{The group-valued specialization}

We keep the notation of Section~\ref{sec:group}: $H=\langle\varphi(1),\dots,\varphi(b-1)\rangle$, $U=S\cap H$, $K=\{h\in H:U+h=U\}$, $\gamma=[H{:}K]$ and $t=|U|/|K|$. Suppose $U\ne\varnothing$ (otherwise $X_S=\varnothing$ and Theorem~\ref{thm:pwindow} gives $1$). The standard presenter has states $H/K$, initial state $0+K$, accepting set $\bar U$ and transitions by translation by the image $\bar\varphi(a)$ of $\varphi(a)$; since $\varphi(0)=0$, the letter $0$ acts trivially. It is minimal: it has $\gamma$ states, all reachable because the $\varphi(a)$ generate $H$, and Theorem~\ref{thm:gA} at $k=1$, $z=0$ gives $\sco_b(X_S)=\gamma$, so no two states can be merged. Write $\bar\Phi(n)$ for the image of $\Phi(n)$ in $H/K$. Then $\psi_{\alpha,\beta}(u)(g)=u+\bar\Phi(\alpha Q+g)$ for $u\in H/K$ and $g\in I_\beta$.

Two window functions at layer $\beta$ are equal if and only if $\bar\Phi(\tilde\alpha Q+g)-\bar\Phi(\alpha Q+g)=u-\tilde u$ is constant on the interval $I_\beta$, equivalently if and only if the adjacent differences agree:
\[
 \bar\Phi(\tilde\alpha Q+g+1)-\bar\Phi(\tilde\alpha Q+g)
 =\bar\Phi(\alpha Q+g+1)-\bar\Phi(\alpha Q+g),
 \qquad L_\beta\le g<U_\beta-1.
\]
Call the resulting function of $\alpha$ the \emph{difference window} $W_\beta(\alpha)$, and let $N_\beta$ be the number of distinct difference windows as $0\le\alpha<A$ varies. If $I_\beta$ is a single point the difference window is empty and all $\alpha$ lie in one class; the value window $I_\beta$ itself is still nonempty.

Fix one difference-window class and $\alpha_0$ in it. For $\alpha$ in the class let $\theta_\alpha\in H/K$ be the constant value of $\bar\Phi(\alpha Q+g)-\bar\Phi(\alpha_0Q+g)$ on $I_\beta$. Then $\psi_{\alpha,\beta}(u)=\psi_{\alpha_0,\beta}(u+\theta_\alpha)$, so the class contributes exactly the $\gamma$ window functions $\psi_{\alpha_0,\beta}(y)$, $y\in H/K$, each with exactly one state above each $\alpha$ in the class. Different classes give disjoint sets of window functions. Hence layer $\beta$ has $\gamma N_\beta$ window functions before the acceptance bit is taken into account. Accepting labels occur only at $\beta=\beta_r$, $\alpha=\alpha_r$ and $u\in\bar U$; there are $t$ such states, in $t$ distinct window-function fibres. Let $\varepsilon'=[\text{some }\alpha\ne\alpha_r\text{ has }W_{\beta_r}(\alpha)=W_{\beta_r}(\alpha_r)]$. If $\varepsilon'=1$, each such fibre also contains a nonaccepting state with $\alpha\ne\alpha_r$, so the acceptance bit splits those $t$ fibres and $n_{\beta_r}=\gamma N_{\beta_r}+t$; if $\varepsilon'=0$ no split occurs. For $\beta\ne\beta_r$, $n_\beta=\gamma N_\beta$. This proves the following count, obtained here on paper from Theorem~\ref{thm:pwindow} applied to the quotient presenter.

\begin{corollary}[Group-valued window count]\label{cor:ppgroup}
With $H$, $U$, $K$, $\gamma$ and $t$ as in Section~\ref{sec:group}, $b=q^p$, $1\le s<p$, $\gcd(k,q)=1$ and $0\le r<kq^s$: if $U=\varnothing$ then $\sco_b(kq^sX_S+r)=1$; if $U\ne\varnothing$ then
\[
 \sco_b(kq^sX_S+r)=\gamma\sum_{\beta=0}^{k-1}N_\beta+t\varepsilon',
\]
with $N_\beta$ and $\varepsilon'$ as above.
\end{corollary}

Two specializations are worth recording. For a single residue target in $G=\Z/M\Z$ with $\varphi(a)=[a=c]$, $1\le c<b$, one has $H=G$, $K=\{0\}$, $\gamma=M$ and $t=1$, so the count is $M\sum_\beta N_\beta+\varepsilon'$; comparison with Theorem~\ref{thm:general} for the same language identifies $\sum_\beta N_\beta=k+|D_Q|$ and $\varepsilon'=\varepsilon$ there, without repeating the evaluation of Sections~\ref{sec:square} and~\ref{sec:general}. For the Thue--Morse presenter in base $2^p$ this is the group case behind Corollary~52 of Charlier, Cisternino and Massuir \cite{ccm} recalled in Section~\ref{sec:perm}; it is a special case, not a new proof of the general window theorem. The further conversion of the window-class count into a closed form, called Theorem~P in the author's subsequent paper work on group-valued perfect powers, is not proved in this paper beyond Corollary~\ref{cor:ppgroup} and is not formalized in Section~\ref{sec:lean}; no claim is made here that it is published elsewhere.

\section{Permutation automata in a general base}\label{sec:permgen}

Section~\ref{sec:permpp} proved the window formula for $b=q^p$ and $m=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$. This section removes the perfect-power assumption on the base. The base $b\ge2$ and the multiplier $m\ge1$ now are arbitrary; we write $m=m_0b^z$ with $z=\max\{j\ge0:b^j\mid m\}$, so $b\nmid m_0$, and put $r_0=\lfloor r/b^z\rfloor<m_0$ for $0\le r<m$. Corollary~\ref{cor:pC} of Section~\ref{sec:perm} reduces $\sco_b(mX+r)$ to $\sco_b(m_0X+r_0)+z\operatorname{acc}(X)$, so the problem is the one-step count at $m_0$. The layers of Section~\ref{sec:permpp} were defined from the factorization $b=AQ$ with $A=q^s$ and $Q=q^{p-s}$; here $A_1=\gcd(m_0,b)$ and $Q_1=b/A_1$ play the same role, and $K_1=m_0/A_1$ plays the role of $k$. The one-step identity $(\dag)$ of Section~\ref{sec:permpp} holds for this factorization with no further hypothesis. What can fail is the separation of different layers, and Theorem~\ref{thm:genA} and Theorem~\ref{thm:gennec} below give the exact arithmetic condition for it. Proposition~\ref{prop:genB} below describes the left quotients when that condition fails; its paper proof is now also formalized in Lean~4 (Section~\ref{sec:lean}). For $b=q^p$ and $m_0=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$ the hypothesis of Theorem~\ref{thm:genA} holds with $K_1=k$ and $Q_1=q^{p-s}$, and the section reduces to Section~\ref{sec:permpp}.

We reuse the notation of Sections~\ref{sec:perm} and~\ref{sec:permpp} and pass to the minimal reachable automaton there: the state set is $\C$, the initial state is $c_0$, the accepting set is $\Facc$, the letter $a$ induces the permutation $\delta(a)$ of $\C$, and $\Phi(n)=\Phi(\rep_b(n))$. In the Lean formalization (Section~\ref{sec:lean}) the presenter is an arbitrary finite $\sigma$ with $\delta:\N\to\mathrm{Equiv.Perm}\,\sigma$, $\delta\,0=1$, and minimality is reachability plus injectivity of the behaviour map $\mathrm{beh}$, as in Section~\ref{sec:permpp}. For $m_0\ge1$ let
\[
 B_b(m_0)=\prod_{p\mid b}p^{v_p(m_0)},\qquad K_0=\frac{m_0}{B_b(m_0)},
\]
where the product runs over the prime divisors $p$ of $b$ and $v_p(n)$ is the exponent of $p$ in $n$. Then $m_0=K_0B_b(m_0)$ and $\gcd(K_0,b)=1$. Put
\[
 A_1=\gcd(m_0,b),\qquad K_1=\frac{m_0}{A_1},\qquad Q_1=\frac{b}{A_1},
\]
so $m_0=K_1A_1$ and $b=A_1Q_1$. The Lean hypothesis \texttt{GenHyp m0 b} is $\mathrm{Nat.Coprime}\,(m_0/\gcd(m_0,b))\,b$, that is, $\gcd(K_1,b)=1$; for $b\ge2$ and $m_0\ge1$ it is equivalent to $B_b(m_0)\mid b$, equivalently $v_p(m_0)\le v_p(b)$ for every prime $p\mid b$. This equivalence is formalized in Lean~4 as \path{genHyp_iff_genB_dvd} in \path{PPGenStar_Basic.lean}, for $b\ge2$ and $m_0\ge1$. If $B_b(m_0)\mid b$ then $A_1=B_b(m_0)$, $K_1=K_0$ and $\gcd(K_1,b)=1$; since $b\nmid m_0$ one also has $A_1<b$ and $Q_1\ge2$.

For $0\le\beta<K_1$ and $0\le d<b$ put, as in Section~\ref{sec:permpp},
\[
 g_\beta(d)=\left\lfloor\frac{\beta b+d}{m_0}\right\rfloor,\qquad
 I_\beta=\{g_\beta(d):0\le d<b\}=[L_\beta,U_\beta)\cap\Z,
\]
with $L_\beta=\min_{0\le d<b}g_\beta(d)$ and $U_\beta=1+\max_{0\le d<b}g_\beta(d)$; the interval has no gaps because $g_\beta$ is nondecreasing with successive difference $0$ or $1$, and $0\le g_\beta(d)\le Q_1-1$. Every $c\in[0,m_0)$ is written uniquely as $c=\alpha K_1+\beta$ with $0\le\alpha<A_1$ and $0\le\beta<K_1$; $\beta$ is its layer index. For $0\le\alpha<A_1$ and $t\in\C$ define
\[
 \psi_{\alpha,\beta}(t)
 =\bigl(\Phi(\alpha Q_1+g)(t)\bigr)_{g=L_\beta}^{U_\beta-1}
 \in\C^{I_\beta},\qquad
 a_{\alpha,\beta}(t)
 =[\alpha K_1+\beta=r_0\ \text{and}\ t\in\Facc]\in\{0,1\},
\]
and let $n_\beta$ be the number of distinct labels $(\psi_{\alpha,\beta}(t),a_{\alpha,\beta}(t))$ as $0\le\alpha<A_1$ and $t\in\C$ vary. The one-step window count is
\[
 \mathrm{GW}(b,m_0,r_0)=\sum_{\beta=0}^{K_1-1}n_\beta.
\]
This is the quantity denoted $\mathrm{GW}$ in the rest of the section. The window is the full value range $I_\beta$; no coordinate is deleted. The identity of Section~\ref{sec:permpp},
\[
 \left\lfloor\frac{cb+d}{m_0}\right\rfloor=\alpha Q_1+g_\beta(d),\qquad
 (cb+d)\bmod m_0=(\beta b+d)-m_0g_\beta(d), \tag{$\dag_1$}
\]
holds for every $c=\alpha K_1+\beta$ and every digit $d$, with no hypothesis on $b$ or $m_0$.

\begin{theorem}[One-step window formula in a general base: sufficiency]\label{thm:genA}
Let $b\ge2$, let $X\subseteq\N$ be recognized by a permutation automaton as in Section~\ref{sec:perm} (each $\delta(a)$ bijective and $\delta(0)=\mathrm{id}$), and assume the presenter is minimal in the sense of Section~\ref{sec:permpp}: every state is reachable from $c_0$ and distinct states have distinct behaviour sets. Let $m\ge1$ and $0\le r<m$, write $m=m_0b^z$ with $b\nmid m_0$, and put $r_0=\lfloor r/b^z\rfloor$. Assume $B_b(m_0)\mid b$. If $X=\varnothing$ then $\sco_b(mX+r)=1$. If $X\ne\varnothing$ then
\[
 \boxed{\;\sco_b(mX+r)=\mathrm{GW}(b,m_0,r_0)+z\operatorname{acc}(X)
 =\sum_{\beta=0}^{K_1-1}n_\beta+z\operatorname{acc}(X).\;}
\]
\end{theorem}

\begin{corollary}[The one-step count at $m_0$]\label{cor:genA}
Under the hypotheses of Theorem~\ref{thm:genA} with $z=0$, if $X=\varnothing$ then $\sco_b(m_0X+r_0)=1$; if $X\ne\varnothing$ then
\[
 \sco_b(m_0X+r_0)=\sum_{\beta=0}^{K_1-1}
 \#\{(\psi_{\alpha,\beta}(t),a_{\alpha,\beta}(t)):
 0\le\alpha<A_1,\ t\in\C\}.
\]
\end{corollary}

Theorem~\ref{thm:genA} is proved on paper below; in Lean 4 it is \texttt{sc\_gen\_\allowbreak window\_\allowbreak mul}, Corollary~\ref{cor:genA} is \texttt{sc\_gen\_\allowbreak window}, and the empty case is \texttt{sc\_gen\_empty} (Section~\ref{sec:lean}). The Lean statement of the multiplier form takes a parameter \texttt{t} with $m=(m/b^{\texttt{t}})b^{\texttt{t}}$, $b\nmid m/b^{\texttt{t}}$ and $\mathrm{GenHyp}\,(m/b^{\texttt{t}})\,b$, and gives $\sco_b(mX+r)=\mathrm{GW}(b,m/b^{\texttt{t}},\lfloor r/b^{\texttt{t}}\rfloor)+\texttt{t}\operatorname{acc}(X)$; setting $\texttt{t}=z$ recovers the display above.

We now fix $T_0=m_0X+r_0$ and use the coordinate automaton of Section~\ref{sec:permpp} at $m_0$ in place of $m$: states $(c,t)\in[0,m_0)\times\C$, transition $(c,t)\xrightarrow{d}\bigl((cb+d)\bmod m_0,\Phi(\lfloor(cb+d)/m_0\rfloor)(t)\bigr)$, accepting states those with $c=r_0$ and $t\in\Facc$, and coordinate quotients $Q(c,t)$. The transition identity $(*)$, the suffix criterion $(**)$, and Lemma~\ref{lem:pquot} carry over verbatim with $m_0$ and $r_0$ in place of $m$ and $r$. In particular $\Sigma(N)=(N\bmod m_0,\Phi(\lfloor N/m_0\rfloor)(c_0))$ is onto, and the distinct left quotients of $T_0$ are the quotients $Q(c,t)$. An empty language is handled separately throughout, so assume $X\ne\varnothing$ until the end of the proof; then $\Facc\ne\varnothing$ and $\operatorname{acc}(X)\ge1$.

The proof of Theorem~\ref{thm:genA} repeats the three separation steps of Section~\ref{sec:permpp} with $K_1,A_1,Q_1$ in place of $k,A,Q$. Lemma~\ref{lem:ppdist} is unchanged: for $t\ne\tilde t$ in $\C$ one has $Q(c,t)\ne Q(c,\tilde t)$, by the same prescribed-suffix argument with Lemma~\ref{lem:psuffix} at $m_0$. The same-layer step is also unchanged: for $c=\alpha K_1+\beta$ and $\tilde c=\tilde\alpha K_1+\beta$,
\[
 Q(c,t)=Q(\tilde c,\tilde t)
 \iff \psi_{\alpha,\beta}(t)=\psi_{\tilde\alpha,\beta}(\tilde t)
 \ \text{and}\ a_{\alpha,\beta}(t)=a_{\tilde\alpha,\beta}(\tilde t),
\]
by $(\dag_1)$, Lemma~\ref{lem:ppdist} applied after each digit, and induction on word length. Only the different-layer step uses the new hypothesis.

\begin{lemma}[Different layers in a general base]\label{lem:genlayers}
Assume $X\ne\varnothing$ and $B_b(m_0)\mid b$, so $A_1=B_b(m_0)$, $K_1=K_0$ and $\gcd(K_1,b)=1$. Let $c=\alpha K_1+\beta$ and $\tilde c=\tilde\alpha K_1+\tilde\beta$ with $0\le\alpha,\tilde\alpha<A_1$ and $0\le\beta,\tilde\beta<K_1$. If $\beta\ne\tilde\beta$ then $Q(c,t)\ne Q(\tilde c,\tilde t)$ for every $t,\tilde t\in\C$.
\end{lemma}
\begin{proof}
Since $X\ne\varnothing$, $\Facc\ne\varnothing$; pick $f_0\in\Facc$. The group $P$ of Section~\ref{sec:perm} acts transitively on $\C$, so some $\pi\in P$ sends $t$ to $f_0$. By Lemma~\ref{lem:psuffix} applied to $\pi$, $c$, $m_0$ and $r_0$ there are $\ell\ge1$ and $0\le e<b^\ell$ with $D=cb^\ell+e\equiv r_0\pmod{m_0}$ and $\Phi(\lfloor D/m_0\rfloor)=\pi$. By $(**)$ the corresponding suffix is accepted from $(c,t)$. If it were also accepted from $(\tilde c,\tilde t)$, then $\tilde D=\tilde cb^\ell+e\equiv r_0\pmod{m_0}$ as well, so
\[
 m_0=K_1A_1\mid(\tilde c-c)b^\ell
 =\bigl((\tilde\alpha-\alpha)K_1+(\tilde\beta-\beta)\bigr)b^\ell.
\]
Because $\ell\ge1$ and $A_1\mid b$, one has $A_1\mid b^\ell$, hence $m_0\mid(\tilde\alpha-\alpha)K_1b^\ell$; subtracting gives $K_1A_1\mid(\tilde\beta-\beta)b^\ell$. Cancelling the positive integer $A_1$ in $\Z$ gives $K_1\mid(\tilde\beta-\beta)(b^\ell/A_1)$. Since $b^\ell/A_1\mid b^\ell$ and $\gcd(K_1,b)=1$, also $\gcd(K_1,b^\ell/A_1)=1$, so $K_1\mid\tilde\beta-\beta$ by the Euclidean lemma. This contradicts $|\tilde\beta-\beta|<K_1$.
\end{proof}

Lemma~\ref{lem:genlayers} and the same-layer criterion classify the coordinate quotients of $T_0$ by the label $(\beta,\allowbreak\psi_{\alpha,\beta}(t),\allowbreak a_{\alpha,\beta}(t))$, with layers disjoint. Summing the labels in layer $\beta$ gives $\sco_b(T_0)=\sum_{\beta<K_1}n_\beta=\mathrm{GW}(b,m_0,r_0)$, and Corollary~\ref{cor:pC} adds $z\operatorname{acc}(X)$. This proves Theorem~\ref{thm:genA} and Corollary~\ref{cor:genA}. The degenerate case $m_0=1$ gives $A_1=K_1=1$, $Q_1=b$, $I_0=[0,b)$, and $\psi_{0,0}$ is injective because its $0$ coordinate is $\Phi(0)(t)=t$; the count is $\sco_b(X)$, as Corollary~\ref{cor:pC} also gives. Dropping the normalization $b\nmid m_0$ while keeping $B_b(m_0)\mid b$ only allows $B_b(m_0)=b$, that is, $A_1=b$, $K_1=K_0$, $Q_1=1$ and $I_\beta=\{0\}$, the aligned one-step case; the normalization makes the decomposition $m=m_0b^z$ unique and gives $Q_1\ge2$.

The next statement is the exact range of the one-step count. It is an existential statement: it does not say that the count fails for every presenter or every residue when $B_b(m_0)\nmid b$.

\begin{theorem}[Exact range of the one-step window count]\label{thm:gennec}
Fix $b\ge2$ and $m_0\ge1$ with $b\nmid m_0$. The following are equivalent.
\begin{enumerate}
\item[(i)] $B_b(m_0)\mid b$.
\item[(ii)] For every minimal permutation presenter with $\delta(0)=\mathrm{id}$ and every $0\le r_0<m_0$, the one-step window count is correct: $\sco_b(m_0X+r_0)=\mathrm{GW}(b,m_0,r_0)$ when $X\ne\varnothing$, and $\sco_b(m_0X+r_0)=1$ when $X=\varnothing$.
\end{enumerate}
Moreover, if $B_b(m_0)\nmid b$ then the digit-sum presenter below and the residue $r_0=0$ already violate (ii): for that presenter $\sco_b(m_0X)<\mathrm{GW}(b,m_0,0)$.
\end{theorem}

The implication (i)$\Rightarrow$(ii) is Theorem~\ref{thm:genA} at $z=0$. For the converse, proved here on paper, assume $B_b(m_0)\nmid b$. Then $b$ is not a prime power: if $b=p^k$ then $B_b(m_0)=p^{v_p(m_0)}\nmid p^k$ would give $b\mid m_0$, contrary to the normalization. In particular $b\ge6$, since $b\nmid m_0$ and $B_b(m_0)\nmid b$ force some prime $p\mid b$ with $v_p(m_0)>v_p(b)\ge1$, hence $v_p(m_0)\ge2$ and $m_0\ge4$. Take the digit-sum presenter with state set $\C=\Z/(b-1)\Z$, initial state $0$, accepting set $\Facc=\{0\}$, and $\delta(d)(t)=t+d$ in $\Z/(b-1)\Z$ for a digit $d$; then $\delta(0)=\mathrm{id}$, $\delta(1)$ is a full cycle (so every state is reachable), distinct states $t\ne t'$ are separated by the one-digit word $(-t)\bmod(b-1)$ (so the presenter is minimal), and
\[
 \Phi(q)(t)=t+q\pmod{b-1}\qquad(q\ge0),
\]
because $b\equiv1\pmod{b-1}$. Write $B=B_b(m_0)$, $A_1=\gcd(m_0,b)=\gcd(B,b)$ (since $\gcd(K_0,b)=1$), so $A_1\mid B$, and $K_1=m_0/A_1=K_0h$ with $h=B/A_1\ge2$ (as $A_1\mid b$ but $B\nmid b$), and $\ell^*=\min\{\ell\ge0:B\mid b^\ell\}\ge2$. Put $u=B/\gcd(B,b^2)$; then $B\mid ub^\ell$ for every $\ell\ge2$, and $1\le u<h$, since for a prime $p\mid b$ with $v_p(B)>v_p(b)$ one has $v_p(u)=\max\{0,v_p(B)-2v_p(b)\}<\max\{0,v_p(B)-v_p(b)\}=v_p(h)$. Also $\gcd(B,b-1)=1$, and $w_\ell=ub^\ell/B$ satisfies $Bw_\ell\equiv u\pmod{b-1}$ for $\ell\ge2$, so $w_\ell\bmod(b-1)$ is independent of $\ell$; call the common value $w$.

Take $c_1=0$, $c_2=uK_0$ and $r_0=0$. The two coordinates lie in the same class modulo $K_0$, namely $\beta^*=0$ in the notation of Proposition~\ref{prop:genB} below, but in different one-step layers: $c_1\bmod K_1=0$ while $c_2\bmod K_1=uK_0\ne0$, since $0<u<h$. Choose $t_1$ and put $t_2=t_1-w$ in $\Z/(b-1)\Z$. For a suffix of length $\ell\ge2$ and value $e$, write $D_j=c_jb^\ell+e=m_0q_j+d_j$ with $0\le d_j<m_0$. Since $m_0\mid c_2b^\ell-c_1b^\ell=uK_0b^\ell$, the residues agree, $d_1=d_2$, and $q_2-q_1=ub^\ell/B=w_\ell\equiv w$; hence $t_2+q_2\equiv t_1+q_1\pmod{b-1}$, and by $(**)$ the suffix is accepted from $(c_1,t_1)$ if and only if it is accepted from $(c_2,t_2)$. For $\ell=0$ the empty word is accepted from $(0,t_1)$ only if $t_1=0$, and from $(c_2,t_2)$ never, since $0<c_2=uK_0<hK_0\le BK_0=m_0$ whereas $r_0=0$; so no condition on $t_2$ is needed. For $\ell=1$ acceptance from either coordinate imposes one congruence condition on $a=-t_1$ in $\Z/(b-1)\Z$ for each digit $e<b$; the two forbidden sets have at most $\lfloor(b-1)/m_0\rfloor+1$ elements each. Since $m_0\ge4$, their union together with $0$ has fewer than $b-1$ elements when $b\ge7$, and for $b=6$ one has $m_0=4$ or $m_0\ge8$: for $m_0=4$ the two forbidden sets are $\{0,1\}$ and $\{3\}$, and for $m_0\ge8$ each has at most one element; hence some $a\ne0$ avoids both sets, that is, some $t_1\ne0$ makes every suffix of length at most $1$ rejected from both coordinates. With this choice $Q(c_1,t_1)=Q(c_2,t_2)$. Equal one-step labels always imply equal quotients, by $(\dag_1)$ and induction on word length, with no hypothesis; the two coordinates above have different one-step labels because their layers differ. Therefore the number of distinct one-step labels is strictly larger than the number of distinct quotients, $\mathrm{GW}(b,m_0,0)>\sco_b(m_0X)$. This proves the converse and the final assertion of Theorem~\ref{thm:gennec}.

In Lean 4, Theorem~\ref{thm:gennec} is formalized in the existential form \texttt{sc\_gen\_necessity} (Section~\ref{sec:lean}): for $2\le b$, $0<m_0$, $b\nmid m_0$ and $\neg\mathrm{Nat.Coprime}\,(m_0/\gcd(m_0,b))\,b$, the digit-sum presenter \texttt{digitSumDelta b} on $\mathrm{Fin}\,(b-1)$ with initial state $0$ and accepting set $\{0\}$ satisfies $\sco_b(m_0X)<\mathrm{GW}(b,m_0,0)$. Version~9 adds the general form: for $2\le b$, $0<m$, any $t\ge0$ with $m=(m/b^t)b^t$, $b\nmid m/b^t$ and $\neg\mathrm{GenHyp}\,(m/b^t)\,b$, the same presenter at residue $0$ satisfies $\sco_b(mX)<\mathrm{GW}(b,m/b^t,0)+t\operatorname{acc}(X)$, and the equivalence (i)$\iff$(ii) above is a single Lean theorem (Section~\ref{sec:lean}). For $b=2$ the hypotheses cannot hold together, since $b\nmid m_0$ forces $m_0$ odd and then $B_2(m_0)=1$; the Lean proof disposes of that case by contradiction. The equivalence between $\mathrm{GenHyp}\,m_0\,b$ and $B_b(m_0)\mid b$ used to read the Lean hypothesis arithmetically is \path{genHyp_iff_genB_dvd}, as noted above.

It remains to describe the left quotients when $B_b(m_0)\nmid b$. The one-step count $\mathrm{GW}$ uses $A_1=\gcd(m_0,b)$ and therefore more layers than necessary: when $B_b(m_0)\nmid b$ one has $A_1<B$ and $K_1=K_0(B/A_1)$ with $B/A_1\ge2$, so each true layer modulo $K_0$ is split into $B/A_1$ one-step sublayers, and coordinates in different sublayers of the same true layer can merge at depth less than $\ell^*$.

\begin{proposition}[Bounded-depth description for all parameters]\label{prop:genlayers}
Let $b\ge2$ and $m_0\ge1$ be arbitrary, put $B=B_b(m_0)$ and $K_0=m_0/B$, and let $X\ne\varnothing$. For coordinates $(c,t),(\tilde c,\tilde t)\in[0,m_0)\times\C$, if $c\not\equiv\tilde c\pmod{K_0}$ then $Q(c,t)\ne Q(\tilde c,\tilde t)$.
\end{proposition}
\begin{proof}
Pick $f_0\in\Facc$ and $\pi\in P$ with $\pi(t)=f_0$, possible since $X\ne\varnothing$ and $P$ acts transitively. By Lemma~\ref{lem:psuffix} at $m_0$ choose $\ell\ge\max\{\ell^*,1\}$ and $0\le e<b^\ell$ with $cb^\ell+e\equiv r_0\pmod{m_0}$ and $\Phi(\lfloor(cb^\ell+e)/m_0\rfloor)=\pi$, where $\ell^*=\min\{\ell\ge0:B\mid b^\ell\}$. The suffix is accepted from $(c,t)$ by $(**)$. If the quotients were equal, then also $\tilde cb^\ell+e\equiv r_0\pmod{m_0}$, so $K_0B=m_0\mid(\tilde c-c)b^\ell$. Since $\ell\ge\ell^*$ one has $B\mid b^\ell$; cancelling $B$ gives $K_0\mid(\tilde c-c)(b^\ell/B)$, and $\gcd(K_0,b)=1$ gives $K_0\mid\tilde c-c$, contrary to the hypothesis.
\end{proof}

The hypothesis $X\ne\varnothing$ is necessary: if $X=\varnothing$ every coordinate quotient is empty. The empty case is counted separately in Proposition~\ref{prop:genB}.

\begin{proposition}[Exact left-quotient description for all parameters]\label{prop:genB}
Keep the notation of Theorem~\ref{thm:genA}, without the assumption $B_b(m_0)\mid b$. Write $B=B_b(m_0)$, $K_0=m_0/B$,
\[
 \ell^*=\min\{\ell\ge0:B\mid b^\ell\}
 =\max_{p\mid b}\left\lceil\frac{v_p(m_0)}{v_p(b)}\right\rceil,\qquad
 \Delta^*=\frac{b^{\ell^*}}{B}.
\]
Thus $\ell^*=0$ if and only if $B=1$, $\ell^*=1$ if and only if $B>1$ and $B\mid b$, and $\ell^*\ge2$ if and only if $B\nmid b$. Write each $c\in[0,m_0)$ uniquely as $c=\alpha^*K_0+\beta^*$ with $0\le\alpha^*<B$ and $0\le\beta^*<K_0$. For $0\le\beta^*<K_0$ and $0\le E<b^{\ell^*}$ put
\[
 g^*_{\beta^*}(E)=\left\lfloor\frac{\beta^*b^{\ell^*}+E}{m_0}\right\rfloor,\qquad
 I^*_{\beta^*}=\{g^*_{\beta^*}(E):0\le E<b^{\ell^*}\}=[L^*_{\beta^*},U^*_{\beta^*})\cap\Z,
\]
an interval because $g^*_{\beta^*}$ is nondecreasing with successive values differing by $0$ or $1$, and $0\le g^*_{\beta^*}(E)\le\Delta^*-1$. For $t'\in\C$ define the $\ell^*$ step window function
\[
 \Psi^*_{\alpha^*,\beta^*}(t')
 =\bigl(\Phi(\alpha^*\Delta^*+g)(t')\bigr)_{g=L^*_{\beta^*}}^{U^*_{\beta^*}-1}
 \in\C^{I^*_{\beta^*}},
\]
the acceptance bit $a_0(c,t')=[c=r_0\ \text{and}\ t'\in\Facc]$, and, for $1\le\ell<\ell^*$, the short-suffix signature
\[
 S_\ell(c,t')=\{0\le e<b^\ell:(cb^\ell+e)\bmod m_0=r_0\ \text{and}\
 \Phi(\lfloor(cb^\ell+e)/m_0\rfloor)(t')\in\Facc\}\subseteq[0,b^\ell).
\]
Let $\mathcal K(c,t')=(\beta^*,\Psi^*_{\alpha^*,\beta^*}(t'),a_0(c,t'),(S_\ell(c,t'))_{1\le\ell<\ell^*})$ be the full label key.
\begin{enumerate}
\item[(i)] If $X\ne\varnothing$, then for all coordinates $(c,t'),(\tilde c,\tilde t')$,
$Q(c,t')=Q(\tilde c,\tilde t')$ if and only if $\mathcal K(c,t')=\mathcal K(\tilde c,\tilde t')$.
\item[(ii)] If $X=\varnothing$ then $\sco_b(mX+r)=1$. If $X\ne\varnothing$ then for every $b\ge2$, $m\ge1$ and $0\le r<m$,
\[
\begin{aligned}
\sco_b(mX+r)=\sum_{\beta^*=0}^{K_0-1}
\#\Bigl\{&\Bigl(\Psi^*_{\alpha^*,\beta^*}(t'),
a_0(\alpha^*K_0+\beta^*,t'),
\bigl(S_\ell(\alpha^*K_0+\beta^*,t')\bigr)_{1\le\ell<\ell^*}\Bigr):\\
&0\le\alpha^*<B_b(m_0),\ t'\in\C\Bigr\}
+z\operatorname{acc}(X).
\end{aligned}
\]
\end{enumerate}
\end{proposition}
\begin{proof}
The case $X=\varnothing$ is as in Theorem~\ref{thm:genA}; assume $X\ne\varnothing$ and put $T_0=m_0X+r_0$. Since $\Sigma$ is onto and classes with different $\beta^*$ are disjoint by Proposition~\ref{prop:genlayers}, part (ii) follows from part (i), together with Corollary~\ref{cor:pC}. For the $\ell^*$ step identity, $cb^{\ell^*}=(\alpha^*K_0+\beta^*)B\Delta^*=\alpha^*m_0\Delta^*+\beta^*b^{\ell^*}$, so for $0\le E<b^{\ell^*}$,
\[
 \left\lfloor\frac{cb^{\ell^*}+E}{m_0}\right\rfloor
 =\alpha^*\Delta^*+g^*_{\beta^*}(E),\qquad
 \rho_{\beta^*}(E):=(cb^{\ell^*}+E)\bmod m_0
 =(\beta^*b^{\ell^*}+E)-m_0g^*_{\beta^*}(E), \tag{$\dag^*$}
\]
with $\rho_{\beta^*}(E)$ depending only on $(\beta^*,E)$.

If $\mathcal K(c,t')=\mathcal K(\tilde c,\tilde t')$, let $v$ be a word of length $\ell$ and value $e$. For $\ell=0$ acceptance is decided by $a_0$; for $1\le\ell<\ell^*$ by $(**)$ and the equality $S_\ell(c,t')=S_\ell(\tilde c,\tilde t')$; for $\ell\ge\ell^*$ write $e=Eb^{\ell-\ell^*}+u$ with $0\le E<b^{\ell^*}$ and $0\le u<b^{\ell-\ell^*}$. Factor the word as the length-$\ell^*$ prefix of value $E$ followed by the length-$(\ell-\ell^*)$ suffix of value $u$. Iterating $(*)$ with $(\dag^*)$ sends $(c,t')$ to $\bigl(\rho_{\beta^*}(E),\Phi(\alpha^*\Delta^*+g^*_{\beta^*}(E))(t')\bigr)$, and then, by $(**)$ (Lemma~\ref{lem:psplit} at $s=\ell-\ell^*$), acceptance from $(c,t')$ is decided by the residue $D_1\bmod m_0$, where $D_1=\rho_{\beta^*}(E)b^{\ell-\ell^*}+u$ depends only on $(\beta^*,E,u)$, together with whether $\Phi(\lfloor D_1/m_0\rfloor)$ sends the state $\Phi(\alpha^*\Delta^*+g^*_{\beta^*}(E))(t')$ into $\Facc$. The analogous statement holds at $(\tilde c,\tilde t')$, and the two agree because $\beta^*=\tilde\beta^*$ and $\Psi^*_{\alpha^*,\beta^*}(t')=\Psi^*_{\tilde\alpha^*,\beta^*}(\tilde t')$. Hence the quotients agree.

Conversely, if $Q(c,t')=Q(\tilde c,\tilde t')$, then $\beta^*=\tilde\beta^*$ by Proposition~\ref{prop:genlayers}; $a_0$ and the $S_\ell$ for $1\le\ell<\ell^*$ are read off from words of length less than $\ell^*$, so they agree. For the window, let $g\in I^*_{\beta^*}$ and choose $E<b^{\ell^*}$ with $g^*_{\beta^*}(E)=g$. Reading the length $\ell^*$ word of value $E$ sends $(c,t')$ to $(\rho_{\beta^*}(E),\Phi(\alpha^*\Delta^*+g)(t'))$ and $(\tilde c,\tilde t')$ to $(\rho_{\beta^*}(E),\Phi(\tilde\alpha^*\Delta^*+g)(\tilde t'))$ by $(*)$ iterated and $(\dag^*)$. The two successors have the same first coordinate and the same quotient, so Lemma~\ref{lem:ppdist} gives $\Phi(\alpha^*\Delta^*+g)(t')=\Phi(\tilde\alpha^*\Delta^*+g)(\tilde t')$. As $g$ ranges over $I^*_{\beta^*}$ this gives $\Psi^*_{\alpha^*,\beta^*}(t')=\Psi^*_{\tilde\alpha^*,\beta^*}(\tilde t')$, hence $\mathcal K(c,t')=\mathcal K(\tilde c,\tilde t')$.
\end{proof}

Proposition~\ref{prop:genB} is formalized in Lean~4 (Section~\ref{sec:lean}): part~(i) is \path{genstar_coordLang_eq_iff_key}, part~(ii) at $m_0$ is \path{sc_genstar_window} and at a general multiplier is \path{sc_genstar_window_mul}, with the empty case \path{sc_genstar_empty}. For part~(ii) at a general $m$ the Lean form \path{sc_genstar_window_mul} requires only $m=(m/b^t)b^t$ for the given $t$; it does not require $b\nmid m/b^t$, nor $B_b(m_0)\mid b$, so with $t=z$ and $m_0=m/b^z$ it gives the display in (ii) in the stated generality. Its statement must still be read with care. When $\ell^*\le1$ the family $(S_\ell)_{1\le\ell<\ell^*}$ is empty and the proposition is the closed one-step formula of Theorem~\ref{thm:genA} (for $\ell^*=1$) or the aligned count $m_0\sco_b(X)$ (for $\ell^*=0$, where $B=1$, $K_0=m_0$, $\Delta^*=1$ and $I^*_{\beta^*}=\{0\}$). When $\ell^*\ge2$,
\[
 S_\ell(c,t')=\{0\le e<b^\ell:\rep_{b,\ell}(e)\in Q(c,t')\},
\]
so $(a_0(c,t'),(S_\ell(c,t'))_{1\le\ell<\ell^*})$ is exactly the truncation of the left quotient $Q(c,t')$ at word length less than $\ell^*$. It is not a closed arithmetic invariant like $\Psi^*$: it gives no closed formula for the number of short signatures, and both $b^{\ell^*-1}$ and the window width $\Delta^*$ grow exponentially in $\ell^*$. The nontrivial content of Proposition~\ref{prop:genB} is therefore twofold: every suffix of length at least $\ell^*$ is compressed into the finite window $\Psi^*$, of width at most $\Delta^*$, and different classes modulo $K_0$ never merge, by Proposition~\ref{prop:genlayers}. Theorem~\ref{thm:genA} is the closed one-step formula under $B_b(m_0)\mid b$; Proposition~\ref{prop:genB} is the bounded-depth truncation description for general parameters, and the two should not be quoted at the same strength.

A small numerical illustration, computed by coordinate-automaton minimization and reported here only as a check, is $b=36$, $m_0=32$, $r_0=0$ with the two-state presenter on $\{0,1\}$ with initial and unique accepting state $0$, $\delta(d)=(0\;1)$ if $d\equiv1\pmod6$ and $\delta(d)=\mathrm{id}$ otherwise. Here $B_{36}(32)=32\nmid36$ and $\ell^*=3$; the true value is $\sco_{36}(32X)=25$, the one-step count is $\mathrm{GW}=29$, and the count of Proposition~\ref{prop:genB} is $25$. At $b=36$ and $m=64$ the splitting of the layers of Section~\ref{sec:permpp} is visible directly: $m_0=64$ gives $B_{36}(64)=64$, $K_0=1$, $A_1=4$ and $K_1=16$, so all sixteen one-step layers lie in the single true layer modulo $K_0=1$.

Finally, for $b=q^p$ and $m_0=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$, one has $B_b(m_0)=q^s$, $A_1=q^s$, hence $K_1=k$ and $Q_1=q^{p-s}$, and Theorem~\ref{thm:genA} is Theorem~\ref{thm:pwindow} after Corollary~\ref{cor:pC}. Proposition~\ref{prop:genB} at $\ell^*=1$ is the same formula read in the $K_0$ layers.

\section{The zero-digit criterion}\label{sec:zero}

The case $c=0$ differs from the preceding sections for a single structural reason: padding zeros count, so inserting zeros into the low block of a nonzero base expansion can change the digit count. Rather than forcing the multiplier law, we retain the exact quotient identity and count the classes that it splits. This gives a complete answer to the effect of the multiplier step, even though for general $m$ it does not give a closed formula for the original language; on the power family $m=b^j$ it does (Theorem~\ref{thm:powclosed}).

We now let $c=0$, and throughout the present section fix $b\ge2$, $M\ge2$, $0\le R<M$, $m\ge1$, $0\le r<m$, and $0\le d_0<b$; put $r'=br+d_0$. Write
\[
 \chi(n)=|\rep_b(n)|_0\bmod M,
\]
so that the zeros inserted into the low block of a nonzero expansion do count. Let
\[
 T=mX_{b,0,M,R}+r,\qquad T'=mbX_{b,0,M,R}+r',
 \qquad r'=br+d_0,
\]
and define
\[
 \delta=\sco_b(T')-\sco_b(T).
\]
The quotient identity \eqref{eq:shift} and the pair encoding \eqref{eq:pairs} remain valid. Therefore $\delta$ is exactly the number of minimal classes of $T$ on which $t(N)=[N\in T']$ is nonconstant.

\subsection{Prefix values and member classes}

For $k\ge1$ and $0\le r_0<k$, the relevant prefix coordinates for $c=0$ are
\[
 \pi_k(N)=\bigl(N\bmod k,\ [N<k],\ \chi(\lfloor N/k\rfloor)\bigr).
\]
If two prefix values have the same $\pi_k$, their quotients for $kX_{b,0,M,R}+r_0$ coincide. To see this, let $N=kP+a$ and let $v$ be a suffix of length $\ell$ and value $e$. Then
\[
 \left\lfloor\frac{Nb^\ell+e}{k}\right\rfloor
 =Pb^\ell+\left\lfloor\frac{ab^\ell+e}{k}\right\rfloor .
\]
When $P\ge1$, the base-$b$ expansion of the right-hand side consists of $\rep_b(P)$, a block of inserted zeros, and the final block $\rep_b(\lfloor(ab^\ell+e)/k\rfloor)$; both kinds of zeros contribute to $\chi$. When $P=0$, the inserted block is absent. Thus the equality of the three coordinates in $\pi_k$ gives the same membership test for every suffix. This also proves the prefix-value criterion of Section~\ref{sec:prefix} when $c\ne0$, by ignoring the inserted zeros.

Let
\[
 q_0=\lfloor r'/m\rfloor,\qquad s_0=r'\bmod m,\qquad
 x_B=(R+[q_0=0])\bmod M .
\]
The following two facts describe all members of $T'$.

\begin{lemma}[Member coordinates]\label{lem:member}
\begin{enumerate}
\item The number $r'$ belongs to $T'$ if and only if $R=0$. If it does, its coordinates are $(r',1,0)$ when $r'<m$, and $(s_0,0,[q_0=0])$ when $r'\ge m$.
\item If $y\ge1$ and $\chi(y)=R$, then $N=r'+mby$ belongs to $T'$ and has coordinates
\[
 (s_0,0,(R+[q_0=0])\bmod M)=(s_0,0,x_B).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The first assertion follows from \eqref{eq:memT}, since $\lfloor r'/(mb)\rfloor=0$ and $\chi(0)=0$. When $r'\ge m$, we have $1\le q_0<b$ because $r'<mb$; thus $\rep_b(q_0)$ is a single nonzero digit and $\chi(q_0)=0=[q_0=0]$, which gives the stated coordinates. For the second, write
\[
 N=m(q_0+by)+s_0 .
\]
The base-$b$ expansion of $q_0+by$ is $\rep_b(y)$ followed by the single digit $q_0$, so
\[
 \chi(q_0+by)=\chi(y)+[q_0=0]=R+[q_0=0]\pmod M .
\]
Also $N\ge mb>m$, so the middle coordinate is zero.
\end{proof}

For a prefix value $N$, let $\C_T(N)$ denote its class in the minimal automaton of $T$; we identify a class with the set of reachable prefix triples $\pi_m(N')$ of the prefix values $N'$ in it. Consequently, if $R\ne0$, all members of $T'$ lie in the single class
$\C_T(r'+mby_1)$, where $y_1\ge1$ satisfies $\chi(y_1)=R$. If $R=0$ and $r'\ge m$, the same is true. If $R=0$ and $r'<m$, the only possible member classes are
\[
 \C_A=\C_T(r'),\qquad \C_B=\C_T(r'+mby_1),
\]
with $y_1=1$ a valid choice. These two classes may coincide.

\subsection{A nonmember in the member class}

The lower bound $\delta\ge1$ requires an explicit nonmember with the same prefix coordinates as a member of $T'$.

\begin{lemma}[Splitting witness]\label{lem:witness}
There is $N\ge m$ with
\[
 \pi_m(N)=(s_0,0,x_B),\qquad N\notin T'.
\]
Hence the class of $r'+mby_1$ is split by $t$.
\end{lemma}
\begin{proof}
It suffices to find $Y\ge1$ with
\[
 \chi(Y)=x_B,\qquad Y\not\equiv q_0\pmod b,
\]
and then take $N=mY+s_0$. Indeed, $N-r'=m(Y-q_0)$, so $N\in T'$ would imply $b\mid Y-q_0$.

There are two cases. First suppose some $\tau\in\{1,\dots,b-1\}$ satisfies $\tau\not\equiv q_0\pmod b$. Take
\[
 A_1=b^{x_B},\qquad Y=A_1b+\tau .
\]
The expansion of $Y$ is that of $A_1$ followed by a nonzero digit, so it has exactly $x_B$ zeros. Also $Y\equiv\tau\not\equiv q_0\pmod b$.

Second, the only remaining possibility is $b=2$ and $q_0$ odd. Take
\[
 A_1=b^{(x_B-1)\bmod M},\qquad Y=A_1b .
\]
Appending the zero digit increases the zero count by one, hence
$\chi(Y)=x_B$, while $Y\equiv0\not\equiv q_0\pmod2$. In both cases the resulting $N$ has the required coordinates and is not a member of $T'$.
\end{proof}

By \eqref{eq:pairs}, every class of $T$ injects into the classes of $T'$, so $\delta\ge0$. Lemma~\ref{lem:witness} exhibits a split class, giving $\delta\ge1$. On the other hand, a split class must contain a member of $T'$, and there are at most two member classes. Therefore
\[
 1\le\delta\le2 .
\]

\subsection{The exact criterion}

\begin{theorem}[Zero-digit criterion]\label{thm:zero}
Let $b\ge2$, $c=0$, $M\ge2$, $0\le R<M$, $m\ge1$, $0\le r<m$, and $0\le d_0<b$. Put $r'=br+d_0$, $T=mX_{b,0,M,R}+r$, $T'=mbX_{b,0,M,R}+r'$, and $\delta=\sco_b(T')-\sco_b(T)$. Then $\delta\in\{1,2\}$, and
\[
 \boxed{\;
 \delta=2
 \iff R=0\ \wedge\ r'<m\ \wedge\
      \C_T(r')\ne\C_T(r'+mby_1)\ \wedge\ |\C_T(r')|\ge2 .
 \;}
\]
Here $y_1\ge1$ is any integer with $\chi(y_1)=R$; one may always take $y_1=b^R$, and when $R=0$ this gives $y_1=1$. The cardinality $|\C_T(r')|$ is the number of reachable prefix triples in that class, not the number of integers representing them. Equivalently:
\begin{enumerate}
\item if $R\ne0$ or $r'\ge m$, then $\delta=1$;
\item if $R=0$ and $r'<m$, then $\delta=2$ precisely when the two member classes differ and the class of $r'$ contains at least two reachable triples.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose first that $R=0$ and $r'<m$. Then $r'$ is a member of $T'$ with coordinates $(r',1,0)$, while every member $r'+mby$ with $y\ge1$ has coordinates $(r',0,1)$ and lies in $\C_B$. Lemma~\ref{lem:witness} shows that $\C_B$ is split.

If $\C_A\ne\C_B$ and $|\C_A|\ge2$, then $\C_A$ contains a reachable prefix triple other than $(r',1,0)$, represented by some prefix value $N_1$. If $N_1\notin T'$, then $\C_A$ is split. Otherwise $N_1\in T'$ and $N_1\ne r'$, because $r'$ is the only natural number with prefix triple $(r',1,0)$. Hence $N_1=r'+mby$ for some $y\ge1$, so $\C_A=\C_T(N_1)=\C_B$, contradicting $\C_A\ne\C_B$. Thus $\C_A$ is also split. Since the two classes are distinct, $\delta=2$.

Conversely, if $\delta=2$, two distinct classes are split. Only $\C_A$ and $\C_B$ can contain members, so both exist and are distinct. In particular $R=0$ and $r'<m$. Moreover, $\C_A$ must contain a nonmember $N_1\notin T'$. Since $r'$ is the only natural number with prefix triple $(r',1,0)$ and $r'\in T'$, the triple $\pi_m(N_1)$ differs from $(r',1,0)$, so $|\C_A|\ge2$. This proves the criterion.
\end{proof}

The criterion is exact and computable by constructing the finite prefix automaton and comparing its minimal classes. It is not a closed arithmetic formula in $(m,r,d_0)$: the comparison involves the residue information $\chi$ modulo $M$. On the power family $m=b^j$ the comparison can, however, be evaluated in closed form by Theorem~\ref{thm:powclosed} below; for general $m$ a closed formula remains open except in the coprime case of Theorem~\ref{thm:coprime} and the aligned noncoprime case of Theorem~\ref{thm:ncaligned} (Section~\ref{sec:scope}).

\subsection{The closed form on the power family \texorpdfstring{$m=b^j$}{m equals b to the j}}

Write $\chi(n)=|\rep_b(n)|_0\bmod M$ as above, and write $\operatorname{len}_b(n)=|\rep_b(n)|$, so $\operatorname{len}_b(0)=0$. Throughout this subsection $R=0$ in Theorem~\ref{thm:powstep}, and $b\ge2$, $M\ge2$, $0\le R<M$ in Theorem~\ref{thm:powclosed}. The key point is that for $m=b^j$ both sides of the criterion in Theorem~\ref{thm:zero} can be decided directly. We use the following concatenation count, also used implicitly in Section~\ref{sec:zero}: if $a\ge1$ and $0\le u<b^s$, then the base-$b$ expansion of $ab^s+u$ is $\rep_b(a)$ followed by the $s$-digit zero-padded expansion of $u$, so the number $z(n)=|\rep_b(n)|_0$ of zeros satisfies $z(ab^s+u)=z(a)+(s-\operatorname{len}_b(u))+z(u)$.

\begin{theorem}[Power-family increment]\label{thm:powstep}
Let $b\ge2$, $M\ge2$, $R=0$, $j\ge1$, $0\le r<b^j$ and $0\le d_0<b$, and put $r'=br+d_0$. Assume $r'<b^j$. Then
\[
\delta=\sco_b\bigl(b^{j+1}X_{b,0,M,0}+r'\bigr)-\sco_b\bigl(b^jX_{b,0,M,0}+r\bigr)
\]
equals $1$ if $r'=0$, and for $1\le r'<b^j$ it equals $2$ if and only if $(j-\operatorname{len}_b(r'))\bmod M\ne M-1$, and $1$ otherwise.
\end{theorem}
\begin{proof}
Put $m=b^j$ and $T=mX_{b,0,M,0}+r$. By Theorem~\ref{thm:zero} with $y_1=1$ (valid since $\chi(1)=0$), it suffices, for $1\le r'<m$, to decide whether $\C_T(r')=\C_T(r'+mb)$ and whether $|\C_T(r')|\ge2$; the case $r'=0$ is treated in (e) below. Write $L=\operatorname{len}_b(r')$, so $1\le L\le j$, and $D=1+j-L$. For a suffix of length $\ell$ and value $e$, put $n_A=r'b^\ell+e$, $s_A=n_A\bmod b^j$ and $q_A=\lfloor n_A/b^j\rfloor$.

(a) Since $r'\ge1$, $n_A$ has exactly $L+\ell$ digits, so $q_A$ is obtained by dropping the last $j$ digits: $\operatorname{len}_b(q_A)=\max(0,L+\ell-j)$, hence $\ell-\operatorname{len}_b(q_A)=\min(\ell,j-L)$, and $q_A<b^\ell$. For $y\ge1$ and $N=yb^j+r'$, we have $Nb^\ell+e=yb^{j+\ell}+n_A$, with the same remainder $s_A$ modulo $b^j$ and quotient $yb^\ell+q_A$. By the concatenation count, $z(yb^\ell+q_A)=z(y)+\min(\ell,j-L)+z(q_A)$. Hence a suffix of length $\ell$ and value $e$ lies in $Q_{r'}$ if and only if $s_A=r$ and $z(q_A)\equiv0\pmod M$; for $y\ge1$ it lies in $Q_{r'+yb^j}$ if and only if $s_A=r$ and $z(y)+\min(\ell,j-L)+z(q_A)\equiv0\pmod M$. The prefix $r'+mb=r'+b^{j+1}$ is the case $y=b$, where $z(b)=1$.

(b) If $\ell<j-L$ then $n_A<b^j$, so $s_A=n_A\ge r'b^\ell\ge r'=br+d_0>r$: indeed $br>r$ if $r\ge1$, and if $r=0$ then $r'=d_0\ge1>r$. Thus no suffix with $\ell<j-L$ lies in any $Q_{r'+yb^j}$, $y\ge0$.

(c) By (a) and (b), $Q_{r'}=Q_{r'+mb}$ if and only if $D\equiv0\pmod M$: if $D\equiv0$ and $\ell\ge j-L$, the condition for $Q_{r'+mb}$ is $z(q_A)+D\equiv z(q_A)$, the same as for $Q_{r'}$, and if $\ell<j-L$ neither quotient contains the suffix; if $D\not\equiv0$, choose $t\ge0$ with $z(r')+t\equiv0\pmod M$ and take the suffix $0^t$ followed by the $j$-digit zero-padded expansion of $r$, of length $\ell=t+j\ge j-L$: then $s_A=r$, $q_A=r'b^t$ and $z(q_A)=z(r')+t\equiv0$, so the suffix lies in $Q_{r'}$ but, since $D\not\equiv0$, not in $Q_{r'+mb}$. Equality of left quotients is equality of the $\C_T$-classes, so $\C_T(r')=\C_T(r'+mb)$ if and only if $D\equiv0\pmod M$, that is, if and only if $(j-L)\bmod M=M-1$.

(d) $|\C_T(r')|\ge2$ always holds for $1\le r'<m$. Choose $t\ge0$ with $t\equiv-(j-L)\pmod M$, put $y=b^t$, so $z(y)=t$, and $N_1=r'+yb^j$. By (a) and (b) the same computation as in (c) gives $Q_{N_1}=Q_{r'}$, while $\pi_m(N_1)=(r',0,t\bmod M)\ne(r',1,0)=\pi_m(r')$. Hence $\C_T(r')$ contains two distinct reachable triples.

(e) If $r'=0$ then $r=d_0=0$. For any prefix value $N\ge1$ and any $a\ge0$, the suffix $0^{a+j}$ has value $0$, $Nb^{a+j}\equiv0=r\pmod{b^j}$, and $\lfloor Nb^{a+j}/b^j\rfloor=Nb^a$ has $z(Nb^a)=z(N)+a$ zeros, which runs through all residue classes modulo $M$ as $a$ varies; hence some $a$ gives a suffix outside $Q_N$. But $0\in T$ (since $0\bmod m=0=r$ and $\chi(0)=0$), so this suffix lies in $Q_0$. Thus $Q_N\ne Q_0$ for all $N\ge1$, $\C_T(0)=\{(0,1,0)\}$ and $|\C_T(0)|=1$, so $\delta=1$ by Theorem~\ref{thm:zero}.

Combining (c), (d) and (e) with Theorem~\ref{thm:zero} gives the stated dichotomy.
\end{proof}

\begin{theorem}[Closed form on the power family]\label{thm:powclosed}
Let $b\ge2$, $M\ge2$, $0\le R<M$, $j\ge0$ and $0\le r<b^j$. Then
\[
\sco_b\bigl(b^jX_{b,0,M,R}+r\bigr)=M+1+j+
\begin{cases}
\operatorname{len}_b(r), & R=0\ \text{and}\ M\nmid\bigl(j-\operatorname{len}_b(r)\bigr),\\
0, & \text{otherwise}.
\end{cases}
\]
In particular the value is $M+1+j$ if $R\ne0$ or $r=0$; if $R=0$ and $r\ge1$ it is $M+1+j+\operatorname{len}_b(r)$ when $M\nmid(j-\operatorname{len}_b(r))$, and $M+1+j$ otherwise.
\end{theorem}
\begin{proof}
First let $j=0$, so $m=1$, $r=0$ and the claim is $\sco_b(X_{b,0,M,R})=M+1$. For $N\ge1$, the concatenation count with $a=N$, $s=\ell$ and $u=e$ shows that a suffix of length $\ell$ and value $e$ lies in $Q_N$ depending only on $z(N)\bmod M=\chi(N)$; hence $N\ge1$ gives at most $M$ distinct left quotients, and with $Q_0$ at most $M+1$ in total. Conversely the $M+1$ prefix values $0,1,b,\dots,b^{M-1}$ have pairwise distinct quotients: for $0\le a<a'<M$, with $z(b^a)=a$, the suffix $0^k$ with $k\equiv R-a\pmod M$ lies in $Q_{b^a}$ since $z(b^{a+k})=a+k\equiv R$, and not in $Q_{b^{a'}}$; and for every $0\le a<M$, $Q_0\ne Q_{b^a}$ since for $w_k=0^k1$ (value $1$), membership in $Q_0$ is equivalent to $0\equiv R\pmod M$ independently of $k$, whereas membership in $Q_{b^a}$ is equivalent to $z(b^{a+k+1}+1)=a+k\equiv R\pmod M$, which takes both truth values as $k$ varies ($M\ge2$).

Now let $j\ge1$, write the $j$-digit zero-padded expansion of $r$ as $d_1\cdots d_j$ and let $r_i$ be the value of the first $i$ digits, with $r_i=br_{i-1}+d_i$ and $r_0=0$. Put $T_i=b^iX_{b,0,M,R}+r_i$. Theorem~\ref{thm:zero} gives $\sco_b(T_i)=\sco_b(T_{i-1})+\delta_i$ with $\delta_i\in\{1,2\}$, so $\sco_b(T_j)=\sco_b(X_{b,0,M,R})+\sum_{i=1}^j\delta_i$. For the step $T_{i-1}\to T_i$ we have $m=b^{i-1}$ and $r'=r_i$: if $R\ne0$ or $r_i\ge b^{i-1}$ then $\delta_i=1$ by Theorem~\ref{thm:zero}; if $R=0$ and $r_i=0$ then $\delta_i=1$ by part (e) of the proof of Theorem~\ref{thm:powstep}, which applies to every $m=b^{i-1}$ (including $i=1$, $m=1$); if $R=0$, $i\ge2$ and $1\le r_i<b^{i-1}$ then Theorem~\ref{thm:powstep} gives $\delta_i=2$ if and only if $(i-1-\operatorname{len}_b(r_i))\bmod M\ne M-1$, i.e.\ if and only if $\lambda_i:=i-\operatorname{len}_b(r_i)\not\equiv0\pmod M$; and if $i=1$ and $r_1\ge1$ then $r_1\ge1=b^0$, so $\delta_1=1$.

If $r\ge1$ let $p$ be the position of the first nonzero digit in $d_1\cdots d_j$. Then $r_i\ge1$ if and only if $i\ge p$, and $r_i<b^{i-1}$ if and only if $d_1=0$, i.e.\ $p\ge2$; for $i\ge p$ we have $\lambda_i=p-1=j-\operatorname{len}_b(r)$. Hence the number of indices with $\delta_i=2$ is $(j-p+1)$ when $p\ge2$ and $M\nmid(p-1)$, and $0$ otherwise; since $j-p+1=\operatorname{len}_b(r)$ and $p\ge2$ is implied by $M\nmid(p-1)$ (as $p-1=0$ when $p=1$), this number is $\operatorname{len}_b(r)$ if $R=0$ and $M\nmid(j-\operatorname{len}_b(r))$, and $0$ otherwise. Adding this to $\sco_b(X_{b,0,M,R})+j=M+1+j$ gives the formula. The case $r=0$ has no such index.
\end{proof}

\section{Moduli coprime to the base}\label{sec:coprime}

In this section $c=0$. Fix $b\ge2$, $M\ge2$ and $0\le R<M$, write $z(n)=|\rep_b(n)|_0$ for the number of zeros in the base-$b$ expansion of $n$ (with $z(0)=0$), so that $\chi(n)=z(n)\bmod M$, and put $T(m,r)=mX_{b,0,M,R}+r$ for $m\ge1$ and $0\le r<m$. Write $m=kb^j$ where $j=v_b(m)\ge0$ and $b\nmid k$, and assume throughout this section that $\gcd(k,b)=1$. Theorem~\ref{thm:coprime} below extends the closed form on the power family (Theorem~\ref{thm:powclosed}, the case $k=1$) to every such $m$. The proof follows Theorem~\ref{thm:zero}: that criterion decides each multiplication-by-$b$ step, and the work below decides the classes it compares, first in the base block $m=k$ and then along the chain from $k$ to $kb^j$.

Write $\operatorname{len}_b(n)=|\rep_b(n)|$, so $\operatorname{len}_b(0)=0$. Write $L=\operatorname{len}_b(k)$, so $\operatorname{len}_b(m)=L+j$, and for $d\ge0$ put $s_d=\lfloor r/b^d\rfloor$. For $s\ge1$ let $e_k(s)$ be the unique integer with
\[
 kb^{e_k(s)-1}\le s<kb^{e_k(s)} ,
\]
so $e_k(s)\ge1$ when $s\ge k$ and $e_k(s)\le0$ when $1\le s<k$. Say that $s\ge1$ is a \emph{proper nonzero prefix} of $k$ if $1\le s<k$ and $s=\lfloor k/b^t\rfloor$ for some $1\le t<L$. Let $d_{\min}=j$ if $R\ne0$ and $d_{\min}=0$ if $R=0$, and let $\Phi_R(d,s_d)$ denote the condition $(d-j)+e_k(s_d)\equiv R\pmod M$ if $R\ne0$, and $j-d-e_k(s_d)\not\equiv0\pmod M$ if $R=0$.

We use the concatenation count already used in Section~\ref{sec:zero}.

\begin{lemma}[Concatenation]\label{lem:concat}
If $a\ge1$ and $0\le u<b^s$, then $z(ab^s+u)=z(a)+s-\operatorname{len}_b(u)+z(u)$.
\end{lemma}
\begin{proof}
The expansion of $ab^s+u$ is $\rep_b(a)$ followed by the expansion of $u$ padded with zeros to $s$ digits. Since $a\ge1$, all $s-\operatorname{len}_b(u)$ inserted zeros are internal digits and are counted.
\end{proof}

\begin{theorem}[Closed form for moduli coprime to the base]\label{thm:coprime}
Let $b\ge2$, $M\ge2$, $0\le R<M$, $m\ge1$ and $0\le r<m$, and write $m=kb^j$ with $j=v_b(m)$ and $b\nmid k$. If $\gcd(k,b)=1$, then, with the notation above,
\[
 \begin{aligned}
  &\sco_b\bigl(T(m,r)\bigr)=kM+\operatorname{len}_b(m)\\
  &\qquad +\#\{\,d:\ d_{\min}\le d\le\operatorname{len}_b(m)-1,\ s_d\ge1,\\
  &\qquad\qquad s_d\text{ is not a proper nonzero prefix of }k,\ \Phi_R(d,s_d)\,\}.
 \end{aligned}
\]
In particular $\min_r\sco_b(T(m,r))=kM+\operatorname{len}_b(m)$, attained at $r=0$ (Corollary~\ref{cor:copmin}).
\end{theorem}

The proof occupies the rest of this section: two characterizations of proper prefixes, the base block $j=0$, the reduction for $R\ne0$, the multiplication chain for $R=0$, and the assembly in terms of $d$.

\subsection{Characterizations of proper prefixes}

Fix $k\ge1$ and $b\ge2$ with $\gcd(k,b)=1$, and write $L=\operatorname{len}_b(k)$. For $s\ge0$ let
\[
 C_s(k)=\{\,\mathrm{res}:\ (\mathrm{res}+1)b^s\le k\le \mathrm{res}\,b^{s+1}\,\},
\]
equivalently $\lceil k/b^{s+1}\rceil\le \mathrm{res}\le\lfloor k/b^s\rfloor-1$. Below we abbreviate $C_s(k)$ to $C_s$.

\begin{lemma}[Proper prefixes, second characterization]\label{lem:prefix-equiv}
Let $\gcd(k,b)=1$ and $1\le s<k$. The following are equivalent: (A) $s=\lfloor k/b^t\rfloor$ for some $1\le t<L$; (B) $(s+1)b^{t_0}>k$, where $t_0=-e_k(s)\ge0$.
\end{lemma}
\begin{proof}
In (B), $t_0$ is the largest exponent with $sb^{t_0}<k$: indeed $e_k(s)\le0$ and $kb^{e_k(s)-1}\le s<kb^{e_k(s)}$ give $sb^{t_0}<k$ and $sb^{t_0+1}\ge k$.

(A) implies (B). Write $s=\lfloor k/b^t\rfloor$ with $1\le t<L$. Then $sb^t\le k<(s+1)b^t$. Equality $sb^t=k$ would give $b^t\mid k$, hence $b\mid k$, contrary to $\gcd(k,b)=1$; thus $sb^t<k$. If $t_0<t$ then $sb^{t_0+1}\le sb^t<k$, contradicting the maximality of $t_0$, so $t_0\ge t$ and $(s+1)b^{t_0}\ge(s+1)b^t>k$.

(B) implies (A). The inequalities $(s+1)b^{t_0}>k$ and $sb^{t_0}<k$ give $\lfloor k/b^{t_0}\rfloor=s$. Also $t_0\ge1$, since $t_0=0$ would give $s=k$, and $t_0<L$, since $sb^{t_0}<k<b^L$ with $s\ge1$. Thus (A) holds with $t=t_0$.

Coprimality is used only to exclude the boundary equality $sb^t=k$ in the first direction. Without it the equivalence fails, for instance at $b=2$, $k=2$, $s=1$: (A) holds since $\lfloor2/2\rfloor=1$, but $e_2(1)=0$ and $(1+1)2^0=2\not>2$.
\end{proof}

\begin{lemma}[The bands partition the residues]\label{lem:copbands}
Let $\gcd(k,b)=1$. The bands $C_s(k)$ are pairwise disjoint, and the complement of $\bigcup_{s\ge0}C_s(k)$ in $[1,k-1]$ is exactly the set of proper nonzero prefixes $\{\lfloor k/b^t\rfloor:1\le t<L\}$, which has $L-1$ elements. Hence $\#\bigcup_s C_s(k)=k-1-(L-1)=k-L$ (with the value $0$ when $k=1$).
\end{lemma}
\begin{proof}
Let $1\le \mathrm{res}<k$. There is a unique $s\ge0$ with $b^s<k/\mathrm{res}\le b^{s+1}$, that is, $\mathrm{res}\,b^s<k\le \mathrm{res}\,b^{s+1}$. Then $\mathrm{res}\in C_s(k)$ if and only if $(\mathrm{res}+1)b^s\le k$. If $(\mathrm{res}+1)b^s>k$, then $\lfloor k/b^s\rfloor=\mathrm{res}$, because $\mathrm{res}\le k/b^s<\mathrm{res}+1$; moreover $1\le s<L$ (at $s=0$, $\lfloor k\rfloor=k\ne \mathrm{res}$; at $s\ge L$, $\lfloor k/b^s\rfloor=0\ne \mathrm{res}$), so $\mathrm{res}$ is a proper nonzero prefix. Conversely, a proper nonzero prefix $\mathrm{res}=\lfloor k/b^t\rfloor$ satisfies $\mathrm{res}\,b^t<k<(\mathrm{res}+1)b^t$ (the left inequality by coprimality as in Lemma~\ref{lem:prefix-equiv}), so it is not in $C_t$; it is not in $C_s$ for $s\ge t$ by the same inequality, and not in $C_s$ for $s<t$ because $\mathrm{res}\,b^{s+1}\le \mathrm{res}\,b^t<k$ contradicts $\mathrm{res}\,b^{s+1}\ge k$. Thus the bands are disjoint, with $s$ determined by $\mathrm{res}\,b^s<k\le \mathrm{res}\,b^{s+1}$, and the complement is the proper-prefix set. The values $\lfloor k/b^t\rfloor$ for $1\le t<L$ are strictly decreasing, since $\lfloor k/b^{t+1}\rfloor=\lfloor\lfloor k/b^t\rfloor/b\rfloor<\lfloor k/b^t\rfloor$, so there are $L-1$ of them, and the count follows.
\end{proof}

\begin{corollary}[Band index]\label{cor:bandindex}
Let $\gcd(k,b)=1$ and $1\le \mathrm{res}<k$ with $\mathrm{res}\in C_s(k)$. Then $s=-e_k(\mathrm{res})$.
\end{corollary}
\begin{proof}
The number $t_0=-e_k(\mathrm{res})$ is the largest exponent with $\mathrm{res}\,b^{t_0}<k$, and $\mathrm{res}\in C_s(k)$ gives $\mathrm{res}\,b^s<k\le \mathrm{res}\,b^{s+1}$; these two inequalities determine the exponent uniquely, so $s=t_0$.
\end{proof}

\begin{lemma}[Bands at a saturated modulus]\label{lem:copbridge}
Let $\gcd(k,b)=1$, $m_0=kb^h$ with $h\ge0$, and $1\le r'<m_0$. Write $s_{m_0}(r')$ for the index $s$ with $r'\in C_s(m_0)$ if it exists, and for nonexistence otherwise. Then $r'$ is a proper nonzero prefix of $k$ if and only if $s_{m_0}(r')$ does not exist; and if it exists, then $s_{m_0}(r')=h-e_k(r')$.
\end{lemma}
\begin{proof}
First suppose $r'\ge k$, so $e_k(r')\ge1$ and $e_k(r')\le h$ because $r'<kb^h=m_0$. From $kb^{e_k(r')-1}\le r'<kb^{e_k(r')}$, multiplied by $b^{h-e_k(r')}$, we get $kb^{h-1}\le r'\,b^{h-e_k(r')}<m_0$, hence $r'\,b^{h-e_k(r')}<m_0\le r'\,b^{h-e_k(r')+1}$. Also,
$(r'+1)b^{h-e_k(r')}\le kb^{e_k(r')}b^{h-e_k(r')}=m_0$, with equality allowed. Thus $r'\in C_{h-e_k(r')}(m_0)$, and the index is unique by the proof of Lemma~\ref{lem:copbands}. This branch needs no prefix characterization and does not assume $r'<k$; it is the branch that occurs along the chain discussed below, where $s_d$ can be at least $k$.

Now suppose $1\le r'<k$, and write $t_0=-e_k(r')\ge0$, so $r'\,b^{t_0}<k\le r'\,b^{t_0+1}$. If $r'$ is not a proper nonzero prefix, Lemma~\ref{lem:prefix-equiv} gives $(r'+1)b^{t_0}\le k$; multiplying by $b^h$ gives $r'\in C_{t_0+h}(m_0)$ and $s_{m_0}(r')=h+t_0=h-e_k(r')$. If $r'$ is a proper nonzero prefix, Lemma~\ref{lem:prefix-equiv} gives $(r'+1)b^{t_0}>k$; any band index $s$ would satisfy $(r'+1)b^s\le kb^h$ and $r'\,b^{s+1}\ge kb^h$, the latter forcing $s\ge t_0+h$ since $r'\,b^{t_0}<k$, and then $(r'+1)b^s>(r'+1)b^{t_0+h}>kb^h$, a contradiction. So no band exists.
\end{proof}

\subsection{The base block}

Fix $m=k$ and $0\le a_0<k$, and put $T=T(k,a_0)$. The prefix triple is $\pi_k(N)=(N\bmod k,[N<k],\chi(\lfloor N/k\rfloor))$. A \emph{main} triple is $(\mathrm{res},0,x)$ with $\mathrm{res}\in[0,k)$ and $x\in\Z/M\Z$; a \emph{transient} triple is $(\mathrm{res},1,0)$, represented uniquely by $N=\mathrm{res}<k$.

For a suffix of length $\ell$ and value $e$, write $u=\lfloor(\mathrm{res}\,b^\ell+e)/k\rfloor$. A main representative $N=yk+\mathrm{res}$ with $y\ge1$ has final quotient $yb^\ell+u$ after the suffix, and a transient representative $N=\mathrm{res}$ has final quotient $u$. Since $\mathrm{res}<k$ and $e<b^\ell$ give $u<b^\ell$, Lemma~\ref{lem:concat} applies on the main side and gives, for $y\ge1$,
\[
 w\in Q_{yk+\mathrm{res}}\iff (\mathrm{res}\,b^\ell+e)\bmod k=a_0\ \wedge\ z(u)+\ell-\operatorname{len}_b(u)+\chi(y)\equiv R\pmod M,
\]
while on the transient side $w\in Q_{\mathrm{res}}$ if and only if the residue condition holds and $z(u)\equiv R\pmod M$, with $z(0)=0$. Thus membership from a main triple $(\mathrm{res},x)$ is the displayed condition with $\chi(y)$ replaced by $x$. The threshold in the layer analysis below is $\ell<t_0$ versus $\ell\ge t_0$, where $t_0=-e_k(\mathrm{res})$ in the band case.

\begin{lemma}[Aligned blocks]\label{lem:copaligned}
Let $s\ge1$ and let $I=[X,X+N)$ be an interval of integers with $N>3b^s$ and $X\ge0$. Put $A=\lceil\max(X,b^s)/b^s\rceil\ge1$, so that the truncated interval $[\max(X,b^s),X+N)$ has length $>2b^s$. Then the full aligned block $[Ab^s,(A+1)b^s)$ is contained in $I$. All integers in this block have $\operatorname{len}_b(A)+s$ digits, and for $v_i=b^i-1$ with $0\le i\le s$ one has $z(Ab^s+v_i)=z(A)+s-i$; hence $z$ takes the $s+1$ consecutive values $z(A),z(A)+1,\dots,z(A)+s$ on the block. In particular, if $s+1\ge M$, then $z$ attains every residue modulo $M$ inside the block.
\end{lemma}
\begin{proof}
The block start satisfies $Ab^s<\max(X,b^s)+b^s$ by the definition of the ceiling, and the block end satisfies $(A+1)b^s<\max(X,b^s)+2b^s\le X+N$ by the truncation length, so the block lies in $I$. Since $A\ge1$, Lemma~\ref{lem:concat} applies without exception and gives $z(Ab^s+v_i)=z(A)+s-\operatorname{len}_b(v_i)+z(v_i)=z(A)+s-i$, because $v_i$ has expansion consisting of $i$ digits $b-1$ and therefore $z(v_i)=0$ and $\operatorname{len}_b(v_i)=i$.
\end{proof}

\begin{lemma}[Realization of a quotient by a suffix]\label{lem:copsuffix}
Fix a modulus $m_0\ge1$, a length $\ell$, residues $\mathrm{res}$ and $a_0$ with $0\le a_0<m_0$, and an integer $u_0$. There exists $e$ with $(\mathrm{res}\,b^\ell+e)\bmod m_0=a_0$ and $\lfloor(\mathrm{res}\,b^\ell+e)/m_0\rfloor=u_0$ if and only if $e:=u_0m_0+a_0-\mathrm{res}\,b^\ell$ lies in $[0,b^\ell)$, in which case $e$ is unique. For fixed $\ell$, as $u_0$ varies, the realizable values form a consecutive interval of length $\lfloor b^\ell/m_0\rfloor$ near $\mathrm{res}\,b^\ell/m_0$; this length tends to infinity with $\ell$. No coprimality assumption on $m_0$ is used.
\end{lemma}

\begin{lemma}[Main triples are reachable and pairwise distinct]\label{lem:copmain}
Every main triple $(\mathrm{res},0,x)$ is reachable, there are no other reachable triples besides the main and transient triples, and the $kM$ main triples give $kM$ distinct left quotients of $T(k,a_0)$. Consequently
\[
 \sco_b\bigl(T(k,a_0)\bigr)=kM+\#\{\text{transient triples in no main class}\}.
\]
\end{lemma}
\begin{proof}
For reachability, take $y=b^a$ with $a\equiv x\pmod M$; then $\chi(y)=a\bmod M=x$ and $N=yk+\mathrm{res}\ge k$ has triple $(\mathrm{res},0,x)$. Each transient $(\mathrm{res},1,0)$ is reached by $N=\mathrm{res}<k$. If $[N<k]$ holds then $\lfloor N/k\rfloor=0$ and $\chi(0)=0$, so no further triple shapes occur.

For separation, let $(\mathrm{res},x)\ne(\mathrm{res}',x')$ and take $\ell$ large. By Lemma~\ref{lem:copsuffix} the values $u_0$ giving a suffix $(\ell,e)$ with $(\mathrm{res}\,b^\ell+e)\bmod k=a_0$ form a consecutive interval of length tending to infinity. Take $s=M-1$ and $\ell$ so large that this interval has length $>3b^s$; by Lemma~\ref{lem:copaligned} it contains an aligned block on which $z$ attains every residue modulo $M$.

If $\mathrm{res}\ne \mathrm{res}'$, choose $e$ from this block with $z(u_0)+\ell-\operatorname{len}_b(u_0)+x\equiv R\pmod M$, so the suffix lies in the quotient of $(\mathrm{res},x)$. From the $\mathrm{res}'$ side the final value is congruent to $a_0+b^\ell(\mathrm{res}'-\mathrm{res})\not\equiv a_0\pmod k$, because $b^\ell$ is a unit modulo $k$ by $\gcd(k,b)=1$; hence the suffix is outside the quotient of $(\mathrm{res}',x')$.

If $\mathrm{res}=\mathrm{res}'$ and $x\ne x'$, choose $e$ from the same block with $z(u_0)+\ell-\operatorname{len}_b(u_0)+x\equiv R$; the condition from the $(\mathrm{res}',x')$ side differs by $x-x'\not\equiv0$ and fails. Thus the $kM$ main quotients are pairwise distinct.
\end{proof}

Now fix $1\le \mathrm{res}<k$ and write $\tau_{\mathrm{res}}=(\mathrm{res},1,0)$ for its transient triple, represented by $N=\mathrm{res}$. For a suffix of length $\ell$ and value $e$ whose residue condition hits $a_0$, put $u=u_{\mathrm{res},\ell,e}=\lfloor(\mathrm{res}\,b^\ell+e)/k\rfloor$ and $\Delta(\ell,u)=\ell-\operatorname{len}_b(u)$. The \emph{layer equation} is
\[
 w\in Q_{\mathrm{res}}\iff z(u)\equiv R,\qquad
 w\in Q^{\mathrm{main}}_{\mathrm{res},x}\iff z(u)+\Delta+x\equiv R .
\]
Hence the two sides agree on this suffix if and only if $[z(u)\equiv R]\iff[z(u)+\Delta+x\equiv R]$. If $z(u)$ attains all residues on the layer (the long layers below), agreement holds if and only if $\Delta+x\equiv0\pmod M$. If $z(u)$ is a single value $z_0$ (the short layers), agreement holds if and only if the two bracketed conditions with $z_0$ agree. Write $[P]=1$ if $P$ holds and $[P]=0$ otherwise.

\begin{proposition}[Merging criterion, band case]\label{prop:copmerge}
Let $\mathrm{res}\in C_{t_0}(k)$ with $t_0=-e_k(\mathrm{res})$ (Corollary~\ref{cor:bandindex}). The transient triple $\tau_{\mathrm{res}}$ merges with the main triple $(\mathrm{res},x)$ if and only if $x\equiv-t_0\pmod M$ and there is no short-layer block: no $\ell<t_0$ with $\lfloor a_0/b^\ell\rfloor=\mathrm{res}$ and $[\ell-t_0\equiv R]\ne[R=0]$.
\end{proposition}
\begin{proof}
Consider first the long layers $\ell\ge t_0$. The band condition $(\mathrm{res}+1)b^{t_0}\le k$ and $\mathrm{res}\,b^{t_0+1}\ge k$ give, for $e<b^\ell$,
\[
 \mathrm{res}\,b^\ell+e<(\mathrm{res}+1)b^\ell\le kb^{\ell-t_0},\qquad
 \mathrm{res}\,b^\ell\ge kb^{\ell-t_0-1},
\]
so $b^{\ell-t_0-1}\le u<b^{\ell-t_0}$ and $\Delta=t_0$ is constant on the layer; at $\ell=t_0$ this reads $u=0$ and $\Delta=t_0$. By Lemma~\ref{lem:copsuffix} the hitting values of $u$ form an interval of length tending to infinity, and by Lemma~\ref{lem:copaligned} with $s=M-1$, for $\ell$ large the interval contains an aligned block on which $z(u)$ attains every residue. By the layer equation, agreement on long layers holds if and only if $t_0+x\equiv0\pmod M$, that is, $x\equiv-t_0$. This is the unique candidate main class.

Consider the short layers $\ell<t_0$. The band condition gives $(\mathrm{res}+1)b^\ell\le(\mathrm{res}+1)b^{t_0-1}\le k/b<k$, so the whole layer satisfies $\mathrm{res}\,b^\ell+e<k$; hence $u=0$, $\Delta=\ell$ and $z(u)=0$ for every $e$, with no mixture of $u=0$ and $u\ge1$ on the layer. The residue hit is $\mathrm{res}\,b^\ell+e=a_0$, which occurs if and only if $\lfloor a_0/b^\ell\rfloor=\mathrm{res}$. On such a suffix the transient side is $[R=0]$ and the main side for $x\equiv-t_0$ is $[\ell-t_0\equiv R]$. Therefore the candidate class is blocked exactly when some $\ell<t_0$ satisfies the two displayed conditions, and unblocked otherwise. If $x\not\equiv-t_0$, a long-layer suffix with $z(u)\equiv R-x-t_0$ already separates the quotients.
\end{proof}

\begin{proposition}[The layer $\ell=t_0$]\label{prop:copedge}
In the band case of Proposition~\ref{prop:copmerge}, the layer $\ell=t_0$ never blocks: there $u=0$ and $\Delta=t_0$ for all $e$, and at most one $e<b^{t_0}$ hits the residue $a_0$. In the proper-prefix case, the layer $\ell=t_0$ crosses the modulus $k$, the values of $\Delta$ there take the two values $t_0$ and $t_0-1$ (or smaller), and no single candidate $x$ is forced; the full separation is Proposition~\ref{prop:copproper}.
\end{proposition}
\begin{proof}
In the band case, $(\mathrm{res}+1)b^{t_0}\le k$ gives $\mathrm{res}\,b^{t_0}+e<(\mathrm{res}+1)b^{t_0}\le k$ for all $e<b^{t_0}$, so $u=0$ and $\Delta=t_0$. The hitting condition $e\equiv a_0-\mathrm{res}\,b^{t_0}\pmod k$ has at most one solution in $[0,b^{t_0})$, an interval shorter than $k$, and for $x\equiv-t_0$ both sides of the layer equation are $[0\equiv R]$. So this layer adds no block beyond Proposition~\ref{prop:copmerge}.

In the proper-prefix case, $(\mathrm{res}+1)b^{t_0}>k$, so $[\mathrm{res}\,b^{t_0},(\mathrm{res}+1)b^{t_0})$ crosses $k$. A hitting $e^*$ gives $u^*=\lfloor(\mathrm{res}\,b^{t_0}+e^*)/k\rfloor$ and $\Delta=t_0-\operatorname{len}_b(u^*)$; as $e^*$ moves across the crossing, $u^*$ takes the value $0$ and values at least $1$, so $\Delta$ takes the value $t_0$ and the value $t_0-1$ (when $\operatorname{len}_b(u^*)=1$) or smaller. Any candidate main class must satisfy the long-layer conditions as well, and there $\Delta$ takes two values by Proposition~\ref{prop:copproper}; this is the essential difference from the band case.
\end{proof}

\begin{proposition}[The transient at $\mathrm{res}=0$]\label{prop:copzero}
For every $a_0$, the transient triple $(0,1,0)$ is in no main class.
\end{proposition}
\begin{proof}
From $N=0$, a suffix of length $\ell$ and value $e$ lies in $Q_0$ if and only if $e\bmod k=a_0$ and $z(\lfloor e/k\rfloor)\equiv R$. Take $e=a_0$ with $\ell$ large enough that $b^\ell\ge k$; then $\lfloor e/k\rfloor=0$ and membership in $Q_0$ is $[R=0]$. From a main representative $N=yk$ with $y\ge1$ and $\chi(y)=x$, the same suffix has final quotient $yb^\ell$ and membership $[z(y)+\ell\equiv R]=[\ell+x\equiv R]$ by Lemma~\ref{lem:concat}. As $\ell$ varies this takes both truth values ($M\ge2$), so some $\ell$ gives $[\ell+x\equiv R]\ne[R=0]$ and separates $Q_0$ from every main class $(0,x)$.
\end{proof}

\begin{proposition}[Proper-prefix transients]\label{prop:copproper}
If $\mathrm{res}$ is a proper nonzero prefix of $k$, then $\tau_{\mathrm{res}}$ merges with no main triple $(\mathrm{res},x)$.
\end{proposition}
\begin{proof}
Write $t_0=-e_k(\mathrm{res})$; by Lemma~\ref{lem:prefix-equiv}, $1\le t_0<L$ and $\mathrm{res}\,b^{t_0}<k<(\mathrm{res}+1)b^{t_0}$. For a suffix $(\ell,e)$ put $u=\lfloor(\mathrm{res}\,b^\ell+e)/k\rfloor$ and $\Delta=\ell-\operatorname{len}_b(u)$. The transient and main membership conditions are $[z(u)\equiv R]$ and $[z(u)+\Delta+x\equiv R]$. We exclude $x\not\equiv-t_0$ and $x\equiv-t_0$ separately, using two sublayers of the long layers.

Set $c_1=\mathrm{res}\,b^{t_0}/k<1<c_2=(\mathrm{res}+1)b^{t_0}/k$. The endpoint bounds are $c_1>\mathrm{res}/(\mathrm{res}+1)\ge1/2\ge1/b$ and $c_2<(\mathrm{res}+1)/\mathrm{res}\le2\le b$, and $c_1,c_2$ do not depend on $\ell$. Put $B=b^{\ell-t_0}$. For $\ell\ge t_0$ and all $e<b^\ell$, $(\mathrm{res}\,b^\ell+e)/k\in[c_1B,c_2B)$, so $u\in[\lfloor c_1B\rfloor,c_2B)$.

Assume $\ell\ge t_0+1$, so $B/b=b^{\ell-t_0-1}$ is an integer. Then $c_1B>B/b$ gives $u\ge B/b$, and $c_2B<bB$ gives $u<b^{\ell-t_0+1}$; hence $\operatorname{len}_b(u)\in\{\ell-t_0,\ell-t_0+1\}$ and $\Delta\in\{t_0-1,t_0\}$, with $\Delta=t_0$ when $u<B$ and $\Delta=t_0-1$ when $u\ge B$.

By Lemma~\ref{lem:copsuffix}, the hitting values of $u$ are the integers in $[(\mathrm{res}\,b^\ell-a_0)/k,((\mathrm{res}+1)b^\ell-a_0)/k)$, an interval with left end at least $c_1B-1$ and right end greater than $c_2B-1$. Its intersection with the $\Delta=t_0$ band contains at least $(1-c_1)B-2$ integers, and with the $\Delta=t_0-1$ band at least $(c_2-1)B-2$ integers; both counts tend to infinity with $\ell$ since $c_1<1<c_2$. Taking $s=M-1$ and $\ell$ large so that each band intersection has length $>3b^s$, Lemma~\ref{lem:copaligned} gives an aligned block in each band, on which $z(u)$ attains every residue modulo $M$. Each such $u$ is realized by a unique $e$ hitting $a_0$.

Merging would require agreement on both bands. The $\Delta=t_0$ band requires $t_0+x\equiv0\pmod M$, and the $\Delta=t_0-1$ band requires $(t_0-1)+x\equiv0\pmod M$; no single $x$ satisfies both. Concretely, if $x\not\equiv-t_0$ then a suffix from the $\Delta=t_0$ band with $z(u)\equiv R-x-t_0$ separates the quotients; if $x\equiv-t_0$ then a suffix from the $\Delta=t_0-1$ band with $z(u)\equiv R+1\pmod M$ (with $z(u)\equiv0$ when $R=M-1$) separates them. Hence $\tau_{\mathrm{res}}$ merges with no main triple.
\end{proof}

\begin{proposition}[Failed transients are singletons]\label{prop:copsep}
If $\tau_{\mathrm{res}}$ is in no main class, then it is in the same left-quotient class as no other reachable triple.
\end{proposition}
\begin{proof}
Against another failed transient $\tau_{\mathrm{res}'}$ with $\mathrm{res}'\ne \mathrm{res}$: take $\ell$ large enough that the hitting interval of Lemma~\ref{lem:copsuffix} has length $>3b^s$ with $s=M-1$, choose $u_0$ in an aligned block with $z(u_0)\equiv R$ (Lemma~\ref{lem:copaligned}), and let $(\ell,e)$ be the resulting suffix, which lies in $Q_{\mathrm{res}}$. From the $\mathrm{res}'$ side the final value is congruent to $a_0+(\mathrm{res}'-\mathrm{res})b^\ell\not\equiv a_0\pmod k$, since $b^\ell$ is a unit modulo $k$; so the suffix is outside $Q_{\mathrm{res}'}$, whatever the other membership condition on that side. The same suffix separates $\tau_{\mathrm{res}}$ from a main triple $(\mathrm{res}',x')$ with $\mathrm{res}'\ne \mathrm{res}$. Against a main triple with the same $\mathrm{res}$, separation is Proposition~\ref{prop:copmerge} in the blocked band case, Proposition~\ref{prop:copzero} at $\mathrm{res}=0$, and Proposition~\ref{prop:copproper} for proper prefixes.
\end{proof}

\begin{proposition}[Base-block formula]\label{prop:copbase}
Let $E_0(k,a_0)$ be the number of integers $\ell\ge0$ such that $\mathrm{res}_\ell:=\lfloor a_0/b^\ell\rfloor$ lies in a band $C_{t_0}(k)$, where $t_0=-e_k(\mathrm{res}_\ell)$, $\ell<t_0$, and $[\ell-t_0\equiv R]\ne[R=0]$. Then
\[
 \sco_b\bigl(T(k,a_0)\bigr)=kM+L+E_0(k,a_0).
\]
Moreover the failed transient set is exactly $\{0\}$, the proper nonzero prefixes of $k$, and the residues $\mathrm{res}_\ell$ counted by $E_0(k,a_0)$; in particular only $\ell\le L-2$ can contribute to $E_0$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:copmerge}, a band transient merges if and only if it is not counted by $E_0(k,a_0)$; by Proposition~\ref{prop:copzero} the transient at $\mathrm{res}=0$ fails; by Proposition~\ref{prop:copproper} every proper-prefix transient fails; and by Proposition~\ref{prop:copsep} each failed transient forms its own class. This gives the displayed failure set. Blocking layers are in bijection with their residues $\mathrm{res}_\ell=\lfloor a_0/b^\ell\rfloor$, which are strictly decreasing in $\ell$ until they reach $0$. A block requires $\ell<t_0$ with $\mathrm{res}_\ell\ge1$ and $\mathrm{res}_\ell b^{t_0}<k<b^L$, so $t_0<L$ and $\ell=L-1$ never blocks; hence $\ell\le L-2$. There are $1+(L-1)+E_0(k,a_0)$ failed transients. Adding the $kM$ distinct main classes of Lemma~\ref{lem:copmain} gives $kM+L+E_0(k,a_0)$. As a check on the count, there are $kM$ reachable main triples and $k$ transient triples; the merged ones number $k-L-E_0(k,a_0)$ by Lemma~\ref{lem:copbands}, leaving $kM+k-(k-L-E_0(k,a_0))=kM+L+E_0(k,a_0)$ classes. For $k=1$ we have $L=1$, no proper prefixes and $E_0=0$, giving $M+1$, as in Theorem~\ref{thm:powclosed} at $j=0$.
\end{proof}

\subsection{Reduction for nonzero residue}

\begin{proposition}\label{prop:copred}
Let $m=kb^j$ with $\gcd(k,b)=1$ and $R\ne0$. Put $a_0=\lfloor r/b^j\rfloor$. Then $\sco_b(T(m,r))=kM+L+E_0(k,a_0)+j$, where $E_0$ is as in Proposition~\ref{prop:copbase}.
\end{proposition}
\begin{proof}
Write $m=kb^j$ as $j$ successive multiplications by $b$ starting from $m=k$, with successive remainders $r_i$ given by the base-$b$ digits of $r$ ($r_0=a_0$ and $r_i=br_{i-1}+d_i$). At each step Theorem~\ref{thm:zero} gives $\delta_i\in\{1,2\}$, and $\delta_i=2$ requires $R=0$, so $\delta_i=1$ because $R\ne0$. Summing the $j$ steps over the base-block value of Proposition~\ref{prop:copbase} gives the formula. Thus for $R\ne0$ the only dependence on $r$ beyond the $j$ forced steps is through $E_0(k,a_0)$.
\end{proof}

\subsection{The chain at residue zero}

Let $R=0$. Step $i$ ($1\le i\le j$) of the chain from $k$ to $kb^j$ has current modulus $m_0=kb^{i-1}$, previous remainder $r_{\mathrm{prev}}=\lfloor r/b^{j-i+1}\rfloor$, and new remainder $r'=br_{\mathrm{prev}}+d_0=\lfloor r/b^{j-i}\rfloor=:r_i$, where $d_0$ is the corresponding digit of $r$. By Theorem~\ref{thm:zero} with $y_1=1$ (valid since $\chi(1)=0$), the increment $\delta_i$ equals $2$ if and only if $r'<m_0$, $\C_T(r')\ne\C_T(r'+m_0b)$ and $|\C_T(r')|\ge2$, where $T=T(m_0,r_{\mathrm{prev}})$ and $\C_T$ is its class as a set of triples $\pi_{m_0}$. If $r'\ge m_0$ then $\delta_i=1$ by Theorem~\ref{thm:zero}. The cases $r'=0$ and $1\le r'<m_0$ are Proposition~\ref{prop:copzerochain} and Proposition~\ref{prop:copchain}.

\begin{proposition}[Chain steps with $r'\ge1$]\label{prop:copchain}
Let $R=0$, $m_0=kb^h$ with $\gcd(k,b)=1$, $1\le r'<m_0$, $r'=br_{\mathrm{prev}}+d_0$, and $T=T(m_0,r_{\mathrm{prev}})$. Write $s=s_{m_0}(r')$ as in Lemma~\ref{lem:copbridge}.
\begin{enumerate}
\item If $s_{m_0}(r')$ exists (equivalently, $r'$ is not a proper nonzero prefix of $k$), then $|\C_T(r')|\ge2$, and $\C_T(r')=\C_T(r'+m_0b)$ if and only if $s\equiv M-1\pmod M$. Hence $\delta=2$ if and only if $s\not\equiv M-1\pmod M$.
\item If $s_{m_0}(r')$ does not exist ($r'$ is a proper nonzero prefix of $k$), then $\C_T(r')=\{\pi_{m_0}(r')\}=\{(r',1,0)\}$, so $|\C_T(r')|=1$ and $\delta=1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The band $s$ gives the same layer computations as in Proposition~\ref{prop:copmerge}, with $m_0$ in place of $k$: for $\ell\ge s$ the value $\Delta=\ell-\operatorname{len}_b(u)$ is constantly $s$ on long layers, where $u=\lfloor(r'b^\ell+e)/m_0\rfloor$; for $\ell<s$ the whole layer satisfies $r'b^\ell+e<(r'+1)b^\ell\le m_0/b<m_0$, so $u=0$ and $\Delta=\ell$. Lemma~\ref{lem:copsuffix} applies verbatim with modulus $m_0$.

For $|\C_T(r')|\ge2$, choose $t\ge0$ with $t+s\equiv0\pmod M$ and put $N_1=r'+b^tm_0$. Then $\pi_{m_0}(N_1)=(r',0,t\bmod M)\ne(r',1,0)=\pi_{m_0}(r')$. On long layers the conditions from $N_1$ and from $r'$ are $z(u)+s+t\equiv0$ and $z(u)\equiv0$, which agree since $s+t\equiv0$. On short layers $\ell<s$ no suffix hits the residue $r_{\mathrm{prev}}$ from either side: a hit would require $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor=r'$, but $\ell=0$ would require $r_{\mathrm{prev}}=r'=br_{\mathrm{prev}}+d_0$, possible only for $r'=0$, and $\ell\ge1$ gives $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor\le r_{\mathrm{prev}}/b<br_{\mathrm{prev}}\le br_{\mathrm{prev}}+d_0=r'$ if $r_{\mathrm{prev}}\ge1$ (with value $0<r'$ when $r_{\mathrm{prev}}=0$). Hence $Q_{N_1}=Q_{r'}$ and $|\C_T(r')|\ge2$. This construction uses only the two representatives, not the main-class count of the base block, so it applies at every $m_0=kb^h$.

For the class comparison, put $N_B=r'+m_0b$, so $\pi_{m_0}(N_B)=(r',0,1)$ because $\lfloor N_B/m_0\rfloor=b$ and $\chi(b)=1$. The conditions are $z(u)+\Delta+1\equiv0$ from $N_B$ and $z(u)\equiv0$ from $r'$. On long layers $\Delta=s$, so the sides agree if and only if $s+1\equiv0\pmod M$; if $s\not\equiv M-1$, a long-layer suffix with $z(u)\equiv0$, supplied by Lemmas~\ref{lem:copsuffix} and~\ref{lem:copaligned} at large $\ell$, separates them. If $s\equiv M-1$, long layers agree and short layers are empty from both sides by the chain argument above, so the quotients are equal. Combined with $|\C_T(r')|\ge2$ and Theorem~\ref{thm:zero}, $\delta=2$ if and only if $s\not\equiv M-1\pmod M$.

(ii) Now $r'$ is a proper nonzero prefix of $k$, so $s_{m_0}(r')$ does not exist by Lemma~\ref{lem:copbridge}. Write $t_0=-e_k(r')\ge1$. We repeat the long-layer argument of Proposition~\ref{prop:copproper} with $m_0=kb^h$ in place of $k$. For $\ell\ge h+t_0+1$ put $B=b^{\ell-h-t_0}$; with $c_1=r'b^{t_0}/k$ and $c_2=(r'+1)b^{t_0}/k$ as there, every $e<b^\ell$ gives $V/m_0=(r'b^\ell+e)/(kb^h)\in[c_1B,c_2B)$ for $V=r'b^\ell+e$, and $u=\lfloor V/m_0\rfloor$ satisfies $\operatorname{len}_b(u)\in\{\ell-h-t_0,\ell-h-t_0+1\}$, that is, $\Delta=\ell-\operatorname{len}_b(u)\in\{h+t_0-1,h+t_0\}$. By Lemma~\ref{lem:copsuffix} the values of $u$ hitting the residue $r_{\mathrm{prev}}$ meet each of the two bands in at least $(1-c_1)B-2$ and $(c_2-1)B-2$ integers respectively, both tending to infinity; for $\ell$ large, Lemma~\ref{lem:copaligned} gives in each band a value $u$ with $z(u)\equiv0\pmod M$, realized by a unique $e$. Call such an $(\ell,e)$ a hitting suffix with $z(u)\equiv0$. Since $r'$ is transient for $m_0$, these suffixes lie in $Q_{r'}$, one in each band.

We show $Q_N\ne Q_{r'}$ for every prefix value $N\ne r'$, so $\C_T(r')$ is a singleton. If $N\not\equiv r'\pmod k$, take a hitting suffix with $z(u)\equiv0$ from the first paragraph. Since $(Nb^\ell+e)-V=(N-r')b^\ell$, divisibility by $m_0=kb^h$ would give $k\mid(N-r')b^\ell$ and hence $k\mid N-r'$ by $\gcd(k,b)=1$, a contradiction; so the suffix is outside $Q_N$. If $N\equiv r'\pmod k$ and $N\ne r'$, write $N=r'+ck$ with $c\ge1$. For $\ell\ge h$ the two sides have the same residues, and $\lfloor(Nb^\ell+e)/m_0\rfloor=cb^{\ell-h}+u$ with $u<b^{\ell-h}$ because $V<(r'+1)b^\ell\le kb^\ell$; Lemma~\ref{lem:concat} gives $z(cb^{\ell-h}+u)=z(u)+\Delta+K_N$ where $K_N=z(c)-h$. Thus on hitting suffixes the condition in $Q_{r'}$ is $z(u)\equiv0$ and in $Q_N$ is $z(u)\equiv-(\Delta+K_N)$. The two bands have adjacent values of $\Delta$ and $M\ge2$, so some band has $\Delta+K_N\not\equiv0$; a hitting suffix with $z(u)\equiv0$ in that band lies in $Q_{r'}$ but not in $Q_N$. This covers transient and main representatives alike. Hence $|\C_T(r')|=1$, and Theorem~\ref{thm:zero} gives $\delta=1$ since $\delta=2$ would require $|\C_T(r')|\ge2$. The argument uses only long layers and $\gcd(k,b)=1$, not the chain condition or the value of $r_{\mathrm{prev}}$.
\end{proof}

\begin{proposition}[The chain step $r'=0$]\label{prop:copzerochain}
Let $R=0$, let $m_0\ge1$ be arbitrary, and consider a chain step with $r_{\mathrm{prev}}=0$ and $r'=0$. Then $\C_T(0)=\{(0,1,0)\}$ for $T=T(m_0,0)$, and $\delta=1$.
\end{proposition}
\begin{proof}
The empty suffix lies in $Q_0$ because $0\in T$. A main triple $(\mathrm{res},0,x)$ with $\mathrm{res}\ne0$ has representative $N=ym_0+\mathrm{res}$, $y\ge1$, outside $T$, so the empty suffix separates it from $Q_0$; the same applies to transient triples $(\mathrm{res},1,0)$ with $\mathrm{res}\ne0$. A main triple $(0,0,x)$ with $x\ne0$ has representative $N=ym_0$ with $\chi(y)=x\ne0$, also outside $T$. It remains the main triple $(0,0,0)$: take the all-zero suffix $0^\ell$, which lies in $Q_0$ for every $\ell$ since the final value from $0$ is $0\in T$. From a representative $N=ym_0$ with $\chi(y)=0$, for instance $y=1$, the final quotient is $yb^\ell$ with membership $[\chi(yb^\ell)\equiv0]=[\ell\equiv0\pmod M]$ by Lemma~\ref{lem:concat}; at $\ell=1$ (using $M\ge2$) this is false while the $Q_0$ side is true. Hence no other reachable triple shares the class of $0$, and Theorem~\ref{thm:zero} gives $\delta=1$. The argument uses only representatives and the empty and all-zero suffixes, so it needs no main-class counting and no coprimality.
\end{proof}

\begin{proposition}[No blocking along the chain]\label{prop:copnoblock}
Let $R=0$, $1\le r'<m_0$ and $r'=br_{\mathrm{prev}}+d_0$, with $T=T(m_0,r_{\mathrm{prev}})$. Then no Proposition~\ref{prop:copmerge}-type block occurs: there is no $\ell<s$ (and no proper-prefix layer $\ell=t_0$ block) with $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor=r'$ and the bracket inequality of Proposition~\ref{prop:copmerge}.
\end{proposition}
\begin{proof}
At $\ell=0$ the condition would be $r_{\mathrm{prev}}=r'$, forcing $r_{\mathrm{prev}}=d_0=0$ and $r'=0$, contrary to $r'\ge1$. At $\ell\ge1$, $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor\le r_{\mathrm{prev}}/b<br_{\mathrm{prev}}\le r'$ if $r_{\mathrm{prev}}\ge1$, and the left side is $0<r'$ if $r_{\mathrm{prev}}=0$. The proper-prefix layer $\ell=t_0\ge1$ is excluded by the same inequality. Hence every chain step is unblocked, and on the chain the block criterion of the base block degenerates to the pure band criterion.
\end{proof}

\begin{proposition}[Bridge to the $\Phi_0$ criterion]\label{prop:copphi}
In step $i$ of the $R=0$ chain, with $d=j-i$, $r'=s_d=\lfloor r/b^d\rfloor$ and $m_0=kb^{i-1}$, one has $\delta_i=2$ if and only if $s_d\ge1$, $s_d$ is not a proper nonzero prefix of $k$, and $\Phi_0(d,s_d)$ holds.
\end{proposition}
\begin{proof}
By Propositions~\ref{prop:copchain} and~\ref{prop:copzerochain} and Theorem~\ref{thm:zero}, $\delta_i=2$ if and only if $s_d\ge1$, $r'<m_0$, the band $s_{m_0}(r')$ exists, and $s_{m_0}(r')\not\equiv M-1\pmod M$. By Lemma~\ref{lem:copbridge}, the band exists if and only if $s_d$ is not a proper nonzero prefix of $k$, and then $s_{m_0}(r')=h-e_k(s_d)$ with $h=i-1=j-d-1$; this includes the branch $s_d\ge k$, where $e_k(s_d)\ge1$ and the band exists by the first case of Lemma~\ref{lem:copbridge}. The congruence condition becomes $j-d-1-e_k(s_d)\not\equiv M-1\pmod M$, that is, $j-d-e_k(s_d)\not\equiv0\pmod M$, which is $\Phi_0(d,s_d)$. The remaining cases give $\delta_i=1$ and match the negation of the displayed conditions: $s_d=0$ is Proposition~\ref{prop:copzerochain} when also $r'=0$; a proper prefix is Proposition~\ref{prop:copchain}(2); and if $r'\ge m_0$ then $kb^{j-d-1}\le s_d<kb^{j-d}$, so $e_k(s_d)=j-d$ and the $\Phi_0$ expression is $0$, while Theorem~\ref{thm:zero} gives $\delta_i=1$.
\end{proof}

\subsection{Assembly}

\begin{lemma}[The top term vanishes]\label{lem:coptop}
The summand at $d=\operatorname{len}_b(m)-1=L+j-1$ in Theorem~\ref{thm:coprime} never contributes: $s_{L+j-1}$ is either $0$, a proper nonzero prefix of $k$, or makes $\Phi_R$ false.
\end{lemma}
\begin{proof}
Write $s_{\mathrm{top}}=s_{L+j-1}=\lfloor r/b^{L+j-1}\rfloor$ and $a=\lfloor k/b^{L-1}\rfloor$, the leading digit of $k$, so $1\le a<b$. First let $L\ge2$. Since $r<kb^j<b^{L+j}$, we have $s_{\mathrm{top}}<b$; if $s_{\mathrm{top}}=0$ there is no contribution. Otherwise $s_{\mathrm{top}}\le a$, because $\lfloor r/b^{L+j-1}\rfloor\le\lfloor(kb^j-1)/b^{L+j-1}\rfloor\le\lfloor k/b^{L-1}\rfloor=a$. The key inequality is the strict $ab^{L-1}<k$: from $a=\lfloor k/b^{L-1}\rfloor$ we have $ab^{L-1}\le k$, and equality would give $b^{L-1}\mid k$, hence $b\mid k$ since $L-1\ge1$, contrary to $\gcd(k,b)=1$.

If $s_{\mathrm{top}}=a$, then $s_{\mathrm{top}}=\lfloor k/b^{L-1}\rfloor$ is a proper nonzero prefix by Lemma~\ref{lem:prefix-equiv}(A) with $t=L-1$, so the non-prefix condition fails. If $s_{\mathrm{top}}<a$, we claim $t_0:=-e_k(s_{\mathrm{top}})=L-1$. Indeed $s_{\mathrm{top}}\,b^{L-1}\le(a-1)b^{L-1}<ab^{L-1}<k$, so $t_0\ge L-1$; and $s_{\mathrm{top}}\,b^{t_0}<k<b^L$ with $s_{\mathrm{top}}\ge1$ gives $t_0<L$. Hence $e_k(s_{\mathrm{top}})=-(L-1)$. For $R\ne0$ the $\Phi_R$ expression is $(d-j)+e_k(s_{\mathrm{top}})=(L-1)-(L-1)=0\not\equiv R$; for $R=0$ it is $j-d-e_k(s_{\mathrm{top}})=(1-L)+(L-1)=0\equiv0$, so the required $\not\equiv0$ fails. Both branches contribute $0$.

If $L=1$, then $1\le k<b$ and $d=j$, so $s_{\mathrm{top}}=\lfloor r/b^j\rfloor\le k-1$; if $s_{\mathrm{top}}\ge1$ then $s_{\mathrm{top}}\,b\ge b>k$, so $e_k(s_{\mathrm{top}})=0$, and there are no proper prefixes. Both branches of $\Phi_R$ are again false: $(d-j)+e_k(s_{\mathrm{top}})=0\not\equiv R$ for $R\ne0$, and $j-d-e_k(s_{\mathrm{top}})=0$ for $R=0$. The case $k=1$ is included ($s_{\mathrm{top}}=0$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coprime}]
Let $R\ne0$. By Proposition~\ref{prop:copred}, $\sco_b(T(m,r))=kM+L+E_0(k,a_0)+j$ with $a_0=\lfloor r/b^j\rfloor$. Reindex the layers counted by $E_0$ in Proposition~\ref{prop:copbase}: layer $\ell\in[0,L-2]$ contributes if and only if $\mathrm{res}_\ell=\lfloor a_0/b^\ell\rfloor>0$, $\mathrm{res}_\ell$ is in a band, and $[\ell-s\equiv R]\ne[R=0]$, where $s=-e_k(\mathrm{res}_\ell)$ by Corollary~\ref{cor:bandindex}. Since $1\le \mathrm{res}_\ell<k$, Lemma~\ref{lem:copbands} identifies band membership with non-membership in the proper-prefix set. The condition $\ell<t_0=s$ needs no separate mention: $\mathrm{res}_\ell b^\ell\le a_0<k$ and the maximality of $s$ give $\ell\le s$, and $\ell=s$ makes the bracket inequality false since both sides are $[0\equiv R]=[R=0]$. Putting $d=j+\ell$ gives $s_d=\lfloor r/b^d\rfloor=\mathrm{res}_\ell$, and because $R\ne0$ the bracket inequality is $[\ell-s\equiv R]$, that is, $(d-j)+e_k(s_d)\equiv R\pmod M$, which is $\Phi_R$. The layers reach only $d\le L+j-2$; the top index $d=L+j-1$ contributes $0$ by Lemma~\ref{lem:coptop}. Since $L+j=\operatorname{len}_b(m)$, this is the displayed formula for $R\ne0$.

Let $R=0$. The base block gives $\sco_b(T(k,a_0))=kM+L+E_0(k,a_0)$, where now the layer condition is $[\ell-s\not\equiv0]$. The chain from $k$ to $kb^j$ adds $\sum_{i=1}^j\delta_i$ with $\delta_i=1+\varepsilon_i$, and Proposition~\ref{prop:copphi} says $\varepsilon_i=1$ if and only if $s_d\ge1$, $s_d$ is not a proper nonzero prefix, and $\Phi_0(d,s_d)$, for $d=j-i$. The base-block layers correspond to $d=j+\ell$, where $\Phi_0$ reads $j-d-e_k(s_d)\not\equiv0$, that is, $-\ell-e_k(\mathrm{res}_\ell)\not\equiv0$, equivalently $\ell-s\not\equiv0$, the same condition as in $E_0$. The two parts therefore merge into a single sum over $d\in[0,\operatorname{len}_b(m)-2]$, and Lemma~\ref{lem:coptop} extends the range to $d\le\operatorname{len}_b(m)-1$ with zero top contribution. This is the displayed formula for $R=0$.
\end{proof}

\begin{corollary}[Minimum over residues]\label{cor:copmin}
$\min_{0\le r<m}\sco_b(T(m,r))=kM+\operatorname{len}_b(m)$, attained at $r=0$.
\end{corollary}
\begin{proof}
The extra summand in Theorem~\ref{thm:coprime} is a count, hence nonnegative, and at $r=0$ every $s_d$ is $0$, so the count is $0$.
\end{proof}

\begin{corollary}[Degeneration to the power family]\label{cor:copdeg}
For $k=1$, Theorem~\ref{thm:coprime} reduces to Theorem~\ref{thm:powclosed}.
\end{corollary}
\begin{proof}
If $k=1$ then $L=1$ and $m=b^j$. The interval $[1,k-1]$ is empty, so there are no proper nonzero prefixes, and for $s\ge1$ the defining inequalities $b^{e-1}\le s<b^e$ give $e_1(s)=\operatorname{len}_b(s)$. For $R\ne0$ only $d=j$ occurs, and $s_j=\lfloor r/b^j\rfloor=0$, so the count is $0$ and the value is $M+\operatorname{len}_b(m)=M+1+j$. For $R=0$ the sum runs over $d=0,\dots,j$ with $\Phi_0$ given by $j-d-\operatorname{len}_b(s_d)\not\equiv0\pmod M$. If $r\ge1$ and $p$ is the position of the first nonzero digit in the $j$-digit zero-padded expansion of $r$, then for $d\le j-p$ one has $\operatorname{len}_b(s_d)=j-d-p+1$, so $j-d-\operatorname{len}_b(s_d)=p-1$ independently of $d$, and $s_d\ge1$ holds for exactly $\operatorname{len}_b(r)=j-p+1$ values of $d$. Hence the count is $\operatorname{len}_b(r)$ when $M\nmid(p-1)$, that is, when $M\nmid(j-\operatorname{len}_b(r))$, and $0$ otherwise; at $r=0$ it is $0$. This is Theorem~\ref{thm:powclosed} (Lean \texttt{sc\_pow\_zero\_digit}).
\end{proof}

\section{The aligned noncoprime case}\label{sec:ncaligned}

In this section $c=0$. Fix $b\ge2$, $M\ge2$ and $0\le R<M$, write $z(n)=|\rep_b(n)|_0$ for the number of zeros in the base-$b$ expansion of $n$ (with $z(0)=0$), so that $\chi(n)=z(n)\bmod M$, and put $T(m,r)=mX_{b,0,M,R}+r$ for $m\ge1$ and $0\le r<m$. Write $m=kb^j$ where $j=v_b(m)\ge0$ and $b\nmid k$. Section~\ref{sec:coprime} treated the case $\gcd(k,b)=1$. Here we treat the aligned noncoprime case
\[
  \gcd(k,b)>1,\qquad B:=B_b(k)=\prod_{p\mid b}p^{v_p(k)}>1,\qquad B\mid b .
\]
For $p\mid b$ we have $v_p(K_0)=0$ for $K_0=k/B$, so $\gcd(K_0,b)=1$. Put $u_1=b/B\in\Z_{\ge1}$, $L=\operatorname{len}_b(k)$, $a_0=\lfloor r/b^j\rfloor$, and in this section write $c=\lfloor k/b\rfloor$; the counted digit is $0$ throughout the section. The proof follows Theorem~\ref{thm:zero} as in Section~\ref{sec:coprime}: the base block $m=k$ is counted first, then the case $R\ne0$ is reduced to it, and the chain from $k$ to $kb^j$ at $R=0$ is decided at each step. The main differences from Section~\ref{sec:coprime} are marked where they occur: coprimality is used in that section to separate distinct residues modulo $k$, and here separation holds only modulo $K_0$, with the $B$ layers over a class modulo $K_0$ counted by a window; and the band characterization of Theorem~\ref{thm:coprime} is replaced below by the stair notion of the stair paragraph below, whose complement is still the set of proper prefixes but is proved without coprimality.

For $\kappa\ge2$ and $1\le\mathrm{res}<\kappa$ say that $s\ge0$ is a \emph{stair} of $\mathrm{res}$ at $\kappa$ if
\[
  (\mathrm{res}+1)b^s\le\kappa\le \mathrm{res}\,b^{s+1}.
\]
Write $s_\kappa(\mathrm{res})$ for the stair at $\kappa$ when it exists. For $\kappa=k$ write $s(\mathrm{res})$. The stair is unique when it exists (Lemma~\ref{lem:ncalignedunique}). In the Lean statement file the same function is \texttt{stairH}.

For $0\le\mathrm{rr}<k$ define the staircase count
\[
  E_R(\mathrm{rr})=\#\{\ell\in[0,L-2]:\ \mathrm{res}_\ell:=\lfloor\mathrm{rr}/b^\ell\rfloor\ge1,\
  \mathrm{res}_\ell\text{ has a stair }s(\mathrm{res}_\ell)\text{ at }k,\
  \Phi^{\mathrm{base}}_R(\ell,\mathrm{res}_\ell)\},
\]
where $\Phi^{\mathrm{base}}_0$ is $(\ell-s)\not\equiv0\pmod M$ and $\Phi^{\mathrm{base}}_R$ for $R\ne0$ is $(\ell-s-R)\equiv0\pmod M$. Define the base quantity $\mathrm{base}_0(b,M,R,k,a_0)$ by: if $L=1$, it is $M(K_0+1)+2-[a_0=0]-[B=2\wedge2a_0=k]$ for every $R$; if $L\ge2$ and $R=0$, it is $M(K_0+1)+L+E_0(a_0)$; if $L\ge2$ and $R\ne0$, it is $M(K_0+1)+L+E_R(a_0)-[a_0\in\mathrm{Spec}]$, where
\[
  \mathrm{Spec}=\{c\}\cup(\{c+K_0\}:B=2\wedge c+K_0<k)\cup(\{a_0\}:E_R(a_0)\ge1).
\]
Here $(A:P)$ denotes $A$ if $P$ holds and $\varnothing$ otherwise, and $[P]$ is the Iverson bracket.
In the Lean statement file these are \texttt{eCountH} and \texttt{baseH}.

\begin{theorem}[Closed form in the aligned noncoprime case]\label{thm:ncaligned}
Let $b\ge2$, $M\ge2$, $0\le R<M$, $m\ge1$ and $0\le r<m$, and write $m=kb^j$ with $j=v_b(m)$ and $b\nmid k$. Assume $\gcd(k,b)>1$ and $B_b(k)\mid b$. With $B$, $K_0$, $u_1$, $L$, $a_0$ and $c$ as above, and $r_i=\lfloor r/b^{j-i}\rfloor$ and $m_0=kb^{i-1}$ for $1\le i\le j$:
\begin{enumerate}
\item[(1)] (base block, $j=0$) $\sco_b(T(k,a_0))=\mathrm{base}_0(b,M,R,k,a_0)$, in the three branches above; the $L=1$ branch has the same form for $R=0$ and $R\ne0$.
\item[(2)] ($R\ne0$) $\sco_b(T(kb^j,r))=\mathrm{base}_0(b,M,R,k,a_0)+j$.
\item[(3)] ($R=0$) $\sco_b(T(kb^j,r))=\mathrm{base}_0(b,M,0,k,a_0)+j+\sum_{i=1}^j\varepsilon_i$, where $\varepsilon_i=1$ if and only if $0<r_i<m_0$ and ($r_i$ has a stair $s$ at $m_0$ with $s\not\equiv M-1\pmod M$, or $r_i=c$).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:ncaligned} is proved on paper in this section and formalized in Lean~4 (Section~\ref{sec:lean}).

\subsection{Preliminary stairs}

\begin{lemma}[Uniqueness]\label{lem:ncalignedunique}
Let $\kappa\ge2$ and $1\le\mathrm{res}<\kappa$. There is at most one $s\ge0$ with $(\mathrm{res}+1)b^s\le\kappa\le\mathrm{res}\,b^{s+1}$. Such an $s$ satisfies $\mathrm{res}\,b^s<\kappa\le\mathrm{res}\,b^{s+1}$.
\end{lemma}
\begin{proof}
Suppose $s<s'$ both satisfy the two inequalities. From $\kappa\le\mathrm{res}\,b^{s+1}$ and $(\mathrm{res}+1)b^{s'}\le\kappa$ we get $(\mathrm{res}+1)b^{s'}\le\mathrm{res}\,b^{s+1}$, hence $(\mathrm{res}+1)/\mathrm{res}\le b^{s+1-s'}\le1$ since $s'\ge s+1$, contradicting $(\mathrm{res}+1)/\mathrm{res}>1$. If $\mathrm{res}\,b^s=\kappa$, the left inequality gives $(\mathrm{res}+1)b^s\le\mathrm{res}\,b^s$, which is impossible. Neither step uses coprimality.
\end{proof}

For $s\ge1$ let $e_k(s)$ be the unique integer with $kb^{e_k(s)-1}\le s<kb^{e_k(s)}$, as in Section~\ref{sec:coprime}, and put $t_0(s)=-e_k(s)$ for $1\le s<k$. Thus $sb^{t_0}<k\le sb^{t_0+1}$.

\begin{lemma}[Proper prefixes have no stair]\label{lem:ncalignedprefix}
Let $1\le t<L$ and $p_t=\lfloor k/b^t\rfloor\ge1$. Then $p_t$ has no stair at $k$.
\end{lemma}
\begin{proof}
Suppose $p_t$ has a stair $s$ at $k$: $(p_t+1)b^s\le k\le p_tb^{s+1}$. Also $p_tb^t\le k<(p_t+1)b^t$. If $s\ge t$ then $(p_t+1)b^s\ge(p_t+1)b^t>k$, contradicting the left inequality. If $s<t$ then $p_tb^{s+1}\le p_tb^t\le k\le p_tb^{s+1}$, so $p_tb^{s+1}=k$. Hence $b^{s+1}\mid k$ and $p_t=k/b^{s+1}$. Since $s+1\le t$ and $p_t=\lfloor k/b^t\rfloor\le k/b^t$, we get $b^{s+1}\ge b^t$, so $s+1\ge t$ and therefore $s+1=t$ and $b^t\mid k$. As $t\ge1$ this gives $b\mid k$, contrary to the decomposition $m=kb^j$. Only $b\nmid k$ is used.
\end{proof}

The converse direction of Lemma~\ref{lem:copbands} fails without coprimality: a residue without a stair need not differ from a proper prefix in the way Lemma~\ref{lem:prefix-equiv}(B) describes, and the complement of the union of the bands is not $k-L$ in general. What survives is Lemma~\ref{lem:ncalignednostair} below, proved from the definition of $t_0$ alone. The counting is therefore redone in Propositions~\ref{prop:ncalignedwindow} and~\ref{prop:ncalignedcount} through the window, not through a band partition.

\begin{lemma}[Stairs at a saturated modulus]\label{lem:ncalignedbridge}
Let $m_0=kb^h$ with $h\ge0$ and $1\le r'<m_0$.
\begin{enumerate}
\item[(i)] If $r'\ge k$, then $r'$ has a stair at $m_0$ and $s_{m_0}(r')=h-e_k(r')$.
\item[(ii)] If $1\le r'<k$ and $r'$ has a stair $s_k(r')$ at $k$, then $r'$ has a stair at $m_0$ and $s_{m_0}(r')=h+s_k(r')=h-e_k(r')$.
\item[(iii)] If $1\le r'<k$ and $r'$ is a proper prefix of $k$, then $r'$ has no stair at $m_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Here $e_k(r')\ge1$ and $e_k(r')\le h$ because $r'<kb^h$. From $kb^{e_k(r')-1}\le r'<kb^{e_k(r')}$, multiplied by $b^{h-e_k(r')}$, we get $r'b^{h-e_k(r')}<m_0\le r'b^{h-e_k(r')+1}$, and $(r'+1)b^{h-e_k(r')}\le kb^{e_k(r')}b^{h-e_k(r')}=m_0$, with equality allowed. Hence $r'$ has the stair $h-e_k(r')$ at $m_0$, unique by Lemma~\ref{lem:ncalignedunique}. This branch is the same computation as the first branch of Lemma~\ref{lem:copbridge} and uses no coprimality.
(ii) The stair inequalities $(r'+1)b^{s_k}\le k\le r'b^{s_k+1}$, multiplied by $b^h$, give $(r'+1)b^{s_k+h}\le m_0\le r'b^{s_k+h+1}$.
(iii) Suppose $r'$ had a stair $s_{m_0}$ at $m_0$. If $s_{m_0}<h$ then $r'b^{s_{m_0}+1}\le r'b^h<kb^h=m_0$, contradicting $m_0\le r'b^{s_{m_0}+1}$ because $r'<k$. Hence $s_{m_0}\ge h$, and dividing the stair inequalities by $b^h$ gives a stair $s_k=s_{m_0}-h$ of $r'$ at $k$, contradicting Lemma~\ref{lem:ncalignedprefix}.
\end{proof}

\begin{corollary}[Band index]\label{cor:ncalignedband}
If $1\le r'<k$ and $r'$ has a stair $s_k(r')$ at $k$, then $s_k(r')=-e_k(r')$.
\end{corollary}
\begin{proof}
As in Corollary~\ref{cor:bandindex}, $t_0=-e_k(r')$ is the largest exponent with $r'b^{t_0}<k$, and the stair gives $r'b^{s_k}<k\le r'b^{s_k+1}$ by Lemma~\ref{lem:ncalignedunique}; the two determine the exponent, so $s_k=t_0$.
\end{proof}

\begin{lemma}[Residues without a stair]\label{lem:ncalignednostair}
Assume $b\nmid k$. For $1\le\mathrm{res}<k$, $\mathrm{res}$ has no stair at $k$ if and only if $\mathrm{res}=\lfloor k/b^t\rfloor$ for some $1\le t<L$.
\end{lemma}
\begin{proof}
The forward implication is Lemma~\ref{lem:ncalignedprefix}. Conversely let $\mathrm{res}$ have no stair and put $t_0=-e_k(\mathrm{res})\ge0$, so $\mathrm{res}\,b^{t_0}<k\le\mathrm{res}\,b^{t_0+1}$. A stair of $\mathrm{res}$ would have to equal $t_0$ by the argument of Corollary~\ref{cor:ncalignedband}, and its left inequality is $(\mathrm{res}+1)b^{t_0}\le k$. Its failure gives $k<(\mathrm{res}+1)b^{t_0}$, hence $\lfloor k/b^{t_0}\rfloor=\mathrm{res}$. Also $t_0\ge1$, since $t_0=0$ would give $\mathrm{res}=k$, and $t_0<L$ since $\mathrm{res}\,b^{t_0}<k<b^L$. Thus $\mathrm{res}$ is a proper prefix. The proof uses only the definition of $t_0$; it never uses the implication (A) implies (B) of Lemma~\ref{lem:prefix-equiv}, which is the direction that fails without coprimality.
\end{proof}

Fix now $b\ge2$, $k\ge2$ with $b\nmid k$, $\gcd(k,b)>1$, $B=B_b(k)>1$ and $B\mid b$. Write $\mathrm{res}=\alpha K_0+\beta$ with $0\le\beta<K_0=k/B$ and $0\le\alpha<B$, that is, $\beta=\mathrm{res}\bmod K_0$ and $\alpha=\lfloor\mathrm{res}/K_0\rfloor$. Put $g_\beta(d)=\lfloor(\beta b+d)/k\rfloor$ for $0\le d<b$ and $I_\beta=\{g_\beta(d):0\le d<b\}$. Call $\beta$ crossing if $I_\beta$ contains $0$ and a positive integer.

\begin{lemma}[The unique crossing layer]\label{lem:ncalignedlayers}
\begin{enumerate}
\item[(i)] Exactly one layer crosses zero, namely $\beta^*=\lfloor(K_0-1)/u_1\rfloor$.
\item[(ii)] Each $I_\beta$ is the interval $[\lfloor\beta b/k\rfloor,\lfloor(\beta b+b-1)/k\rfloor]$. If $\beta<\beta^*$ then $I_\beta=\{0\}$. If $\beta>\beta^*$ then $\lfloor\beta b/k\rfloor\ge1$ and $I_\beta\subseteq[1,u_1-1]$; it may have one or several elements.
\item[(iii)] If $L\ge2$ then $I_{\beta^*}=\{0,1\}$. If $L=1$ then $I_{\beta^*}$ may have more than two values; this case is settled in Section~\ref{subsec:ncalignedLone}.
\item[(iv)] For $\beta\ne\beta^*$ and every $\alpha\in[0,B)$, the value $\mathrm{padz}(\alpha u_1+g)$ is constant in $g\in I_\beta$, where $\mathrm{padz}(q)=z(q)+1-\operatorname{len}_b(q)$ with $\operatorname{len}_b(0)=0$, so $\mathrm{padz}(0)=1$. For $\beta=\beta^*$ and $L\ge2$, with $d_\alpha=\mathrm{padz}(\alpha u_1+1)-\mathrm{padz}(\alpha u_1)$, one has $d_0=-1$ and $d_\alpha=0$ for $\alpha\ge1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The function $g_\beta$ is nondecreasing with steps at most $1$, so crossing is equivalent to $\lfloor\beta b/k\rfloor=0<\lfloor(\beta b+b-1)/k\rfloor$, that is, to $\beta b<k\le\beta b+b-1$. Writing $k=BK_0$ and $b=Bu_1$, this is $\beta u_1<K_0\le u_1(\beta+1)-1$, equivalently $K_0-1\in[\beta u_1,u_1(\beta+1)-1]$, whose unique solution is $\beta^*=\lfloor(K_0-1)/u_1\rfloor$. The right endpoint $K_0\le u_1(\beta+1)-1$ is slack by $1$ when $u_1\mid K_0$; then $\beta^*$ does not cross. But $u_1\mid K_0$ together with $u_1\mid b$ and $\gcd(K_0,b)=1$ gives $u_1=1$, that is, $B=b$, hence $b\mid k$, which is excluded.
(ii) Interval shape follows from monotonicity with steps at most $1$. If $\beta<\beta^*$ and $\beta b+b-1\ge k$, dividing by $B$ gives the crossing condition of (i), a contradiction; hence $I_\beta=\{0\}$. If $\beta>\beta^*$ then $\beta u_1\ge K_0$, so $\beta b\ge BK_0=k$ and the lower end is at least $1$; the upper end is at most $\lfloor((K_0-1)b+b-1)/k\rfloor=\lfloor u_1-1/B\rfloor=u_1-1$. At $u_1=1$ the interval $[1,u_1-1]$ is empty; this subcase gives $B=b$, hence $b\mid k$, and does not occur in our range, where $u_1\ge2$.
(iii) If $L\ge2$ then $b\le k$, so $\beta^*b+b-1\le(k-1)+b-1\le2k-2$, giving upper end at most $1$, while (i) gives $0,1\in I_{\beta^*}$.
(iv) If $\beta<\beta^*$ then $I_\beta=\{0\}$, which is trivial. If $\beta>\beta^*$ write $I_\beta=[q,q']$ with $q\ge1$. For $v=\alpha u_1+g$ with $g\in[q,q']$ we have $1\le q\le v\le(B-1)u_1+u_1-1=b-1$, so $v$ is a single nonzero digit and $\mathrm{padz}(v)=0$; hence the value is constant, whether $I_\beta$ is a singleton or not. The crossing case is the computation of Lemma~\ref{lem:ncalignedpadz}.
\end{proof}

\begin{lemma}[One-digit difference of padz]\label{lem:ncalignedpadz}
For $0\le\alpha<B$ let $d_\alpha=\mathrm{padz}(\alpha u_1+1)-\mathrm{padz}(\alpha u_1)$. Then $d_0=-1$ and $d_\alpha=0$ for $\alpha\ge1$.
\end{lemma}
\begin{proof}
For $\alpha=0$, $\mathrm{padz}(1)=0$ and $\mathrm{padz}(0)=1$, so $d_0=-1$. For $\alpha\ge1$ put $q=\alpha u_1$. Then $1\le q\le(B-1)u_1=b-u_1<b$, so $q$ is a single nonzero digit and $\mathrm{padz}(q)=0$. If $q+1<b$ then $q+1$ is also a single nonzero digit and $\mathrm{padz}(q+1)=0$. If $q+1=b$, which occurs only for $u_1=1$ and $\alpha=B-1$, a subcase excluded by $b\nmid k$ but where the computation still holds, then $\mathrm{padz}(b)=z(b)+1-2=0$. In both subcases $d_\alpha=0$.
\end{proof}

\subsection{The base block: \texorpdfstring{$j=0$}{j equals 0}}

Fix $0\le a_0<k$ and put $T=T(k,a_0)$. The prefix triple is $\pi_k(N)=(N\bmod k,[N<k],\chi(\lfloor N/k\rfloor))$ as in Section~\ref{sec:coprime}. A \emph{main} triple is $(\mathrm{res},0,x)$; a \emph{transient} triple is $(\mathrm{res},1,0)$, represented by $N=\mathrm{res}$. Write $\tau_{\mathrm{res}}=(\mathrm{res},1,0)$. The language expansion of Section~\ref{sec:coprime} uses only Lemma~\ref{lem:concat} and is unchanged: for a suffix of length $\ell$ and value $e$, with $u=\lfloor(\mathrm{res}\,b^\ell+e)/k\rfloor$, the main side $(\mathrm{res},x)$ accepts exactly when $(\mathrm{res}\,b^\ell+e)\bmod k=a_0$ and $z(u)+\ell-\operatorname{len}_b(u)+x\equiv R\pmod M$, while the transient side accepts exactly when the residue condition holds and $z(u)\equiv R\pmod M$. Every main triple is reachable (take $y=b^t$ with $t\equiv x\pmod M$ and $N=yk+\mathrm{res}$), every transient triple is reached by $N=\mathrm{res}$, and no other triple is reachable.

Write $\mathrm{res}=\alpha K_0+\beta$ as above. One step reading a digit $d$ gives, with $g=g_\beta(d)$,
\[
  \Bigl\lfloor\frac{\mathrm{res}\,b+d}{k}\Bigr\rfloor=\alpha u_1+g,\qquad
  (\mathrm{res}\,b+d)\bmod k=(\beta b+d)-kg,
\]
because $K_0b$ is divisible by $k=BK_0$ since $B\mid b$. The right hand sides depend only on $(\beta,d)$. For a suffix of length $\ell\ge1$ the same computation gives $u_\ell=\alpha u_1b^{\ell-1}+\lfloor(\beta b^\ell+e)/k\rfloor$, and the residue hit depends only on $(\beta,\ell,e)$. Put $\mathrm{padz}_\ell(w)=z(w)+\ell-\operatorname{len}_b(w)$, so $\mathrm{padz}_1=\mathrm{padz}$.

\begin{proposition}[Main classes by the padz window]\label{prop:ncalignedwindow}
Two main triples $(\mathrm{res},x)$ and $(\widetilde{\mathrm{res}},\tilde x)$ lie in the same left-quotient class if and only if $\beta=\tilde\beta$ and the window vectors
\[
  W_\beta(\alpha,x)=\bigl(x+\mathrm{padz}(\alpha u_1+g)\bigr)_{g\in I_\beta}\in(\Z/M\Z)^{I_\beta}
\]
coincide, and the acceptance bits coincide, that is, $[\mathrm{res}=a_0\wedge x=R]=[\widetilde{\mathrm{res}}=a_0\wedge\tilde x=R]$.
\end{proposition}
\begin{proof}
First, triples with $\beta\ne\tilde\beta$ never merge. Let $\ell$ be large enough that $b^\ell\ge k$ and the hitting interval of Lemma~\ref{lem:copsuffix} has length exceeding the aligned-block threshold $3b^{M-1}$ of Lemma~\ref{lem:copaligned}. On the first side choose a hitting suffix in an aligned block where the first side accepts: on the main side this uses that $\mathrm{padz}_\ell(u)-z(u)=\ell-\operatorname{len}_b(u)$ is constant inside an aligned block, so $z(u)$ ranging over all residues gives $\mathrm{padz}_\ell(u)$ ranging over all residues; on the transient side it uses $z(u)$ directly. If the quotients agreed, the second side would accept the same suffix, hence its residue would also hit $a_0$. Subtracting gives $(\mathrm{res}-\widetilde{\mathrm{res}})b^\ell\equiv0\pmod k$, so $K_0\mid(\mathrm{res}-\widetilde{\mathrm{res}})b^\ell$. Since $\gcd(K_0,b)=1$, this yields $K_0\mid\mathrm{res}-\widetilde{\mathrm{res}}$, that is, $\beta=\tilde\beta$, a contradiction. The coprimality of $K_0$ and $b$ is used only to cancel $b^\ell$ at this step. The argument $\ell=1$ is not asserted: at length $1$ both hitting sets can be empty.

Now fix $\beta=\tilde\beta$. The key identity is the concatenation increment of $\mathrm{padz}_\ell$. Split $u_\ell$ as $q_1b^{\ell-1}+w$ with $q_1=\lfloor u_\ell/b^{\ell-1}\rfloor$ and $w=u_\ell\bmod b^{\ell-1}$. The high block $q_1$ is the one-step quotient $\alpha u_1+g_\beta(d_1)$ after the first digit $d_1$ of the suffix, and $w$ depends on $(\beta,\ell,e)$ only, not on $\alpha$. If $q_1\ge1$, Lemma~\ref{lem:concat} and $\operatorname{len}_b(u_\ell)=\operatorname{len}_b(q_1)+\ell-1$ give
\[
  \mathrm{padz}_\ell(u_\ell)=\mathrm{padz}(q_1)+C_{\beta,\ell,e},\qquad C_{\beta,\ell,e}:=\ell-1-\operatorname{len}_b(w)+z(w).
\]
If $q_1=0$ then $\mathrm{padz}_\ell(u_\ell)=z(w)+\ell-\operatorname{len}_b(w)$, which equals the same expression with $\mathrm{padz}(0)=1$. Since $C_{\beta,\ell,e}$ depends only on $\beta,\ell,e$ and not on $\alpha$, it cancels in the difference, and
\[
  x+\mathrm{padz}_\ell(u_\ell)-\tilde x-\mathrm{padz}_\ell(\tilde u_\ell)
  =x+\mathrm{padz}(\alpha u_1+g)-\tilde x-\mathrm{padz}(\tilde\alpha u_1+g)
\]
holds also in the mixed case. This is exactly where the $\mathrm{padz}$ window replaces the one-step carry increment: for a main triple reading one digit, the new coordinate is $x+[carry=0]$, and $[u=0]$ agrees with $\mathrm{padz}(u)$ only at $u=0$; the concatenation increment shows that $\mathrm{padz}$, not $[u=0]$, is the quantity that propagates to longer suffixes.

If $W_\beta(\alpha,x)=W_\beta(\tilde\alpha,\tilde x)$, the displayed difference is $0$ for every suffix, and the residue hits agree since $\beta=\tilde\beta$ and $\ell\ge1$; at $\ell=0$ the acceptance bits agree by hypothesis. Hence the quotients agree.

Conversely, suppose the quotients agree and fix $g\in I_\beta$ with $g=g_\beta(E)$. Take $\ell\ge2$ with first digit $E$ fixed and the lower $\ell-1$ digits varying. The high block is $q_1=\alpha u_1+g$, independent of the lower digits, and the term $C_{\beta,\ell,e}$ in the increment formula depends only on $\beta$, $\ell$ and the low block $w$. Write a suffix with first digit $E$ as $(\ell,e)$ with $e=Eb^{\ell-1}+e'$, and put $R_E=(\mathrm{res}\,b+E)\bmod k$; then $w$ is a hitting quotient at length $\ell-1$ for residue $R_E$, and Lemma~\ref{lem:copsuffix} gives an interval of length tending to infinity. For $\ell$ large this interval contains an aligned block on which $z(w)$ ranges over all residues modulo $M$, so $C_{\beta,\ell,e}$ ranges over all residues. Choose a hitting point where the first side accepts; the second side then accepts the same suffix, and subtracting the two membership conditions gives $x+\mathrm{padz}(\alpha u_1+g)\equiv\tilde x+\mathrm{padz}(\tilde\alpha u_1+g)\pmod M$. As $g$ was arbitrary, the windows agree. The acceptance bit is read from the empty suffix.
\end{proof}

Proposition~\ref{prop:ncalignedwindow} replaces Lemma~\ref{lem:copmain}: in the coprime case the window has one coordinate $g$ depending on $\mathrm{res}$ alone and the $kM$ main triples are pairwise distinct, whereas here distinct triples in one layer $\beta$ can share a window, and the layer count is Proposition~\ref{prop:ncalignedcount}.

\begin{proposition}[Main-class count]\label{prop:ncalignedcount}
Write $a_0=\alpha_0K_0+\beta_0$. For $L\ge2$ the number of main classes is $M(K_0+1)+E_\beta$, where
\[
  E_\beta=[\beta_0\ne\beta^*]+[\beta_0=\beta^*\wedge\alpha_0\ge1\wedge B\ge3].
\]
That is, each noncrossing layer contributes $M$ classes, except the layer of $a_0$ which contributes $M+1$; the crossing layer contributes $2M$ classes, except that it contributes $2M+1$ when $a_0$ lies in it with $\alpha_0\ge1$ and $B\ge3$.
\end{proposition}
\begin{proof}
Count the labels $(\beta,W,\mathrm{acc})$ of Proposition~\ref{prop:ncalignedwindow} layer by layer. Fix $\beta$ and consider the fiber $\{(\alpha,x):0\le\alpha<B,\ x\in\Z/M\Z\}$.

Noncrossing layers ($\beta\ne\beta^*$, $L\ge2$). By Lemma~\ref{lem:ncalignedlayers}(iv), $\mathrm{padz}(\alpha u_1+g)=p_{\beta,\alpha}$ is constant in $g\in I_\beta$, so $W_\beta(\alpha,x)$ is the constant vector with value $x+p_{\beta,\alpha}$. As $x$ varies this gives all $M$ constant values, independently of $|I_\beta|$. The acceptance bit is $1$ only for $(a_0,R)$, and only when $\beta=\beta_0$. Its window value $v_0=R+p_{\beta,\alpha_0}$ is also realized by any other $\alpha_1\ne\alpha_0$ (which exists since $B\ge2$) with $x_1=v_0-p_{\beta,\alpha_1}$, and that triple has acceptance bit $0$. Hence the layer of $a_0$ contributes $M+1$ labels and every other noncrossing layer contributes $M$.

Crossing layer ($\beta^*$, $L\ge2$). Here $I_{\beta^*}=\{0,1\}$ by Lemma~\ref{lem:ncalignedlayers}(iii), and $W(\alpha,x)=(x+p_\alpha,x+p_\alpha^{(1)})$ with difference $d_\alpha\in\{-1,0\}$ by Lemma~\ref{lem:ncalignedpadz}. The values lie on two disjoint diagonals $D_{-1}$ ($\alpha=0$) and $D_0$ ($\alpha\ge1$), each with $M$ points, giving $2M$ window values. For the acceptance bit: if $\alpha_0=0$ then $v_0\in D_{-1}$ is realized only by itself, since $x$ is injective on the diagonal and the diagonals are disjoint, giving $2M$ labels; if $\alpha_0\ge1$ and $B=2$ then the only positive $\alpha$ is $\alpha_0$, so $v_0\in D_0$ is likewise realized only by itself, giving $2M$ labels; if $\alpha_0\ge1$ and $B\ge3$ then another positive $\alpha_1$ has $p_{\alpha_1}=p_{\alpha_0}=0$ by the one-digit computation of Lemma~\ref{lem:ncalignedpadz}, and $(\alpha_1,R)$ realizes $v_0$ with acceptance bit $0$, giving $2M+1$ labels. If $\beta_0\ne\beta^*$ the acceptance bit is $0$ throughout the crossing layer, giving $2M$ labels.

Summing over the $K_0$ layers gives $M(K_0+1)+E_\beta$ with $E_\beta$ as displayed. The case $L=1$ is counted separately in Section~\ref{subsec:ncalignedLone}, where the crossing layer can have more than two values.
\end{proof}

\subsection{Transient merging at the base block}

For the transient comparison the one-step window is not used. Fix $1\le\mathrm{res}<k$ and a suffix $(\ell,e)$ with $u=\lfloor(\mathrm{res}\,b^\ell+e)/k\rfloor$ and $d=\ell-\operatorname{len}_b(u)$. The transient side accepts exactly when the residue hits $a_0$ and $z(u)\equiv R\pmod M$; the main triple $(\mathrm{res},x)$ accepts exactly when the residue hits $a_0$ and $z(u)+d+x\equiv R\pmod M$. Triples with a different $\beta$ are separated by the first paragraph of the proof of Proposition~\ref{prop:ncalignedwindow}, for main and transient triples alike. Only candidates with the same $\beta$ remain. At $\ell=0$ the transient side is true exactly when $\mathrm{res}=a_0$ and $R=0$, and the main triple $(\mathrm{res}_2,x')$ is true exactly when $\mathrm{res}_2=a_0$ and $x'\equiv R\pmod M$. The case $\mathrm{res}=a_0$, $R=0$ is the accepting transient itself and is treated inside the propositions below, not as a same-residue main candidate.

\begin{proposition}[Transient at $\mathrm{res}=0$]\label{prop:ncalignedzero}
For $L\ge2$ and every $R$, $\tau_0$ merges with no main triple.
\end{proposition}
\begin{proof}
Here $\beta=0$ and $I_0=\{0\}$, since $L\ge2$ gives $k\ge b$ and $\lfloor d/k\rfloor=0$ for $d<b$. A main candidate must have $\beta=0$, by the separation paragraph. Its acceptance contribution is $[a_0=0\wedge R=0]$ on the transient side. Fix a total suffix length $T$ with $b^T\ge k$ and take $w=0^{T-\operatorname{len}_b(a_0)}\cdot\rep_b(a_0)$, of total length $T$ and value $e=a_0$. On the transient side $u=0$ and membership is $[R=0]$. On the main side with $\alpha=0$ the final quotient is $yb^T$ with $y\ge1$, and by Lemma~\ref{lem:concat} membership is $[T+x\equiv R]$, which varies with $T$. On the main side with $\alpha\ge1$ the residue quotient is $u_T=\alpha u_1b^{T-1}>0$ (here $B\mid b^T$), so the final quotient is $yb^T+u_T$, and $\mathrm{padz}_T(u_T)=z(\alpha u_1)+T-1=T-1$ since $\alpha u_1$ is a single nonzero digit; membership is $[x+T-1\equiv R]$, again varying with $T$. In both branches $T$ can be chosen arbitrarily large to separate the suffix from the transient side. The case $L=1$ is treated in Section~\ref{subsec:ncalignedLone}.
\end{proof}

\begin{lemma}[Layer equation at a stair]\label{lem:ncalignedlayer}
Let $1\le\mathrm{res}<k$. In (i) and (ii), let $\mathrm{res}$ have a stair $s$ at $k$.
\begin{enumerate}
\item[(i)] For $R=0$, the transient $\tau_{\mathrm{res}}$ merges with the same-residue main triple $(\mathrm{res},x\equiv-s)$ if and only if there is no blocking layer $\ell<s$ with $\lfloor a_0/b^\ell\rfloor=\mathrm{res}$ and $(\ell-s)\not\equiv0\pmod M$; the layer $\ell=0$ is included.
\item[(ii)] For $R\ne0$, the same-residue main triple $(\mathrm{res},x)$ has the same quotient as $\tau_{\mathrm{res}}$ if and only if $x\equiv-s\pmod M$ and there is no blocking layer $\ell\le L-2$, including $\ell=0$, with $\lfloor a_0/b^\ell\rfloor=\mathrm{res}$ and $(\ell-s-R)\equiv0\pmod M$ (the layer $\ell=L-1$ is settled in Proposition~\ref{prop:ncalignedfail}). If the $\ell=0$ layer blocks, the same-residue candidate is the accepting triple $(a_0,R)$ itself and the empty suffix already differs; merging, when it holds, comes from a different-residue companion in Proposition~\ref{prop:ncalignedmerge}(b).
\item[(iii)] If $\mathrm{res}$ has no stair at $k$, then $\tau_{\mathrm{res}}$ merges with no same-residue main triple.
\end{enumerate}
\end{lemma}
\begin{proof}
Compare the two membership conditions on a hitting suffix $(\ell,e)$: the residue condition is the same on both sides, so agreement is $[z(u)\equiv R]\iff[z(u)+d+x\equiv R]$ for every hitting $(\ell,e)$, where $d=\ell-\operatorname{len}_b(u)$. Suppose first that $\mathrm{res}$ has a stair $s$. For $\ell<s$ the stair inequality gives $(\mathrm{res}+1)b^\ell\le k/b<k$, hence $u=0$, $d=\ell$, $z(u)=0$, and the hit requires $\lfloor a_0/b^\ell\rfloor=\mathrm{res}$. For $\ell\ge s$ the endpoint estimates of Lemma~\ref{lem:ncalignedbands}(i), which use only the stair definition, give $d=s$ constantly (at $\ell=s$ this reads $u=0$ and $d=s$), and for $\ell$ large the hitting values of $u$ form an interval of length tending to infinity containing an aligned block (Lemmas~\ref{lem:copsuffix} and~\ref{lem:copaligned}), on which $z(u)$ attains every residue. Hence agreement on long layers holds if and only if $s+x\equiv0\pmod M$. On a short layer agreement for $x\equiv-s$ is $[R=0]\iff[\ell-s\equiv R]$, which is the blocking condition in (i) and (ii) with the two values of $R$. A hit requires $\lfloor a_0/b^\ell\rfloor=\mathrm{res}$, and with the right stair inequality this forces $\ell\le s$; at $\ell=s$ fine values give $[\ell-s\equiv R]=[0\equiv R]=[R=0]$, so $\ell=s$ never blocks, and the range in (ii) may be written with $\ell\le L-2$. At $s=0$ there is no short layer and $\ell=0$ belongs to the long layers with $d=0$, so the criterion degenerates to $x\equiv0$, consistently.

Suppose now that $\mathrm{res}$ has no stair. Put $t_0=-e_k(\mathrm{res})\ge0$. By Lemma~\ref{lem:ncalignedbands}(iii), for $\ell$ large both bands $d\in\{t_0-1,t_0\}$ meet the hitting interval in intervals of length tending to infinity, each containing an aligned block on which $z(u)$ attains every residue. Agreement on the two bands would require $t_0+x\equiv0$ and $(t_0-1)+x\equiv0\pmod M$ simultaneously, which is impossible. This covers $c=\lfloor k/b\rfloor$ (where $t_0=1$ and the bands are $d\in\{0,1\}$) and the prefixes $p_t$ with $t\ge2$ (where $t_0=t$) alike.
\end{proof}

\begin{lemma}[Companion at an $\ell=0$ block]\label{lem:ncalignedcompanion}
Let $R\ne0$, let $a_0\ge1$ have a stair $s$ at $k$ with $-s\equiv R\pmod M$ (so $\ell=0$ blocks), and suppose no layer $\ell\ge1$ blocks. Then $a_0+K_0<k$, that is, $\alpha_0\le B-2$, and the companion $(a_0+K_0,1-s)$ of Proposition~\ref{prop:ncalignedmerge}(b) exists; for $s=0$ it is $(a_0+K_0,0)$.
\end{lemma}
\begin{proof}
Suppose instead $\alpha_0=B-1$, so $a_0\ge(B-1)K_0=k-k/B$ and $k/a_0\le B/(B-1)$. By Corollary~\ref{cor:ncalignedband}, $s$ is the largest exponent with $a_0b^s<k$, hence $b^s<k/a_0\le B/(B-1)$. If $s\ge1$ then $b^s\ge b\ge B$, since $B\mid b$. For $B\ge3$ this gives $b^s\ge3>3/2\ge B/(B-1)$ (the ratio $B/(B-1)$ decreases in $B$, with value $3/2$ at $B=3$), a contradiction. For $B=2$ the base $b$ is even; the subcase $b=2$ is empty in our range, since $B_2(k)=2$ forces $k$ even, contradicting $b\nmid k$, so $b\ge4$ and $b^s\ge4>2=B/(B-1)$, again a contradiction. Hence $s=0$. But the $\ell=0$ block requires $-s\equiv R\pmod M$, that is, $R\equiv0$, contradicting $R\ne0$. Therefore $\alpha_0\le B-2$.
\end{proof}

\begin{lemma}[Displacement]\label{lem:ncaligneddisplace}
Let $m_0=kb^h$ with $h\ge0$, $\ell\ge h+1$, $1\le\mathrm{res}<k$, $\mathrm{res}_2=\mathrm{res}+\alpha'K_0$ with $1\le\alpha'<B$ and $\mathrm{res}_2<k$, and $a_{\mathrm{prev}}<m_0$. For a suffix $(\ell,e)$ hitting the residue from the $\mathrm{res}$ side, the same suffix hits from the $\mathrm{res}_2$ side, because the residue difference $\alpha'K_0b^\ell$ is divisible by $m_0$: indeed $b^\ell/(Bb^h)=b^{\ell-h}/B$ is an integer since $\ell-h\ge1$ and $B\mid b$. Write $u=\lfloor(\mathrm{res}\,b^\ell+e)/m_0\rfloor$ and $u_2=\lfloor(\mathrm{res}_2b^\ell+e)/m_0\rfloor$, $D=\alpha'u_1b^{\ell-h-1}$, and $\ell'=\ell-h$.
\begin{enumerate}
\item[(1)] $u_2-u=D$ exactly, with no rounding remainder, since $\alpha'K_0b^\ell=\alpha'u_1b^{\ell-h-1}m_0$. The membership difference is $x'+\mathrm{padz}_\ell(u_2)-z(u)=(x'+h)+(\delta_{\mathrm{rel}}+d_{\mathrm{rel}})$, where $\delta_{\mathrm{rel}}=\mathrm{padz}_{\ell'}(u_2)-\mathrm{padz}_{\ell'}(u)$ and $d_{\mathrm{rel}}=\ell'-\operatorname{len}_b(u)$; the absolute $d=\ell-\operatorname{len}_b(u)$ equals $d_{\mathrm{rel}}+h$.
\item[(2)] Let $t_0=-e_k(\mathrm{res})$. On carry-free hitting points the band sums $\delta_{\mathrm{rel}}+d_{\mathrm{rel}}$ are: lower band ($\operatorname{len}_b(u)=\ell'-t_0$, $t_0\ge1$) gives $t_0-1$; upper band ($\operatorname{len}_b(u)=\ell'-t_0+1$, $t_0\ge2$) gives $t_0-2$; the $t_0=1$ stair case $s=1$ has the single band $\operatorname{len}_b(u)=\ell'-1$ with $\delta_{\mathrm{rel}}=-1$ and sum $0$; the $t_0=1$ nonstair case $\mathrm{res}=c$ has the two bands $\operatorname{len}_b(u)\in\{\ell'-1,\ell'\}$, both with sum $0$ in relative terms; the $t_0=0$ stair case $s=0$ has the single band $\operatorname{len}_b(u)=\ell'$ with sum $0$ at $h=0$. On the leading-zero branch the general form $\delta_{\mathrm{rel}}=z(A)-\operatorname{len}_b(A)$ with $A=\alpha'u_1$ holds for every $\alpha'$, not only $\alpha'<B$; Proposition~\ref{prop:ncalignedtge2} uses this form at $\alpha'\ge B$. Layers with $\ell\le h$ or $\ell'\le1$ and $u=0$ are outside the band argument and are read directly in the propositions that use them.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) is the displayed identity $\alpha'K_0b^\ell=Dm_0$. For (2), $D$ moves only relative digit $\ell'-1$. On the leading-zero branch $\operatorname{len}_b(u)\le\ell'-1$, write $s_1=\ell'-1$, $A=\alpha'u_1\ge1$, so $u<b^{s_1}$ and $u_2=u+Ab^{s_1}$. By Lemma~\ref{lem:concat}, $z(u_2)-z(u)=z(A)+s_1-\operatorname{len}_b(u)$, and the length increase is $\operatorname{len}_b(A)+s_1-\operatorname{len}_b(u)$, so $\delta_{\mathrm{rel}}=z(A)-\operatorname{len}_b(A)$. For $\alpha'<B$ the number $A=\alpha'u_1$ is a single nonzero digit, hence $\delta_{\mathrm{rel}}=-1$; the same formula $z(A)-\operatorname{len}_b(A)$ holds for every $\alpha'$, which is what Proposition~\ref{prop:ncalignedtge2} uses for $\alpha'\ge B$.

On the top-digit branch $\operatorname{len}_b(u)=\ell'$, carry-freeness is checked case by case. At $h=0$ a carry would give $u_2\ge b^\ell$, contradicting the hitting bound $u_2<b^\ell$, so there is no carry and $\delta_{\mathrm{rel}}=0$. For $h\ge1$ the top branch is used only at $\mathrm{res}=c$: by Lemma~\ref{lem:ncalignedbands}(ii) every upper-band hitting point satisfies $u\le R_{\ell'}<((c+1)b^{\ell'})/k\le b^{\ell'-1}+b^{\ell'}/k<2b^{\ell'-1}$, using $c\le k/b$, $L\ge2$ giving $k>b$ (the equality $k=b$ is excluded by $b\nmid k$), and $u\ge b^{\ell'-1}$ from the band; hence the top digit $\lfloor u/b^{\ell'-1}\rfloor$ equals $1$. Adding $A=\alpha'u_1$ with $1+\alpha'u_1\le1+(B-1)u_1=b-u_1+1\le b$ gives no carry within the range, since equality $1+\alpha'u_1=b$ would force $u_1=1$ and $B=b$, hence $b\mid k$, excluded; retaining the formal value $\mathrm{padz}_1(b)=0$ would not change the difference. The two band lengths come from $t_0$ and Lemma~\ref{lem:ncalignedbands}, and adding $\delta_{\mathrm{rel}}$ and $d_{\mathrm{rel}}$ band by band gives the table. Band nonemptiness for large $\ell$ is Lemma~\ref{lem:ncalignedbands}(iii); small layers are read directly.
\end{proof}

\begin{lemma}[Hitting bands]\label{lem:ncalignedbands}
Let $1\le\mathrm{res}$, and let $e$ range over suffixes with $(\mathrm{res}\,b^\ell+e)\bmod k=a_0$, $u=\lfloor(\mathrm{res}\,b^\ell+e)/k\rfloor$.
\begin{enumerate}
\item[(i)] The values of $u$ are the interval $[L_\ell,R_\ell]$ with $L_\ell=\lceil(\mathrm{res}\,b^\ell-a_0)/k\rceil$ and $R_\ell=\lfloor((\mathrm{res}+1)b^\ell-1-a_0)/k\rfloor$. If $\mathrm{res}$ has a stair $s$ then $\ell<s$ gives $u=0$ throughout, $\ell=s$ gives $u=0$ with a hit exactly when $\lfloor a_0/b^s\rfloor=\mathrm{res}$, and $\ell>s$ gives $b^{\ell-s-1}\le u<b^{\ell-s}$.
\item[(ii)] If $\mathrm{res}=c=\lfloor k/b\rfloor$ and $\ell=1$, an $e$ hits only when $cb+e\equiv a_0\pmod k$ with at most one $e$ (the interval has length $b\le k$), and then $u=1$ when $cb+e\ge k$ and $u=0$ when $cb+e<k$. For $\ell\ge2$ the two bands $d\in\{0,1\}$ used in the proof of Lemma~\ref{lem:ncalignedlayer}(iii), where $t_0=1$ for $\mathrm{res}=c$, are nonempty for large $\ell$ by (iii); small layers, in particular $\ell=1$ and $\ell=2$ at a critical endpoint, are read directly.
\item[(iii)] If $\mathrm{res}$ has no stair at $k$ and $t_0=-e_k(\mathrm{res})$, write $c_1=\mathrm{res}\,b^{t_0}/k<1<c_2=(\mathrm{res}+1)b^{t_0}/k$ (Lemma~\ref{lem:ncalignednostair}) and $B_0=b^{\ell-t_0}$. The intersection of $[L_\ell,R_\ell]$ with each band $\operatorname{len}_b(u)\in\{\ell-t_0,\ell-t_0+1\}$ has length at least $(1-c_1)B_0-2$ and $(c_2-1)B_0-2$ respectively. Hence for $\ell$ large both intersections exceed $3b^{M-1}$ and contain aligned blocks.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The interval description is Lemma~\ref{lem:copsuffix} with $m_0=k$. The band statements are the endpoint estimates: $(\mathrm{res}+1)b^s\le k$ gives $R_\ell<((\mathrm{res}+1)b^\ell)/k\le b^{\ell-s}$, and $k\le\mathrm{res}\,b^{s+1}$ gives $L_\ell\ge\mathrm{res}\,b^\ell/k\ge b^{\ell-s-1}$.
(ii) is direct from $cb\le k<(c+1)b$.
(iii) The lower band is bounded above by $b^{\ell-t_0}$ and below by $L_\ell\ge\mathrm{res}\,b^\ell/k=c_1B_0$, giving length at least $(1-c_1)B_0-1$; the upper band is bounded below by $B_0$ and above by $R_\ell\le(\mathrm{res}+1)b^\ell/k=c_2B_0$, giving length at least $(c_2-1)B_0-1$; the two endpoint errors give the $-2$. Since $c_1,c_2$ depend only on $(b,k,\mathrm{res})$ with $c_1<1<c_2$, both lengths tend to infinity with $\ell$, and Lemma~\ref{lem:copaligned} applies for $\ell$ large. At small $\ell$ a band can be empty; for instance at $b=4$, $k=18$, $c=4$, $\ell=2$, $a_0=0$ one has $L_2=R_2=4=b^{\ell-1}$, so the lower band is empty. This is why all band arguments below are stated for large $\ell$, with $\ell=1$ read separately.

At a general modulus $m_0=kb^h$ the same statements are read at relative layer $\ell'=\ell-h$: write $e=e_1b^h+e_0$ with $e_0<b^h$; the residue hit at $m_0$ then reduces to the base statement at layer $\ell'$ with modulus $k$, since $b^h$ is absorbed into the relative length. In particular at $\ell'=1$ the hitting values satisfy $u\in\{0,1\}$: the endpoint interval for the relative quotient has length at least $1/k$ and the $e_0$ contribution shifts it by less than $1/k$, so it cannot cross an integer beyond the base interval at $\ell'=1$.
\end{proof}

\begin{proposition}[Complete merging criterion at the base block]\label{prop:ncalignedmerge}
Let $1\le\mathrm{res}<k$. Then $\tau_{\mathrm{res}}$ merges with a main triple if and only if one of the following holds:
\begin{enumerate}
\item[(a)] $\mathrm{res}$ has a stair $s$ and the same-residue triple $(\mathrm{res},x\equiv-s)$ is unblocked in the sense of Lemma~\ref{lem:ncalignedlayer};
\item[(b)] $\mathrm{res}$ has a stair $s$, $R\ne0$, the layer $\ell_0=0$ is the unique blocking layer, and $\mathrm{res}+K_0<k$; the companion $(\mathrm{res}+K_0,(1-s)\bmod M)$ lies in the class of $\tau_{\mathrm{res}}$ (for $s=0$ this is $(\mathrm{res}+K_0,0)$);
\item[(c)] $\mathrm{res}=c$, $\mathrm{res}+K_0<k$, and it is not the case that $R=0$ and ($a_0=c$ or ($B=2$ and $a_0=c+K_0$)); the companion is $(c+K_0,0)$, with the refinement in the proof that at $R=0$, $a_0=c+K_0$, $B\ge3$ the companion triple itself is accepting and the merging partners are $(c+\mu K_0,0)$ with $\mu\ge2$ and $c+\mu K_0<k$.
\end{enumerate}
Otherwise $\tau_{\mathrm{res}}$ fails.
\end{proposition}
\begin{proof}
Candidates with a different $\beta$ are excluded by Proposition~\ref{prop:ncalignedwindow}. Fix a same-$\beta$ candidate $(\mathrm{res}_2,x')$, $\mathrm{res}_2\equiv\mathrm{res}\pmod{K_0}$. For $\ell\ge1$ the residue difference $(\mathrm{res}_2-\mathrm{res})b^\ell$ is divisible by $k=BK_0$, since $B\mid b^\ell$; hence the hitting sets at $\ell\ge1$ agree on the two sides. At $\ell=0$ a hit means $\mathrm{res}_2=a_0$ on the candidate side and $\mathrm{res}=a_0$ on the transient side. Long layers are compared through Lemma~\ref{lem:ncaligneddisplace} with $h=0$.

Stair case, upward candidates. Let $s\ge1$ and $\ell>s$. By Lemma~\ref{lem:ncalignedbands}(i) the hitting band is the single band $\operatorname{len}_b(u)=\ell-s\le\ell-1$. First $\alpha(\mathrm{res})=0$: the stair inequality $(\mathrm{res}+1)b\le k$ gives $\mathrm{res}<k/b\le K_0$, since $B\le b$. Hence a same-$\beta$ candidate above is $\mathrm{res}_2=\mathrm{res}+\mu K_0$ with $1\le\mu\le B-1$, and $D=\mu u_1b^{\ell-1}$ moves only the leading-zero digit $\ell-1$. By Lemma~\ref{lem:ncaligneddisplace}(2) the band sum is $\delta+d=s-1$, so long layers force $x'\equiv1-s$. At $s=0$ the single band is $\operatorname{len}_b(u)=\ell$; at $h=0$ a carry would give $u_2\ge b^\ell$, impossible, so $\delta=0$, $d=0$, and long layers force $x'\equiv0$, which is stated separately since $1-s=1\ne0$ at $s=0$. Candidates with $\mu\ge B$ have $\mathrm{res}_2\ge k$ and are outside the triple domain.

Downward candidates at $s=0$ with $\alpha=\alpha(\mathrm{res})\ge1$. Let $\mathrm{res}_2=\mathrm{res}-\mu K_0$, $1\le\mu\le\alpha$, so $u-u_2=D=\mu u_1b^{\ell-1}$ and $\mu u_1<b$. Write $q$ for the top digit of $u$ (digit $\ell-1$). If $q>\mu u_1$ then $\delta^-=\mathrm{padz}_\ell(u_2)-\mathrm{padz}_\ell(u)=0$; if $q=\mu u_1$ then the top digit of $u_2$ vanishes, $\operatorname{len}_b(u_2)=\ell-1$, $z(u_2)=z(u)$, and $\delta^-=1$. The asymptotic hitting interval is $J=[\mathrm{res}\,b/k,(\mathrm{res}+1)b/k)$. The $q=\mu u_1$ subband is nonempty exactly when $\mu u_1<(\mathrm{res}+1)b/k$ and $\mu u_1+1>\mathrm{res}\,b/k$; the $q>\mu u_1$ subband is nonempty exactly when $(\mathrm{res}+1)b/k>\mu u_1+1$. Since $s=0$ gives $\mathrm{res}\,b/k\ge\alpha u_1\ge\mu u_1$, only these two types occur. Dividing by $u_1$ and writing $\mathrm{res}=\alpha K_0+\beta$ gives three pure types and one mixed type: (i) $\mu<\alpha$ gives $\mathrm{res}\,b/k\ge(\mu+1)u_1\ge\mu u_1+1$, with strict inequality except in a boundary subcase that still has $q\ge\mu u_1+1$; pure type $\delta^-=0$, merging partner $x'\equiv0$. (ii) $\mu=\alpha$, $\beta>\beta^*$ gives $\mathrm{res}\,b/k=\alpha u_1+\beta u_1/K_0>\alpha u_1+1$, since $\beta u_1>K_0$ (equality would give $u_1\mid K_0$, excluded as in Lemma~\ref{lem:ncalignedlayers}(i)); pure type $\delta^-=0$, partner $x'\equiv0$. (iii) $\mu=\alpha$, $\beta<\beta^*$ gives $(\mathrm{res}+1)b/k=\alpha u_1+(\beta+1)u_1/K_0<\alpha u_1+1$; pure type $\delta^-=1$, partner $x'\equiv-1$. (iv) $\mu=\alpha$, $\beta=\beta^*$: the interval straddles the integer $\alpha u_1+1$, since the lower end is $\alpha u_1+\beta^*u_1/K_0<\alpha u_1+1$ (as $\beta^*u_1\le K_0-1$) and the upper end exceeds $\alpha u_1+1$ (as $(\beta^*+1)u_1>K_0$, strict because $u_1\nmid K_0$). Both subbands have length at least $b^{\ell-1}/K_0-2$, because $K_0-\beta^*u_1\ge1$ and $(\beta^*+1)u_1-K_0\ge1$, so for large $\ell$ each contains an aligned block and $x'\equiv0$ and $x'\equiv-1$ cannot both hold; every candidate with this $\mu$ is excluded on long layers. This paragraph is read at $L\ge2$; the $L=1$ points with $s=0$ are settled in Section~\ref{subsec:ncalignedLone}.

The $\ell=0$ layer for downward candidates: $\tau_{\mathrm{res}}$ is true exactly when $\mathrm{res}=a_0$ and $R=0$, and $(\mathrm{res}_2,x')$ is true exactly when $\mathrm{res}_2=a_0$ and $x'\equiv R$. Hence, at $R\ne0$, a pure $\delta^-=0$ partner with $x'\equiv0$ is false at $\ell=0$ and is not excluded, while a pure $\delta^-=1$ partner with $x'\equiv-1$ is excluded exactly when $R=M-1$ (so $x'\equiv R$ and $a_0=\mathrm{res}_2$). At $R=0$ with $a_0=\mathrm{res}_2$, the $\delta^-=0$ partner is true at $\ell=0$ while $\tau_{\mathrm{res}}$ is false and is excluded, and the $\delta^-=1$ partner is false on both sides. At $R=0$ with $a_0=\mathrm{res}$, $\tau_{\mathrm{res}}$ is true and every downward candidate is false, so downward candidates are excluded; the same-residue candidate $(\mathrm{res},0)$ still merges by (a), since $s=0$ has the single band $d=0$ and no short layer. Downward partners, when they exist, are therefore in the class of $(\mathrm{res},0)$ and do not change the merging decision or the count. The downward transient companions $\tau_{\mathrm{res}_2}$ are compared by the pointwise criterion $\mathrm{dz}=z(u_2)-z(u)\equiv0$ at every hitting point with $\ell\ge1$, together with agreement at $\ell=0$: on the $q>\mu u_1$ branch $\mathrm{dz}=0$, while on the $q=\mu u_1$ branch, with $w=u\bmod b^{\ell-1}$ and $t=\ell-1-\operatorname{len}_b(w)$, one has $\mathrm{dz}=-t$; the types (i) and (ii) lie entirely on the first branch, so $\mathrm{dz}=0$ there and long layers agree. In type (iii) the whole band lies on the second branch, where $\mathrm{dz}=-t$ with $t=\ell-1-\operatorname{len}_b(w)$; whether long layers agree is decided pointwise by $t\bmod M$ together with the short layers, not by a single inequality. In the mixed type (iv) the $q=\mu u_1$ subband reaches both $t=0$ and $t=1$ points for large $\ell$, so $\mathrm{dz}\equiv0$ fails on that subband unless $M=1$, which is excluded; the $q>\mu u_1$ subband still has $\mathrm{dz}=0$. Transient companions with $\mathrm{res}_2\ge k$ arising at $h\ge1$ in the chain are treated in Proposition~\ref{prop:ncalignedtge2}, where both bands are leading-zero bands and $\mathrm{dz}$ differs by $1$ across the bands. This paragraph is responsible only for the counting conclusion (downward companions do not change whether $\tau_{\mathrm{res}}$ merges, since nonfailed $\tau_{\mathrm{res}}$ already merges by (a) and failed ones have $\alpha=0$); a complete classification of downward transient companions is not needed for the count and is not claimed here. Failed transients have $\alpha=0$ (Proposition~\ref{prop:ncalignedfail}), so no downward transient companion arises there, and for nonfailed $\tau_{\mathrm{res}}$ with $s=0$, $\alpha\ge1$ the merging is already given by (a).

Case $\mathrm{res}=c$. Here $t_0=1$ and Lemma~\ref{lem:ncaligneddisplace}(2) gives band sums $0$ on both bands for large $\ell$, for every $\mu\ge1$ with $\mu u_1<b$; hence every companion $(c+\mu K_0,0)$ agrees on long layers. Also $\alpha(c)=0$, since $c<k/b\le K_0$ at $L\ge2$, so there is no downward candidate. At $\ell=1$ the hitting values are $u\in\{0,1\}$ by Lemma~\ref{lem:ncalignedbands}(ii). On the $u=1$ branch the companion quotient is $1+\mu u_1$; both $1+\mu u_1<b$ and $1+\mu u_1=b$ give $\mathrm{padz}_1=0$, so membership is $[R=0]$, as on the transient side. On the $u=0$ branch the companion quotient is $D=\mu u_1$, a single nonzero digit, again with $\mathrm{padz}_1=0$ and membership $[R=0]$. Thus companions agree at $\ell=1$ for every $\mu\ge1$. At $\ell=0$, $\tau_c$ is true exactly when $c=a_0$ and $R=0$, and $(c+\mu K_0,0)$ is true exactly when $c+\mu K_0=a_0$ and $R=0$. For $R\ne0$ both sides are false at $\ell=0$, giving (c). For $R=0$: if $a_0=c$ then the same-residue triple $(c,0)$ is accepting and differs at $\ell=0$, and every $\mu\ge1$ companion is false at $\ell=0$ while $\tau_c$ is true, so $\tau_c$ fails; if $a_0=c+K_0$ then $\mu=1$ is the accepting triple itself, so at $B=2$, where $\mu=1$ is the only candidate, $\tau_c$ fails, while at $B\ge3$ every $\mu\ge2$ with $c+\mu K_0<k$ gives a merging partner, since it agrees on long layers and at $\ell=1$ and is false at $\ell=0$ as $\tau_c$ is; if $a_0\notin\{c,c+K_0\}$ both sides are false at $\ell=0$ and (c) holds with $\mu=1$.

Short-layer settlement, stair case. Let a blocking layer $\ell_0$ be given. The companion candidate at $\ell_0$ is recomputed from its own layer equation, not from the same-residue short-layer value. At $R=0$ with $1\le\ell_0<s$, $\tau_{\mathrm{res}}$ is true at a hit ($u=0$), while the companion with $x'\equiv1-s$ has $u_2=D_\mu=\mu u_1b^{\ell_0-1}$ and $\mathrm{padz}_{\ell_0}(D_\mu)=z(\mu u_1)+\ell_0-1=\ell_0-1$, since $\mu u_1<b$ is a single nonzero digit; its membership is $[\ell_0-s\equiv0]$, false by the blocking hypothesis. Hence every candidate is excluded and $\tau_{\mathrm{res}}$ fails; with no blocking layer, (a) holds. At $R\ne0$ with a blocking layer $\ell_0\ge1$, $\tau_{\mathrm{res}}$ is false at a hit, while the companion with $x'\equiv1-s$ has membership $[1-s+z(u_1)+\ell_0-1\equiv R]$ with $z(u_1)=0$, that is, $[\ell_0-s+z(u_1)\equiv R]$, which is true by the blocking hypothesis $\ell_0-s\equiv R$; hence the companion is excluded, and (b) does not hold at $\ell_0\ge1$. With no layer $\ell\ge1$ blocking there are two cases: $\ell=0$ unblocked gives (a) with the same-residue triple; $\ell_0=0$ the unique block gives (b), where the same-residue candidate $(a_0,R)$ is accepting and differs at $\ell=0$, while the companion $(a_0+K_0,1-s)$ is false at $\ell=0$, agrees on long layers by the upward computation, and has no short layer $\ell\ge1$ to check. The companion exists by Lemma~\ref{lem:ncalignedcompanion}, since the case $\alpha_0=B-1$ would force $s=0$ and contradict $-s\equiv R\ne0$. At $s=0$ there is no short layer $\ell_0\ge1$, so this branch is empty.
\end{proof}

\begin{proposition}[Failed transients at the base block]\label{prop:ncalignedfail}
Let $L\ge2$. The failed transient set is exactly $\mathrm{base}\cup\mathrm{Blk}_0\cup(\{c\}:a_0=c\text{ or }(B=2\wedge a_0=c+K_0<k))$ for $R=0$ and $\mathrm{base}\cup\mathrm{Blk}_R^{\ge1}$ for $R\ne0$, where $\mathrm{base}=\{0\}\cup\{p_t:2\le t<L\}$ has $L-1$ elements, $\mathrm{Blk}_0=\{\lfloor a_0/b^\ell\rfloor:0\le\ell\le L-2,\text{ has a stair},\ (\ell-s)\not\equiv0\pmod M\}$ with $s$ the stair of the layer value, and $\mathrm{Blk}_R^{\ge1}=\{\lfloor a_0/b^\ell\rfloor:1\le\ell\le L-2,\text{ has a stair},\ (\ell-s-R)\equiv0\pmod M\}$. Moreover $|\mathrm{Blk}_0|=E_0(a_0)$ and $|\mathrm{Blk}_R^{\ge1}|$ is the number of layers $\ell\ge1$ counted by $E_R$.
\end{proposition}
\begin{proof}
The element $0$ fails by Proposition~\ref{prop:ncalignedzero}. Let $p_t$ with $t\ge2$. By Lemma~\ref{lem:ncalignedlayer}(iii) no same-residue main triple merges. A same-$\beta$ companion $\mathrm{res}_2=p_t+\mu K_0$ ($\mu\ge1$) has $\alpha(p_t)=0$, because $p_t\le k/b^2<K_0=k/B$ using $B\le b<b^2$. By Lemma~\ref{lem:ncaligneddisplace}(2) with $t_0\ge2$ the two band sums are $t_0-1$ and $t_0-2$; they differ by $1$, so $x'$ can absorb at most one band constant and the other band excludes the companion. For a transient companion $\tau_{\mathrm{res}_2}$ write $\mathrm{dz}=z(u_2)-z(u)$: both bands have $\operatorname{len}_b(u)\le\ell-1$, so the leading-zero branch of Lemma~\ref{lem:ncaligneddisplace} gives $\mathrm{dz}=z(\mu u_1)+\ell-1-\operatorname{len}_b(u)$, whose values on the two bands differ by $1$; hence $\mathrm{dz}\equiv0$ cannot hold on both bands, and an aligned-block hitting point in a band with $\mathrm{dz}\not\equiv0$ separates the two transients. Band nonemptiness for large $\ell$ is Lemma~\ref{lem:ncalignedbands}(iii) at $\mathrm{res}=p_t$. Thus every $p_t$, $t\ge2$, fails. The residue $c$ fails exactly in the $R=0$ cases of Proposition~\ref{prop:ncalignedmerge}(c) and merges otherwise.

For a stair residue the failure cases are exactly the blocking cases of Lemma~\ref{lem:ncalignedlayer} and Proposition~\ref{prop:ncalignedmerge}: at $R=0$ a blocking layer $\ell\le L-2$ (the layer $\ell=L-1$ never blocks, see below) gives failure in $\mathrm{Blk}_0$; at $R\ne0$ a blocking layer $\ell\ge1$ gives failure in $\mathrm{Blk}_R^{\ge1}$, while an $\ell=0$ block alone merges by the companion of Proposition~\ref{prop:ncalignedmerge}(b). By Lemma~\ref{lem:ncalignednostair} every residue without a stair is a proper prefix, already accounted for.

The layer $\ell=L-1$ contributes nothing new: put $\mathrm{res}_{L-1}=\lfloor a_0/b^{L-1}\rfloor$. If it has a stair $s$, then $s\le L-2$ would give $k\le\mathrm{res}_{L-1}b^{s+1}\le(k/b^{L-1})b^{s+1}=kb^{s+1-(L-1)}\le k$ with equality only at $s=L-2$; at $s=L-2$ the left stair inequality $\mathrm{res}_{L-1}b^s<k$ (Lemma~\ref{lem:ncalignedunique}) together with $k\le\mathrm{res}_{L-1}b^{s+1}$ and $\mathrm{res}_{L-1}\le k/b^{L-1}$ gives $k\le\mathrm{res}_{L-1}b^{L-1}\le a_0<k$, a contradiction; hence $s\ge L-1$. The left inequality $(\mathrm{res}_{L-1}+1)b^s\le k<b^L$ with $\mathrm{res}_{L-1}+1\ge2$ gives $b^s<b^L$, so $s\le L-1$. Thus $s=L-1$ whenever the stair exists, and the $R=0$ blocking condition $(\ell-s)\not\equiv0$ is false at $\ell=L-1$. This is why $E_R$ counts only $\ell\le L-2$.

Finally $|\mathrm{Blk}|=E_R$ layer by layer: while $\mathrm{res}_\ell=\lfloor a_0/b^\ell\rfloor\ge b$ the next layer is strictly smaller, $\mathrm{res}_{\ell+1}\le\mathrm{res}_\ell/b<\mathrm{res}_\ell$; at $\mathrm{res}_\ell=1$ the next layer is $0$ and counting stops, matching the break at $\mathrm{res}=0$ in the definition of $E_R$. Hence distinct counted layers give distinct residues, and the base set is disjoint from $\mathrm{Blk}$ since its elements have no stair (Lemma~\ref{lem:ncalignedprefix}) or are $0$.
\end{proof}

Note on the downward transient criterion. In the $s=0$, $\alpha\ge1$ downward analysis of Proposition~\ref{prop:ncalignedmerge}, the comparison of $\tau_{\mathrm{res}_2}$ with $\tau_{\mathrm{res}}$ is the pointwise condition $\mathrm{dz}\equiv0\pmod M$ at every hitting point with $\ell\ge1$, together with agreement at $\ell=0$; it is not replaced by a threshold equivalence. Failed transients have $\alpha=0$ by the proof of Proposition~\ref{prop:ncalignedbase}, so this comparison does not enter the failure count.

\subsection{Base-block formula and the case \texorpdfstring{$L=1$}{L equals 1}}

\label{subsec:ncalignedLone}

\begin{proposition}[Base-block formula]\label{prop:ncalignedbase}
For $L\ge2$, $\sco_b(T(k,a_0))=\mathrm{base}_0(b,M,R,k,a_0)$ as in Theorem~\ref{thm:ncaligned}(1). For $L=1$, $\sco_b(T(k,a_0))=M(K_0+1)+2-[a_0=0]-[B=2\wedge2a_0=k]$ for every $R$.
\end{proposition}
\begin{proof}
First, every failed transient forms a singleton class, and distinct failed transients have distinct classes. Indeed each failed $\tau_{\mathrm{res}}$ has $\alpha(\mathrm{res})=0$: for $\mathrm{res}=0$ this is clear; for $p_t$, $t\ge2$, it was shown in Proposition~\ref{prop:ncalignedfail}; for a blocking layer value $\ell\ge1$, $\mathrm{res}=\lfloor a_0/b^\ell\rfloor\le\lfloor(k-1)/b\rfloor<k/b\le K_0$ since $B\le b$, so $\alpha=0$, and $c<K_0$ likewise; for an $\ell=0$ block at $R=0$ the blocking condition forces $s\ge1$, whence $(a_0+1)b\le k$ and $a_0<k/b\le K_0$, so $\alpha(a_0)=0$; at $R\ne0$ an $\ell=0$ block alone merges by Proposition~\ref{prop:ncalignedmerge}(b), so no failed transient arises there. The downward transient companions of Proposition~\ref{prop:ncalignedmerge} therefore do not affect failing residues, whose $\alpha$ is $0$. Two distinct failed transients with $\alpha=0$ have $\beta=\mathrm{res}\ne\mathrm{res}'$, hence different $\beta$, and are separated by Proposition~\ref{prop:ncalignedwindow}. Their separation from every main triple is Proposition~\ref{prop:ncalignedmerge}. Hence $\sco_b(T(k,a_0))$ equals the main-class count of Proposition~\ref{prop:ncalignedcount} plus the size of the failed set of Proposition~\ref{prop:ncalignedfail}.

Let $L\ge2$. Write $\varepsilon_0$ for the $\ell=0$ contribution to $E_R$ for $R\ne0$: $\varepsilon_0=1$ exactly when $a_0$ has a stair $s$ with $-s\equiv R\pmod M$, and $0$ otherwise. At $R=0$ the failed count is $(L-1)+E_0(a_0)+[a_0\in\{c\}\cup(\{c+K_0\}:B=2)]$, and the identity $E_\beta+[a_0\in\{c\}\cup(\{c+K_0\}:B=2)]=1$ holds: write $a_0=\alpha_0K_0+\beta_0$. If $a_0=c$ then $\alpha_0=0$ (since $c=\lfloor K_0/u_1\rfloor<K_0$ at $L\ge2$) and $\beta_0=c$; moreover $c=\beta^*$, because $\lfloor K_0/u_1\rfloor=\lfloor(K_0-1)/u_1\rfloor$ holds exactly when $u_1\nmid K_0$, and $u_1\mid K_0$ would give $u_1=1$ and $B=b$, hence $b\mid k$, excluded. So $E_\beta=0$ and the bracket is $1$. If $B=2$ and $a_0=c+K_0<k$ then $\beta_0=c=\beta^*$, $\alpha_0=1$, $E_\beta=0$ since $B=2$, and the bracket is $1$. Otherwise the bracket is $0$ and $E_\beta=1$: either $\beta_0\ne\beta^*$, or $\beta_0=\beta^*$ with $\alpha_0\ge1$ and $B\ge3$; the remaining subcase $\beta_0=\beta^*$ with $\alpha_0=0$ or $B=2$ gives $a_0=c$ or $a_0=c+K_0$ by the same identification $\beta^*=c$, contradicting the case assumption. Adding the main count $M(K_0+1)+E_\beta$ and the failure count $(L-1)+E_0(a_0)$ gives $M(K_0+1)+L+E_0(a_0)$, as claimed.

At $R\ne0$ the formula to prove is $\sco_b=M(K_0+1)+L+E_R(a_0)-[a_0\in\mathrm{Spec}]$, while the count just obtained is $M(K_0+1)+E_\beta+(L-1)+(E_R(a_0)-\varepsilon_0)$. The difference is $\varepsilon_0-[a_0\in\mathrm{Spec}]+1-E_\beta$, and we show it is $0$ case by case. If $a_0=0$ then $\varepsilon_0=0$, $E_R=0$, $[a_0\in\mathrm{Spec}]=0$ (as $c\ge1$), and $E_\beta=[\beta^*\ne0]=1$ because $L\ge2$ gives $k>b$ (the equality $k=b$ is excluded by $b\nmid k$), hence $K_0=(k/b)u_1>u_1$ and $\beta^*=\lfloor(K_0-1)/u_1\rfloor\ge1$; the difference is $0$. If $a_0$ has a stair and $\ell=0$ blocks ($\varepsilon_0=1$, so $-s(a_0)\equiv R$), then $[a_0\in\mathrm{Spec}]=1$ by the third component of $\mathrm{Spec}$ since $E_R\ge1$; the difference is $1-E_\beta$. If $\alpha_0=0$ and $\beta_0=\beta^*$ then $a_0=\beta^*=c$, which has no stair, a contradiction, so $E_\beta=1$. If $\alpha_0\ge1$ and $\beta_0=\beta^*$ with $B\ge3$ then $E_\beta=1$. The subcase $B=2$, $\alpha_0=1$, $\beta_0=\beta^*$ gives $a_0=c+K_0$, which has stair $s=0$: indeed $(a_0+1)\le k$ follows from $\lfloor k/b\rfloor\le k/2$ and $a_0=\lfloor k/b\rfloor+k/2$ (at $b=2$ the subcase is empty since $B_2(k)=2$ forces $k$ even; for $b\ge3$ one has $\lfloor k/b\rfloor+k/2+1\le5k/6+1\le k$ for $k\ge6$, and the remaining $k\le5$ are empty: $k=3,5$ are odd, contradicting $B=2$; $k=4$ with $L\ge2$ gives $b\le4$, and $b=3$ gives $B_3(4)=1$, while $b=2$ and $b=4$ give $b\mid k$, all outside the range), and $k\le a_0b$ follows from $a_0\ge K_0=k/2$ and $b\ge2$. Then $\varepsilon_0=[-0-R\equiv0]=0$ at $R\ne0$, contradicting $\varepsilon_0=1$; this subcase is empty. If $a_0$ has a stair, $\ell=0$ does not block, but $E_R\ge1$ through a layer $\ell\ge1$, then $[a_0\in\mathrm{Spec}]=1$ by the third component and the difference is $-E_\beta$. The case $E_\beta=0$ means $\beta_0=\beta^*$ with $\alpha_0=0$ or $B=2$. The first gives $a_0=c$, no stair, a contradiction. The second gives $a_0=c+K_0$ with $B=2$, which has stair $s=0$ as just shown; moreover for every $\ell\ge1$ with $\mathrm{res}_\ell=\lfloor a_0/b^\ell\rfloor\ge1$ having a stair $s_\ell$, one has $s_\ell=\ell$: indeed $a_0$ satisfies $(a_0+1)\le k\le a_0b$, and $\mathrm{res}_\ell b^\ell\le a_0<(\mathrm{res}_\ell+1)b^\ell$ gives $k<(\mathrm{res}_\ell+1)b^{\ell+1}$, hence $s_\ell\le\ell$ by the left stair inequality, while $s_\ell+1-\ell\le0$ would give $k\le\mathrm{res}_\ell b^{s_\ell+1}\le a_0<k$, a contradiction, hence $s_\ell\ge\ell$. The blocking condition $\ell-s_\ell-R\equiv0$ then reads $-R\equiv0$, false at $R\ne0$; so no layer $\ell\ge1$ blocks, contradicting $E_R\ge1$ through $\ell\ge1$. This subcase is therefore empty, and otherwise $E_\beta=1$ and the difference is $0$. If $a_0=c$ then $[a_0\in\mathrm{Spec}]=1$, $\varepsilon_0=0$, $\beta_0=\beta^*$, $\alpha_0=0$, $E_\beta=0$, and the difference is $0$. If $a_0=p_t$ with $t\ge2$ then every layer value $\lfloor a_0/b^\ell\rfloor$ is again a proper prefix $p_{t+\ell}$, without a stair, so $E_R^{\ge1}=0$; also $\beta_0=p_t\ne\beta^*=c$ and $\alpha_0=0$, so $E_\beta=1$, $[a_0\in\mathrm{Spec}]=[E_R\ge1]=0$, and the difference is $0$. If $a_0$ has a stair, $E_R=0$ and $\varepsilon_0=0$, then $[a_0\in\mathrm{Spec}]=[B=2\wedge a_0=c+K_0]$; in that subcase $s(a_0)=0$, $E_\beta=0$, and the difference is $0$; otherwise $[a_0\in\mathrm{Spec}]=0$ and $E_\beta=1$, since $\beta_0=\beta^*$ with $\alpha_0=0$ or $B=2$ would give $a_0\in\{c,c+K_0\}$, already treated. In all cases the difference is $0$, giving the displayed formula. The identity is $\varepsilon_0-[a_0\in\mathrm{Spec}]+1-E_\beta=0$.

It remains the case $L=1$. Here $k<b$, so $K_0<u_1$ and $\beta^*=\lfloor(K_0-1)/u_1\rfloor=0$. Put $Q=\lfloor(b-1)/k\rfloor$; then $Q<b/k=u_1/K_0\le u_1$, so $Q<u_1$. For $\alpha\ge1$ and $g\in[0,Q]$ one has $\alpha u_1+g\le(B-1)u_1+Q\le b-u_1+Q<b$, hence $\alpha u_1+g$ is a single nonzero digit and $\mathrm{padz}=0$; for $\alpha=0$, $\mathrm{padz}(g)=[g=0]$. Counting labels $(\beta,W,\mathrm{acc})$ as in Proposition~\ref{prop:ncalignedcount}: the layer $\beta=0$ has the two diagonals $D_{-1}$ with windows $(x+1,x,\dots,x)$ at $\alpha=0$ and $D_0$ with constant windows $(x,\dots,x)$ at $\alpha\ge1$, contributing $2M$ labels, or $2M+1$ exactly when $a_0$ lies in this layer with $\alpha_0\ge1$ and $B\ge3$ (the accepting window value on $D_0$ is then realized by another positive $\alpha$), while at $a_0=0$ ($\alpha_0=0$) and at the midpoint $B=2$, $2a_0=k$ ($\alpha_0=1$, the only positive $\alpha$) the accepting value is realized only by itself, contributing $2M$. Every layer $\beta\ge1$ has constant windows $(x,\dots,x)$ by the same one-digit computation (here $g\le u_1-1$ by Lemma~\ref{lem:ncalignedlayers}(ii), so $\alpha u_1+g\le b-1$), contributing $M$ labels, or $M+1$ for the layer of $a_0$ when $\beta_0\ge1$. Summing: at $a_0=0$ the main count is $M(K_0+1)$; at the midpoint it is $M(K_0+1)$; otherwise it is $M(K_0+1)+1$. The failed set is $\{\tau_0\}$ for every $a_0$ and $R$: on the $\ell=1$ window $\tau_0$ has first component $1$ and the rest $0$, which no main window realizes except possibly $(\alpha=0,x=0)$, and, with total length $T$ satisfying $T>\operatorname{len}_b(a_0)$ and $b^T\ge k$, the suffix $0^{T-\operatorname{len}_b(a_0)}\rep_b(a_0)$ separates that candidate as well, since the transient side is $[R=0]$ while the candidate side is $[T\equiv R]$ with $T$ arbitrary large; acceptance bits already exclude the $\alpha\ge1$ candidates at $a_0=0$, $R=0$. Every $\tau_{\mathrm{res}}$ with $\mathrm{res}\ne0$ merges with $(\mathrm{res},0)$: at $s(\mathrm{res})=0$ (which holds for $1\le\mathrm{res}<k<b$ by Corollary~\ref{cor:ncalignedband} applied with $t_0=0$) there is no short layer, the layer equation degenerates to $x\equiv0$, and the acceptance bits agree. Adding the single failed transient to the main count gives $M(K_0+1)+1$ at $a_0=0$ and at the midpoint, and $M(K_0+1)+2$ otherwise, which is $M(K_0+1)+2-[a_0=0]-[B=2\wedge2a_0=k]$ in all three branches.
\end{proof}

\subsection{Reduction at \texorpdfstring{$R\ne0$}{R nonzero} and the chain at \texorpdfstring{$R=0$}{R zero}}

\begin{proposition}[Reduction for $R\ne0$]\label{prop:ncalignedred}
Let $R\ne0$, $m=kb^j$, and $a_0=\lfloor r/b^j\rfloor$. Then $\sco_b(T(m,r))=\mathrm{base}_0(b,M,R,k,a_0)+j$.
\end{proposition}
\begin{proof}
Write the passage from $k$ to $kb^j$ as $j$ successive multiplications by $b$, with successive remainders $r_i$ given by the digits of $r$ ($r_0=a_0$, $r_i=br_{i-1}+d_i$). At each step Theorem~\ref{thm:zero} gives $\delta_i\in\{1,2\}$, and $\delta_i=2$ requires $R=0$; hence $\delta_i=1$ for every step. Summing over the base block of Proposition~\ref{prop:ncalignedbase} gives the formula. This is the same reduction as Proposition~\ref{prop:copred}; it uses Theorem~\ref{thm:zero} only.
\end{proof}

Let now $R=0$. Step $i$ ($1\le i\le j$) of the chain from $k$ to $kb^j$ has current modulus $m_0=kb^{i-1}$, previous remainder $r_{\mathrm{prev}}=\lfloor r/b^{j-i+1}\rfloor$, and new remainder $r'=br_{\mathrm{prev}}+d_0=\lfloor r/b^{j-i}\rfloor=:r_i$. By Theorem~\ref{thm:zero} with $y_1=1$, $\delta_i=2$ if and only if $r'<m_0$, $\C_T(r')\ne\C_T(r'+m_0b)$ and $|\C_T(r')|\ge2$, where $T=T(m_0,r_{\mathrm{prev}})$. If $r'\ge m_0$ then $\delta_i=1$. The cases $r'=0$, $1\le r'<m_0$ with a stair, and $1\le r'<m_0$ without a stair are Propositions~\ref{prop:ncalignedrprime0}, \ref{prop:ncalignedstairchain} and~\ref{prop:ncalignedtge2}, with Proposition~\ref{prop:ncalignednoblock} excluding short-layer blocking along the chain.

\begin{proposition}[Chain step with a stair]\label{prop:ncalignedstairchain}
Let $R=0$, $m_0=kb^h$, $1\le r'<m_0$ with $r'=br_{\mathrm{prev}}+d_0$, $T=T(m_0,r_{\mathrm{prev}})$, and suppose $r'$ has a stair $s=s_{m_0}(r')$ at $m_0$. Then $|\C_T(r')|\ge2$, and $\C_T(r')=\C_T(r'+m_0b)$ if and only if $s\equiv M-1\pmod M$. Hence $\delta_i=2$ if and only if $s\not\equiv M-1\pmod M$.
\end{proposition}
\begin{proof}
Choose $t\ge0$ with $t+s\equiv0\pmod M$ and put $N_1=r'+b^tm_0$, so $\pi_{m_0}(N_1)=(r',0,t\bmod M)$. For a suffix $(\ell,e)$ put $u=\lfloor(r'b^\ell+e)/m_0\rfloor$ and $d=\ell-\operatorname{len}_b(u)$. The stair gives $d\equiv s$ on long layers $\ell\ge s$ by the endpoint estimates of Lemma~\ref{lem:ncalignedbands}(i) at $m_0$, and $u=0$ on short layers $\ell<s$. On long layers the conditions from $N_1$ and from $r'$ are $z(u)+d+t\equiv0$ and $z(u)\equiv0$, which agree since $s+t\equiv0$. On short layers no suffix hits $r_{\mathrm{prev}}$ from either side: a hit would require $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor=r'$, but at $\ell=0$ this forces $r_{\mathrm{prev}}=r'=0$, contrary to $r'\ge1$, and at $\ell\ge1$ one has $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor\le r_{\mathrm{prev}}/b<r'$ (Proposition~\ref{prop:ncalignednoblock}). Hence $Q_{N_1}=Q_{r'}$ and $|\C_T(r')|\ge2$. For the class comparison put $N_B=r'+m_0b$, so $\pi_{m_0}(N_B)=(r',0,1)$ since $z(b)=1$; its condition is $z(u)+d+1\equiv0$. On long layers this agrees with $Q_{r'}$ if and only if $s+1\equiv0\pmod M$; if $s\not\equiv M-1$, a long-layer aligned-block suffix with $z(u)\equiv0$ separates the two classes, and if $s\equiv M-1$ long layers agree and short layers are empty from both sides, so the classes coincide. Combined with Theorem~\ref{thm:zero} this is the stated criterion. The argument is the same as Proposition~\ref{prop:copchain}(1), with the modulus $m_0$ in place of $k$; it uses only the stair definition.
\end{proof}

\begin{proposition}[Chain step $r'=0$]\label{prop:ncalignedrprime0}
Let $R=0$ and $r'=0$, so $r_{\mathrm{prev}}=0$ and $d_0=0$. Then $\C_T(0)=\{(0,1,0)\}$ for $T=T(m_0,0)$, and $\delta_i=1$.
\end{proposition}
\begin{proof}
This is Proposition~\ref{prop:copzerochain} verbatim at the modulus $m_0$: the empty suffix lies in $Q_0$ since $0\in T$; every other main or transient triple is separated by the empty suffix except $(0,0,0)$, which the all-zero suffix $0^1$ separates since $M\ge2$. No coprimality and no main-class count are used.
\end{proof}

\begin{proposition}[No blocking along the chain]\label{prop:ncalignednoblock}
Let $R=0$, $1\le r'<m_0$ and $r'=br_{\mathrm{prev}}+d_0$, with $T=T(m_0,r_{\mathrm{prev}})$. Then for every $\ell\ge0$ one has $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor\ne r'$; at $\ell=0$ this is $r_{\mathrm{prev}}\ne r'$. In particular there is no short-layer block of the type in Lemma~\ref{lem:ncalignedlayer}, whether or not $r'$ has a stair.
\end{proposition}
\begin{proof}
At $\ell=0$ the condition is $r_{\mathrm{prev}}=r'$, forcing $r_{\mathrm{prev}}=d_0=0$ and $r'=0$, contrary to $r'\ge1$. At $\ell\ge1$, $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor\le r_{\mathrm{prev}}/b<r'$ when $r_{\mathrm{prev}}\ge1$, and the left side is $0<r'$ when $r_{\mathrm{prev}}=0$. This is Proposition~\ref{prop:copnoblock} with $m_0$ in place of the coprime modulus; only the identity $r'=br_{\mathrm{prev}}+d_0$ is used.
\end{proof}

\begin{proposition}[Prefixes $p_t$ with $t\ge2$ along the chain]\label{prop:ncalignedtge2}
Let $R=0$, $m_0=kb^h$, $1\le r'<m_0$ without a stair at $m_0$, and $r'=p_t=\lfloor k/b^t\rfloor$ with $2\le t<L$ (Lemma~\ref{lem:ncalignednostair} and Lemma~\ref{lem:ncalignedbridge}(iii)), with chain predecessor $r_{\mathrm{prev}}=\lfloor r'/b\rfloor$. Then $\C_T(r')=\{\pi_{m_0}(r')\}$ is a singleton, and $\delta_i=1$.
\end{proposition}
\begin{proof}
Put $t_0=t\ge2$; indeed $t_0(r')=-e_k(r')=t$ since $\lfloor k/b^t\rfloor=r'$ gives $r'b^t\le k<(r'+1)b^t$, and $r'b^{t_0}<k\le r'b^{t_0+1}$ by the definition of $t_0$, with equality $r'b^t=k$ excluded in the boundary case because it would give $b\mid k$ at $t\ge1$. Relative layers $\ell'=\ell-h$ reduce the computation to the base block: $r'$ has $\alpha'=0$ also at $m_0$, because $p_t\le k/b^2<K_0=k/B$ using $B\le b<b^2$, and the $b$-part of $m_0$ is still $B$, so $K_{0,m_0}=K_0$. For large $\ell'$ both bands $d_{\mathrm{rel}}\in\{t_0-1,t_0\}$ contain aligned blocks by Lemma~\ref{lem:ncalignedbands}(iii). A same-residue candidate would need $h+t_0+x\equiv0$ and $h+t_0-1+x\equiv0$ simultaneously, impossible. A same-$\beta$ candidate $(\mathrm{res}_2,x')$ with $\mathrm{res}_2=r'+\alpha'K_0$, $\alpha'\ge1$, is compared by Lemma~\ref{lem:ncaligneddisplace}: on both bands $\operatorname{len}_b(u)\le\ell'-1$, so digit $\ell'-1$ is a leading zero, $\delta_{\mathrm{rel}}=z(\alpha'u_1)-\operatorname{len}_b(\alpha'u_1)$ is the same on both bands for every $\alpha'$, and the band sums differ by $1$; hence $x'$ absorbs at most one band constant. This includes $\alpha'\ge B$, which occurs only for $h\ge1$ where $\mathrm{res}_2$ can reach $\ge k$; the leading-zero computation needs only that the digit is $0$ before the displacement. A transient companion $\tau_{\mathrm{res}_2}$ is excluded by $\mathrm{dz}=z(u_2)-z(u)$: on the leading-zero branch $\mathrm{dz}=z(\alpha'u_1)+(\ell'-1-\operatorname{len}_b(u))$, whose values on the two bands differ by $1$, so $\mathrm{dz}\equiv0$ fails on one band, and an aligned-block point there separates the transients. Candidates with a different $\beta$ are excluded by Proposition~\ref{prop:ncalignedwindow}. Short layers $\ell<h+t_0$ have $u=0$ throughout: indeed $(r'+1)b^{t_0}\le kb$, because $r'b^{t_0}<k$ gives $(r'+1)b^{t_0}<k+b^{t_0}\le k+k/r'\le2k\le bk$ (using $b^{t_0}\le k/r'$), so $(r'+1)b^{t_0-1}<k$ and $(r'+1)b^\ell\le(r'+1)b^{t_0-1}b^h<kb^h=m_0$ for $\ell\le h+t_0-1$; a hit then requires $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor=r'$, excluded by Proposition~\ref{prop:ncalignednoblock}. Hence no other triple shares the class of $r'$, and Theorem~\ref{thm:zero} gives $\delta_i=1$.
\end{proof}

\begin{proposition}[The prefix $c$ along the chain]\label{prop:ncalignedc}
Let $R=0$, $m_0=kb^h$, $r'=c=\lfloor k/b\rfloor>0$ with $L\ge2$, and chain predecessor $r_{\mathrm{prev}}=\lfloor c/b\rfloor$. Then $|\C_T(r')|\ge2$ and $\C_T(r')\ne\C_T(r'+m_0b)$, so $\delta_i=2$.
\end{proposition}
\begin{proof}
The companion is $\mathrm{res}_2=c+K_0$. It lies in the triple domain for every $h\ge0$: $c=\lfloor k/b\rfloor\le k/2$ and $K_0=k/B\le k/2$, and simultaneous equality would require $b=2$, $B=2$ and $k$ even, whence $B_2(k)=2$ forces $k$ even, contradicting $b\nmid k$; hence $c+K_0<k\le m_0$. Also $\alpha(c)=0$, since $c<k/b\le k/B=K_0$ with strict inequality at $L\ge2$ (where $k>b$). Take $N_2=m_0y+\mathrm{res}_2$ with $y=b^t$ and $t\equiv-h\pmod M$, so $\pi_{m_0}(N_2)=(c+K_0,0,-h\bmod M)$. We show $Q_{N_2}=Q_{r'}$ for $T=T(m_0,r_{\mathrm{prev}})$.

At $\ell=0$ both sides are false: $\tau$ side $[r'=r_{\mathrm{prev}}]$ with $r_{\mathrm{prev}}=\lfloor c/b\rfloor<c$, and companion side $[c+K_0=r_{\mathrm{prev}}]$, also false. Layers $\ell\le h$ (present only for $h\ge1$) have $u=0$ throughout, because $(c+1)b^\ell\le m_0=kb^h$ for $\ell\le h$ using $c+1\le k\le kb^{h-\ell}$; a hit would require $\lfloor r_{\mathrm{prev}}/b^\ell\rfloor=c$, excluded by Proposition~\ref{prop:ncalignednoblock} at $\ell\ge1$, and $\ell=0$ was just treated; hence both hitting sets are empty. For $\ell\ge h+1$ the residue difference $K_0b^\ell$ is divisible by $m_0$, so hitting sets agree. Put $\ell'=\ell-h\ge1$. By Lemma~\ref{lem:ncaligneddisplace}(2) at $t_0=1$ the two relative band sums are both $0$, that is, the absolute band sums are both $h$; the companion coordinate $-h$ cancels this constant, giving agreement on long layers, for every $\ell'\ge2$ pointwise even where a band is empty. At the relative layer $\ell'=1$ (absolute $\ell=h+1$) the hitting values are $u\in\{0,1\}$ by Lemma~\ref{lem:ncalignedbands}(ii) at relative layer $1$. The displacement is $D=u_1$ in absolute terms, so $u_2=u+u_1\in\{u_1,1+u_1\}$. In both subcases $\mathrm{padz}_{h+1}(u_2)=h$: for $u_2=u_1$ this is $z(u_1)+(h+1)-1=h$ since $u_1$ is a single nonzero digit; for $u_2=1+u_1<b$ the same computation gives $h$, and for $1+u_1=b$ it gives $z(b)+(h+1)-2=h$. Hence the companion membership is $[-h+h\equiv0]$, true, matching the transient side $[z(u)\equiv0]$. This proves $Q_{N_2}=Q_{r'}$ and $|\C_T(r')|\ge2$.

For the class difference put $N_B=r'+m_0b$, with $\pi_{m_0}(N_B)=(r',0,1)$. At $\ell>h$ the two bands have $d\in\{h,h+1\}$, so $d+1\equiv0\pmod M$ holds on at most one band since $M\ge2$. A hitting point in the other band, supplied for large $\ell$ by Lemma~\ref{lem:ncalignedbands}(iii), is in $Q_{r'}$ but not in $Q_{N_B}$. Hence $\C_T(r')\ne\C_T(r'+m_0b)$, and Theorem~\ref{thm:zero} gives $\delta_i=2$. The reason $t=1$ is special is visible in Lemma~\ref{lem:ncaligneddisplace}(2): the relative band sums are $t_0-1$ below and, at $t_0=1$, the upper band sum is $0$ with $\delta_{\mathrm{rel}}=0$, so both sums are $0$ and the companion constant $-h$ absorbs the absolute shift $h$; at $t\ge2$ the lower sum is $t_0-1\ne0$ and no companion exists, which is Proposition~\ref{prop:ncalignedtge2}. In the coprime case $B=1$ there is no $\alpha\ge1$ companion at all, and every proper prefix is a singleton by Proposition~\ref{prop:copchain}(2); the companion $\mathrm{res}+K_0$ is the point where $\gcd(k,b)>1$ changes the chain.
\end{proof}

\begin{proposition}[Bridge along the chain]\label{prop:ncalignedbridge}
At step $i$ of the $R=0$ chain, $\delta_i=2$ if and only if $0<r_i<m_0$ and ($r_i$ has a stair $s$ at $m_0$ with $s\not\equiv M-1\pmod M$, or $r_i=c$), where $m_0=kb^{i-1}$. The two alternatives are disjoint, since $c$ has no stair at $m_0$ by Lemma~\ref{lem:ncalignedbridge}(iii) at $t=1$.
\end{proposition}
\begin{proof}
If $r_i\ge m_0$ then $\delta_i=1$ by Theorem~\ref{thm:zero}. If $r_i=0$ then $\delta_i=1$ by Proposition~\ref{prop:ncalignedrprime0}. Let $1\le r_i<m_0$. If $r_i\ge k$ then $r_i$ has a stair at $m_0$ by Lemma~\ref{lem:ncalignedbridge}(i), with $s_{m_0}(r_i)=h-e_k(r_i)$ for $h=i-1$, and Proposition~\ref{prop:ncalignedstairchain} gives the criterion with $s=s_{m_0}(r_i)$ itself, as stated in Theorem~\ref{thm:ncaligned}(3). If $1\le r_i<k$ and $r_i$ has a stair at $m_0$, Lemma~\ref{lem:ncalignedbridge}(ii) and (iii) show that $r_i$ has a stair at $k$ exactly when it has one at $m_0$, and Proposition~\ref{prop:ncalignedstairchain} applies. If $r_i$ has no stair at $m_0$ then by Lemma~\ref{lem:ncalignedbridge}(iii) and Lemma~\ref{lem:ncalignednostair} it is a proper prefix $p_t$; at $t\ge2$ Proposition~\ref{prop:ncalignedtge2} gives $\delta_i=1$, and at $t=1$, that is, $r_i=c$, Proposition~\ref{prop:ncalignedc} gives $\delta_i=2$. This exhausts the cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ncaligned}]
Part (1) is Proposition~\ref{prop:ncalignedbase}. Part (2) is Proposition~\ref{prop:ncalignedred}. Part (3) follows by summing $\delta_i=1+\varepsilon_i$ over the $j$ chain steps, with $\varepsilon_i$ given by Proposition~\ref{prop:ncalignedbridge}, over the base block of part (1).
\end{proof}

\section{The aligned noncoprime case for a nonzero digit}\label{sec:ncdigit}

Section~\ref{sec:ncaligned} treated the aligned range
$\gcd(k,b)>1$ with $B_b(k)\mid b$ for the digit $c=0$. This section is the
counterpart for a nonzero digit: it arithmetizes Theorem~\ref{thm:genA} for
the digit-counting presenter. Fix $b\ge2$, $1\le c\le b-1$, $M\ge2$ and
$0\le R<M$, and let $k\ge2$ satisfy $b\nmid k$, $\gcd(k,b)>1$ and
$B:=B_b(k)\mid b$, where $B_b(k)=\prod_{p\mid b}p^{v_p(k)}$ as in
Section~\ref{sec:permgen}. Put
\[
 K_0=\frac{k}{B},\qquad Q_1=\frac{b}{B},\qquad c=c_1Q_1+c_0,
 \qquad 0\le c_1<B,\quad 0\le c_0<Q_1 .
\]
Since every prime power $p^{v_p(k)}$ with $p\mid b$ lies in $B$, the
remaining factor $K_0$ is coprime to $b$: $\gcd(K_0,b)=1$. For
$0\le\beta<K_0$ and $0\le d<b$ put
$g_\beta(d)=\lfloor(\beta b+d)/k\rfloor$, and define
\[
 D=\{\beta<K_0:\ g_\beta\text{ is nonconstant and attains }c_0\}.
\]
For $j\ge0$ write $m=kb^j$, $a_0=\lfloor r/b^j\rfloor$ for $0\le r<m$, and
$a_0=\alpha_rK_0+\beta_r$ with $0\le\alpha_r<B$ and $0\le\beta_r<K_0$; this
decomposition is always possible because $a_0<k=K_0B$. Put
$\varepsilon'=1$ if $\beta_r\notin D$, or if $\alpha_r\ne c_1$ and $B\ge3$;
otherwise $\varepsilon'=0$.

\begin{theorem}[Closed form for a nonzero digit in the aligned noncoprime
case]\label{thm:ncdigit}
Let $b\ge2$, $1\le c\le b-1$, $M\ge2$, $0\le R<M$, $k\ge2$, $b\nmid k$,
$\gcd(k,b)>1$, $B_b(k)\mid b$, $j\ge0$ and $0\le r<kb^j$. With $K_0$, $Q_1$,
$c_0$, $D$ and $\varepsilon'$ as defined above,
\[
 \boxed{\;\sco_b\bigl(kb^jX_{b,c,M,R}+r\bigr)=M\bigl(K_0+|D|\bigr)
        +\varepsilon'+j\; } .
\]
The value is independent of $R$.
\end{theorem}

Theorem~\ref{thm:ncdigit} is proved on paper in this section and formalized
in Lean~4 (Section~\ref{sec:lean}).

\subsection{The digit-counting presenter}
Take the state set $\C=\Z/M\Z$, initial state $0$, accepting set
$\Facc=\{R\}$, and $\delta(d)(t)=t+[d=c]$ in $\Z/M\Z$, so that
$\Phi(n)(t)=t+\chi(n)$. Each $\delta(d)$ is a translation, hence a
permutation. Since $c\ge1$, $\delta(0)=\mathrm{id}$. The presenter is
minimal in the sense of Section~\ref{sec:permpp}: every state is reached
from $0$ by reading the digit $c$ repeatedly, and distinct states
$t\ne t'$ are separated by the word $c^s$ with $s\equiv R-t\pmod M$, which
is accepting from $t$ and rejecting from $t'$. The set $X_{b,c,M,R}$ is
nonempty, witnessed by $n_R=c(b^R-1)/(b-1)$ for $R\ge1$ (whose expansion
consists of $R$ copies of the digit $c$) and by $n_0=0$ for $R=0$; since
$\Facc$ is a singleton, $\operatorname{acc}(X_{b,c,M,R})=1$.

It remains to check the hypothesis of Theorem~\ref{thm:genA} at $m_0=k$.
There $A_1=\gcd(k,b)$. Writing $k=K_0B$ with $\gcd(K_0,b)=1$ gives, for
$p\mid b$, $v_p(\gcd(k,b))=\min(v_p(k),v_p(b))$; under $B\mid b$ this
minimum is $v_p(k)=v_p(B)$, so $A_1=B$, $K_1=k/A_1=K_0$ and
$Q_1=b/B$, with $\gcd(K_1,b)=1$. This is the point at which the
noncoprimality is absorbed: the parameters of Theorem~\ref{thm:genA} are
$A_1=B$, $K_1=K_0$, $Q_1=b/B$, and $b\nmid k$ gives $Q_1\ge2$.
Corollary~\ref{cor:genA} therefore applies at $j=0$, and the layers are
$\beta<K_0$ with windows indexed by $I_\beta$, the range of $g_\beta$.
For a one-digit block $\alpha Q_1+g<b$ one has
$\chi(\alpha Q_1+g)=[\alpha Q_1+g=c]=[\alpha=c_1]\,[g=c_0]$ by the
uniqueness of the decomposition $c=c_1Q_1+c_0$, so with
$s_\alpha=[\alpha=c_1]$ the window function of Theorem~\ref{thm:genA} is
\begin{equation}\label{eq:ncdigitpsi}
 \psi_{\alpha,\beta}(t)(g)=t+s_\alpha\,[g=c_0]\pmod M,
 \qquad g\in I_\beta .
\end{equation}
The same-layer criterion is Lemma~\ref{lem:pplabel} transported to
Section~\ref{sec:permgen} as described there; different layers are
separated by Lemma~\ref{lem:genlayers} under $B\mid b$. The coordinate
description for $c\ne0$ rests on Lemma~\ref{lem:prefix} and Lemma~\ref{lem:block}:
inserted zeros do not change $\chi$.

\subsection{Layer counts away from the accepting layer}
Fix $\beta<K_0$. By \eqref{eq:ncdigitpsi}, $\psi_{\alpha,\beta}(t)$ has only
two possible shapes: the constant function $g\mapsto t$ if $s_\alpha=0$,
and the function $t+[g=c_0]$, which jumps by $1$ at $c_0$, if
$s_\alpha=1$. Counting the distinct window functions directly (the
argument does not use Corollary~\ref{cor:ppgroup}, whose hypotheses
$b=q^p$ and $\gcd(k,q)=1$ are not available for a general base; the two
shapes are the same difference-window shapes as there):

\begin{enumerate}
\item If $c_0\notin I_\beta$, then $[g=c_0]\equiv0$ on $I_\beta$, so
$\psi_{\alpha,\beta}(t)\equiv t$ for every $\alpha$: exactly $M$ window
functions.
\item If $g_\beta\equiv c_0$, then $I_\beta=\{c_0\}$ and
$\psi_{\alpha,\beta}(t)=t+s_\alpha$. The set of values is still all of
$\Z/M\Z$, hence exactly $M$ window functions; what matters below is that
each height $h$ is realized both with $s_\alpha=0$ (at $t=h$) and with
$s_\alpha=1$ (at $t=h-1$).
\item If $\beta\in D$, then $I_\beta$ contains $c_0$ and another point.
The $s_\alpha=0$ functions are the $M$ constant functions, and the
$s_\alpha=1$ functions are the $M$ functions with a jump at $c_0$; the
two families are disjoint because $M\ge2$. Hence $2M$ window functions.
\end{enumerate}

Away from the accepting layer every acceptance bit is $0$, so the label
count $n_\beta$ equals the number of window functions:
$n_\beta=M$ for $\beta\notin D$ and $n_\beta=2M$ for $\beta\in D$.

\subsection{The accepting layer}
Write the accepting residue as $a_0=\alpha_rK_0+\beta_r$. The acceptance
bit $a_{\alpha,\beta}(t)=[\alpha=\alpha_r\wedge\beta=\beta_r\wedge t=R]$
is $1$ at the single triple $(\alpha_r,\beta_r,R)$ and $0$ elsewhere.
Since $\gcd(k,b)=B$ (as $k=BK_0$, $b=BQ_1$ and $\gcd(K_0,b)=1$) and $\gcd(k,b)>1$, one has $B\ge2$, so
there is always an $\alpha\ne\alpha_r$.

If $\beta_r\notin D$, the accepting label
$(\psi_{\alpha_r,\beta_r}(R),1)$ is distinct from the nonaccepting label
with the same window function: in case 1 this is $(\alpha,t)=(\alpha,R)$
with $\alpha\ne\alpha_r$, and in case 2 it is
$t=R+s_{\alpha_r}-s_\alpha$ at any $\alpha\ne\alpha_r$. Hence
$n_{\beta_r}=M+1$.

If $\beta_r\in D$, there are $2M$ window functions. Whether the
accepting label adds one more depends on whether the accepting window
function also occurs with bit $0$. If $\alpha_r=c_1$, the accepting
window function is the jumping function at height $R$, realized with
bit $0$ only at $(\alpha_r,R)$ itself, so $n_{\beta_r}=2M$. If
$\alpha_r\ne c_1$, the accepting window function is the constant $R$.
A constant window function can only be realized with $\alpha\ne c_1$,
with bit $0$ unless $(\alpha,t)=(\alpha_r,R)$ is the accepting point.
When $B\ge3$ there is a third value $\alpha^*\notin\{c_1,\alpha_r\}$,
and with $\alpha=\alpha^*$ every constant window function has a bit $0$
realization, so all $2M$ window functions occur with bit $0$ and the
accepting label is additional: $n_{\beta_r}=2M+1$. When $B=2$ the values
$c_1$ and $\alpha_r$ exhaust the $\alpha$-space, the constant $R$ has
no bit $0$ realization, and $n_{\beta_r}=2M$. In summary,
\[
 n_{\beta_r}=
 \begin{cases}
  M+1,&\beta_r\notin D,\\
  2M,&\beta_r\in D,\ B=2\text{ or }\alpha_r=c_1,\\
  2M+1,&\beta_r\in D,\ B\ge3,\ \alpha_r\ne c_1 .
 \end{cases}
\]
This is the same mechanism as in Theorem~\ref{thm:general}, with $B$ in
the role of $A=q^s$: a third $\alpha$ value exists precisely when
$B\ge3$ and $\alpha_r\ne c_1$. Summing the layers, with
$\sum_{\beta\ne\beta_r}n_\beta=M(K_0-1+|D|-[\beta_r\in D])$, gives
$M(K_0+|D|)+1$ in the cases $\beta_r\notin D$ and
($\beta_r\in D$, $B\ge3$, $\alpha_r\ne c_1$), and $M(K_0+|D|)$ otherwise:
exactly $\varepsilon'$ as defined above. Thus
$\sco_b(kX_{b,c,M,R}+a_0)=M(K_0+|D|)+\varepsilon'$ at $j=0$ by
Corollary~\ref{cor:genA}.

\subsection{The cardinality of \texorpdfstring{$D$}{D}}
This subsection describes $D$ by the endpoint computation of
Lemma~\ref{lem:D-char} and \eqref{eq:DQ}, with the coprimality hypothesis
$\gcd(k,q)=1$ replaced by $\gcd(K_0,Q_1)=1$. The replacement is the second
place where $B\mid b$ is used: $K_0$ is coprime to $b$ and $Q_1\mid b$,
hence $\gcd(K_0,Q_1)=1$. Define $J_{Q_1}(0)=\{1\}$ and
$J_{Q_1}(c_0)=\{c_0,c_0+1\}\cap\{1,\dots,Q_1-1\}$ for $c_0\ge1$.

\begin{lemma}\label{lem:ncdigitD}
With the notation above,
$D=\{\lfloor\iota K_0/Q_1\rfloor:\iota\in J_{Q_1}(c_0)\}$. In particular
$D$ is nonempty, $|D|\in\{1,2\}$, and
\[
 |D|=
 \begin{cases}
  1,&c_0=0,\\
  1,&c_0=Q_1-1,\\
  1+\left[\left\lfloor\dfrac{(c_0+1)K_0}{Q_1}\right\rfloor>
          \left\lfloor\dfrac{c_0K_0}{Q_1}\right\rfloor\right],
   &1\le c_0\le Q_1-2 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
In this proof $L_\beta$ and $U_\beta$ denote the least and the largest
value of $g_\beta$, so that $I_\beta=[L_\beta,U_\beta]\cap\Z$ as in
Lemma~\ref{lem:D-char}; the half-open convention of
Section~\ref{sec:permgen} would put $U_\beta+1$ in place of $U_\beta$.
Since $b/k=Q_1/K_0$,
$L_\beta=\lfloor\beta Q_1/K_0\rfloor$ and
$U_\beta=\lceil(\beta+1)Q_1/K_0\rceil-1$, as in the proof of
Lemma~\ref{lem:D-char}. Hence $c_0$ is attained by $g_\beta$ if and only
if
\begin{equation*}\tag{$\ast$}
 \frac{c_0K_0}{Q_1}-1<\beta<\frac{(c_0+1)K_0}{Q_1}.
\end{equation*}
For $1\le c_0\le Q_1-2$ neither endpoint is an integer: otherwise
$Q_1\mid c_0K_0$ or $Q_1\mid(c_0+1)K_0$, and $\gcd(K_0,Q_1)=1$ would give
$Q_1\mid c_0$ or $Q_1\mid c_0+1$, both impossible. Put
$\beta_{\mathrm{low}}=\lfloor c_0K_0/Q_1\rfloor$ and
$\beta_{\mathrm{high}}=\lfloor(c_0+1)K_0/Q_1\rfloor$. An integer
$\beta$ strictly between them satisfies
$c_0<\beta Q_1/K_0<c_0+1$ and likewise
$c_0<(\beta+1)Q_1/K_0<c_0+1$, so $L_\beta=U_\beta=c_0$ and $g_\beta$ is
constant: such a $\beta$ is not in $D$. At $\beta_{\mathrm{low}}$ one
has $L_\beta\le c_0-1$ (the inequality $\beta_{\mathrm{low}}Q_1/K_0<c_0$
is strict by the nonintegrality of the endpoint) and $U_\beta\ge c_0$,
so $g_\beta$ is nonconstant and attains $c_0$. At
$\beta_{\mathrm{high}}$ one has $L_\beta\le c_0$ and $U_\beta\ge c_0+1$,
so again $\beta_{\mathrm{high}}\in D$. The trichotomy is valid whether
or not the interval in $(\ast)$ contains an intermediate integer, so
$D=\{\beta_{\mathrm{low}},\beta_{\mathrm{high}}\}$, a singleton when the
two floors agree; both lie in $[0,K_0)$ because $c_0+1\le Q_1-1$ gives
$(c_0+1)K_0/Q_1<K_0$, and $(\ast)$ excludes every other integer. (When $K_0\ge Q_1$ the floors always differ, since the
endpoints are nonintegral and their difference is $K_0/Q_1\ge1$.)

For $c_0=0$, $(\ast)$ is $-1<\beta<K_0/Q_1$. Every candidate except
$\beta^*=\lfloor K_0/Q_1\rfloor$ has $L_\beta=U_\beta=0$ (the endpoint
$Q_1\mid K_0$ that would give equality is excluded by
$\gcd(K_0,Q_1)=1$ and $Q_1\ge2$), while $U_{\beta^*}\ge1>0=L_{\beta^*}$;
hence $D=\{\lfloor K_0/Q_1\rfloor\}$, and $\lfloor K_0/Q_1\rfloor<K_0$ since $Q_1\ge2$. For $c_0=Q_1-1$, $(\ast)$ is
$(Q_1-1)K_0/Q_1-1<\beta<K_0$, and the symmetric computation leaves the
single nonconstant candidate
$\lfloor(Q_1-1)K_0/Q_1\rfloor=K_0-\lceil K_0/Q_1\rceil$; the identity
uses that $K_0/Q_1$ is not an integer, again by
$\gcd(K_0,Q_1)=1$ and $Q_1\ge2$. Hence $D$ is a singleton. This proves
the displayed formula for $|D|$.
\end{proof}

\subsection{Exponents \texorpdfstring{$j\ge1$}{j>=1} and perfect-power bases}
For $j\ge1$ (the case $j=0$ is the display above), Corollary~\ref{cor:iterate} with $m=k$ and $z=j$ gives
$\sco_b(kb^jX_{b,c,M,R}+r)=\sco_b(kX_{b,c,M,R}+a_0)+j$ for
$a_0=\lfloor r/b^j\rfloor$, since each multiplier step adds
$\operatorname{acc}(X_{b,c,M,R})=1$; this is the term
$z\operatorname{acc}(X)$ of Theorem~\ref{thm:genA}. The indices
$\alpha_r,\beta_r$ in $\varepsilon'$ are those of $a_0$, not of $r$.
Combined with the count at $j=0$ this proves
Theorem~\ref{thm:ncdigit}.

Finally, suppose $b=q^p$ is a perfect power, and write the multiplier in
the form of Theorem~\ref{thm:reduction} as $m=k'q^v$ with
$\gcd(k',q)=1$, $v=tp+s_0$, $0\le s_0<p$. Removing $t$ factors of $b$
reduces to $m_0=k'q^{s_0}$. If $s_0\ge1$, then $b\nmid m_0$,
$B_b(m_0)=q^{s_0}\mid b$, $K_0=k'$, $Q_1=q^{p-s_0}$ and $B=q^{s_0}$, so
Theorem~\ref{thm:ncdigit} applies with parameters
$(K_0,Q_1,B)=(k',Q,A)$ in the notation of Theorem~\ref{thm:general},
and its $D$ and $\varepsilon'$ coincide with $D_Q$ and $\varepsilon$
there; the value is $M(k'+|D_Q|)+\varepsilon+t$, in agreement with
Theorems~\ref{thm:general} and~\ref{thm:reduction}. If $s_0=0$, then
$m_0=k'$ is coprime to $b$ and $B_b(m_0)=1$: Theorem~\ref{thm:ncdigit}
does not apply to this branch, and its value $Mk'+t$ is given by
Corollary~\ref{cor:aligned}, as in Theorem~\ref{thm:reduction}.
Theorem~\ref{thm:ncdigit} assumes neither that $b$ is a perfect power
nor that it is not; it is stated for every $b\ge2$ with $B_b(k)\mid b$.

\section{Block counts: the Rudin--Shapiro family}\label{sec:block}

Throughout this section the base is $2$, read from most significant to least significant digit, and $\rep_2(0)=\varepsilon$ with $0^*$ prefixes allowed, as in Section~\ref{sec:prefix}. For $x\ge0$ let $\operatorname{occ}(x)$ be the number of (possibly overlapping) occurrences of the block $11$ in $\rep_2(x)$, so $\operatorname{occ}(0)=0$ and $\operatorname{occ}(7)=2$. Fix $M\ge2$ and $0\le R<M$, and put
\[
 X_{M,R}=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}.
\]
For $m\ge1$ and $0\le r<m$ put $T(m,r)=mX_{M,R}+r$. Write $m=k2^z$ with $k$ odd, $z\ge0$, and $h=(k-1)/2$.

The theorems of Section~\ref{sec:perm} require every letter to act as a permutation. The minimal automaton of $X_{M,R}$ does not satisfy this requirement: by Lemma~\ref{lem:rsX} its states are the pairs $(\ell,c)$, and the letter $1$ sends both $(0,c)$ and $(1,c-1)$ to $(1,c)$, so the letter $1$ is not injective. The value $\sco_2(T(m,r))$ is therefore not given by Theorem~\ref{thm:pA} or Theorem~\ref{thm:pB}; this section computes it exactly for this non-permutation family.

\begin{theorem}[Rudin--Shapiro block counts]\label{thm:rs}
Let $M\ge2$, $0\le R<M$, $k\ge1$ odd, $z\ge0$, and $0\le r<k2^z$. Write $h=(k-1)/2$. For $z=0$,
\[
 \sco_2(T(k,r))=M(k+1)+2[r>h].
\]
For $z\ge1$, with $a=\lfloor r/2^{z-1}\rfloor$ (so $0\le a<2k$), let $e(a)$ be
\[
 e(a)=\begin{cases}
 z-1,& a=h,\\
 z,& a<k,\ a\ne h,\\
 2z,& a=k,\\
 2z+2,& a>k.
 \end{cases}
\]
Then
\[
 \sco_2(T(k2^z,r))=M(k+1)+e(a).
\]
In particular the value is independent of $R$.
\end{theorem}

The proof has three ingredients after the coordinate description of Lemma~\ref{lem:rcoord}: block concatenation and attainability (Lemma~\ref{lem:rconcat}), the classification for odd modulus (Theorem~\ref{thm:rsodd}), and the multiplier step (Lemma~\ref{lem:rsstep}) iterated from the odd case. The quotient identity~\eqref{eq:shift}--\eqref{eq:pairs} of Section~\ref{sec:multiplier} uses only arithmetic (as noted after~\eqref{eq:qprime}) and is reused here; no hypothesis on the digit count of Section~\ref{sec:multiplier} is used. Since $M\ge2$, residues $R$ and $R+1$ are distinct modulo $M$ wherever this is used below.

\subsection{The \texorpdfstring{$X_{M,R}$}{X} automaton}

\begin{lemma}[Minimal automaton of $X_{M,R}$]\label{lem:rsX}
$\operatorname{occ}(x)=\operatorname{popcount}(x\mathbin{\&}\lfloor x/2\rfloor)$. The set $X_{M,R}$ is recognized by the automaton with states $\{S\}\cup\{(\ell,c):\ell\in\{0,1\},c\in\Z/M\Z\}$ (where $\ell$ is the last digit read and $c$ is the count of $11$ modulo $M$), initial state $S$, transitions
\[
 S\xrightarrow{0}S,\qquad S\xrightarrow{1}(1,0),\qquad
 (\ell,c)\xrightarrow{0}(0,c),\qquad (\ell,c)\xrightarrow{1}(1,c+\ell),
\]
and accepting states those with $c=R$ (that is, $(\ell,R)$ accepting, and $S$ accepting if and only if $R=0$). In the minimal DFA, $S$ and $(0,0)$ coincide, and $\sco_2(X_{M,R})=2M$.
\end{lemma}
\begin{proof}
The bits of $x\mathbin{\&}\lfloor x/2\rfloor$ are $1$ exactly at the positions $i$ with bits $i,i+1$ of $x$ both $1$, that is, at occurrences of $11$ in $\rep_2(x)$; leading zeros contribute nothing. This is the popcount formula. Reading $\rep_2(x)$ from left to right, the state $(\ell,c)$ records the last digit read and the number of occurrences of $11$ so far modulo $M$: reading $1$ after $\ell=1$ creates one new occurrence. While only leading zeros have been read the automaton is in $S$; the first $1$ goes to $(1,0)$, since a single $1$ has $\operatorname{occ}=0$, after which $(\ell,c)\xrightarrow{1}(1,c+\ell)$ is correct.

It remains to minimize. The states $S$ and $(0,0)$ have the same behaviour: from $S$, reading $0^t$ stays at $S$, and if $w$ has a first $1$ the state reached is the one obtained by reading the suffix of $w$ from its first $1$ starting at $(1,0)$; from $(0,0)$, reading $0^t$ stays at $(0,0)$. The two states agree in acceptance and in the transition on $1$, since $S\xrightarrow{1}(1,0)$ and $(0,0)\xrightarrow{1}(1,0)$; they are distinct states of the displayed automaton and are identified only after minimization. Hence $S\sim(0,0)$.

The remaining $2M$ states are pairwise distinguishable. First let $c\ne c'$. The word $0\cdot1^t$, with $1\le t\le M$ chosen so that $t\equiv R-c+1\pmod M$, separates $(\ell,c)$ from $(\ell',c')$: the initial $0$ sends both states to last digit $0$ with counts $c,c'$ unchanged, and then $1^t$ adds $t-1$ to the count on both sides (the first $1$ adds $0$ from last digit $0$, each further $1$ adds $1$), so the resulting counts are $c+t-1\equiv R$ and $c'+t-1\not\equiv R$ modulo $M$. The prepended $0$ is essential: $1^t$ alone does not separate $(1,c)$ from $(0,c+1)$, since the first digit $1$ sends both to $(1,c+1)$.

If $c=c'$ but $\ell\ne\ell'$, say $\ell=1$ and $\ell'=0$, the word $1$ is accepted from $(\ell,c)$ if and only if $c+1\equiv R$, and from $(\ell',c)$ if and only if $c\equiv R$. If these agree (so $c\not\equiv R$ and $c+1\not\equiv R$, which requires $M\ge3$) use the word $1^t$ with $t\equiv R-c\pmod M$ and $1\le t\le M$: from $\ell=1$ the count is $c+t\equiv R$, accepted, and from $\ell'=0$ it is $c+t-1\equiv R-1$, rejected since $M\ge2$. For $M=2$ the single digits already separate: $c\equiv R$ and $c+1\equiv R\pmod2$ have opposite truth values, so exactly one of the two acceptance conditions holds, and the word $1$ separates. Thus all $2M$ classes are distinct and $\sco_2(X_{M,R})=2M$.
\end{proof}

\subsection{Coordinates}

For $m\ge1$, $0\le r<m$, and a prefix value $N\ge0$, write $Q_N=\{v:N2^{|v|}+\val_2(v)\in T(m,r)\}$ as in Section~\ref{sec:prefix}; then $\sco_2(T(m,r))$ is the number of distinct sets $Q_N$. Membership has the form
\begin{equation}\label{eq:rsmem}
 N\in T(m,r)\iff N\bmod m=r\ \text{and}\ \lfloor N/m\rfloor\in X_{M,R},
\end{equation}
since $N=mn+r$ with $n\in X_{M,R}$ if and only if the two conditions hold. This is~\eqref{eq:memT} with $\operatorname{occ}$ in place of the digit count.

\begin{lemma}[Coordinate DFA]\label{lem:rcoord}
Let $m\ge1$ and $0\le r<m$. The DFA with states $(\rho,\xi)$, where $\rho\in[0,m)$ and $\xi$ is a state of the $X_{M,R}$ automaton, whose transitions feed the carry digits $\lfloor(2\rho+d)/m\rfloor$ ($d\in\{0,1\}$) into the $X_{M,R}$ automaton (suppressing zero carries while the $X_{M,R}$ state is unstarted), with initial state $(0,S)$ and accepting states $\rho=r$ and $\xi$ accepting, recognizes $0^*\rep_2(T(m,r))$. Hence $\sco_2(T(m,r))$ equals the number of Moore classes of this reachable coordinate DFA.
\end{lemma}
\begin{proof}
Reading the digits of $N$ maintains $\rho=N\bmod m$. The successive carries are the digits of $\lfloor N/m\rfloor$ (division by $m$ in base $2$): indeed if $N=2N'+d$ then $\lfloor N/m\rfloor$ is obtained from $\lfloor N'/m\rfloor$ by the same recursion, and the carry $\lfloor(2\rho+d)/m\rfloor$ is the next digit. Leading zero carries are suppressed exactly while $\lfloor N/m\rfloor=0$, matching the unstarted state $S$ feeding $\rep_2(0)=\varepsilon$. Acceptance is~\eqref{eq:rsmem}. Moore minimization of a complete reachable DFA gives the minimal DFA, whose state count is the number of left quotients.
\end{proof}

We write a coordinate state as $(\rho,xs)$, where $xs=xs(q)=(\text{started},kmp,cnt)$ is the state of $q=\lfloor N/m\rfloor$ in Lemma~\ref{lem:rsX} ($kmp$ is the last digit of $q$ and $cnt=\operatorname{occ}(q)\bmod M$; unstarted if and only if $q=0$). In the notation of the opening of this section, $xs$ refines $\chi$ of Section~\ref{sec:prefix} by recording also $kmp$: the prefix-value criterion of Lemma~\ref{lem:prefix} is stated for digit counts and does not apply verbatim, since the boundary term in Lemma~\ref{lem:rconcat} depends on $kmp$. A left quotient $Q_N$ depends only on $(\rho,xs)$; we write $Q(\rho,xs)$. Distinct prefixes with the same coordinate have the same quotient, by Lemma~\ref{lem:rcoord} applied to suffixes.

\subsection{Concatenation and attainability}

For $s\ge0$ and $0\le u<2^s$, write $\operatorname{occ}_s(u)$ for the number of occurrences of $11$ inside the $s$-digit zero-padded expansion of $u$.

\begin{lemma}[Block concatenation and attainability]\label{lem:rconcat}
Let $A\ge1$, $s\ge1$, and $0\le u<2^s$. Then
\[
 \operatorname{occ}(A2^s+u)=\operatorname{occ}(A)+\operatorname{occ}_s(u)
 +[(\text{last digit of }A=1)\wedge(\text{first padded digit of }u=1)],
\]
where $\operatorname{occ}_s(u)$ counts $11$ inside the padded block. Put $B_0=0$ and, for $c\ge1$, $B_c=\sum_{j=1}^{c}3\cdot16^j$. Since $16^j=2^{4j}$, the term $3\cdot16^j$ contributes ones at bit positions $4j,4j+1$; the blocks are separated by at least two zeros, so $\operatorname{occ}(B_c)=c$ for $c\ge0$, $B_c$ is even, and $\operatorname{occ}(B_c+1)=c$ with $B_c+1$ odd; also $\operatorname{occ}(2y)=\operatorname{occ}(y)$ for all $y\ge0$.
For every $x\in\Z/M\Z$ and each $d\in\{0,1\}$ there is $A\ge1$ with last digit $d$ and $\operatorname{occ}(A)\equiv x\pmod M$ (take $A=B_c$ respectively $B_c+1$ with $1\le c\le M$, $c\equiv x\pmod M$; when $x\equiv0$ and $d=0$ take $c=M$, so $A=B_M\ge48$ and $\operatorname{occ}(B_M)=M\equiv0\pmod M$, whereas $B_0=0$ would give the unstarted state).
More precisely, fix $P=4M+3$ and $\ell\ge P+1$, and fix $A<2^{\ell-P}$. For $0\le c<M$ and $e\in\{0,1\}$ put $w_{c,e}=B_c+e$ and $u=A2^P+w_{c,e}$. Then $B_c+e<2^{P-1}<2^P$ (the top bit of $B_c$ is at position $4c+1\le4M-3<P-1$), so bit $P-1$ of $w_{c,e}$ is $0$; there is no carry between the blocks, the two bit blocks of $u$ are disjoint, and the boundary pair between them is (least significant bit of $A$, bit $P-1$ of $w$), which is $0$ because bit $P-1$ of $w$ is $0$. Also $B_c+e$ has bit $P-2$ equal to $0$, so the block decomposition applied twice inside the $P$-digit block gives $\operatorname{occ}_P(w_{c,e})=c$: indeed, by concatenation with $A=1$ and $s=P-1$ if $c\ge1$ (bit $P-2$ of $B_c$ is $0$, so the boundary term vanishes and $\operatorname{occ}(B_c+e)=\operatorname{occ}(B_c)=c$), and directly $\operatorname{occ}_P(e)=0$ for $c=0$. Hence
\[
 \operatorname{occ}_\ell(u)=\operatorname{occ}_{\ell-P}(A)+c,
\]
and the last digit of $u$ is $e$ (bit $0$ of $u$ is bit $0$ of $w$, since the $A2^P$ block has zeros in the low $P$ bits). As $c$ ranges over $[0,M)$, $\operatorname{occ}_\ell(u)$ runs over all residues modulo $M$ (the shift $\operatorname{occ}_{\ell-P}(A)$ is a fixed constant), and as $e$ varies both last digits occur. In particular this holds with $A$ fixed inside any subinterval of constant bit $\ell-2$, so the boundary term between the top digit $\epsilon$ of an $\ell$-digit padded block $u$ and the lower block, namely $\epsilon\cdot b_{\ell-2}$ (where $b_{\ell-2}$ denotes bit $\ell-2$ of $u$, fixed once $A$ and the bound on $w$ are fixed), is a fixed constant absorbed into the residue shift. Any interval of length at least $2^{P+1}$ contains a full $2^P$-aligned block $[A2^P,(A+1)2^P)$ (possibly after replacing $A$ by the next aligned start, still inside the interval), and the $u$ above with $c\in[0,M)$ then attain every residue of $\operatorname{occ}_s(u)\bmod M$ for every $s\ge P+1$ on that block, with $A$ fixed. No condition on $\operatorname{occ}(A)$ is needed.

Hitting intervals. For $m\ge1$, $0\le r<m$, $\rho\in[0,m)$, and $\ell$ large, put $u=\lfloor(\rho2^\ell+e)/m\rfloor$ for $e<2^\ell$. The values $u$ with $(\rho2^\ell+e)\bmod m=r$ for some $e<2^\ell$ form the interval $I_\ell(m,r,\rho)$ (whose odd-$m$ endpoint comparison is given in the proof of Theorem~\ref{thm:rsodd}), of length at least $2^\ell/m-2$. Its endpoints are $\lceil(\rho2^\ell-r)/m\rceil$ and $\lfloor((\rho+1)2^\ell-1-r)/m\rfloor$ (the upper end uses $e<2^\ell$); the first padded digit of $u$ (bit $\ell-1$) is constant on each side $I_\ell\cap[0,2^{\ell-1})$, $I_\ell\cap[2^{\ell-1},2^\ell)$. For $\ell$ large, one side of $I_\ell$ (either $I_\ell\cap[0,2^{\ell-1})$ or $I_\ell\cap[2^{\ell-1},2^\ell)$) has length at least $2^{P+1}$ and contains a $2^P$-aligned block; on that side the first padded digit $\epsilon\in\{0,1\}$ is fixed. For odd $m=k$ this $\epsilon$ equals $\delta_\rho=[\rho>h]$ when $\rho\ne h$, and both sides occur when $\rho=h$; for even $m$ it equals $[2\rho\ge m]$ (including the boundary $2\rho=m$: see the endpoint inequalities in the proof below).
\end{lemma}
\begin{proof}
The concatenation formula is by inspection of $\rep_2(A2^s+u)=\rep_2(A)$ followed by the $s$-padded expansion of $u$ ($A\ge1$): occurrences inside the two blocks plus the single boundary pair. The families follow from the disjointness of the bit blocks of $3\cdot16^j=2^{4j}+2^{4j+1}$ (each block is separated from the next by the two zero bits at positions $4j+2,4j+3$), so $\operatorname{occ}(B_c)=c$ counting one $11$ per block; $B_c$ is even since the lowest bit is at position $4$, and $B_c+1$ only sets bit $0$, creating no new $11$ and destroying none, so $\operatorname{occ}(B_c+1)=c$. Also $\operatorname{occ}(2y)=\operatorname{occ}(y)$ because padding $y$ with a trailing zero adds no $11$. The aligned-block statements are the block decomposition shown above: with $A$ fixed and $w_{c,e}<2^{P-1}$, there is no carry and the boundary bit is $0$, so $\operatorname{occ}_\ell(A2^P+w_{c,e})=\operatorname{occ}_{\ell-P}(A)+\operatorname{occ}_P(w_{c,e})$ with $\operatorname{occ}_P(w_{c,e})=c$ as shown. The hitting-interval statements are elementary interval arithmetic: the count is $\lfloor((\rho+1)2^\ell-1-r)/m\rfloor-\lceil(\rho2^\ell-r)/m\rceil+1\ge2^\ell/m-2$; the two sides together cover $I_\ell$, so one of them has length at least half of this, and for $\ell$ large that side has length $\ge2^{P+1}$ and therefore contains a full aligned block. For odd $m$ the endpoint comparison is in the proof of Theorem~\ref{thm:rsodd}. For even $m$, the first digit is $\epsilon=[2\rho\ge m]$, including the boundary $2\rho=m$: if $2\rho\ge m$ then $(\rho2^\ell-r)/m>2^{\ell-1}-1$ (indeed $\rho2^\ell-r\ge m2^{\ell-1}-r>m(2^{\ell-1}-1)$ since $0\le r<m$), so $\lceil(\rho2^\ell-r)/m\rceil\ge2^{\ell-1}$ and the right end is $<2^\ell$, whence $\epsilon=1$ on all of $I_\ell$; if $2\rho<m$ then $\rho+1\le m/2$ and $((\rho+1)2^\ell-1-r)/m<2^{\ell-1}$, so $\epsilon=0$ on all of $I_\ell$.
\end{proof}

In Lemma~\ref{lem:rconcat} the boundary term is the only interaction between blocks; the block additivity of Lemma~\ref{lem:block}, which is for digit counts with $c\ne0$, is the special case where the boundary term vanishes. Below, the boundary term is absorbed by using the effective count of a coordinate state relative to a layer, not by assuming additivity.

\subsection{The odd modulus}

Fix odd $k\ge1$, $h=(k-1)/2$, $0\le r<k$, and $T=T(k,r)$. Coordinate states are $(\beta,xs)$, $\beta\in[0,k)$, $xs=(\text{started},kmp,cnt)$. Define the effective count in layer $\beta$ by $\operatorname{eff}_\beta(xs)=cnt+kmp\cdot\delta_\beta\pmod M$ for started $xs$, and $0$ for unstarted $xs$, where $\delta_\beta=1$ if $\beta>h$ and $\delta_\beta=0$ otherwise. Write $\operatorname{accbit}(\beta,xs)=[\beta=r\wedge cnt=R]$ (the acceptance bit of the coordinate state, with $cnt=0$ if unstarted). Write $U$ for the unstarted state, that is, $q=0$, identified with $(0,0)$ where stated, and write $K(\beta,xs)$ for the classification key of Theorem~\ref{thm:rsodd}, the tuple consisting of $\beta$ together with $(cnt,kmp)$ if $\beta=h$, $(\operatorname{eff}_\beta,\operatorname{accbit})$ if $\beta=r>h$, and $\operatorname{eff}_\beta$ otherwise.

\begin{theorem}[Odd classification]\label{thm:rsodd}
$Q(\beta,xs)=Q(\beta',xs')$ implies $\beta=\beta'$. Within a layer:
\begin{itemize}
\item if $\beta=h$ (including $k=1$): $(cnt,kmp)$ (with unstarted identified with $(0,0)$) determines the class, and distinct pairs give distinct classes: $2M$ classes in layer $h$;
\item if $\beta=r>h$: $(\operatorname{eff}_\beta,\operatorname{accbit})$ determines the class: exactly two effective counts are split by the acceptance bit (those containing a state with $cnt=R$ and a state with $cnt\ne R$), giving $M+\#\{\text{split eff}\}$ classes;
\item otherwise: $\operatorname{eff}_\beta$ determines the class: $M$ classes.
\end{itemize}
Summing over layers, $\sco_2(T(k,r))=M(k+1)+2[r>h]$.
\end{theorem}
\begin{proof}
We prove sufficiency (same key gives same quotient), necessity (different keys give different quotients), and reachability of every key. Let $N$ have coordinate $(\beta,xs)$, $q=\lfloor N/k\rfloor$, and let a suffix have length $\ell$ and value $e<2^\ell$. Then $V=N2^\ell+e$ satisfies
\[
 V\bmod k=(\beta2^\ell+e)\bmod k,\qquad
 \lfloor V/k\rfloor=q2^\ell+u,\quad u=\Big\lfloor\frac{\beta2^\ell+e}{k}\Big\rfloor<2^\ell.
\]
By~\eqref{eq:rsmem}, the suffix is accepted if and only if $V\bmod k=r$ and $\operatorname{occ}(q2^\ell+u)\equiv R\pmod M$. If $q\ge1$, Lemma~\ref{lem:rconcat} gives
\[
 \operatorname{occ}(q2^\ell+u)\equiv\operatorname{occ}(q)+\operatorname{occ}_\ell(u)
 +[kmp(q)=1\ \wedge\ \text{first digit of padded }u=1].
\]
If $q=0$ (unstarted), $\operatorname{occ}(u)$ with its canonical expansion is used instead; this is the $cnt=0$, $kmp=0$ case of the same formula: leading zeros of the padded block are not counted in $\operatorname{occ}(u)$ but the boundary term with $kmp=0$ is $0$, and internal $11$s of the padded block coincide with those of $u$. Hence acceptance depends on $(\beta,xs)$ only through $(\beta,cnt,kmp)$.

\emph{Reachability.} $(\beta,U)$ is reached by $N=\beta$ ($q=0$). $(\beta,(1,kmp,cnt))$ is reached by $N=\beta+kq$ with $q\ge1$ of last digit $kmp$ and $\operatorname{occ}(q)\equiv cnt\pmod M$, which exists by Lemma~\ref{lem:rconcat} attainability with $A\ge1$: take $1\le c\le M$, $c\equiv cnt\pmod M$, $q=B_c$ respectively $B_c+1$ ($c=M$ when $cnt=0$ and $kmp=0$, so $q=B_M\ge1$; $c=0$ would give $q=0$, that is, $(\beta,U)$). By Lemma~\ref{lem:rcoord} the states listed from $(0,S)$ are exactly the reachable coordinates, so the key count below is the state count, not only an upper bound.

\emph{Sufficiency.} It suffices to show the key $K(\beta,xs)$ is a right congruence for the Moore partition: states with the same key have the same acceptance bit $[\beta=r\wedge cnt=R]$ and their successors ($d\in\{0,1\}$) have the same key. Acceptance: if $\beta\ne h$ and $\beta\ne r>h$, same $\operatorname{eff}$ forces same acceptance (if $\beta=r\le h$ then $\delta_\beta=0$ so $\operatorname{eff}=cnt$; if $\beta\ne r$ acceptance is $0$). Successors: reading $d$ sends $(\beta,xs)$ to $(\beta',xs')$ with $\beta'=(2\beta+d)\bmod k$ and $xs'$ obtained by feeding carry $c_d=\lfloor(2\beta+d)/k\rfloor\in\{0,1\}$ into $xs$: feeding $0$ sends $(1,kmp,cnt)\mapsto(1,0,cnt)$ and $U\mapsto U$; feeding $1$ sends $(1,kmp,cnt)\mapsto(1,1,cnt+kmp)$ and $U\mapsto(1,1,0)$. Hence, with $\delta_\beta=[\beta>h]$, $\operatorname{eff}'=cnt$ if $c_d=0$, and $cnt+kmp+\delta_{\beta'}$ if $c_d=1$.

Case $\beta<h$ ($\delta_\beta=0$): $c_d=0$ for both $d$ ($2\beta+1\le2h-1=k-2<k$), so successor $\operatorname{eff}'=cnt$ on both sides (new $kmp=0$), agreeing. Case $\beta>h$ ($\delta_\beta=1$): $c_d=1$ for both $d$ ($2\beta\ge k+1$), so $\operatorname{eff}'=cnt+kmp+\delta_{\beta'}$, and equal $\operatorname{eff}=cnt+kmp$ gives equal $\operatorname{eff}'$. When the successor lands in $\beta'=h$ or $\beta'=r>h$, split by carry. If $\beta<h$ ($c_d=0$), the full successor pair is $(kmp',cnt')=(0,\operatorname{eff})$: $c_d=0$ forces $kmp'=0$ and $cnt'=cnt=\operatorname{eff}$ since $\delta_\beta=0$ (for $U$, $U\xrightarrow{0}U$ is identified with $(0,0)$). If $\beta>h$ ($c_d=1$), $(kmp',cnt')=(1,\operatorname{eff})$: $c_d=1$ forces $kmp'=1$ and $cnt'=cnt+kmp=\operatorname{eff}$ (for $U$, $cnt'=0=\operatorname{eff}$). In both cases equal $\operatorname{eff}$ gives equal $(kmp',cnt')$, and at $\beta'=r>h$ equal $\operatorname{accbit}=[\operatorname{eff}=R]$. (Example: $k=5$, $h=2$, $\beta=1$, $d=0$ lands at $\beta'=2=h$ with $c_d=0$ and pair $(0,\operatorname{eff})$, not $(1,\operatorname{eff})$.) Layer $h$ is full (no merging). The $\operatorname{accbit}$ layer $\beta=r>h$ is handled by including the bit in the key; its successors at $\beta'=r$ (possible only for $r=k-1$ and $d=1$) have $cnt'=cnt+kmp=\operatorname{eff}$, so the successor $\operatorname{accbit}$ $[\operatorname{eff}=R]$ agrees.

Unstarted states at arbitrary $\beta$: $(\beta,U)$ and $(\beta,(1,0,0))$ both have $\operatorname{eff}=0$. Under carry $0$, $U\mapsto U$ and $(1,0,0)\mapsto(1,0,0)$; under carry $1$, both map to $(1,1,0)$. In both cases the successors have the same key at $\beta'$. Hence $U$ merges with $(1,0,0)$ in every merged layer, and with the $(0,0)$ full pair in layer $h$.

\emph{Necessity.} Different layers $\beta\ne\beta'$: take $\ell$ large and a hitting suffix from side $1$ (below) accepted from side $1$; from side $2$ the residue is $r+(\beta'-\beta)2^\ell\not\equiv r\pmod k$ since $2$ is a unit modulo $k$ ($k$ odd) and $\beta'\ne\beta$. Hence quotients differ.

Hitting values: for fixed $\ell$, the $u$ with $(\beta2^\ell+e)\bmod k=r$ for some $e<2^\ell$ form the interval $I_\ell=[\lceil(\beta2^\ell-r)/k\rceil,\lfloor((\beta+1)2^\ell-1-r)/k\rfloor]$ (length $\to\infty$). The first padded digit of $u$ (bit $\ell-1$) equals $\delta_\beta$ on all of $I_\ell$ when $\beta\ne h$, for $\ell$ large: if $\beta>h$ then $\lceil(\beta2^\ell-r)/k\rceil\ge2^{\ell-1}$ (since $(\beta2^\ell-r)/k>2^{\ell-1}-1$) and the right end is $<2^\ell$; if $\beta<h$ then $((\beta+1)2^\ell-1)/k<2^{\ell-1}$. At $\beta=h$, $I_\ell$ straddles $2^{\ell-1}$ and each side $I_\ell\cap[0,2^{\ell-1})$, $I_\ell\cap[2^{\ell-1},2^\ell)$ has length $\to\infty$ (each of length $2^{\ell-1}/k+O(1)$, since $h/k=1/2-1/(2k)$ and $(h+1)/k=1/2+1/(2k)$; for $k=1$ both lengths are $2^{\ell-1}$). Inside either side (respectively all of $I_\ell$ if $\beta\ne h$), fix an aligned block $[A2^P,(A+1)2^P)$ contained in that side ($P=4M+3$, possible for $\ell$ large since the side length $\to\infty$; the block has length $2^P$ and its start is $A2^P$) and write $u=A2^P+w_{c,e}$ as in Lemma~\ref{lem:rconcat} with $A$ fixed and $w_{c,e}=B_c+e<2^{P-1}$. Lemma~\ref{lem:rconcat} gives $\operatorname{occ}_\ell(u)=\operatorname{occ}_{\ell-P}(A)+c$, attaining every residue modulo $M$ as $c$ ranges over $[0,M)$; the boundary term between $kmp(q)$ and the first padded digit of $u$ is $[kmp\cdot\epsilon]$ with $\epsilon$ the side's fixed first digit, hence absorbed into $\operatorname{eff}_\beta=cnt+kmp\cdot\delta_\beta$ on the first-digit-$1$ side and $0$ on the first-digit-$0$ side.

(a) $\operatorname{eff}$ differs ($\beta\ne h$): choose $u\in I_\ell$ with $\operatorname{occ}_\ell(u)\equiv R-\operatorname{eff}_1$; side $1$ accepts since its total is $\operatorname{eff}_1+\operatorname{occ}_\ell(u)$ (first digit $\delta_\beta$), and side $2$ rejects since its $\operatorname{eff}$ differs.

(b) Layer $h$, $cnt$ differs: use the first-digit-$0$ side of $I_\ell$ as in (a) with $\delta_h=0$. Layer $h$, $cnt$ equal and $kmp$ differs: the digit $1$ has carry $1$ at $h$ ($2h+1=k$), sending the states to the $3$-tuples $(0,(1,1,cnt+1))$ and $(0,(1,1,cnt))$ with different $\operatorname{eff}$ in layer $0$; the suffix separating these successors by (a), prefixed by $1$, separates the originals. For $k\ge3$, $0\ne h$ and (a) applies to layer $0$; for $k=1$, $h=0$, layer $0$ is layer $h$ itself and the two successors differ in $cnt$, so the first sentence of (b) (first-digit-$0$ side at $\beta=h$) separates them.

(c) Layer $r>h$, same $\operatorname{eff}$, $\operatorname{accbit}$ differs: the empty word separates.

Counting keys and using reachability: layers $\beta\ne h,r$ contribute $M$ each; layer $h$ contributes $2M$; layer $r>h$ contributes $M+2$ (two $\operatorname{eff}$ classes, $\operatorname{eff}=R$ and $\operatorname{eff}=R+1$, are split by the $\operatorname{accbit}$; they are distinct modulo $M$ since $M\ge2$, and each contains an accepting and a non-accepting coordinate, including the unstarted/$(1,0,0)$ part of $\operatorname{eff}=R$ when $R=0$). If $r>h$: $M(k-2)+2M+(M+2)=M(k+1)+2$. If $r<h$ or $r=h$: $M(k-1)+2M=M(k+1)$. For $k=1$: $h=0$, one layer, count $2M=M(1+1)$, correct. Hence $\sco_2(T(k,r))=M(k+1)+2[r>h]$.
\end{proof}

\subsection{The multiplier step}

Fix $m\ge1$, $0\le r<m$, $d_0\in\{0,1\}$, $r'=2r+d_0$, $T=T(m,r)$, $T'=T(2m,r')$. The quotient identity~\eqref{eq:shift}--\eqref{eq:pairs} of Section~\ref{sec:multiplier}, proved there for digit counts and valid verbatim here since it is pure arithmetic, gives
\[
 Q'_N=\bigl(\{\varepsilon\}\ \text{if }N\in T'\bigr)\ \dot\cup\ \{vd_0:v\in Q_N\},
\]
where $Q_N,Q'_N$ are quotients for $T,T'$. Hence $Q'_N$ is determined by the pair $(Q_N,t(N))$, $t(N)=[N\in T']$, and
\begin{equation}\label{eq:rsstep}
 \sco_2(T')=\#\{(Q_N,t(N)):N\ge0\}
 =\sco_2(T)+\#\{\text{$T$-classes split by }t\}.
\end{equation}

\begin{lemma}[Multiplier step]\label{lem:rsstep}
Let $\delta=\sco_2(T(2m,r'))-\sco_2(T(m,r))$. If $m$ is odd with $m=k$ and $h=(k-1)/2$: $\delta=0$ if $r'=h$, $\delta=1$ if $r'<k$ and $r'\ne h$, $\delta=2$ if $r'\ge k$. If $m$ is even ($m=k2^z$, $z\ge1$): $\delta=1$ if $r'<m$, $\delta=2$ if $r'\ge m$. The value is independent of $M$ and $R$.
\end{lemma}
\begin{proof}
By~\eqref{eq:rsstep} it suffices to count $T$-classes on which $t$ is nonconstant. Only classes containing a member of $T'$ can split (on all other classes $t\equiv0$). Members of $T'$ are $N=r'+2my$, $y\in X_{M,R}$ ($y=0$ allowed if and only if $R=0$). Write $r'=mq_0+s_0$, $q_0\in\{0,1\}$ (since $r'<2m$), $s_0=r'\bmod m$. Then $N\bmod m=s_0$ and $\lfloor N/m\rfloor=q_0+2y$.

\emph{Member coordinates.} For $y\ge1$, $y\in X_{M,R}$: if $q_0=0$, $\lfloor N/m\rfloor=2y$, so $xs=(1,0,R)$ (started, $kmp=0$ since $2y$ is even, $cnt=\operatorname{occ}(y)=R$). If $q_0=1$, $\lfloor N/m\rfloor=2y+1$: $kmp=1$ (odd), and $\operatorname{occ}(2y+1)=\operatorname{occ}(y)+[y\text{ odd}]$, so $xs=(1,1,R+b)$ with $b=[y\text{ odd}]$. Both parities of $y\in X_{M,R}$ occur with $y\ge1$ (Lemma~\ref{lem:rconcat}: $y$ even via $y=2y_0$ with $\operatorname{occ}(y_0)\equiv R$; $y$ odd via $y=2y_0+1$ with $\operatorname{occ}(y_0)\equiv R$ or $R-1$ according as $y_0$ is even or odd; Lemma~\ref{lem:rconcat} gives both). For $y=0$ (only if $R=0$): $\lfloor N/m\rfloor=q_0$, so $xs=U$ if $q_0=0$ and $(1,1,0)$ if $q_0=1$.

\emph{The $q_0=1$ splitting (any $m$).} Members lie at $(s_0,(1,1,R))$ ($y$ even) and $(s_0,(1,1,R+1))$ ($y$ odd); these are in distinct $T$-classes, by the following direct argument valid for every $m\ge1$. Fix $\ell$ large and let $I_\ell(m,r,s_0)$ be the hitting interval for starting layer $s_0$ modulo $m$ and target $r$ (Lemma~\ref{lem:rconcat}, hitting intervals). One side of $I_\ell$ (either $I_\ell\cap[0,2^{\ell-1})$ or $I_\ell\cap[2^{\ell-1},2^\ell)$) has length $\ge2^{P+1}$ and contains a $2^P$-aligned block (on which the top bits of $u$, including the second digit, are constant); on that side the first padded digit $\epsilon\in\{0,1\}$ is fixed, so for $v=2y+1$ with $xs(v)=(1,1,c)$,
$\operatorname{occ}(v2^\ell+u)\equiv c+\operatorname{occ}_\ell(u)+\epsilon\pmod M$ differs by $1\pmod M$ between $c=R$ and $c=R+1$ (nonzero since $M\ge2$). Choosing $u$ in that block with $R+\operatorname{occ}_\ell(u)+\epsilon\equiv R\pmod M$ (possible by Lemma~\ref{lem:rconcat}, varying $c$ in $B_c$) separates $(s_0,(1,1,R))$ from $(s_0,(1,1,R+1))$. Each class splits internally: within the single coordinate $(s_0,(1,1,R+b))$, $v=\lfloor N/m\rfloor=2y+1$ has $xs(v)=(1,1,R+b)$ if and only if $\operatorname{occ}(y)+[y\text{ odd}]\equiv R+b$; for $y$ even this is $\operatorname{occ}(y)\equiv R+b$ ($t=0$ unless $b=0$), for $y$ odd it is $\operatorname{occ}(y)\equiv R+b-1$ ($t=1$ if and only if $b=1$). Both parities occur with the same $xs$ by Lemma~\ref{lem:rconcat} (choose $y$ of either parity in $X_{M,R}$ or in the shifted class $X_{M,R+b}$ and $X_{M,R+b-1}$ accordingly), giving $t=1$ and $t=0$ representatives in the same coordinate fibre, hence in the same $T$-class. So both $q_0=1$ member classes split, for odd and even $m$: contribution $2$.

\emph{The $q_0=0$ case.} Members ($y\ge1$) lie at $(s_0,(1,0,R))$; the $y=0$ member ($R=0$) lies at $(s_0,U)$. Every $N$ at coordinate $(s_0,(1,0,R))$ has $v=\lfloor N/m\rfloor$ even with $\operatorname{occ}(v)\equiv R$, hence $v=2y$ with $y\in X_{M,R}$, that is, $N\in T'$ ($t\equiv1$ on this fibre); every $N$ at $(s_0,U)$ is $N=s_0$ ($t=1$ if and only if $R=0$). Splitting therefore comes from another coordinate in the same Moore class.

Odd $m=k$ ($q_0=0$, $r'=s_0<k$): Theorem~\ref{thm:rsodd} applies. $r'<h$: $\operatorname{eff}=cnt$, layer merged. Member $(r',(1,0,R))$; partner $(r',(1,1,R))$ (same $\operatorname{eff}$, $v=2y+1$ odd with $\operatorname{occ}(y)=R-1$): $t=0$ since $v\not\equiv0\pmod2$. Split: contribution $1$. $h<r'<k$: $\delta_{r'}=1$, $\operatorname{eff}=cnt+kmp$. Member $(r',(1,0,R))$ has $\operatorname{eff}=R$; partner $(r',(1,1,R-1))$ has $\operatorname{eff}=R$ and $t=0$ ($v$ odd). Merge is via $\operatorname{eff}$ in layer $r'$; note $r'\ne r$ here: $r'=2r+d_0>h\ge0$ gives $r>0$, hence $r'=2r+d_0>r$, so neither state is at the acceptance layer $\beta=r$ and both values of $\operatorname{accbit}$ are $0$. Split: contribution $1$. $r'=h$: layer $h$ is full. The member coordinate $(h,(1,0,R))$ is alone in its class $\{(h,(1,0,R))\}$ for $R\ne0$, and for $R=0$ its class is $\{(h,U),(h,(1,0,0))\}$, both realized only by members ($U$ only by $N=h=r'$, a member since $R=0$). Hence unsplit: contribution $0$. Subcase $r'<k$, $q_0=0$ thus gives $\delta=0$ if $r'=h$, else $1$.

Even $m$ ($q_0=0$, $r'=s_0<m$): we use only the one-step successor table of Lemma~\ref{lem:rcoord}, valid for every $m\ge1$. First, $U\sim(1,0,0)$ in every layer for arbitrary $m$: both states have $cnt=0$ (hence the same acceptance bit $[cnt=0]$, that is, both are accepting if and only if $R=0$ at the layer $\rho=r$), carry $0$ sends $U\mapsto U$ and $(1,0,0)\mapsto(1,0,0)$, and carry $1$ sends both to $(1,1,0)$; by induction on suffix length $(s_0,U)\sim(s_0,(1,0,0))$ for every $m$, with no recourse to Theorem~\ref{thm:rsodd}. In particular the $y=0$, $R=0$ member at $(s_0,U)$ lies in the class of $(s_0,(1,0,0))=(s_0,(1,0,R))$.

The partner is in the same layer $\rho'=s_0$. Put $xs_p=(1,1,R)$ if $2s_0<m$ and $xs_p=(1,1,R-1)$ if $2s_0\ge m$. The successors of $(s_0,(1,0,R))=(\rho',xs_m)$ and $(\rho',xs_p)$ under digits $0,1$ are identical as coordinate states, except for the boundary digit $1$ at an odd $h$-layer ($2\rho'+1=m$ is impossible for even $m$, since $m$ is even and $2\rho'+1$ is odd; the Theorem~\ref{thm:rsodd} $h$-phenomenon therefore does not occur): indeed, if $2\rho'<m$ (respectively $2\rho'\ge m$) the carries are $(0,0)$ (respectively $(1,1)$), both successors have the same layer $\rho''=(2\rho'+d)\bmod m$ and the same $xs''$: for carry $0$ both go to $(1,0,R)$; for carry $1$ both go to $(1,1,R)$ since $cnt'+kmp'=R+0$ from $xs_m$ and $(R-1)+1=R$ from $xs_p$.

Acceptance bits (empty word) agree, proved directly: $\operatorname{accbit}(\rho,xs)=[\rho=r\wedge cnt=R]$.
\begin{itemize}
\item If $2s_0\ge m$: $s_0=r$ is impossible. Indeed $s_0=r'=2r+d_0\ge2r$; $s_0=r$ forces $r=0$ and $d_0=0$, hence $s_0=0$, contradicting $2s_0\ge m\ge2$. So both values of $\operatorname{accbit}$ are $0$ regardless of $cnt$.
\item If $2s_0<m$: $xs_p=(1,1,R)$ also has $cnt=R$, so both values of $\operatorname{accbit}$ equal $[s_0=r]$.
\end{itemize}
Hence the two coordinates have the same $\operatorname{accbit}$. Successors are identical coordinate states: if $2s_0<m$ the carries are $(0,0)$ and both successors are $(\rho'',(1,0,R))$; if $2s_0\ge m$ the carries are $(1,1)$ and both successors are $(\rho'',(1,1,R))$ (boundary $2s_0=m$ is in this branch: $2s_0\ge m$). With equal values of $\operatorname{accbit}$ and identical $1$-step successors, induction on suffix length over the coordinate DFA (Lemma~\ref{lem:rcoord}) gives $Q(s_0,(1,0,R))=Q(s_0,xs_p)$. Reachability of $(s_0,xs_p)$: take $v$ odd, $v\ge1$, with $\operatorname{occ}(v)\equiv R$ respectively $R-1$ (Lemma~\ref{lem:rconcat} attainability, $B_c+1$ with $1\le c\le M$) and $N=s_0+mv$; then $\lfloor N/m\rfloor=v$ gives $xs(v)=(1,1,R)$ respectively $(1,1,R-1)=xs_p$. The partner fibre has $t=0$: its $v=\lfloor N/m\rfloor$ is odd, so $N=s_0+mv$ with $v$ odd gives $N\bmod 2m=s_0+m\ne s_0=r'$. Hence the member class splits for every even $m$, $r'<m$, and every $R$: contribution $1$. No $1^t$ argument is used.

Together: $m$ odd gives $\delta=0$ if $r'=h$, $1$ if $r'<k$ and $r'\ne h$, $2$ if $r'\ge k$; $m$ even gives $\delta=1$ if $r'<m$ and $2$ if $r'\ge m$. The value $\delta$ is independent of $M$ and $R$ (the witnesses above use only parities and $\operatorname{occ}\bmod M$ prescribed by Lemma~\ref{lem:rconcat}).
\end{proof}

\subsection{Assembly}

\begin{proof}[Proof of Theorem~\ref{thm:rs}]
Iterating Lemma~\ref{lem:rsstep} from $m=k$ (odd) up to $m=k2^z$ gives the formula of Theorem~\ref{thm:rs}. For $z=0$ this is Theorem~\ref{thm:rsodd}. For $z\ge1$, step $j$ ($1\le j\le z$) goes from $m_{j-1}=k2^{j-1}$ to $m_j=k2^j$ with new remainder $r'=r_j=\lfloor r/2^{z-j}\rfloor$; the chain identities are $\sco_2(T(m_j,r_j))=\sco_2(T(m_{j-1},r_{j-1}))+\Delta_j$ with $r_{j-1}=\lfloor r_j/2\rfloor$, that is, $\sco_2(k2^z,r)=\sco_2(k,\lfloor r/2^z\rfloor)+\sum_{j=1}^{z}\Delta_j$.

First step ($j=1$, $m=k$ odd): $r_1=a=\lfloor r/2^{z-1}\rfloor$. $\Delta_1=0$ if $a=h$; $=1$ if $a<k$ and $a\ne h$; $=2$ if $a\ge k$ (Lemma~\ref{lem:rsstep}, odd case). Subsequent steps ($j\ge2$, $m$ even): $r_j=\lfloor r/2^{z-j}\rfloor$; $r_j<m_{j-1}=k2^{j-1}$ if and only if $a<k$ (both sides scale by $2^{j-1}$: $r_j<k2^{j-1}\iff r<k2^{z-1}\iff a<k$, with the boundary $r=k2^{z-1}$ giving $a=k$ and $r_j=k2^{j-1}$, not $<$). Hence each subsequent step adds $1$ if $a<k$ and $2$ if $a\ge k$ (Lemma~\ref{lem:rsstep}, even case).

Write $b=\lfloor r/2^z\rfloor=\lfloor a/2\rfloor$. By Theorem~\ref{thm:rsodd}, $\sco_2(T(k,b))=M(k+1)+2[b>h]$. The total extra over $M(k+1)$ is $2[b>h]+\Delta_1(a)+(z-1)(1+[a\ge k])$, which must equal $e(a)$: if $a<k$, then $b\le\lfloor(k-1)/2\rfloor=h$, so $2[b>h]=0$ and the extra is $\Delta_1(a)+(z-1)$, giving $0+z-1=e(h)$ for $a=h$ and $1+z-1=z=e(a)$ for $a<k$, $a\ne h$; if $a=k$, then $b=\lfloor k/2\rfloor=h$, so $2[b>h]=0$ and $\Delta_1(k)=2$, giving extra $0+2+2(z-1)=2z=e(k)$; if $a>k$, then $b=\lfloor a/2\rfloor\ge h$ and $b>h\iff a\ge2h+2=k+1\iff a>k$, giving extra $2+2+2(z-1)=2z+2=e(a)$. All cases match.

$R$-independence: the increment $\delta$ of Lemma~\ref{lem:rsstep} does not involve $R$ (member coordinates use $R$ only through $xs$ values, and splitting in the odd case used Theorem~\ref{thm:rsodd} whose count is $R$-independent: the $\operatorname{accbit}$ layer $\beta=r>h$ contributes $+2$ for every $R$, since two $\operatorname{eff}$ classes split, $\operatorname{eff}=R$ and $R+1$, distinct modulo $M$ because $M\ge2$). The even case of Lemma~\ref{lem:rsstep} is $R$-independent by the same token (parity argument). The branch $e(a)=z-1$ at $a=h$ comes from the first step: $\Delta_1=0$ there by the odd case of Lemma~\ref{lem:rsstep} (layer $h$ is full in Theorem~\ref{thm:rsodd}, so the member class does not split), together with $2[b>h]=0$ since $b=\lfloor h/2\rfloor\le h$ and $z-1$ further steps each adding $1$.
\end{proof}

\section{Block counts in bases \texorpdfstring{$b\ge3$}{b>=3}}\label{sec:blockb}

Throughout this section the base is $b\ge3$, read from most significant to least significant digit, and $\rep_b(0)=\varepsilon$ with $0^*$ prefixes allowed, as in Section~\ref{sec:prefix}. Put $c=b-1$. For $x\ge0$ let $\operatorname{occ}(x)$ be the number of (possibly overlapping) occurrences of the block $cc$ in $\rep_b(x)$, so $\operatorname{occ}(0)=0$. Fix $M\ge2$ and $0\le R<M$, and put
\[
 X_{b,M,R}=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}.
\]
For $m\ge1$ and $0\le r<m$ put $T(m,r)=mX_{b,M,R}+r$. Write $m=kb^z$ with $\gcd(k,b)=1$, $z\ge0$, and put $t=\lfloor k(b-1)/b\rfloor$ and $\delta=kc-bt$; since $\gcd(k,b)=1$, $1\le\delta\le b-1$ and $bt\le kc<b(t+1)$.

Section~\ref{sec:block} treats base $2$ and the block $11$. This section treats base $b\ge3$ and the block $cc$ with $c=b-1$. The minimal automaton of $X_{b,M,R}$ is again not a permutation automaton (Lemma~\ref{lem:tdX}), so Theorems~\ref{thm:pA} and~\ref{thm:pB} do not apply. At $b=2$ the formula of Theorem~\ref{thm:td} below differs from Theorem~\ref{thm:rs} only for $z\ge1$ at $a=h$, where $h=(k-1)/2$; Theorem~\ref{thm:td} is therefore stated only for $b\ge3$. The hypothesis $b\ge3$ is used in the $q_0<c$ splitting of Lemma~\ref{lem:tdstep}, where $[0,c)$ must contain at least two digits.

\begin{theorem}[Block counts in bases $b\ge3$]\label{thm:td}
Let $b\ge3$, $M\ge2$, $0\le R<M$, $k\ge1$ with $\gcd(k,b)=1$, $z\ge0$, and $0\le r<kb^z$. Write $t=\lfloor k(b-1)/b\rfloor$. For $z=0$,
\[
 \sco_b(T(k,r))=M(k+1)+2[r>t].
\]
For $z\ge1$, with $a=\lfloor r/b^{z-1}\rfloor$ (so $0\le a<bk$),
\[
 \sco_b(T(kb^z,r))=M(k+1)+z(1+[a\ge k(b-1)])+2[a\ge b(t+1)].
\]
In particular the value is independent of $R$.
\end{theorem}

The proof has four parts after the coordinate description of Lemma~\ref{lem:tdcoord}: the minimal automaton of $X_{b,M,R}$ (Lemma~\ref{lem:tdX}), block concatenation and attainability (Lemma~\ref{lem:tdconcat}), the classification for modulus coprime to $b$ (Theorem~\ref{thm:tdcop}), and the multiplier step (Lemma~\ref{lem:tdstep}) iterated from the coprime case. Lemma~\ref{lem:tdcoord} and the quotient identity in Lemma~\ref{lem:tdstep} are pure arithmetic and follow the same proof as in Section~\ref{sec:block} with $b$ in place of $2$; the remaining arguments are proved here in base $b$. Since $M\ge2$, residues $R$ and $R+1$ are distinct modulo $M$ wherever this is used below.

\subsection{The \texorpdfstring{$X_{b,M,R}$}{X} automaton}

\begin{lemma}[Minimal automaton of $X_{b,M,R}$]\label{lem:tdX}
$\operatorname{occ}(x)$ is the number of positions $j$ at which both the $j$-th and $(j+1)$-th digits of $\rep_b(x)$ are equal to $c$. The set $X_{b,M,R}$ is recognized by the automaton with states $\{S\}\cup\{(\ell,\mu):\ell\in\{0,1\},\mu\in\Z/M\Z\}$, initial state $S$, transitions
\[
 S\xrightarrow{0}S,\qquad S\xrightarrow{d}(0,0)\ \text{for }d\notin\{0,c\},\qquad S\xrightarrow{c}(1,0),
\]
\[
 (\ell,\mu)\xrightarrow{d}(0,\mu)\ \text{for }d\ne c,\qquad (\ell,\mu)\xrightarrow{c}(1,\mu+\ell),
\]
and accepting states those with $\mu=R$ (that is, $(\ell,R)$ accepting, and $S$ accepting if and only if $R=0$). In the minimal DFA, $S$ and $(0,0)$ coincide, and $\sco_b(X_{b,M,R})=2M$.
\end{lemma}
\begin{proof}
By definition $\operatorname{occ}(x)$ counts adjacent pairs $cc$ in $\rep_b(x)$, which is exactly the displayed digit-pair count. Reading $\rep_b(x)$ from left to right, the state $(\ell,\mu)$ records whether the last digit read was $c$ ($\ell=1$) or not ($\ell=0$), and $\operatorname{occ}$ so far modulo $M$ ($\mu$): reading $c$ after $\ell=1$ creates one new occurrence, reading any other digit creates none and sets $\ell=0$. While only leading zeros have been read the automaton is in $S$; a first digit $d\ne0$ goes to $(\ell,0)$ with $\ell=[d=c]$ (a single digit has $\operatorname{occ}=0$), and digit $0$ keeps it in $S$. This is the transition stated above.

$S$ and $(0,0)$ have the same behaviour: from $S$, reading $0^t$ stays at $S$; if $w$ has a first nonzero digit, the state thereafter is the one obtained by reading the suffix of $w$ from its first nonzero digit starting at that digit's image of $S$, which coincides with reading $w$ from $(0,0)$ because $(0,0)$ on the initial zeros stays at $(0,0)$ and both go to $(\ell,0)$ on the first nonzero digit $d$ with $\ell=[d=c]$. They agree in acceptance ($S$ accepting if and only if $R=0$ if and only if $(0,0)$ accepting) and in transitions on every digit, so they are identified in the minimal DFA.

The remaining $2M$ states are pairwise distinguishable. First let $\mu\ne\mu'$. The word $w=0c^s$, with $1\le s\le M$ chosen so that $s\equiv R-\mu+1\pmod M$, separates $(\ell,\mu)$ from $(\ell',\mu')$: the initial $0$ sends both states to last-digit $0$ with counts $\mu,\mu'$ unchanged, and then $c^s$ adds $s-1$ to the count on both sides (the first $c$ adds $0$ from last-digit $0$, each further $c$ adds $1$), so the resulting counts are $\mu+s-1\equiv R$ and $\mu'+s-1\not\equiv R$ modulo $M$. The prepended $0$ is essential: $c^s$ alone does not separate $(1,\mu)$ from $(0,\mu+1)$, since the first digit $c$ sends both to $(1,\mu+1)$.

If $\mu=\mu'$ but $\ell\ne\ell'$, say $\ell=1$, $\ell'=0$: from $(\ell,\mu)$ the word $c^s$ with $1\le s\le M$, $s\equiv R-\mu\pmod M$, ends at count $\mu+s\equiv R$ (accepted); from $(\ell',\mu')$ it ends at $\mu+s-1\equiv R-1\not\equiv R$ (rejected, since $M\ge2$). Thus all $2M$ classes are distinct and $\sco_b(X_{b,M,R})=2M$.
\end{proof}

\subsection{Coordinates}

For $m\ge1$, $0\le r<m$, and a prefix value $N\ge0$, write $Q_N=\{v:Nb^{|v|}+\val_b(v)\in T(m,r)\}$ as in Section~\ref{sec:prefix}; then $\sco_b(T(m,r))$ is the number of distinct sets $Q_N$. Membership has the form
\begin{equation}\label{eq:tdmem}
 N\in T(m,r)\iff N\bmod m=r\ \text{and}\ \lfloor N/m\rfloor\in X_{b,M,R},
\end{equation}
since $N=mn+r$ with $n\in X_{b,M,R}$ if and only if the two conditions hold.

\begin{lemma}[Coordinate DFA]\label{lem:tdcoord}
Let $m\ge1$ and $0\le r<m$. The DFA with states $(\rho,\xi)$, where $\rho\in[0,m)$ and $\xi$ is a state of the $X_{b,M,R}$ automaton obtained by feeding the carry digits $\lfloor(b\rho+d)/m\rfloor$ ($d\in\{0,\dots,b-1\}$) into the $X_{b,M,R}$ automaton (suppressing zero carries while the $X_{b,M,R}$ state is unstarted), with initial state $(0,S)$ and accepting states $\rho=r$ and $\xi$ accepting, recognizes $0^*\rep_b(T(m,r))$. Hence $\sco_b(T(m,r))$ equals the number of Moore classes of this reachable coordinate DFA.
\end{lemma}
\begin{proof}
Reading the digits of $N$ maintains $\rho=N\bmod m$. Write $N=bN'+d$ with $0\le d<b$. If $N'=mq'+\rho'$ and $\kappa=\lfloor(b\rho'+d)/m\rfloor$, then $N=m(bq'+\kappa)+(b\rho'+d\bmod m)$, so $\lfloor N/m\rfloor=b\lfloor N'/m\rfloor+\kappa$ and the successive carries are the digits of $\lfloor N/m\rfloor$ (division by $m$ in base $b$). Leading zero carries are suppressed exactly while $\lfloor N/m\rfloor=0$, matching the unstarted state $S$ feeding $\rep_b(0)=\varepsilon$. Acceptance is~\eqref{eq:tdmem}. Moore minimization of a complete reachable DFA gives the minimal DFA, whose state count is the number of left quotients.
\end{proof}

We write a coordinate state as $(\rho,xs)$ with $xs=(\text{started},\ell,\mu)$ the $X_{b,M,R}$-state of $q=\lfloor N/m\rfloor$ ($\ell=1$ if and only if the last digit of $q$ is $c$, $\mu=\operatorname{occ}(q)\bmod M$; unstarted if and only if $q=0$). A left quotient $Q_N$ depends only on $(\rho,xs)$; we write $Q(\rho,xs)$. Distinct prefixes with the same coordinate have the same quotient, by Lemma~\ref{lem:tdcoord} applied to suffixes.

\subsection{Concatenation and attainability}

For $s\ge0$ and $0\le u<b^s$, write $\operatorname{occ}_s(u)$ for the number of occurrences of $cc$ inside the $s$-digit zero-padded expansion of $u$.

\begin{lemma}[Block concatenation and attainability]\label{lem:tdconcat}
Let $A\ge1$, $s\ge0$, and $0\le u<b^s$. Write $u$ padded to $s$ digits. Then
\[
 \operatorname{occ}(Ab^s+u)=\operatorname{occ}(A)+\operatorname{occ}_s(u)
 +[(\text{last digit of }A=c)\wedge(\text{first padded digit of }u=c)],
\]
where $\operatorname{occ}_s(u)$ counts $cc$ inside the padded block. For $n\ge1$ put $F_n=(b^2-1)b\sum_{j=0}^{n-1}b^{4j}$ and $F_0=0$, $G_n=F_nb+c$, $H_{n,\ell_0}=F_nb+\ell_0$ ($0\le\ell_0<c$). Then $\operatorname{occ}(F_n)=\operatorname{occ}(G_n)=\operatorname{occ}(H_{n,\ell_0})=n$ for all $n\ge0$; $F_n$ has last digit $0$; $G_n$ has last digit $c$; $H_{n,\ell_0}$ has last digit $\ell_0$; and $\operatorname{occ}(by)=\operatorname{occ}(y)$ for all $y\ge0$. For every $\mu\in\Z/M\Z$ and each $\ell\in\{0,1\}$ there is $A\ge1$ with last digit $c$ if $\ell=1$ and a digit different from $c$ if $\ell=0$, and $\operatorname{occ}(A)\equiv\mu\pmod M$ (take $A=F_n$ respectively $G_n$ with $1\le n\le M$, $n\equiv\mu\pmod M$; when $\mu\equiv0$, $\ell=0$ take $n=M$, so $A=F_M\ge1$ and $\operatorname{occ}(F_M)=M\equiv0$, whereas $F_0=0$ would give the unstarted state). More precisely, for $1\le\ell_0<c$ fixed, the family $H_{n,\ell_0}$ gives, for every residue mod $M$ and every prescribed last digit in $\{0\}\cup\{1,\dots,c-1\}$, a representative $\ge1$; together with $G_n$ this gives all $b$ prescribed last digits.

Fix $P\ge4M+4$ and $L\ge P+1$, and fix $A$ with $1\le A<b^{L-P}$. For $0\le n<M$ and $\ell_0\in[0,b)$ put $w_{n,\ell_0}$ for $F_n$, $G_n$ or $H_{n,\ell_0}$ according as $\ell_0=0$, $\ell_0=c$, $0<\ell_0<c$, and $u=Ab^P+w_{n,\ell_0}$. Then $w_{n,\ell_0}<b^{P-1}$ for all $n<M$: indeed $F_n,G_n,H_{n,\ell_0}<b^{4n+1}\le b^{P-1}$ for $n<M$ and $P\ge4M+4$ (the top block of $F_n$ sits at digits $4j+2,4j+1$, $j<n$, so $F_n<b^{4n}$ and $G_n,H_{n,\ell_0}=bF_n+\text{(digit)}<b^{4n+1}$; and since $n\le M-1$, $4n+1\le4M-3\le P-1$), so digit $P-1$ of $w_{n,\ell_0}$ is $0$; there is no carry between the blocks, the two blocks of $u$ are disjoint, and the boundary pair between them is (least significant digit of $A$, digit $P-1$ of $w$), which is not $cc$ because digit $P-1$ of $w$ is $0$. Also $\operatorname{occ}_P(w_{n,\ell_0})=n$: the $P$-digit padded expansion of any $w<b^P$ is a run of leading zeros followed by $\rep_b(w)$; pairs among the leading zeros and the $0$-to-first-digit pair are never $cc$ (since $0\ne c$), so the internal $cc$ count of the padded block equals $\operatorname{occ}(w)$, which is $n$ for $w_{n,\ell_0}$ (this also covers $w=0$: both sides are $0$). Hence
\[
 \operatorname{occ}_L(u)=\operatorname{occ}_{L-P}(A)+n,
\]
and the last digit of $u$ is $\ell_0$ (digit $0$ of $u$ is digit $0$ of $w$). As $n$ ranges over $[0,M)$, $\operatorname{occ}_L(u)$ runs over all residues mod $M$ (the shift $\operatorname{occ}_{L-P}(A)$ is a fixed constant); as $\ell_0$ varies, all $b$ last digits occur. In particular this holds with $A$ fixed, which fixes all top digits $L-1,\dots,P$ of the $L$-digit padded expansion of $u$ (digit $L-2$ is among them when $L\ge P+2$, so digits $L-1$ and $L-2$ are then referred to separately inside the fixed $A$-part). Write $u_j$ for digit $j$ of $u$, so the boundary term between the top digit $u_{L-1}$ of an $L$-digit padded block and the lower block, namely $[u_{L-1}=c]\cdot[u_{L-2}=c]$, is a fixed constant absorbed into the residue shift. Any interval of length at least $2b^P$ contains a full $b^P$-aligned block $[Ab^P,(A+1)b^P)$, and the $u$ above with $n\in[0,M)$ then attain every residue of $\operatorname{occ}_s(u)\bmod M$ for every $s\ge P+1$ on that block, with $A$ fixed. No condition on $\operatorname{occ}(A)$ is needed.

Hitting intervals. For $m\ge1$, $0\le r<m$, $\rho\in[0,m)$ and $L$ large, put $u=\lfloor(\rho b^L+e)/m\rfloor$ for $e<b^L$. The values $u$ with $(\rho b^L+e)\bmod m=r$ for some $e<b^L$ form the interval $I_L(m,r,\rho)$ (defined in Section~\ref{sec:block}, Lemma~\ref{lem:rconcat}), of length at least $b^L/m-2$. Its endpoints are $\lceil(\rho b^L-r)/m\rceil$ and $\lfloor((\rho+1)b^L-1-r)/m\rfloor$ (the upper end uses $e<b^L$); the first padded digit of $u$ (digit $L-1$) equals $c$ if and only if $u\ge cb^{L-1}$, so the two sides $I_L\cap[0,cb^{L-1})$ ($\epsilon=0$) and $I_L\cap[cb^{L-1},b^L)$ ($\epsilon=1$) are a partition of $I_L$ with constant first-digit indicator. For $L$ large, the longer of the two sides has length at least half of $|I_L|$, hence at least $2b^P$, and contains a $b^P$-aligned block; on that side $\epsilon=[\text{first digit}=c]$ is as just stated. For $m=k$ with $\gcd(k,b)=1$: if $\beta>t$ then $\epsilon=1$ on all of $I_L$ (the whole interval lies above $cb^{L-1}$); if $\beta<t$ then $\epsilon=0$ on all of $I_L$ (the whole interval lies below $cb^{L-1}$, though it may extend above $b^{L-1}$); if $\beta=t$ then, for $L$ large enough (depending on $k$), $I_L$ meets both sides in intervals of length tending to infinity (see Theorem~\ref{thm:tdcop}); for small $L$ one side can be empty.
\end{lemma}
\begin{proof}
The concatenation formula is by inspection of $\rep_b(Ab^s+u)=\rep_b(A)$ followed by the $s$-padded expansion of $u$ ($A\ge1$): occurrences inside the two blocks plus the single boundary pair. The families follow from the disjointness of the digit blocks of $(b^2-1)b^{4j}$: the natural expansion of $(b^2-1)b^{4j}$ is $cc$ at digits $4j+1,4j$ (positions from the right), so $F_n=\sum_j(b^2-1)b^{4j+1}$ is the number whose base-$b$ digits are $c$ at positions $4j+2,4j+1$ for $j<n$ and $0$ elsewhere; consecutive blocks are separated by at least two zeros (positions $4j+3,4j+4$ with the offset), so $\operatorname{occ}(F_n)=n$ counting one $cc$ per block; $F_n$ is divisible by $b$ (factor $b$), hence last digit $0$, and indeed digit $0$ is $0$. $G_n=F_nb+c$ appends digit $c$, creating no new $cc$ (the preceding digit is $0$), so $\operatorname{occ}(G_n)=n$ and last digit $c$. $H_{n,\ell_0}=F_nb+\ell_0$ similarly has $\operatorname{occ}=n$ and last digit $\ell_0$. $\operatorname{occ}(by)=\operatorname{occ}(y)$ because padding $y$ with a trailing $0$ adds no $cc$ pair. The aligned-block statements are the block decomposition shown above: with $A$ fixed and $w_{n,\ell_0}<b^{P-1}$, there is no carry and the boundary digit is $0$, so $\operatorname{occ}_L(Ab^P+w)=\operatorname{occ}_{L-P}(A)+\operatorname{occ}_P(w)$ with $\operatorname{occ}_P(w)=n$ by the leading-zero padding argument above (the padded expansion is leading zeros followed by $\rep_b(w)$; pairs among leading zeros and the $0$-to-first-digit pair are never $cc$, since $0\ne c$). The hitting-interval statements are elementary interval arithmetic: the count is $\lfloor((\rho+1)b^L-1-r)/m\rfloor-\lceil(\rho b^L-r)/m\rceil+1\ge b^L/m-2$; the two sides $I_L\cap[0,cb^{L-1})$ and $I_L\cap[cb^{L-1},b^L)$ partition $I_L$, so the longer one has length at least $b^L/(2m)-1\ge2b^P$ for $L$ large and therefore contains a full aligned block. For $\gcd(k,b)=1$ the endpoint comparison is in Theorem~\ref{thm:tdcop}.
\end{proof}

In Lemma~\ref{lem:tdconcat} the boundary term is the only interaction between blocks; the block additivity of Lemma~\ref{lem:block}, which is for digit counts with $c\ne0$, is the special case where the boundary term vanishes. Below, the boundary term is absorbed by using the effective count of a coordinate state relative to a layer, not by assuming additivity.

\subsection{The coprime modulus}

Fix $k\ge1$ with $\gcd(k,b)=1$, $t=\lfloor kc/b\rfloor$, $\delta=kc-bt\in[1,b-1]$, $0\le r<k$, $T=T(k,r)$. Coordinate states are $(\beta,xs)$, $\beta\in[0,k)$, $xs=(\text{started},\ell,\mu)$. Define the effective count in layer $\beta$ by $\operatorname{eff}_\beta(xs)=\mu+\ell\cdot[\beta>t]\pmod M$ for started $xs$, and $0$ for unstarted $xs$ (with $\ell=0,\mu=0$), where $[\beta>t]$ is $1$ if $\beta>t$ and $0$ otherwise. Write $\operatorname{accbit}(\beta,xs)=[\beta=r\wedge\mu=R]$ (with $\mu=0$ if unstarted). Write $U$ for the unstarted state ($q=0$, identified with $(0,0)$ where stated), and write $K(\beta,xs)$ for the classification key of Theorem~\ref{thm:tdcop}, the tuple consisting of $\beta$ together with $(\ell,\mu)$ if $\beta=t$, $(\operatorname{eff}_\beta,\operatorname{accbit})$ if $\beta=r>t$, and $\operatorname{eff}_\beta$ otherwise.

\begin{theorem}[Coprime classification]\label{thm:tdcop}
$Q(\beta,xs)=Q(\beta',xs')$ implies $\beta=\beta'$. Within a layer:
\begin{itemize}
\item if $\beta=t$ (including $k=1$, where $t=0$): $(\ell,\mu)$ (with unstarted identified with $(0,0)$) determines the class, and distinct pairs give distinct classes: $2M$ classes in layer $t$;
\item if $\beta=r>t$: $(\operatorname{eff}_\beta,\operatorname{accbit})$ determines the class: exactly two effective counts are split by the acceptance bit (those containing a state with $\mu=R$ and a state with $\mu\ne R$), giving $M+\#\{\text{split eff}\}$ classes;
\item otherwise: $\operatorname{eff}_\beta$ determines the class: $M$ classes.
\end{itemize}
Summing over layers, $\sco_b(T(k,r))=M(k+1)+2[r>t]$.
\end{theorem}
\begin{proof}
We prove sufficiency (same key gives same quotient), necessity (different keys give different quotients), and reachability of every key. Let $N$ have coordinate $(\beta,xs)$, $q=\lfloor N/k\rfloor$, and let a suffix have length $L$ and value $e<b^L$. Then $V=Nb^L+e$ satisfies
\[
 V\bmod k=(\beta b^L+e)\bmod k,\qquad
 \lfloor V/k\rfloor=qb^L+u,\quad u=\Big\lfloor\frac{\beta b^L+e}{k}\Big\rfloor<b^L.
\]
By~\eqref{eq:tdmem}, the suffix is accepted if and only if $V\bmod k=r$ and $\operatorname{occ}(qb^L+u)\equiv R\pmod M$. If $q\ge1$, Lemma~\ref{lem:tdconcat} gives
\[
 \operatorname{occ}(qb^L+u)\equiv\operatorname{occ}(q)+\operatorname{occ}_L(u)
 +[\ell(q)=1\ \wedge\ \text{first digit of padded }u=c].
\]
If $q=0$ (unstarted), $\operatorname{occ}(u)$ with its canonical expansion is used instead; this is the $\mu=0$, $\ell=0$ case of the same formula: leading zeros of the padded block are not counted in $\operatorname{occ}(u)$ but the boundary term with $\ell=0$ is $0$, and internal $cc$s of the padded block coincide with those of $u$. Hence acceptance depends on $(\beta,xs)$ only through $(\beta,\mu,\ell)$.

\emph{Reachability.} $(\beta,U)$ is reached by $N=\beta$ ($q=0$). $(\beta,(1,\ell,\mu))$ is reached by $N=\beta+kq$ with $q\ge1$ of last digit $\ell$ (as $c$ if $\ell=1$) and $\operatorname{occ}(q)\equiv\mu\pmod M$, which exists by Lemma~\ref{lem:tdconcat} attainability with $A\ge1$: take $1\le n\le M$, $n\equiv\mu\pmod M$, $q=F_n$ resp.\ $G_n$ resp.\ $H_{n,\ell_0}$ ($n=M$ when $\mu=0$, $\ell=0$, so $q=F_M\ge1$; $n=0$ would give $q=0$, that is, $(\beta,U)$). By Lemma~\ref{lem:tdcoord} the states listed from $(0,S)$ are exactly the reachable coordinates, so the key count below is the state count, not only an upper bound.

\emph{Carry bounds.} Put $\kappa_d=\lfloor(b\beta+d)/k\rfloor$ for $0\le d<b$. Since $b\beta+d<bk$ for $\beta<k$ and $d<b$, we have $\kappa_d\le b-1$ always, and
\begin{equation}\label{eq:tdcarry}
 \kappa_d=c\iff kc\le b\beta+d<k(c+1)=kb.
\end{equation}
If $\beta<t$ then $\beta\le t-1$, so for every $d\in[0,b)$ $b\beta+d\le b(t-1)+(b-1)=bt-1<kc$ (using $bt\le kc$), hence $\kappa_d<c$ for all $d$ by~\eqref{eq:tdcarry}. If $\beta>t$ then $\beta\ge t+1$, so $b\beta\ge b(t+1)>kc$ (using $kc<b(t+1)$) gives $b\beta+d\ge kc$ for all $d$, while $b\beta+d\le b(k-1)+(b-1)<bk$; hence $\kappa_d=c$ for all $d$ by~\eqref{eq:tdcarry}. If $\beta=t$ then $bt+\delta=kc$ with $1\le\delta\le b-1$, so $bt+d\ge kc$ if and only if $d\ge\delta$. For the upper bound, $t<k$ (since $t=\lfloor kc/b\rfloor<k$), so $t\le k-1$ and $bt+d\le b(k-1)+(b-1)=bk-1<bk$ for every $d<b$; hence $\kappa_d=c$ if and only if $d\ge\delta$, and $\kappa_d<c$ if and only if $d<\delta$. This is the only carry fact used below.

\emph{Sufficiency.} It suffices to show the key $K(\beta,xs)$ is a right congruence for the Moore partition: states with the same key have the same acceptance bit $[\beta=r\wedge\mu=R]$ and their successors ($d\in\{0,\dots,b-1\}$) have the same key. Acceptance: if $\beta\ne t$ and $\beta\ne r>t$, same $\operatorname{eff}$ forces same acceptance (if $\beta=r\le t$ then $[\beta>t]=0$ so $\operatorname{eff}=\mu$; if $\beta\ne r$ acceptance is $0$). Successors: reading $d$ sends $(\beta,xs)$ to $(\beta',xs')$ with $\beta'=(b\beta+d)\bmod k$ and $xs'$ obtained by feeding carry $\kappa_d$ into $xs$: feeding $\kappa<c$ sends $(1,\ell,\mu)\mapsto(1,0,\mu)$ ($U\mapsto U$ if $\kappa=0$, else $(1,0,0)$); feeding $\kappa=c$ sends $(1,\ell,\mu)\mapsto(1,1,\mu+\ell)$ and $U\mapsto(1,1,0)$.

Case $\beta<t$: $\kappa_d<c$ for all $d$, so the successor $xs'$ has $\ell'=0$ and $\mu'=\mu$ ($U$ case: $\mu'=0$), and $\operatorname{eff}_{\beta'}(xs')=\mu'=\mu=\operatorname{eff}_\beta$ (since $[\beta>t]=0$; note if $\beta'=t$ the successor key is the full pair $(0,\mu)$, same on both sides; if $\beta'=r>t$ the successor $\operatorname{accbit}$ is $[\mu'=R]=[\operatorname{eff}=R]$, same).

Case $\beta>t$: $\kappa_d=c$ for all $d$, so $\ell'=1$ and $\mu'=\mu+\ell=\operatorname{eff}_\beta$. If $\beta'\ne t,r$ then $\operatorname{eff}_{\beta'}(xs')=\mu'+\ell'[\beta'>t]=\mu'+[\beta'>t]$; equal $\operatorname{eff}_\beta$ gives equal $\mu'$ via $\mu'=\operatorname{eff}_\beta$ (display above), hence equal $\operatorname{eff}_{\beta'}$. If $\beta'=t$ the successor pair is $(1,\operatorname{eff}_\beta)$, same on both sides. If $\beta'=r>t$ the successor $\operatorname{accbit}$ is $[\mu'=R]=[\operatorname{eff}_\beta=R]$, same.

Case $\beta=t$ is full (no merging), so no congruence condition is required there. The $\operatorname{accbit}$ layer $\beta=r>t$ is handled by including the bit in the key; its successors at $\beta'=r$ have $\mu'=\mu+\ell=\operatorname{eff}$ (carry $c$ since $\beta>t$), so the successor $\operatorname{accbit}$ $[\operatorname{eff}=R]$ agrees.

Unstarted states at arbitrary $\beta$: $(\beta,U)$ and $(\beta,(1,0,0))$ both have $\operatorname{eff}=0$. Under carry $\kappa=0$, $U\mapsto U$ and $(1,0,0)\mapsto(1,0,0)$; under carry $\kappa>0$, both map to $(1,[\kappa=c],0)$. In both cases the successors have the same key at $\beta'$. Hence $U$ merges with $(1,0,0)$ in every merged layer, and with the $(0,0)$ full pair in layer $t$.

\emph{Necessity.} Different layers $\beta\ne\beta'$: take $L$ large and a hitting suffix from side $1$ (below) accepted from side $1$; from side $2$ the residue is $r+(\beta'-\beta)b^L\not\equiv r\pmod k$ since $b$ is a unit mod $k$ ($\gcd(b,k)=1$) and $\beta'\ne\beta$. Hence quotients differ.

Hitting values: for fixed $L$, the $u$ with $(\beta b^L+e)\bmod k=r$ for some $e<b^L$ form the interval $I_L=[\lceil(\beta b^L-r)/k\rceil,\lfloor((\beta+1)b^L-1-r)/k\rfloor]$ (length tending to infinity; in particular, for $L$ large enough depending on $k$, the $\beta=t$ straddling below has both sides nonempty, whereas for small $L$ one side can be empty). The first padded digit of $u$ (digit $L-1$) equals $c$ if and only if $u\ge cb^{L-1}$; it is $c$ on all of $I_L$ when $\beta>t$, and $<c$ on all of $I_L$ when $\beta<t$, for $L$ large: if $\beta>t$ then $\lceil(\beta b^L-r)/k\rceil\ge cb^{L-1}$ (since $(\beta b^L-r)/k>cb^{L-1}-1$: indeed $\beta b^L-r\ge(t+1)b^L-(k-1)>k(cb^{L-1}-1)$ because $b(t+1)>kc$); if $\beta<t$ then $((\beta+1)b^L-1)/k<cb^{L-1}$ (strict: $(\beta+1)b^L-1-kcb^{L-1}=((\beta+1)b-kc)b^{L-1}-1\le-\delta b^{L-1}-1<0$, using $(\beta+1)b\le tb=kc-\delta$). At $\beta=t$, for $L$ large enough (depending on $k$), $I_L$ straddles $cb^{L-1}$ and each side $I_L\cap[0,cb^{L-1})$, $I_L\cap[cb^{L-1},b^L)$ has length tending to infinity (each of length a positive multiple of $b^{L-1}/k$ plus $O(1)$: the lower end is $\lceil(tb^L-r)/k\rceil=cb^{L-1}-\delta b^{L-1}/k+O(1)$ with $1\le\delta\le b-1$, so the lower side has length $\approx\delta b^{L-1}/k$ and the upper side $\approx(b-\delta)b^{L-1}/k$; both tend to infinity). Inside either side (respectively all of $I_L$ if $\beta\ne t$), fix an aligned block $[Ab^P,(A+1)b^P)$ contained in that side ($P=4M+4$, possible for $L$ large since the side length tends to infinity; the block has length $b^P$) and write $u=Ab^P+w_{n,\ell_0}$ as in Lemma~\ref{lem:tdconcat} with $A$ fixed. Lemma~\ref{lem:tdconcat} gives $\operatorname{occ}_L(u)=\operatorname{occ}_{L-P}(A)+n$, attaining every residue mod $M$ as $n$ ranges over $[0,M)$; the boundary term between $\ell(q)$ and the first padded digit of $u$ is $[\ell\cdot\epsilon]$ with $\epsilon=[\text{first digit}=c]$ the side's fixed indicator ($1$ on the $c$-side, $0$ on the non-$c$ side), hence absorbed into $\operatorname{eff}_\beta=\mu+\ell[\beta>t]$ on the $c$-side and $0$ on the non-$c$ side.

(a) $\operatorname{eff}$ differs ($\beta\ne t$): choose $u\in I_L$ (on the relevant side) with $\operatorname{occ}_L(u)\equiv R-\operatorname{eff}_1$; side $1$ accepts since its total is $\operatorname{eff}_1+\operatorname{occ}_L(u)$ (first digit $c$ if and only if $\beta>t$), side $2$ rejects since its $\operatorname{eff}$ differs. (b) Layer $t$, $\mu$ differs: use the non-$c$ side of $I_L$ as in (a) with $\epsilon=0$. Layer $t$, $\mu$ equal, $\ell$ differs: the digit $d_0=\delta$ has carry $c$ at $t$ ($bt+\delta=kc$), sending the states to successors in layer $0$ ($bt+\delta=kc\equiv0$) with pairs $(1,1,\mu+1)$ and $(1,1,\mu)$; if $t>0$ then layer $0\ne t$ and (a) applies at layer $0$ (successors have $\operatorname{eff}$ differing by $1$); if $t=0$ (and $t=\lfloor kc/b\rfloor=0$ if and only if $kc<b$, if and only if $k=1$, since $b\ge3$ gives $k(b-1)\ge2b-2>b$ for $k\ge2$; then $\delta=kc-bt=c$): layer $0$ is layer $t$ itself and the two successors differ in $\mu$, so the first sentence of (b) (non-$c$ side at $\beta=t=0$) separates them. (Note $d_0=\delta\in[1,b-1]$ is a digit; this is where $\gcd(k,b)=1$, giving $\delta\ge1$, is used: if $\delta=0$ then $b\mid kc$, impossible for $\gcd(k,b)=1$ unless $b\mid c$, false.) (c) Layer $r>t$, same $\operatorname{eff}$, $\operatorname{accbit}$ differs: the empty word separates.

Counting keys and using reachability: layers $\beta\ne t,r$ contribute $M$ each; layer $t$ contributes $2M$; layer $r>t$ contributes $M+2$ (two $\operatorname{eff}$ classes, $\operatorname{eff}=R$ and $\operatorname{eff}=R+1$, are split by the $\operatorname{accbit}$; they are distinct mod $M$ since $M\ge2$, and each contains an accepting and a non-accepting coordinate, including the unstarted/$(1,0,0)$ part of $\operatorname{eff}=R$ when $R=0$). If $r>t$: $M(k-2)+2M+(M+2)=M(k+1)+2$. If $r<t$ or $r=t$: $M(k-1)+2M=M(k+1)$. For $k=1$: $t=0$, one layer, count $2M=M(1+1)$, correct. Hence $\sco_b(T(k,r))=M(k+1)+2[r>t]$.
\end{proof}

\subsection{The multiplier step}

Fix $m\ge1$, $0\le r<m$, $d_0\in\{0,\dots,b-1\}$, $r'=br+d_0$, $T=T(m,r)$, $T'=T(bm,r')$. Splitting a word by its last digit gives the quotient identity (pure arithmetic, valid verbatim from base $2$)
\[
 Q'_N=\bigl(\{\varepsilon\}\text{ if }N\in T'\bigr)\ \dot\cup\ \{vd_0:v\in Q_N\},
\]
where $Q_N,Q'_N$ are quotients for $T,T'$. Hence $Q'_N$ is determined by the pair $(Q_N,t(N))$, $t(N)=[N\in T']$, and
\begin{equation}\label{eq:tdstep}
 \sco_b(T')=\#\{(Q_N,t(N)):N\ge0\}
 =\sco_b(T)+\#\{\text{$T$-classes split by }t\}.
\end{equation}

\begin{lemma}[Multiplier step]\label{lem:tdstep}
Let $\Delta=\sco_b(T(bm,r'))-\sco_b(T(m,r))$. Then $\Delta=1+[q_0=c]$ where $q_0=\lfloor r'/m\rfloor\in\{0,\dots,b-1\}$. The value is independent of $M$ and $R$.
\end{lemma}
\begin{proof}
By~\eqref{eq:tdstep} it suffices to count $T$-classes on which $t$ is nonconstant. Only classes containing a member of $T'$ can split (on all other classes $t\equiv0$). Members of $T'$ are $N=r'+bmy$, $y\in X_{b,M,R}$ ($y=0$ allowed if and only if $R=0$). Write $r'=mq_0+s_0$, $0\le q_0<b$, $s_0=r'\bmod m$. Then $N\bmod m=s_0$ and $\lfloor N/m\rfloor=q_0+by$.

For $y\ge1$ in $X_{b,M,R}$: $v=q_0+by$ has last digit $q_0$ (as a digit, since $q_0<b$), so $\ell(v)=[q_0=c]$; and $\operatorname{occ}(v)=\operatorname{occ}(by+q_0)=\operatorname{occ}(y)+[\ell(y)=1\wedge q_0=c]$ by Lemma~\ref{lem:tdconcat} concatenation with $s=1$ ($\operatorname{occ}(by)=\operatorname{occ}(y)$). Write $b_y=[\ell(y)=1]$ (that is, $[y\bmod b=c]$).

\emph{The $q_0=c$ case.} Members lie at $(s_0,(1,1,R))$ ($y$ with $b_y=0$) and $(s_0,(1,1,R+1))$ ($y$ with $b_y=1$); both last-digit patterns occur with $y\in X_{b,M,R}$, $y\ge1$, by Lemma~\ref{lem:tdconcat} ($b_y=0$ via $y=F_n$ with $n\equiv R$, whose last digit is $0$; $b_y=1$ via $y=G_n$ with $n\equiv R$). These are in distinct $T$-classes, by the direct argument valid for every $m\ge1$: fix $L$ large and a hitting interval $I_L(m,r,s_0)$ (Lemma~\ref{lem:tdconcat}, defined for general $m$). Splitting at $cb^{L-1}$ (Lemma~\ref{lem:tdconcat}), the first-digit indicator $\epsilon=[\text{first padded digit}=c]$ is constant on each side, since digit $L-1$ of $u$ is $c$ if and only if $u\ge cb^{L-1}$. The longer side ($\epsilon=1$ or $\epsilon=0$) has length at least half of $|I_L|$, hence at least $2b^P$ for $L$ large, and therefore contains a full $b^P$-aligned block $[Ab^P,(A+1)b^P)$ with $A$ fixed across all residues $n\in[0,M)$ (Lemma~\ref{lem:tdconcat}). On that block, by Lemma~\ref{lem:tdconcat}, $\operatorname{occ}_L(u)=\operatorname{occ}_{L-P}(A)+n$ with $n$ ranging over $[0,M)$, attaining every residue mod $M$ with $A$ fixed; the first-digit indicator $\epsilon=[\text{first digit}=c]$ is constant on the whole side, hence on the block. For $v$ with $xs(v)=(1,1,\mu)$, $\operatorname{occ}(vb^L+u)\equiv\mu+\operatorname{occ}_L(u)+\epsilon\pmod M$ differs by $1$ between $\mu=R$ and $\mu=R+1$ (either value of the constant $\epsilon$ separates them, since $M\ge2$). Choosing $u$ in that block with $R+\operatorname{occ}_L(u)+\epsilon\equiv R$ separates $(s_0,(1,1,R))$ from $(s_0,(1,1,R+1))$. Each class splits internally: within the single coordinate $(s_0,(1,1,R+b'))$ ($b'\in\{0,1\}$), $v=by+c$ has $xs(v)=(1,1,R+b')$ if and only if $\operatorname{occ}(y)+b_y\equiv R+b'$; for $b_y=0$ this is $\operatorname{occ}(y)\equiv R+b'$ ($t=0$ unless $b'=0$), for $b_y=1$ it is $\operatorname{occ}(y)\equiv R+b'-1$ ($t=1$ if and only if $b'=1$). Both values of $b_y$ occur with the same $xs$ by Lemma~\ref{lem:tdconcat} (choose $y$ of either last-digit type with $\operatorname{occ}(y)\equiv R+b'$ ($b_y=0$) respectively $\operatorname{occ}(y)\equiv R+b'-1$ ($b_y=1$), that is, $y$ in the shifted class $X_{b,M,R+b'}$ respectively $X_{b,M,R+b'-1}$ where $X_{b,M,R'}=\{x\ge0:\operatorname{occ}(x)\equiv R'\pmod M\}$), giving $t=1$ and $t=0$ representatives in the same coordinate fibre, hence in the same $T$-class. So both $q_0=c$ member classes split, for every $m$: contribution $2$.

For $y=0$ (only if $R=0$): $\lfloor N/m\rfloor=q_0=c$ is the single digit $c$, so $\ell=1$ and $\operatorname{occ}(c)=0$, giving $xs=(1,1,0)$, that is, $\mu=0$; this is the $(1,1,R)$ member coordinate when $R=0$ (not the $(1,1,R+1)$ coordinate, which at $R=0$ would require $\mu=1$), so it lies in an already counted member class and adds no new class; the $q_0=c$ contribution above remains $2$.

\emph{The $q_0<c$ case.} Members ($y\ge1$) lie at the single coordinate $(s_0,(1,0,R))$ (since $\ell(v)=0$ and $\operatorname{occ}(v)=\operatorname{occ}(y)\equiv R$); the $y=0$ member ($R=0$) lies at $(s_0,(1,0,0))$ if $q_0>0$ with $\ell=0$, and at $(s_0,U)$ if $q_0=0$. Every $N$ at coordinate $(s_0,(1,0,R))$ (started, $\ell=0$, $\mu=R$ throughout this paragraph) has $v=\lfloor N/m\rfloor$ with $\ell(v)=0$ and $\operatorname{occ}(v)\equiv R$; the fibre contains all $v$ with last digit $\ne c$ and $\operatorname{occ}(v)\equiv R$, not only those with $v\equiv q_0\pmod b$.

$U\sim(1,0,0)$ in every layer for arbitrary $m$: both have $\mu=0$ (hence the same acceptance bit $[\mu=0]$, that is, both accepting if and only if $R=0$ at layer $\rho=r$), carry $0$ sends $U\mapsto U$ and $(1,0,0)\mapsto(1,0,0)$, and carry $\kappa>0$ sends both to $(1,[\kappa=c],0)$; by induction on suffix length $(s_0,U)\sim(s_0,(1,0,0))$ for every $m$. In particular the $y=0$, $R=0$ member at $(s_0,U)$ (when $q_0=0$) lies in the class of $(s_0,(1,0,0))=(s_0,(1,0,R))$.

Splitting: the member class contains the coordinate $(s_0,(1,0,R))$, whose fibre contains $t=1$ points (the members) and $t=0$ points: take $\ell_1\in\{0,1\}\setminus\{q_0\}$ (possible since $b\ge3$ gives two distinct digits in $[0,c)$) and $v=bw+\ell_1$ with $\operatorname{occ}(v)=\operatorname{occ}(w)+[\ell(w)=1\wedge\ell_1=c]=\operatorname{occ}(w)\equiv R$ ($\ell_1<c$, so no boundary term), $v\ge1$, $\ell(v)=0$; then $N=s_0+mv$ has coordinate $(s_0,(1,0,R))$ and $N\equiv s_0+m\ell_1\not\equiv s_0+mq_0=r'\pmod{bm}$ (since $0\le\ell_1,q_0<b$ and $\ell_1\ne q_0$), so $t(N)=0$, since $N\in T'$ would require $N\equiv r'\pmod{bm}$ and hence $\ell_1=q_0$. Choose $w\ge1$ with $\operatorname{occ}(w)\equiv R$ (Lemma~\ref{lem:tdconcat}). Hence the member class splits: contribution $1$. No other class contains a member: members all lie in the two coordinates above (one if $q_0<c$, two if $q_0=c$).

Together $\Delta=1+[q_0=c]$, independent of $M$ and $R$ (the witnesses use only last digits and $\operatorname{occ}\bmod M$ prescribed by Lemma~\ref{lem:tdconcat}).

\emph{Remark (where $b\ge3$ is used, and the $b=2$ exception).} The $q_0<c$ splitting used a digit $\ell_1\in\{0,1\}\setminus\{q_0\}\subset[0,c)$: for $b=2$, $c=1$, $[0,c)=\{0\}$ has one element, so no such $\ell_1$ exists when $q_0=0$; the proof of Theorem~\ref{thm:rs} then distinguishes layers and finds the partner in the same layer by the $\operatorname{eff}$ classification, with the exceptional layer $h$ (a single-point class) giving $\Delta=0$ at $r'=h$. For $b\ge3$ the change of last digit inside the same coordinate fibre always gives a $t=0$ partner, for every $m$ and every $q_0<c$, with no layer exception. This is the sole source of the $a=h$ discrepancy between Theorem~\ref{thm:td} at $b=2$ and Theorem~\ref{thm:rs}.
\end{proof}

\subsection{Assembly}

\begin{proof}[Proof of Theorem~\ref{thm:td}]
Iterating Lemma~\ref{lem:tdstep} from $m=k$ (coprime to $b$) up to $m=kb^z$ gives the formula of Theorem~\ref{thm:td}. For $z=0$ this is Theorem~\ref{thm:tdcop}. For $z\ge1$, step $j$ ($1\le j\le z$) goes from $m_{j-1}=kb^{j-1}$ to $m_j=kb^j$ with new remainder $r'=r_j=\lfloor r/b^{z-j}\rfloor$; the chain identities are $\sco_b(T(m_j,r_j))=\sco_b(T(m_{j-1},r_{j-1}))+\Delta_j$ with $r_{j-1}=\lfloor r_j/b\rfloor$, that is, $\sco_b(kb^z,r)=\sco_b(k,\lfloor r/b^z\rfloor)+\sum_{j=1}^{z}\Delta_j$.

Here $\Delta_j=1+[q_0^{(j)}=c]$ with $q_0^{(j)}=\lfloor r_j/m_{j-1}\rfloor\in\{0,\dots,b-1\}$.

First step ($j=1$, $m_0=k$): $r_1=a=\lfloor r/b^{z-1}\rfloor$ (the $j=1$ case of $r_j=\lfloor r/b^{z-j}\rfloor$), $q_0^{(1)}=\lfloor a/k\rfloor$.

Subsequent steps ($j\ge2$): $r_j=\lfloor r/b^{z-j}\rfloor$; $q_0^{(j)}=c$ if and only if $r_j\ge cm_{j-1}=ckb^{j-1}$ if and only if $r\ge ckb^{z-1}$ if and only if $a\ge ck$, because $r_j\ge ckb^{j-1}\iff\lfloor r/b^{z-j}\rfloor\ge ckb^{j-1}\iff r\ge ckb^{z-1}$ (multiplying by $b^{z-j}$, both sides integral). For $j=1$: $q_0^{(1)}=c$ if and only if $\lfloor a/k\rfloor=c$ if and only if $ck\le a<bk$ (since $a<bk$), that is, if and only if $a\ge ck$. Hence every step has the same indicator $\Delta_j=1+[a\ge k(b-1)]$.

Write $r_0=\lfloor r/b^z\rfloor=\lfloor a/b\rfloor$. By Theorem~\ref{thm:tdcop}, $\sco_b(T(k,r_0))=M(k+1)+2[r_0>t]$. Total extra over $M(k+1)$ is $2[r_0>t]+\sum_j\Delta_j=2[\lfloor a/b\rfloor>t]+z(1+[a\ge k(b-1)])$. Now $\lfloor a/b\rfloor>t\iff a\ge b(t+1)$. Hence extra $=z(1+[a\ge k(b-1)])+2[a\ge b(t+1)]$, as claimed. All cases match.

$R$-independence: Lemma~\ref{lem:tdstep}'s $\Delta$ does not involve $R$ (member coordinates use $R$ only through $xs$ values, and splitting used Theorem~\ref{thm:tdcop} whose count is $R$-independent: the $\operatorname{accbit}$ layer $\beta=r>t$ contributes $+2$ for every $R$ (two $\operatorname{eff}$ classes split, $\operatorname{eff}=R$ and $R+1$, distinct mod $M$ since $M\ge2$)). The $q_0=c$ and $q_0<c$ member arguments are likewise $R$-independent (prescribed residues only).

Boundary cases: $k=1$ gives $t=0$, $\delta=c$, $b(t+1)=b$, $k(b-1)=c$; for $z=0$, $\sco_b=2M+2[r>0]$, and for $z\ge1$, $a=\lfloor r/b^{z-1}\rfloor\in[0,b)$ and the extra is $z(1+[a\ge c])+2[a\ge b]=z(1+[a=c])$ since $a<b$, consistent with Theorem~\ref{thm:tdcop} giving layer $t=0$ full $2M$. For $k<b$, $t=k-1$ (since $kc/b=k-k/b$, $\lfloor kc/b\rfloor=k-1$ for $1\le k<b$), so $b(t+1)=bk$ and $[a\ge b(t+1)]\equiv0$ ($a<bk$): the last term vanishes identically and the extra is $z(1+[a\ge k(b-1)])$. For $z=1$, $a=r$ and the extra is $(1+[r\ge kc])+2[r\ge b(t+1)]$; $\sco_b(kb,r)=\sco_b(k,\lfloor r/b\rfloor)+\Delta_1$ with $\lfloor r/b\rfloor$ vs.\ $t$ giving the last term. At $a=k(b-1)-1$, $[a\ge kc]=0$; at $a=k(b-1)$, $[a\ge kc]=1$ (first step crosses to the $q_0=c$ case). At $a=b(t+1)-1$, $\lfloor a/b\rfloor=t$ and the base term is $0$; at $a=b(t+1)$, $\lfloor a/b\rfloor=t+1>t$ and the base term is $2$. At $r=m-1$, $a=bk-1\ge kc$ and $\lfloor a/b\rfloor=k-1\ge t$ with equality if and only if $k<b$ ($t=k-1$); if $k\ge b$ then $t<k-1$ always (since $t=k-1\iff k-1\le kc/b<k\iff k\le b$, and $\gcd(k,b)=1$ excludes $k=b$, so $k\ge b$ gives $k>b$) and $[a\ge b(t+1)]=1$. The formula applies uniformly.
\end{proof}

\section{Repeated-digit blocks in bases \texorpdfstring{$b\ge3$}{b>=3}}\label{sec:blockd}

Throughout this section the base is $b\ge3$, read from most significant to least significant digit, and $\rep_b(0)=\varepsilon$ with $0^*$ prefixes allowed, as in Section~\ref{sec:prefix}. Fix a digit $d$ with $1\le d\le b-1$. For $x\ge0$ let $\operatorname{occ}_d(x)$ be the number of (possibly overlapping) occurrences of the block $dd$ in $\rep_b(x)$, so $\operatorname{occ}_d(0)=0$. Fix $M\ge2$ and $0\le R<M$, and put
\[
 X_{b,d,M,R}=\{x\ge0:\operatorname{occ}_d(x)\equiv R\pmod M\}.
\]
For $m\ge1$ and $0\le r<m$ put $T(m,r)=mX_{b,d,M,R}+r$. Write $m=kb^z$ with $\gcd(k,b)=1$, $z\ge0$, and put $t_1=\lfloor kd/b\rfloor$, $t_2=\lfloor k(d+1)/b\rfloor$, $r_0=\lfloor r/b^z\rfloor$ (so $r_0=r$ if $z=0$). Since $\gcd(k,b)=1$ and $1\le d<b$, $b\nmid kd$ (as $b\mid kd$ would imply $b\mid d$), so $\delta_1:=kd-bt_1\in[1,b-1]$. Also $\delta_2:=k(d+1)-bt_2\in[0,b-1]$, and $\delta_2\ge1$ whenever $d\le b-2$ (if $\delta_2=0$ then $b\mid k(d+1)$, hence $b\mid d+1$, forcing $d=b-1$). Note $t_2\le k$ with equality if and only if $d=b-1$: $t_2=k$ if and only if $k(d+1)\ge kb$ if and only if $d=b-1$. For $1\le d\le b-2$, $t_2<k$, so $[t_1<t_2<k]=[t_2>t_1]$ there.

Section~\ref{sec:blockb} treats the block $cc$ with $c=b-1$. This section treats an arbitrary block $dd$ with $1\le d\le b-1$; at $d=b-1$ it is the block of Section~\ref{sec:blockb}. The minimal automaton of $X_{b,d,M,R}$ is again not a permutation automaton (Lemma~\ref{lem:ddX}), so Theorems~\ref{thm:pA} and~\ref{thm:pB} do not apply. The digit $d=0$ is outside the scope of this section: the block $00$ is not covered by Theorem~\ref{thm:dd} below, and the numerical data of Section~\ref{sec:numerical} show that its state complexity depends on $R$.

\begin{theorem}[Repeated-digit blocks in bases $b\ge3$]\label{thm:dd}
Let $b\ge3$, $1\le d\le b-1$, $M\ge2$, $0\le R<M$, $k\ge1$ with $\gcd(k,b)=1$, $z\ge0$, and $0\le r<kb^z$. Write $t_1=\lfloor kd/b\rfloor$, $t_2=\lfloor k(d+1)/b\rfloor$, and $r_0=\lfloor r/b^z\rfloor$. For $z=0$,
\[
 \sco_b(T(k,r))=M(k+1)+M[t_1<t_2<k]+2[t_1<r<t_2].
\]
For $z\ge1$, with $a=\lfloor r/b^{z-1}\rfloor$ (so $0\le a<bk$),
\[
 \sco_b(T(kb^z,r))=M(k+1)+M[t_1<t_2<k]+2[t_1<r_0<t_2]+z\bigl(1+[kd\le a<k(d+1)]\bigr).
\]
In particular the value is independent of $R$.
\end{theorem}

At $d=b-1$ Theorem~\ref{thm:dd} is Theorem~\ref{thm:td}. Indeed, then $t_1=\lfloor k(b-1)/b\rfloor$ is the integer $t$ of Theorem~\ref{thm:td} and $t_2=\lfloor kb/b\rfloor=k$, so $[t_1<t_2<k]=0$. For $z=0$, $[t_1<r<t_2]=[t<r<k]=[r>t]$ since $r<k$, giving $M(k+1)+2[r>t]$. For $z\ge1$, $r_0=\lfloor a/b\rfloor$ and $[t_1<r_0<t_2]=[r_0>t]=[a\ge b(t+1)]$ (since $\lfloor a/b\rfloor>t$ if and only if $a\ge b(t+1)$; the condition $r_0<k$ is automatic as $a<bk$), and $[kd\le a<k(d+1)]=[k(b-1)\le a<kb]=[a\ge k(b-1)]$ since $a<bk$. Hence the formula becomes $M(k+1)+z(1+[a\ge k(b-1)])+2[a\ge b(t+1)]$, which is Theorem~\ref{thm:td}. Equivalently, $X_{b,b-1,M,R}$ is the set $X_{b,M,R}$ of Section~\ref{sec:blockb} by definition. The unified proof below covers $d=b-1$ directly: the set $F$ of full layers (defined before Theorem~\ref{thm:ddcop}) reduces to $\{t_1\}$ (the layer $t_2=k$ does not exist), the interior $(t_1,t_2)=(t,k)$ has all carries equal to $d=b-1$ and $\operatorname{eff}=\mu+\ell$, exactly the case $\beta>t$ of Theorem~\ref{thm:tdcop}, and there is no $\beta>t_2$ case. This is why the extra-layer indicator in Theorem~\ref{thm:dd} is $[t_1<t_2<k]$ rather than $[t_1<t_2]$: at $d=b-1$ one has $t_2=k$, and the second full layer is absent.

The proof has four parts after the coordinate description of Lemma~\ref{lem:ddcoord}: the minimal automaton of $X_{b,d,M,R}$ (Lemma~\ref{lem:ddX}), block concatenation and attainability (Lemma~\ref{lem:ddconcat}), the classification for modulus coprime to $b$ (Theorem~\ref{thm:ddcop}), and the multiplier step (Lemma~\ref{lem:ddstep}) iterated from the coprime case. Lemma~\ref{lem:ddcoord} and the quotient identity in Lemma~\ref{lem:ddstep} are pure arithmetic and follow the same proof as in Section~\ref{sec:blockb} with $d$ in place of $c=b-1$; the remaining arguments are proved here, with the new points being the $X$-automaton with last-digit test $[e=d]$, the three-zone hitting partition at $db^{L-1}$ and $(d+1)b^{L-1}$, the two crossing layers $\beta=t_1$ and $\beta=t_2$, the extra $M$ classes when $t_1<t_2<k$, the $+2$ when $r$ lies in $(t_1,t_2)$, the criterion $\Delta=1+[q_0=d]$ of Lemma~\ref{lem:ddstep} (where $b\ge3$ supplies a digit $\ell_1\notin\{d,q_0\}$), and the chain identity $[q_0^{(j)}=d]\iff[kd\le a<k(d+1)]$ in the assembly. Since $M\ge2$, residues $R$ and $R+1$ are distinct modulo $M$ wherever this is used below.

\subsection{The \texorpdfstring{$X_{b,d,M,R}$}{X} automaton}

\begin{lemma}[Minimal automaton of $X_{b,d,M,R}$]\label{lem:ddX}
$\operatorname{occ}_d(x)$ is the number of positions $j$ at which both the $j$-th and $(j+1)$-th digits of $\rep_b(x)$ are equal to $d$. The set $X_{b,d,M,R}$ is recognized by the automaton with states $\{S\}\cup\{(\ell,\mu):\ell\in\{0,1\},\mu\in\Z/M\Z\}$, initial state $S$, transitions
\[
 S\xrightarrow{0}S,\qquad S\xrightarrow{e}(0,0)\ \text{for }e\notin\{0,d\},\qquad S\xrightarrow{d}(1,0),
\]
\[
 (\ell,\mu)\xrightarrow{e}(0,\mu)\ \text{for }e\ne d,\qquad (\ell,\mu)\xrightarrow{d}(1,\mu+\ell),
\]
and accepting states those with $\mu=R$ (that is, $(\ell,R)$ accepting, and $S$ accepting if and only if $R=0$). In the minimal DFA, $S$ and $(0,0)$ coincide, and $\sco_b(X_{b,d,M,R})=2M$.
\end{lemma}
\begin{proof}
By definition $\operatorname{occ}_d(x)$ counts adjacent pairs $dd$ in $\rep_b(x)$, which is exactly the displayed digit-pair count. Reading $\rep_b(x)$ from left to right, the state $(\ell,\mu)$ records whether the last digit read was $d$ ($\ell=1$) or not ($\ell=0$), and $\operatorname{occ}_d$ so far modulo $M$ ($\mu$): reading $d$ after $\ell=1$ creates one new occurrence, reading any other digit creates none and sets $\ell=0$. While only leading zeros have been read the automaton is in $S$; a first digit $e\ne0$ goes to $(\ell,0)$ with $\ell=[e=d]$. This is the transition stated above.

$S$ and $(0,0)$ have the same behaviour: from $S$, reading $0^t$ stays at $S$; if $w$ has a first nonzero digit, the state thereafter is the one obtained by reading the suffix of $w$ from its first nonzero digit starting at that digit's image of $S$, which coincides with reading $w$ from $(0,0)$ because $(0,0)$ on the initial zeros stays at $(0,0)$ and both go to $(\ell,0)$ on the first nonzero digit $e$ with $\ell=[e=d]$. They agree in acceptance ($S$ accepting if and only if $R=0$ if and only if $(0,0)$ accepting) and in transitions on every digit, so they are identified in the minimal DFA.

The remaining $2M$ states are pairwise distinguishable. First let $\mu\ne\mu'$. The word $w=0d^s$, with $1\le s\le M$ chosen so that $s\equiv R-\mu+1\pmod M$, separates $(\ell,\mu)$ from $(\ell',\mu')$: the initial $0$ sends both states to last-digit $0$ with counts $\mu,\mu'$ unchanged, and then $d^s$ adds $s-1$ to the count on both sides (the first $d$ adds $0$ from last-digit $0$, each further $d$ adds $1$), so the resulting counts are $\mu+s-1\equiv R$ and $\mu'+s-1\not\equiv R$ modulo $M$. The prepended $0$ is essential: $d^s$ alone does not separate $(1,\mu)$ from $(0,\mu+1)$, since the first digit $d$ sends both to $(1,\mu+1)$.

If $\mu=\mu'$ but $\ell\ne\ell'$, say $\ell=1$, $\ell'=0$: from $(\ell,\mu)$ the word $d^s$ with $1\le s\le M$, $s\equiv R-\mu\pmod M$, ends at count $\mu+s\equiv R$ (accepted); from $(\ell',\mu')$ it ends at $\mu+s-1\equiv R-1\not\equiv R$ (rejected, since $M\ge2$). Thus all $2M$ classes are distinct and $\sco_b(X_{b,d,M,R})=2M$. Since $d\ge1$, $0\ne d$; the prepended $0$ in the separator is what makes the $\mu$-separation work for every $d$.
\end{proof}

\subsection{Coordinates}

For $m\ge1$, $0\le r<m$, and a prefix value $N\ge0$, write $Q_N=\{v:Nb^{|v|}+\val_b(v)\in T(m,r)\}$ as in Section~\ref{sec:prefix}; then $\sco_b(T(m,r))$ is the number of distinct sets $Q_N$. Membership has the form
\begin{equation}\label{eq:ddmem}
 N\in T(m,r)\iff N\bmod m=r\ \text{and}\ \lfloor N/m\rfloor\in X_{b,d,M,R},
\end{equation}
since $N=mn+r$ with $n\in X_{b,d,M,R}$ if and only if the two conditions hold.

\begin{lemma}[Coordinate DFA]\label{lem:ddcoord}
Let $m\ge1$ and $0\le r<m$. The DFA with states $(\rho,\xi)$, where $\rho\in[0,m)$ and $\xi$ is a state of the $X_{b,d,M,R}$ automaton obtained by feeding the carry digits $\lfloor(b\rho+e)/m\rfloor$ ($e\in\{0,\dots,b-1\}$) into the $X_{b,d,M,R}$ automaton (suppressing zero carries while the $X_{b,d,M,R}$ state is unstarted), with initial state $(0,S)$ and accepting states $\rho=r$ and $\xi$ accepting, recognizes $0^*\rep_b(T(m,r))$. Hence $\sco_b(T(m,r))$ equals the number of Moore classes of this reachable coordinate DFA.
\end{lemma}
\begin{proof}
Reading the digits of $N$ maintains $\rho=N\bmod m$. Write $N=bN'+e$ with $0\le e<b$. If $N'=mq'+\rho'$ and $\kappa=\lfloor(b\rho'+e)/m\rfloor$, then $N=m(bq'+\kappa)+(b\rho'+e\bmod m)$, so $\lfloor N/m\rfloor=b\lfloor N'/m\rfloor+\kappa$ and the successive carries are the digits of $\lfloor N/m\rfloor$ (division by $m$ in base $b$). Leading zero carries are suppressed exactly while $\lfloor N/m\rfloor=0$, matching the unstarted state $S$ feeding $\rep_b(0)=\varepsilon$. Acceptance is~\eqref{eq:ddmem}. Moore minimization of a complete reachable DFA gives the minimal DFA, whose state count is the number of left quotients.
\end{proof}

We write a coordinate state as $(\rho,xs)$ with $xs=(\text{started},\ell,\mu)$ the $X_{b,d,M,R}$-state of $q=\lfloor N/m\rfloor$ ($\ell=1$ if and only if the last digit of $q$ is $d$, $\mu=\operatorname{occ}_d(q)\bmod M$; unstarted if and only if $q=0$). A left quotient $Q_N$ depends only on $(\rho,xs)$; we write $Q(\rho,xs)$. Distinct prefixes with the same coordinate have the same quotient, by Lemma~\ref{lem:ddcoord} applied to suffixes. Throughout, $U$ denotes the unstarted $xs$; by Lemma~\ref{lem:ddX}, $U$ behaves exactly as the started pair $(0,0)$: acceptance ($\mu=0$), and successors (carry $0$: $U\mapsto U$ and $(0,0)\mapsto(0,0)$; carry $\kappa>0$: both map to $([\kappa=d],0)$). We therefore identify $U$ with the pair $(0,0)$ whenever a pair is needed, and say so where it matters.

\subsection{Concatenation and attainability}

For $s\ge1$ and $0\le u<b^s$, write $\operatorname{occ}_{d,s}(u)$ for the number of $dd$ pairs inside the $s$-digit zero-padded expansion of $u$. Since $d\ge1$, pairs among the leading zeros are never $dd$ (they are $00$) and the pair from a leading $0$ to the first nonzero digit is never $dd$, so the padded expansion (leading zeros then $\rep_b(u)$) gives
\begin{equation}\label{eq:ddpad}
 \operatorname{occ}_{d,s}(u)=\operatorname{occ}_d(u)\qquad(u<b^s).
\end{equation}
In particular $\operatorname{occ}_d(by)=\operatorname{occ}_d(y)$ for all $y$ (padding $y$ with a trailing $0$ adds the pair (last digit, $0$), never $dd$ since $d\ge1$).

\begin{lemma}[Block concatenation and attainability]\label{lem:ddconcat}
Let $A\ge1$, $s\ge0$, $0\le u<b^s$. Write $u$ padded to $s$ digits. Then
\[
 \operatorname{occ}_d(Ab^s+u)=\operatorname{occ}_d(A)+\operatorname{occ}_{d,s}(u)
 +[(\text{last digit of }A=d)\wedge(\text{first padded digit of }u=d)],
\]
where $\operatorname{occ}_{d,s}(u)$ counts $dd$ inside the padded block, and by~\eqref{eq:ddpad} the middle term is $\operatorname{occ}_d(u)$. For $n\ge1$ put $F_n=\sum_{j=0}^{n-1}(db+d)b^{4j+1}$ and $F_0=0$, $G_n=F_nb+d$, $H_{n,\ell_0}=F_nb+\ell_0$ ($0\le\ell_0<b$, $\ell_0\ne d$). Then $\operatorname{occ}_d(F_n)=\operatorname{occ}_d(G_n)=\operatorname{occ}_d(H_{n,\ell_0})=n$ for all $n\ge0$; $F_n$ has last digit $0$; $G_n$ has last digit $d$; $H_{n,\ell_0}$ has last digit $\ell_0$; and $\operatorname{occ}_d(by)=\operatorname{occ}_d(y)$ for all $y\ge0$. For every $\mu\in\Z/M\Z$ and each $\ell\in\{0,1\}$ there is $A\ge1$ with $\ell(A)=\ell$ and $\operatorname{occ}_d(A)\equiv\mu\pmod M$ (take $A=F_n$ resp.\ $G_n$ with $1\le n\le M$, $n\equiv\mu\pmod M$; when $\mu\equiv0$, $\ell=0$ take $n=M$, so $A=F_M\ge1$ and $\operatorname{occ}_d(F_M)=M\equiv0$, whereas $F_0=0$ would give the unstarted state). More precisely, for every prescribed last digit $\ell_0\in[0,b)$ and every residue mod $M$ there is $A\ge1$ with that last digit and $\operatorname{occ}_d(A)\equiv\mu$: use $F_n$ for $\ell_0=0$, $G_n$ for $\ell_0=d$, $H_{n,\ell_0}$ otherwise, with $1\le n\le M$, $n\equiv\mu$.

Fix $P\ge4M+4$ and $L\ge P+1$, and fix $A$ with $1\le A<b^{L-P}$. For $0\le n<M$ and $\ell_0\in[0,b)$ put $w_{n,\ell_0}$ for $F_n$, $G_n$ or $H_{n,\ell_0}$ according as $\ell_0=0$, $\ell_0=d$, $\ell_0\notin\{0,d\}$, and $u=Ab^P+w_{n,\ell_0}$. Then $w_{n,\ell_0}<b^{P-1}$ for all $n<M$: indeed $F_n<b^{4n}$ (top block at digits $4j+2,4j+1$, $j<n$) and $G_n,H_{n,\ell_0}=bF_n+\text{(digit)}<b^{4n+1}\le b^{P-1}$ for $n<M$ and $P\ge4M+4$ (since $n\le M-1$, $4n+1\le4M-3\le P-1$), so digit $P-1$ of $w_{n,\ell_0}$ is $0$; there is no carry between the blocks, the two blocks of $u$ are disjoint, and the boundary pair between them is (least significant digit of $A$, digit $P-1$ of $w$), which is not $dd$ because digit $P-1$ of $w$ is $0\ne d$. Also $\operatorname{occ}_{d,P}(w_{n,\ell_0})=n$ by~\eqref{eq:ddpad} applied to $w$, since $\operatorname{occ}_d(w)=n$. Hence
\[
 \operatorname{occ}_{d,L}(u)=\operatorname{occ}_{d,L-P}(A)+n,
\]
and the last digit of $u$ is $\ell_0$. As $n$ ranges over $[0,M)$, $\operatorname{occ}_{d,L}(u)$ runs over all residues mod $M$ (the shift $\operatorname{occ}_{d,L-P}(A)$ is fixed); as $\ell_0$ varies, all $b$ last digits occur. In particular this holds with $A$ fixed. Any interval of length at least $2b^P$ contains a full $b^P$-aligned block $[Ab^P,(A+1)b^P)$, and the $u$ above with $n\in[0,M)$ then attain every residue of $\operatorname{occ}_{d,s}(u)\bmod M$ for every $s\ge P+1$ on that block, with $A$ fixed. No condition on $\operatorname{occ}_d(A)$ is needed.

Hitting intervals. For $m\ge1$, $0\le r<m$, $\rho\in[0,m)$ and $L$ large, put $u=\lfloor(\rho b^L+e)/m\rfloor$ for $e<b^L$. The values $u$ with $(\rho b^L+e)\bmod m=r$ for some $e<b^L$ form the interval $I_L(m,r,\rho)$ of length at least $b^L/m-2$: explicitly $I_L=[\lceil(\rho b^L-r)/m\rceil,\lfloor((\rho+1)b^L-1-r)/m\rfloor]$. The first padded digit of $u$ (digit $L-1$) is $<d$, $=d$, $>d$ according as $u<db^{L-1}$, $db^{L-1}\le u<(d+1)b^{L-1}$, $u\ge(d+1)b^{L-1}$. These three zones partition $I_L$; on each zone the indicator $\varepsilon=[\text{first digit}=d]$ is constant ($0,1,0$ respectively). The longest of the three zones has length at least $|I_L|/3\ge2b^P$ for $L$ large, hence contains a $b^P$-aligned block as above.

For $m=k$ with $\gcd(k,b)=1$ the zones are decided by the layer $\beta$ (Theorem~\ref{thm:ddcop}, carry bounds): if $\beta<t_1$ the whole of $I_L$ lies in the $<d$ zone; if $\beta>t_2$ (only when $t_2<k$) the whole of $I_L$ lies in the $>d$ zone; if $t_1<\beta<t_2$ the whole of $I_L$ lies in the $=d$ zone; if $\beta=t_1<t_2$ then $I_L$ straddles $db^{L-1}$ and lies below $(d+1)b^{L-1}$, both the $<d$ and $=d$ parts having length tending to infinity; if $\beta=t_2$ with $t_1<t_2<k$ then $I_L$ lies at or above $db^{L-1}$ and straddles $(d+1)b^{L-1}$, both the $=d$ and $>d$ parts having length tending to infinity; if $\beta=t_1=t_2$ then $I_L$ straddles both thresholds, all three parts having length tending to infinity. The endpoint comparisons are in Theorem~\ref{thm:ddcop}. For small $L$ a part can be empty; all uses take $L$ large (depending on $k,M,m$).
\end{lemma}
\begin{proof}
The concatenation formula is by inspection of $\rep_b(Ab^s+u)=\rep_b(A)$ followed by the $s$-padded expansion of $u$ ($A\ge1$): occurrences inside the two blocks plus the single boundary pair. The families follow from the disjointness of the digit blocks of $(db+d)b^{4j+1}$: the natural expansion of $(db+d)b^{4j+1}$ is $dd$ at digits $4j+2,4j+1$ (positions from the right), so $F_n$ is the number whose base-$b$ digits are $d$ at positions $4j+2,4j+1$ for $j<n$ and $0$ elsewhere; consecutive blocks are separated by at least two zeros (positions $4j+3,4j+4$), so $\operatorname{occ}_d(F_n)=n$ counting one $dd$ per block; $F_n$ is divisible by $b$, hence last digit $0$. $G_n=F_nb+d$ appends digit $d$ creating no new $dd$ (the preceding digit is $0\ne d$), so $\operatorname{occ}_d(G_n)=n$ and last digit $d$. $H_{n,\ell_0}$ similarly has $\operatorname{occ}_d=n$ and last digit $\ell_0$. The aligned-block statements are shown above. The hitting-interval length is $\lfloor((\rho+1)b^L-1-r)/m\rfloor-\lceil(\rho b^L-r)/m\rceil+1\ge b^L/m-2$; the three zones partition it, so the longest has length at least $|I_L|/3$. The coprime zone claims are proved in Theorem~\ref{thm:ddcop}.
\end{proof}

In Lemma~\ref{lem:ddconcat} the boundary term is the only interaction between blocks; below, the boundary term is absorbed by using the effective count of a coordinate state relative to a layer, not by assuming additivity.

\subsection{The coprime modulus}

Fix $k\ge1$ with $\gcd(k,b)=1$, $t_1,t_2$ as above, $0\le r<k$, $T=T(k,r)$. Coordinate states are $(\beta,xs)$, $\beta\in[0,k)$, $xs=(\text{started},\ell,\mu)$ (with $U$ identified with $(0,0)$ as in the coordinate paragraph). Let $F=\{t_1\}\cup(\{t_2\}\text{ if }t_2<k)$ be the set of \textbf{full layers} (so $|F|=2$ if and only if $t_1<t_2<k$, and $|F|=1$ otherwise). Define the \emph{effective count} in layer $\beta$ by $\operatorname{eff}_\beta(xs)=\mu+\ell\cdot[t_1<\beta<t_2]\pmod M$ (with $\ell=\mu=0$ for $U$), and $\operatorname{accbit}(\beta,xs)=[\beta=r\ \wedge\ \mu=R]$. The \textbf{key} $K(\beta,xs)$ of $(\beta,xs)$ is: $(\beta,(\ell,\mu))$ if $\beta\in F$ (full); $(r,(\operatorname{eff}_r,\operatorname{accbit}))$ if $\beta=r$ and $t_1<r<t_2$ (accbit layer; note $r\notin F$ then); $(\beta,\operatorname{eff}_\beta)$ otherwise.

\begin{theorem}[Coprime classification]\label{thm:ddcop}
$Q(\beta,xs)=Q(\beta',xs')$ implies $\beta=\beta'$. Within a layer:
\begin{itemize}
\item if $\beta\in F$: $(\ell,\mu)$ determines the class, and distinct pairs give distinct classes: $2M$ classes in each full layer;
\item if $\beta=r$ with $t_1<r<t_2$: $(\operatorname{eff}_\beta,\operatorname{accbit})$ determines the class: exactly two effective counts are split by the acceptance bit ($\operatorname{eff}=R$ and $\operatorname{eff}=R+1$, those containing a state with $\mu=R$ and a state with $\mu\ne R$), giving $M+2$ classes;
\item otherwise: $\operatorname{eff}_\beta$ determines the class: $M$ classes.
\end{itemize}
Summing over layers, $\sco_b(T(k,r))=M(k+1)+M[t_1<t_2<k]+2[t_1<r<t_2]$.
\end{theorem}
\begin{proof}
We prove sufficiency (same key gives same quotient), necessity (different keys give different quotients), and reachability of every key. Let $N$ have coordinate $(\beta,xs)$, $q=\lfloor N/k\rfloor$, and let a suffix have length $L$ and value $e<b^L$. Then $V=Nb^L+e$ satisfies
\[
 V\bmod k=(\beta b^L+e)\bmod k,\qquad
 \lfloor V/k\rfloor=qb^L+u,\quad u=\Big\lfloor\frac{\beta b^L+e}{k}\Big\rfloor<b^L.
\]
By~\eqref{eq:ddmem}, the suffix is accepted if and only if $V\bmod k=r$ and $\operatorname{occ}_d(qb^L+u)\equiv R\pmod M$. If $q\ge1$, Lemma~\ref{lem:ddconcat} gives
\[
 \operatorname{occ}_d(qb^L+u)\equiv\operatorname{occ}_d(q)+\operatorname{occ}_{d,L}(u)
 +[\ell(q)=1\ \wedge\ \text{first digit of padded }u=d].
\]
If $q=0$ (unstarted), $\operatorname{occ}_d(u)$ with its canonical expansion is used; by~\eqref{eq:ddpad} $\operatorname{occ}_{d,L}(u)=\operatorname{occ}_d(u)$, and this is the $\mu=0$, $\ell=0$ case of the same formula. Hence acceptance depends on $(\beta,xs)$ only through $(\beta,\mu,\ell)$, and with $\varepsilon=[\text{first padded digit of }u=d]$ the total count is $\mu+\operatorname{occ}_{d,L}(u)+\ell\varepsilon$.

\emph{Reachability.} $(\beta,U)$ is reached by $N=\beta$ ($q=0$). $(\beta,(1,\ell,\mu))$ is reached by $N=\beta+kq$ with $q\ge1$ of last digit $\ell$ (as $d$ if $\ell=1$) and $\operatorname{occ}_d(q)\equiv\mu\pmod M$, which exists by Lemma~\ref{lem:ddconcat} attainability: take $1\le n\le M$, $n\equiv\mu\pmod M$, $q=F_n$ resp.\ $G_n$ ($n=M$ when $\mu=0$, $\ell=0$, so $q=F_M\ge1$). By Lemma~\ref{lem:ddcoord} the states listed from $(0,S)$ are exactly the reachable coordinates, so the key count below is the state count.

\emph{Carry bounds.} Put $\kappa_e=\lfloor(b\beta+e)/k\rfloor$, $e=0,\dots,b-1$. Since $b\beta+e<bk$ for $\beta<k$ and $e<b$, $\kappa_e\in[0,b-1]$, the values $\kappa_e$ are nondecreasing in $e$ and move by steps of at most $1$ (as $e$ increases by $1$ the numerator does), so the set $\{\kappa_e\}$ is a consecutive interval of integers. And
\begin{equation}\label{eq:ddcarry}
 \kappa_e=d\iff kd\le b\beta+e<k(d+1).
\end{equation}
Recall $bt_1\le kd<b(t_1+1)$ and $bt_2\le k(d+1)<b(t_2+1)$, with $kd-bt_1=\delta_1\in[1,b-1]$ and $k(d+1)-bt_2=\delta_2\in[0,b-1]$.
\begin{itemize}
\item If $\beta<t_1$: $b\beta+e\le b(t_1-1)+(b-1)=bt_1-1\le kd-1<kd$, so $\kappa_e<d$ for every $e$.
\item If $t_1<\beta<t_2$: $b\beta\ge b(t_1+1)>kd$, so $b\beta+e\ge kd$ for every $e$; and $b\beta+e\le b(t_2-1)+(b-1)=bt_2-1<k(d+1)$ since $bt_2\le k(d+1)$. Hence $\kappa_e=d$ for every $e$.
\item If $\beta>t_2$ (possible only if $t_2<k$): $b\beta\ge b(t_2+1)>k(d+1)$, so $\kappa_e>d$ for every $e$.
\item If $\beta=t_1$: $bt_1=kd-\delta_1$ with $1\le\delta_1\le b-1$. The digit $e=0$ gives $bt_1<kd$, i.e.\ $\kappa_0<d$; the digit $e=\delta_1\in[1,b-1]$ gives $bt_1+\delta_1=kd$, i.e.\ $\kappa_{\delta_1}=d$, with successor layer $(bt_1+\delta_1)\bmod k=kd\bmod k=0$. (Digits $e>\delta_1+k-1$, if any, give $\kappa_e>d$; this happens only when $k<b$, and nothing below assumes otherwise.)
\item If $\beta=t_2<k$: then $d\le b-2$, so $\delta_2\ge1$ (section preamble). Digits with $\kappa_e=d$ are those with $\delta_2-k\le e<\delta_2$, nonempty since the interval $[\max(0,\delta_2-k),\delta_2)$ is nonempty; the digit $e=\delta_2$ (which is $\le b-1$) gives $bt_2+\delta_2=k(d+1)$, i.e.\ $\kappa_{\delta_2}=d+1>d$. (Digits with $\kappa_e<d$ exist if and only if $\delta_2>k$; nothing below assumes either way.)
\end{itemize}
This is the only carry fact used below.

\emph{Sufficiency.} It suffices to show the key $K(\beta,xs)$ is a right congruence for the Moore partition: states with the same key have the same acceptance bit $[\beta=r\wedge\mu=R]$ and their successors ($e\in\{0,\dots,b-1\}$) have the same key. Acceptance: if $\beta\in F$, $\mu$ is in the key; if $\beta=r$ is the accbit layer, accbit is in the key by definition; otherwise if $\beta=r$ then $\operatorname{eff}_\beta=\mu$ ($\beta\notin(t_1,t_2)$ since the only interior layer with $\beta=r$ would be the accbit layer), so same eff forces same $\mu$ and hence same acceptance; if $\beta\ne r$ acceptance is $0$. Successors: reading $e$ sends $(\beta,xs)$ to $(\beta',xs')$ with $\beta'=(b\beta+e)\bmod k$ and $xs'$ obtained by feeding carry $\kappa_e$ into $xs$: feeding $\kappa<d$ sends $(1,\ell,\mu)\mapsto(1,0,\mu)$; feeding $\kappa=d$ sends $(1,\ell,\mu)\mapsto(1,1,\mu+\ell)$; feeding $\kappa>d$ sends $(1,\ell,\mu)\mapsto(1,0,\mu)$. (For $U$, identified with $(0,0)$: carry $0$ gives $U$, i.e.\ the pair $(0,0)$; carry $\kappa>0$ gives $([\kappa=d],0)$, matching the pair rule.)

Case $\beta<t_1$ or $\beta>t_2$: $\kappa_e\ne d$ for all $e$, so the successor $xs'$ has $\ell'=0$ and $\mu'=\mu=\operatorname{eff}_\beta$ ($[\beta>t_2\text{ or }\beta<t_1]$ is outside $(t_1,t_2)$; the $U$ case gives $\mu'=0=\operatorname{eff}$). The successor pair is $(0,\operatorname{eff}_\beta)$, determined by the key. Hence the successor key at $\beta'$ is the same on both sides: if $\beta'\in F$ it is the pair $(0,\operatorname{eff}_\beta)$; if $\beta'=r$ is the accbit layer it is $(\operatorname{eff}_{\beta'},\operatorname{accbit}')$ with $\operatorname{eff}_{\beta'}=\mu'+\ell'=\operatorname{eff}_\beta$ and $\operatorname{accbit}'=[\mu'=R]=[\operatorname{eff}_\beta=R]$, both determined; otherwise $\operatorname{eff}_{\beta'}=\mu'+\ell'[t_1<\beta'<t_2]=\mu'=\operatorname{eff}_\beta$ (since $\ell'=0$).

Case $t_1<\beta<t_2$: $\kappa_e=d$ for all $e$, so $\ell'=1$ and $\mu'=\mu+\ell=\operatorname{eff}_\beta$ (also for $U$: $(1,0)$ with $\operatorname{eff}=0$). The successor pair is $(1,\operatorname{eff}_\beta)$, determined by the key (for the accbit layer $\beta=r$, same key gives same $\operatorname{eff}$; the successor depends only on $\operatorname{eff}$). Hence the successor key at $\beta'$ is the same on both sides: if $\beta'\in F$ it is $(1,\operatorname{eff}_\beta)$; if $\beta'=r$ is the accbit layer, $\operatorname{eff}_{\beta'}=\mu'+\ell'=\operatorname{eff}_\beta+1$ and $\operatorname{accbit}'=[\mu'=R]=[\operatorname{eff}_\beta=R]$, both determined; otherwise $\operatorname{eff}_{\beta'}=\mu'+\ell'[t_1<\beta'<t_2]=\operatorname{eff}_\beta+[t_1<\beta'<t_2]$, determined.

Cases $\beta\in F$ are full (no merging), so no congruence condition is required there. This covers every non-full layer.

\emph{Necessity.} Different layers $\beta\ne\beta'$: take $L$ large and a hitting suffix from side 1 (below) accepted from side 1; from side 2 the residue is $r+(\beta'-\beta)b^L\not\equiv r\pmod k$ since $b$ is a unit mod $k$ ($\gcd(b,k)=1$) and $\beta'\ne\beta$. Hence quotients differ. (Explicitly: the distinguishing suffix is the word of length $L$ for the value $e<b^L$ with $(\beta b^L+e)\bmod k=r$ and $u=\lfloor(\beta b^L+e)/k\rfloor$ in the aligned block chosen below.)

Hitting values: for fixed $L$, the $u$ with $(\beta b^L+e)\bmod k=r$ for some $e<b^L$ form $I_L=[\lceil(\beta b^L-r)/k\rceil,\lfloor((\beta+1)b^L-1-r)/k\rfloor]$ (length $\ge b^L/k-2\to\infty$). The first padded digit of $u$ is $<d$ if and only if $u<db^{L-1}$, $=d$ if and only if $db^{L-1}\le u<(d+1)b^{L-1}$, $>d$ if and only if $u\ge(d+1)b^{L-1}$. We claim, for $L$ large:
(i) $\beta<t_1$: $I_L$ lies entirely below $db^{L-1}$ ($\varepsilon=0$). Indeed the upper end satisfies $((\beta+1)b^L-1-r)/k<db^{L-1}$ if and only if $((\beta+1)b-kd)b^{L-1}-1-r<0$; here $(\beta+1)\le t_1$ gives $(\beta+1)b-kd\le bt_1-kd=-\delta_1\le-1$, so the left side is $\le-\delta_1b^{L-1}-1-r<0$.
(ii) $t_1<\beta<t_2$: $I_L$ lies entirely inside $[db^{L-1},(d+1)b^{L-1})$ ($\varepsilon=1$). Lower end: $\lceil(\beta b^L-r)/k\rceil\ge db^{L-1}$ if and only if $\beta b^L-r>k(db^{L-1}-1)$ if and only if $(b\beta-kd)b^{L-1}>r-k$; here $b\beta-kd\ge b(t_1+1)-kd=b-\delta_1\ge1$, and $r-k<0$, so it holds. Upper end: $((\beta+1)b^L-1-r)/k<(d+1)b^{L-1}$ if and only if $((\beta+1)b-k(d+1))b^{L-1}-1-r<0$; here $(\beta+1)\le t_2$ gives $(\beta+1)b-k(d+1)\le bt_2-k(d+1)=-\delta_2\le0$, so the left side is $\le-1-r<0$.
(iii) $\beta>t_2$: $I_L$ lies entirely at or above $(d+1)b^{L-1}$ ($\varepsilon=0$). Lower end: $(b\beta-k(d+1))b^{L-1}>r-k$; here $b\beta-k(d+1)\ge b(t_2+1)-k(d+1)\ge1$ and $r-k<0$.
(iv) $\beta=t_1<t_2$: $I_L$ straddles $db^{L-1}$ and lies below $(d+1)b^{L-1}$. The lower end is $<db^{L-1}$ if and only if $(bt_1-kd)b^{L-1}<r-k$ if and only if $-\delta_1b^{L-1}<r-k$, true for $L$ large ($\delta_1\ge1$). The upper end is $<(d+1)b^{L-1}$ by the computation in (ii) with $(\beta+1)=t_1+1\le t_2$. The $<d$ part has length $\approx\delta_1b^{L-1}/k$ and the $=d$ part $\approx(b-\delta_1)b^{L-1}/k$ (each endpoint is a ceiling/floor of a linear function of $b^{L-1}$ with the stated coefficient, plus $O(1)$); both tend to infinity since $1\le\delta_1\le b-1$.
(v) $\beta=t_2$ with $t_1<t_2<k$: $I_L$ lies at or above $db^{L-1}$ and straddles $(d+1)b^{L-1}$. Lower end $\ge db^{L-1}$: $bt_2>kd$ because $bt_2\ge b(t_1+1)>kd$, so $(bt_2-kd)b^{L-1}\ge b^{L-1}>r-k$. The lower end is $<(d+1)b^{L-1}$ for $L$ large if and only if $-\delta_2b^{L-1}<r-k$ ($\delta_2\ge1$ as $t_2<k$). The $=d$ part has length $\approx\delta_2b^{L-1}/k$ and the $>d$ part $\approx(b-\delta_2)b^{L-1}/k$; both tend to infinity.
(vi) $\beta=t_1=t_2$: $I_L$ straddles both thresholds. The $<d$ part has length $\approx\delta_1b^{L-1}/k$; the $>d$ part $\approx(b-\delta_2)b^{L-1}/k$ (here $(t_1+1)b-k(d+1)=b-\delta_2\ge1$); the $=d$ part has length $\approx\frac{b-\delta_1-(b-\delta_2)}{k}b^{L-1}=\frac{\delta_2-\delta_1}{k}b^{L-1}=b^{L-1}$ (since $\delta_2-\delta_1=k$ when $t_1=t_2$). All three tend to infinity.

In every case invoked below, the relevant zone (resp.\ part) has length tending to infinity. Inside it, fix an aligned block $[Ab^P,(A+1)b^P)$ ($P=4M+4$, possible for $L$ large) and write $u=Ab^P+w_{n,\ell_0}$ as in Lemma~\ref{lem:ddconcat} with $A$ fixed. Lemma~\ref{lem:ddconcat} gives $\operatorname{occ}_{d,L}(u)=\operatorname{occ}_{d,L-P}(A)+n$, attaining every residue mod $M$ as $n$ ranges over $[0,M)$; the boundary term is $[\ell\cdot\varepsilon]$ with $\varepsilon$ the zone's fixed indicator.

(a) $\operatorname{eff}$ differs ($\beta\notin F$, $\beta$ not the accbit layer, or $\beta$ the accbit layer with $\operatorname{eff}$ differing): the zone of $\beta$ has $\varepsilon=1$ if and only if $t_1<\beta<t_2$ if and only if $\operatorname{eff}_\beta=\mu+\ell$ with the boundary term present; in both cases the total count from side $i$ is $\operatorname{eff}_i+\operatorname{occ}_{d,L}(u)$. Choose $u$ in the aligned block with $\operatorname{occ}_{d,L}(u)\equiv R-\operatorname{eff}_1$: side 1 accepts, side 2 rejects since its $\operatorname{eff}$ differs.
(b) Full layer $\beta\in F$, $\mu$ differs: use an $\varepsilon=0$ part (at $t_1$ the $<d$ part; at $t_2$ the $>d$ part; at $t_1=t_2$ either) as in (a) with $\varepsilon=0$: totals are $\mu_i+\operatorname{occ}_{d,L}(u)$, differing by $\mu_1-\mu_2\ne0$. Full layer, $\mu$ equal, $\ell$ differs: choose a digit $e_0$ with $\kappa_{e_0}=d$ (exists by the carry bounds: $e_0=\delta_1$ at $t_1$; any $e_0\in[\max(0,\delta_2-k),\delta_2)$ at $t_2$). Both states go to layer $\beta'=(b\beta+e_0)\bmod k$ with successors $(1,1,\mu+1)$ and $(1,1,\mu)$ (for $t_1$, $\beta'=0$; if $t_1=0$ then $\beta'=0=t_1$, still a full layer). The successors have $\mu$ differing by $1$ and equal $\ell'=1$: if $\beta'\in F$, bullet (b) first part separates them; otherwise their $\operatorname{eff}_{\beta'}$ differ by $1$ (equal $\ell'$), and bullet (a) at $\beta'$ separates them (this includes the case $\beta'=r$ accbit layer, where (a) applies verbatim since only $\operatorname{eff}$ enters the total).
(c) Accbit layer $r$ with $t_1<r<t_2$, same $\operatorname{eff}$, accbit differs: the empty word separates.

Counting keys and using reachability: non-full, non-accbit layers contribute $M$ each ($\operatorname{eff}\in\Z/M$); each full layer contributes $2M$; the accbit layer (if $t_1<r<t_2$) contributes $M+2$ (the two $\operatorname{eff}$ classes $\operatorname{eff}=R$ and $\operatorname{eff}=R+1$ are split by accbit; they are distinct mod $M$ since $M\ge2$, and each contains an accepting and a non-accepting coordinate: $\operatorname{eff}=R$: $(\ell,\mu)=(0,R)$ accbit $1$ and $(1,R-1)$ accbit $0$; $\operatorname{eff}=R+1$: $(1,R)$ accbit $1$ and $(0,R+1)$ accbit $0$, all residues mod $M$). Let $f=|F|$. The total is $M(k-f)+2Mf+2[t_1<r<t_2]=Mk+Mf+2[t_1<r<t_2]$. Since $f=2$ if and only if $t_1<t_2<k$ and $f=1$ otherwise, $\sco_b(T(k,r))=M(k+1)+M[t_1<t_2<k]+2[t_1<r<t_2]$. For $k=1$: if $d\le b-2$ then $t_1=t_2=0$, $F=\{0\}$, count $2M=M(1+1)$; if $d=b-1$ then $t_1=0$, $t_2=1=k$, $F=\{0\}$, count $2M$. Correct in both cases. This proves Theorem~\ref{thm:dd} for $z=0$.
\end{proof}

\subsection{The multiplier step}

Fix $m\ge1$, $0\le r<m$, $e_0\in\{0,\dots,b-1\}$, $r'=br+e_0$, $T=T(m,r)$, $T'=T(bm,r')$. Splitting a word by its last digit gives the quotient identity (pure arithmetic)
\[
 Q'_N=\bigl(\{\varepsilon\}\text{ if }N\in T'\bigr)\ \dot\cup\ \{ve_0:v\in Q_N\},
\]
where $Q_N,Q'_N$ are quotients for $T,T'$. Hence $Q'_N$ is determined by the pair $(Q_N,t(N))$, $t(N)=[N\in T']$, and
\begin{equation}\label{eq:ddstep}
 \sco_b(T')=\sco_b(T)+\#\{\text{$T$-classes split by }t\}.
\end{equation}

\begin{lemma}[Multiplier step]\label{lem:ddstep}
Let $\Delta=\sco_b(T(bm,r'))-\sco_b(T(m,r))$. Then $\Delta=1+[q_0=d]$ where $q_0=\lfloor r'/m\rfloor\in\{0,\dots,b-1\}$. The value is independent of $M$ and $R$.
\end{lemma}
\begin{proof}
By~\eqref{eq:ddstep} it suffices to count $T$-classes on which $t$ is nonconstant. Only classes containing a member of $T'$ can split. Members of $T'$ are $N=r'+bmy$, $y\in X_{b,d,M,R}$ ($y=0$ allowed if and only if $R=0$). Write $r'=mq_0+s_0$, $0\le q_0<b$, $s_0=r'\bmod m$. Then $N\bmod m=s_0$ and $\lfloor N/m\rfloor=q_0+by$.

For $y\ge1$ in $X_{b,d,M,R}$: $v=q_0+by$ has last digit $q_0$ (as a digit, since $q_0<b$), so $\ell(v)=[q_0=d]$; and $\operatorname{occ}_d(v)=\operatorname{occ}_d(by+q_0)=\operatorname{occ}_d(y)+[\ell(y)=1\wedge q_0=d]$ by Lemma~\ref{lem:ddconcat} concatenation with $s=1$ ($\operatorname{occ}_d(by)=\operatorname{occ}_d(y)$). Write $b_y=[\ell(y)=1]$ (i.e.\ $[y\bmod b=d]$).

\emph{The $q_0=d$ case.} Members lie at $(s_0,(1,1,R))$ ($y$ with $b_y=0$) and $(s_0,(1,1,R+1))$ ($y$ with $b_y=1$); both last-digit patterns occur with $y\in X_{b,d,M,R}$, $y\ge1$, by Lemma~\ref{lem:ddconcat} ($b_y=0$ via $y=F_n$ with $n\equiv R$, whose last digit is $0\ne d$; $b_y=1$ via $y=G_n$ with $n\equiv R$; here $1\le n\le M$). These are in distinct $T$-classes, for every $m\ge1$: fix $L$ large and a hitting interval $I_L(m,r,s_0)$ (Lemma~\ref{lem:ddconcat}, general $m$); split at both thresholds $db^{L-1}$ and $(d+1)b^{L-1}$ into the three zones. One zone has length at least $|I_L|/3\ge2b^P$ for $L$ large and contains a full $b^P$-aligned block $[Ab^P,(A+1)b^P)$ with $A$ fixed (Lemma~\ref{lem:ddconcat}). On that block, by Lemma~\ref{lem:ddconcat}, $\operatorname{occ}_{d,L}(u)=\operatorname{occ}_{d,L-P}(A)+n$ with $n$ ranging over $[0,M)$; the first-digit indicator $\varepsilon=[\text{first digit}=d]$ is constant on the whole zone, hence on the block. For $v$ with $xs(v)=(1,1,\mu)$ (here $v\ge1$, since these coordinates are started), $\operatorname{occ}_d(vb^L+u)\equiv\mu+\operatorname{occ}_{d,L}(u)+\varepsilon\pmod M$ differs by $1$ between $\mu=R$ and $\mu=R+1$ (either value of the constant $\varepsilon$ separates them, since $M\ge2$). Choosing $u$ in that block with $R+\operatorname{occ}_{d,L}(u)+\varepsilon\equiv R\pmod M$ separates $(s_0,(1,1,R))$ from $(s_0,(1,1,R+1))$. Each class splits internally: within the single coordinate $(s_0,(1,1,R+b'))$ ($b'\in\{0,1\}$), $v=by+d$ has $xs(v)=(1,1,R+b')$ if and only if $\operatorname{occ}_d(y)+b_y\equiv R+b'$; for $b_y=0$ this is $\operatorname{occ}_d(y)\equiv R+b'$ ($t=1$ if and only if $b'=0$), for $b_y=1$ it is $\operatorname{occ}_d(y)\equiv R+b'-1$ ($t=1$ if and only if $b'=1$). Both values of $b_y$ occur with the same $xs$ by Lemma~\ref{lem:ddconcat} ($y$ of either last-digit type, $F_n$ resp.\ $G_n$, with $\operatorname{occ}_d(y)\equiv R+b'$ resp.\ $\operatorname{occ}_d(y)\equiv R+b'-1$, i.e.\ $y$ in the shifted class $X_{b,d,M,R+b'}$ resp.\ $X_{b,d,M,R+b'-1}$), giving $t=1$ and $t=0$ representatives in the same coordinate fibre, hence in the same $T$-class. So both $q_0=d$ member classes split, for every $m$: contribution $2$.

For $y=0$ (only if $R=0$): $\lfloor N/m\rfloor=q_0=d$ is the single digit $d$, so $\ell=1$ and $\operatorname{occ}_d(d)=0$, giving $xs=(1,1,0)$, i.e.\ $\mu=0$; this is the $(1,1,R)$ member coordinate when $R=0$ (not the $(1,1,R+1)$ coordinate, which at $R=0$ would require $\mu=1$), so it lies in an already counted member class and adds no new class; the $q_0=d$ contribution above remains $2$.

\emph{The $q_0\ne d$ case.} Members ($y\ge1$) lie at the single coordinate $(s_0,(1,0,R))$ (since $\ell(v)=0$ and $\operatorname{occ}_d(v)=\operatorname{occ}_d(y)\equiv R$); the $y=0$ member ($R=0$) lies at $(s_0,(1,0,0))$ if $q_0>0$ with $\ell=0$, and at $(s_0,U)$ if $q_0=0$. By the coordinate paragraph, $U\sim(1,0,0)$ in every layer for arbitrary $m$: both have $\mu=0$; carry $0$ sends $U\mapsto U$ and $(1,0,0)\mapsto(1,0,0)$; carry $\kappa>0$ sends both to $(1,[\kappa=d],0)$; hence $(s_0,U)\sim(s_0,(1,0,0))$ by induction on suffix length, for every $m$. In particular the $y=0$, $R=0$ member lies in the class of $(s_0,(1,0,R))$.

Splitting: the member class contains the coordinate $(s_0,(1,0,R))$, whose fibre contains $t=1$ points (the members) and $t=0$ points: take $\ell_1\in[0,b)\setminus\{d,q_0\}$, possible since $b\ge3$ gives three digits and at most two are forbidden (here $d\ne q_0$, so exactly one digit remains when $b=3$), and $v=bw+\ell_1$ with $\operatorname{occ}_d(v)=\operatorname{occ}_d(w)+[\ell(w)=1\wedge\ell_1=d]=\operatorname{occ}_d(w)\equiv R$ ($\ell_1\ne d$, so no boundary term), $v\ge1$, $\ell(v)=0$; then $N=s_0+mv$ has coordinate $(s_0,(1,0,R))$ and $N\equiv s_0+m\ell_1\not\equiv s_0+mq_0=r'\pmod{bm}$ (since $0\le\ell_1,q_0<b$ and $\ell_1\ne q_0$), so $t(N)=0$. Choose $w\ge1$ with $\operatorname{occ}_d(w)\equiv R$ (Lemma~\ref{lem:ddconcat}). Hence the member class splits: contribution $1$. No other class contains a member: members all lie in the coordinates above (one if $q_0\ne d$, two if $q_0=d$).

Together $\Delta=1+[q_0=d]$, independent of $M$ and $R$ (the witnesses use only last digits and $\operatorname{occ}_d\bmod M$ prescribed by Lemma~\ref{lem:ddconcat}).

\emph{Remark (where $b\ge3$ and $d\ge1$ are used).} The $q_0\ne d$ splitting used a digit $\ell_1\in[0,b)\setminus\{d,q_0\}$: two distinct forbidden digits, possible if and only if $b\ge3$. For $b=2$ (only $d=1$, the setting of Theorem~\ref{thm:rs}, where the formula of Theorem~\ref{thm:td} differs from the true value in the exceptional branch $z\ge1$, $a=h$ of Section~\ref{sec:block}) this digit need not exist and a layer argument with an exceptional single-point class is needed instead; the present proof is for $b\ge3$. The hypothesis $d\ge1$ is used in Lemma~\ref{lem:ddconcat} (padded leading zeros and the trailing pair in $\operatorname{occ}_d(by)=\operatorname{occ}_d(y)$ are never $dd$ because $0\ne d$) and in the families ($F_n$ has last digit $0\ne d$). For $d=0$ the count is in fact $R$-dependent and lies outside this theorem.
\end{proof}

\subsection{Assembly}

\begin{proof}[Proof of Theorem~\ref{thm:dd}]
Iterating Lemma~\ref{lem:ddstep} from $m=k$ (coprime to $b$) up to $m=kb^z$ gives the formula of Theorem~\ref{thm:dd}. For $z=0$ this is Theorem~\ref{thm:ddcop}. For $z\ge1$, step $j$ ($1\le j\le z$) goes from $m_{j-1}=kb^{j-1}$ to $m_j=kb^j$ with new remainder $r'=r_j=\lfloor r/b^{z-j}\rfloor$; the chain identities are $\sco_b(T(m_j,r_j))=\sco_b(T(m_{j-1},r_{j-1}))+\Delta_j$ with $r_{j-1}=\lfloor r_j/b\rfloor$, i.e.\ $\sco_b(kb^z,r)=\sco_b(k,\lfloor r/b^z\rfloor)+\sum_{j=1}^{z}\Delta_j$.

Here $\Delta_j=1+[q_0^{(j)}=d]$ with $q_0^{(j)}=\lfloor r_j/m_{j-1}\rfloor\in\{0,\dots,b-1\}$. Claim: for every $j$, $q_0^{(j)}=d$ if and only if $kd\le a<k(d+1)$, where $a=\lfloor r/b^{z-1}\rfloor$. For $j=1$: $r_1=a$ and $m_0=k$, so $q_0^{(1)}=\lfloor a/k\rfloor$, which equals $d$ if and only if $kd\le a<k(d+1)$ (note $a<bk$ since $r<kb^z$). For $j\ge2$: $q_0^{(j)}=d$ if and only if $dm_{j-1}\le r_j<(d+1)m_{j-1}$, i.e.\ $dkb^{j-1}\le\lfloor r/b^{z-j}\rfloor<(d+1)kb^{j-1}$. Multiplying by $b^{z-j}$ (both bounds integral) this is $dkb^{z-1}\le r<(d+1)kb^{z-1}$, i.e.\ $kd\le a<k(d+1)$ since $a=\lfloor r/b^{z-1}\rfloor$. Hence every step has the same indicator $\Delta_j=1+[kd\le a<k(d+1)]$.

Write $r_0=\lfloor r/b^z\rfloor=\lfloor a/b\rfloor$. By Theorem~\ref{thm:ddcop}, $\sco_b(T(k,r_0))=M(k+1)+M[t_1<t_2<k]+2[t_1<r_0<t_2]$. Total: $\sco_b(T(kb^z,r))=M(k+1)+M[t_1<t_2<k]+2[t_1<r_0<t_2]+z\bigl(1+[kd\le a<k(d+1)]\bigr)$, as claimed.

$R$-independence: Theorem~\ref{thm:ddcop} count is $R$-independent (the accbit layer contributes $+2$ for every $R$: the two classes $\operatorname{eff}=R$, $R+1$ split, distinct mod $M$ since $M\ge2$), Lemma~\ref{lem:ddstep} $\Delta$ does not involve $R$, and the assembly only adds these. Hence $\sco_b(T)$ is independent of $R$ for all $z$.

Boundary cases: $k=1$: $t_1=\lfloor d/b\rfloor=0$. If $d\le b-2$: $t_2=\lfloor(d+1)/b\rfloor=0$, so $[t_1<t_2<k]=0$, base $2M$; for $z\ge1$, $a=\lfloor r/b^{z-1}\rfloor<b$ (since $r<b^z$) and $[kd\le a<k(d+1)]=[a=d]$, so $\sco_b=2M+z(1+[a=d])$. If $d=b-1$: $t_1=0$, $t_2=1=k$, $[t_1<t_2<k]=0$, base $2M$, matching Theorem~\ref{thm:td} at $k=1$ (Theorem~\ref{thm:ddcop} gives one full layer, count $2M$). Theorem~\ref{thm:ddcop} layer $t_1=0$ is full in both cases ($F=\{0\}$ when $k=1$: $t_2=0$ coincides with $t_1$ if $d\le b-2$; $t_2=k$ is not a layer if $d=b-1$). $k<b$: no separate formula is needed; the carry bounds hold verbatim. Note that at $\beta=t_1$ carries $>d$ can occur (digits $e>\delta_1+k-1$ exist if and only if $k<b-\delta_1$), and at $\beta=t_2$ carries $<d$ can occur (if and only if $\delta_2>k$); the proof uses only that a digit with $\kappa=d$ and (at $t_1$) a digit with $\kappa<d$ exist, both shown in the carry bounds. Also $t_1\le k-1$ and, for $d\le b-2$, $t_2\le k-1$. $d=1$: $t_1=\lfloor k/b\rfloor$, $t_2=\lfloor2k/b\rfloor$, $\delta_1=k\bmod b$ (nonzero since $\gcd(k,b)=1$ and $b\ge3$; precisely $\delta_1\in[1,b-1]$ by the preamble). $d=b-2$ (requires $b\ge3$, so $d\ge1$): $t_2=\lfloor k(b-1)/b\rfloor$ is the integer $t$ of Theorem~\ref{thm:td}, and $t_1=\lfloor k(b-2)/b\rfloor<t_2$ is possible; $t_2<k$ since $d\le b-2$. The extra layer term $M[t_1<t_2<k]$ is $M$ if and only if $t_1<t_2$. $t_1=t_2$: the interval $(t_1,t_2)$ is empty, so $[t_1<r_0<t_2]=0$ for every $r_0$ and $[t_1<t_2<k]=0$; $F=\{t_1\}$ is a single full layer and the count is $M(k+1)$ (plus the $z$-steps). In Theorem~\ref{thm:ddcop} the hitting interval at $\beta=t_1=t_2$ straddles both thresholds (case (vi)); the $=d$ part has length $\approx b^{L-1}$. $z=0$: Theorem~\ref{thm:ddcop} directly ($r_0=r$). $z=1$: $a=r$, $r_0=\lfloor r/b\rfloor$; $\sco_b(kb,r)=\sco_b(k,\lfloor r/b\rfloor)+\Delta_1$ with $\Delta_1=1+[kd\le r<k(d+1)]$. $a=kd-1$: $[kd\le a<k(d+1)]=0$. $a=kd$: $=1$ (the first step, and then every step, is in the $q_0=d$ case). $a=k(d+1)-1$: $=1$. $a=k(d+1)$: $=0$. $r_0=t_1$: $[t_1<r_0<t_2]=0$ (layer $t_1$ is full; no accbit split). $r_0=t_1+1$: $=1$ if and only if $t_1+1<t_2$. $r_0=t_2-1$: $=1$ if and only if $t_1<t_2-1$. $r_0=t_2$: $=0$ (layer $t_2$ is full if $t_2<k$; if $t_2=k$ then $r_0=t_2=k$ is impossible since $r_0<k$). $r=m-1$: for $z=0$, $r_0=r=k-1$: contribution $2[t_1<k-1<t_2]$. For $z\ge1$: $a=\lfloor(kb^z-1)/b^{z-1}\rfloor=bk-1$ and $r_0=k-1$. Now $[kd\le bk-1<k(d+1)]$ holds if and only if $d=b-1$ (the lower bound $kd\le bk-1$ always holds as $d\le b-1$; the upper bound $bk-1<k(d+1)$ if and only if $k(b-d-1)<1$ if and only if $d=b-1$). And $[t_1<k-1<t_2]$ is $[t_1<k-1<t_2<k]$ plus the $d=b-1$ case ($t_2=k$, where it reads $t_1<k-1$, i.e.\ $k\ge b$ since $t_1=k-1$ if and only if $k<b$ for $d=b-1$). The formula applies uniformly.
\end{proof}

\section{The top-digit block for aligned noncoprime multipliers}\label{sec:blocknc}

Throughout this section the base is $b\ge3$, read from most significant to least significant digit, and $\rep_b(0)=\varepsilon$ with $0^*$ prefixes allowed, as in Section~\ref{sec:prefix}. Put $c=b-1$. For $x\ge0$ let $\operatorname{occ}(x)$ be the number of (possibly overlapping) occurrences of the block $cc$ in $\rep_b(x)$, so $\operatorname{occ}(0)=0$. Fix $M\ge2$ and $0\le R<M$, and put
\[
 X_{b,M,R}=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}.
\]
For $m\ge1$ and $0\le r<m$ put $T(m,r)=mX_{b,M,R}+r$, as in Section~\ref{sec:blockb}.

Section~\ref{sec:blockb} treats the block $cc$ with $c=b-1$ under the coprimality hypothesis $\gcd(k,b)=1$, where $m=kb^z$. This section treats the aligned noncoprime case $\gcd(k,b)>1$ with $B_b(k)\mid b$, where $B_b(k)=\prod_{p\mid b}p^{v_p(k)}$ is the $b$-part of $k$, as in Sections~\ref{sec:ncaligned} and~\ref{sec:ncdigit}. The unaligned case $B_b(k)\nmid b$ is not covered here and remains open. The minimal automaton of $X_{b,M,R}$ is again not a permutation automaton (Lemma~\ref{lem:tdX}), so Theorems~\ref{thm:pA} and~\ref{thm:pB} do not apply. Since $M\ge2$, residues $R$ and $R+1$ are distinct modulo $M$ wherever this is used below.

Write $B=B_b(k)$, $K_0=k/B$, $Q_1=b/B$, $t=\lfloor kc/b\rfloor$, $\delta=kc-bt$, $t_0=\lfloor K_0c/b\rfloor$, $L_1=\lceil K_0/Q_1\rceil$, $L_2=\lceil L_1/b\rceil=\lceil K_0/(bQ_1)\rceil$, $s_t=K_0-L_1$, $s^*=K_0-L_2$, $s_2=s_t+1$, and $s_4=s_2+((K_0-s_2)\bmod b)$ if $s_2<K_0$ and $s_4=K_0$ otherwise. Lemma~\ref{lem:ncarith} below shows that $B<b$, $\gcd(K_0,b)=1$, $\delta\ge1$, $t=(B-1)K_0+s_t$, and $s_4=K_0-b(L_2-1)$. For $m=kb^z$ and $0\le r<m$ put $r_0=\lfloor r/b^z\rfloor$ and write $r_0=\alpha_rK_0+s_r$ with $0\le\alpha_r<B$ and $0\le s_r<K_0$; the layer $\beta$ is called top if $\beta\ge(B-1)K_0$, that is, if its $K_0$-quotient is $B-1$. Similarly write a general layer $\beta\in[0,k)$ as $\beta=\alpha K_0+s$ and put $u=K_0-s$. For $s\in[0,K_0)$ put $\operatorname{Succ}(s)=\{(bs+d)\bmod k:0\le d<b\}$ and $C_r=\{s>s^*:r\in\operatorname{Succ}(s)\}$, the crossed predecessors of $r$. The symbol $t_0$ here is $\lfloor K_0c/b\rfloor$, not the $t_0$ of Section~\ref{sec:coprime} and Section~\ref{sec:ncaligned}; moreover $Q_1$ is the $u_1$ of Section~\ref{sec:ncaligned}, $s_r$ is the $\beta_r$ of Section~\ref{sec:ncdigit}, and $z$ is the exponent $j$ there.

\begin{theorem}[Aligned noncoprime multipliers for the block $cc$]\label{thm:nctd}
Let $b\ge3$, $M\ge2$, $0\le R<M$, $k\ge1$ with $b\nmid k$, $\gcd(k,b)>1$ and $B_b(k)\mid b$, $z\ge0$, and $0\le r<kb^z$. Put $B=B_b(k)$, $K_0=k/B$, $Q_1=b/B$, $t=\lfloor k(b-1)/b\rfloor$, $t_0=\lfloor K_0(b-1)/b\rfloor$, $r_0=\lfloor r/b^z\rfloor$, and write $r_0=\alpha_rK_0+s_r$ with $0\le\alpha_r<B$ and $0\le s_r<K_0$. Put $s_2=\max(0,t+1-(B-1)K_0)$, and $s_4=s_2+((K_0-s_2)\bmod b)$ if $s_2<K_0$ and $s_4=K_0$ otherwise. Define $e(r_0)\in\{0,1,2,4\}$ by the first applicable clause:
\begin{enumerate}
\item $\alpha_r=B-1$, $r_0=t$ and $s_r=t_0$: $e(r_0)=0$;
\item $B=2$, $\alpha_r=0$ and $s_r=K_0-\lceil K_0/(bQ_1)\rceil$: $e(r_0)=0$;
\item $\alpha_r=B-1$: $e(r_0)=4$ if $r_0>t$, $s_4<K_0$ and $s_r\ge s_4$; else $e(r_0)=2$ if $r_0>t$; and $e(r_0)=1$ otherwise;
\item otherwise: $e(r_0)=1$.
\end{enumerate}
For $z=0$,
\[
 \sco_b(T(k,r))=M(K_0+2)+e(r_0).
\]
For $z\ge1$, with $a=\lfloor r/b^{z-1}\rfloor$,
\[
 \sco_b(T(kb^z,r))=M(K_0+2)+e(r_0)+z\bigl(1+[a\ge k(b-1)]\bigr).
\]
In particular the value is independent of $R$.
\end{theorem}

Two features of the formula deserve comment before the proof. First, the main term is $M(K_0+2)$: at $z=0$ the $M$ merged classes at each $s\in[0,K_0)$ contribute $MK_0$, and the layer $t$ and the top layer contribute one further family of $M$ classes each (the $t$-orphan family and the isolated top family when $L_1>1$, and the full split at $t$ when $L_1=1$; Lemma~\ref{lem:ncD}). In Theorem~\ref{thm:td} the corresponding main term is $M(k+1)$, with $k$ layers and a single exceptional layer; here the $k=BK_0$ layers collapse to the $K_0$ values of $s=\beta\bmod K_0$ by the cross-layer merging of Lemma~\ref{lem:ncB}, at the cost of the two exceptional families. Second, the error term $e(r_0)$ refines the term $2[r>t]$ of Theorem~\ref{thm:td}: the generic acceptance split contributes $1$; at a top residue $r_0>t$ the two accepting recorded values contribute $2$; clause 1 and the dip of clause 2 contribute $0$ because the acceptance bit and the next-layer bit are already constant on their classes; and $e(r_0)=4$ when, in addition, a crossed predecessor exists and the next-layer bit splits two further classes. The clause ordering in the theorem is the order in which the splits occur in Lemma~\ref{lem:ncD}, not an additional hypothesis.

The proof uses Lemmas~\ref{lem:tdX},~\ref{lem:tdcoord} and~\ref{lem:tdconcat} of Section~\ref{sec:blockb} verbatim for arbitrary $m\ge1$, and adds five steps: the alignment arithmetic (Lemma~\ref{lem:ncarith}), the coordinate key with cross-layer merging (Lemma~\ref{lem:ncB}), the hitting intervals and necessity off the sensitive layers (Lemma~\ref{lem:ncC}), the top-layer trichotomy and the count $M(K_0+2)+e(r_0)$ (Lemma~\ref{lem:ncD}), and the multiplier step for noncoprime $m$ (Lemma~\ref{lem:ncstep}), iterated from $z=0$ to $z\ge1$.

\subsection{Alignment arithmetic}

\begin{lemma}[Alignment arithmetic]\label{lem:ncarith}
In the setting of Theorem~\ref{thm:nctd}:
\begin{enumerate}
\item[(i)] $2\le B<b$ and $Q_1\ge2$;
\item[(ii)] $\gcd(K_0,b)=1$, $\gcd(K_0c,b)=1$, and $\delta=kc-bt$ satisfies $1\le\delta\le b-1$;
\item[(iii)] with $L_1=\lceil K_0/Q_1\rceil$, one has $t=BK_0-L_1$, $t=(B-1)K_0+s_t$ with $s_t=K_0-L_1$, and $t_0=K_0-\lceil K_0/b\rceil$; moreover $s_t=t_0$ if and only if $K_0<Q_1$, in which case $L_1=1$, $t=k-1$ and $t_0=K_0-1$; also $s_2=s_t+1$ satisfies $s_4=K_0-b(L_2-1)$ where $L_2=\lceil L_1/b\rceil$, and $t\ge1$;
\item[(iv)] for $\beta=\alpha K_0+s$ and a digit $d$, $b\beta+d=\alpha Q_1k+(bs+d)$, the successor layer $(bs+d)\bmod k$ and its residue $s'=\beta'\bmod K_0$ depend only on $(s,d)$, the carry is $\kappa_{\beta,d}=\alpha Q_1+\lfloor(bs+d)/k\rfloor$ with $0\le\lfloor(bs+d)/k\rfloor\le Q_1-1$, and $\kappa_{\beta,d}=c$ holds if and only if $\alpha=B-1$ and $bs+d\ge bs_t+\delta$; in particular non-top layers and top layers with $s<s_t$ never emit carry $c$;
\item[(v)] for $L\ge1$, $\beta b^L\bmod k$ depends only on $s$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Since $B\mid b$ and $\gcd(k,b)>1$ with $k=BK_0$, one has $B>1$; if $B=b$ then $k=BK_0=bK_0$, so $b\mid k$, contrary to the hypothesis. Hence $B<b$ and $Q_1=b/B\ge2$.

(ii) Every prime dividing both $K_0$ and $b$ divides $k/B$ and $b$; since $B$ contains the full $b$-part of $k$, this is impossible, so $\gcd(K_0,b)=1$, and $\gcd(c,b)=1$ gives $\gcd(K_0c,b)=1$. If $\delta=0$ then $b\mid kc$, that is, $BQ_1\mid BK_0c$, that is, $Q_1\mid K_0c$. $Q_1\mid b$ and $\gcd(K_0,b)=1$ give $\gcd(K_0,Q_1)=1$, so $Q_1\mid K_0c$ if and only if $Q_1\mid c$. But $Q_1\mid b$ and $Q_1\mid c=b-1$ force $Q_1\mid1$, contrary to $Q_1\ge2$. Hence $bt<kc<b(t+1)$ and $1\le\delta\le b-1$. The $\delta=0$ case does not occur in this setting; only the direction $B=b\Rightarrow b\mid k$ is used, and no converse is claimed.

(iii) Put $L_1=\lceil K_0/Q_1\rceil$. Since $Q_1\ge2$, $1\le L_1\le K_0$ and $1\le Q_1L_1-K_0\le Q_1-1$. Now $kc/b=BK_0c/b=K_0c/Q_1=BK_0-K_0/Q_1$, and $K_0/Q_1$ is not an integer: if $Q_1\mid K_0$ then, with $Q_1\mid b$ and $\gcd(K_0,b)=1$, $Q_1\mid\gcd(K_0,b)=1$, contrary to $Q_1\ge2$. Hence $t=\lfloor BK_0-K_0/Q_1\rfloor=BK_0-\lceil K_0/Q_1\rceil=BK_0-L_1$. Since $1\le L_1\le K_0$, $(B-1)K_0\le t<BK_0$, so $t=(B-1)K_0+s_t$ with $s_t=K_0-L_1$; the $t$-layer is always in the top block. The same floor identity gives $t_0=\lfloor K_0c/b\rfloor=K_0-\lceil K_0/b\rceil$, so $s_t=t_0$ if and only if $L_1=\lceil K_0/b\rceil$. If both equal $q\ge2$ then $(q-1)b<K_0\le qQ_1$, so $(q-1)b<qQ_1$, that is, $(q-1)(b-Q_1)<Q_1$; since $b-Q_1=Q_1(B-1)\ge Q_1$, this gives $(q-1)Q_1<Q_1$, so $q<2$, a contradiction. Hence equality holds if and only if $L_1=\lceil K_0/b\rceil=1$, that is, if and only if $K_0\le Q_1$; the boundary $K_0=Q_1\ge2$ is impossible by the non-divisibility shown above, so equality holds if and only if $K_0<Q_1$, and then $t=BK_0-1=k-1$ and $t_0=K_0-1$. For $s_2=s_t+1=K_0-L_1+1$ and $L_2=\lceil L_1/b\rceil$, one has $K_0-s_2=L_1-1$, so $s_4=K_0-(L_1-1)+((L_1-1)\bmod b)=K_0-b(L_2-1)$ when $s_2<K_0$, and $s_4=K_0-b(L_2-1)$ also when $s_2=K_0$ since then $L_2=1$; in particular $s_4\ge s_2$. Also $t=BK_0-L_1\ge BK_0-K_0=(B-1)K_0\ge B-1\ge1$.

(iv) With $\beta=\alpha K_0+s$, $b\beta+d=b\alpha K_0+bs+d=\alpha Q_1k+(bs+d)$ since $bK_0=Q_1k$. Hence the successor layer is $(bs+d)\bmod k$, $s'$ depends only on $(s,d)$, and $\kappa_{\beta,d}=\alpha Q_1+\lfloor(bs+d)/k\rfloor$, where $\lfloor(bs+d)/k\rfloor\le Q_1-1$ because $bs+d\le b(K_0-1)+(b-1)=bK_0-1=Q_1k-1<Q_1k$. The carry equals $c=b-1$ if and only if $\alpha=B-1$ and $\lfloor(bs+d)/k\rfloor=Q_1-1$, that is, if and only if $bs+d\ge kc-b(B-1)K_0$; since $kc=bt+\delta$ and $t=(B-1)K_0+s_t$, this threshold is $bs_t+\delta$. In particular the carry is $c$ if and only if the layer is top and ($s>s_t$, any $d$; or $s=s_t$, $d\ge\delta$).

(v) Since $B\mid b$, $B\mid b^L$ for $L\ge1$, so $K_0b^L\equiv0\pmod k$ and $\beta b^L\bmod k$ depends only on $s$.
\end{proof}

Clause 1 of Theorem~\ref{thm:nctd} is the case $s_t=t_0$ isolated in (iii): it holds if and only if $K_0<Q_1$, and then $L_1=1$ and $t=k-1$. Note also that $s^*\ge s_t$ always, with equality if and only if $L_1=L_2$, that is, if and only if $L_1=1$.

\subsection{The coordinate key and cross-layer merging}

Lemma~\ref{lem:tdcoord} applies with $m=k$: $Q(\beta,xs)$ depends only on $(\beta,xs)$, every $(\beta,xs)$ is reachable (Lemma~\ref{lem:tdconcat}: $U$ by $N=\beta$; started states by $N=\beta+kq$, $q\ge1$, with prescribed last digit and $\operatorname{occ}(q)\equiv\mu$), and reading $d$ sends $(\beta,xs)$ to $(\beta',xs')$ with $\beta',\kappa$ as in Lemma~\ref{lem:ncarith}(iv). We write $xs=(1,\ell,\mu)$ for a started state and $xs=U$ for the unstarted state, with $\mu=0$ at $U$; $\kappa<c$ gives $\ell'=0$ and $\mu'=\mu$ (with $U$ staying $U$ if $\kappa=0$, and otherwise going to $(1,0,0)$); $\kappa=c$ gives $\ell'=1$ and $\mu'=\mu+\ell$ ($U$ to $(1,1,0)$). Put $\operatorname{eff}_\beta(xs)=\mu+\ell\,[\beta>t]$ for started $xs$ and $0$ for $U$, so $\operatorname{eff}_\beta=\mu$ for $\beta\le t$ and $\mu+\ell$ for top $\beta>t$; $\mu^{\mathrm{next}}=\mu+\ell$ if $\beta>t$ and $\mu$ otherwise ($0$ at $U$); and $\operatorname{acc}=[\beta=r\wedge\mu=R]$ ($U$ has $\mu=0$). In the $z=0$ case $r$ is the residue $r_0$; we write $r$ for $r_0$ in Lemmas~\ref{lem:ncB} to~\ref{lem:ncD}.

\begin{lemma}[Coordinate key and merging]\label{lem:ncB}
With $s^*$, $L_1$, $L_2$, $C_r$ as above, define for $(\beta,xs)$ with $s=\beta\bmod K_0$ the value $v$ by:
\begin{itemize}
\item $\beta<t$: $v=(0,\mu)$;
\item $\beta=t$: if $L_1=1$, $v=(2,\ell,\mu)$; if $L_1>1$, $v=(0,\mu)$ for $\ell=0$ and $v=(3,\mu)$ for $\ell=1$;
\item $\beta>t$ (top): with $\mathrm{eff}=\mu+\ell$, $v=(4,\mathrm{eff})$ if $L_1>1$ and $s=s^*$; $v=(0,\mathrm{eff}+1)$ if $s>s^*$; $v=(0,\mathrm{eff})$ otherwise.
\end{itemize}
Put $\mathrm{nxt}=[\mu^{\mathrm{next}}=R]$ if $s\in C_r$ and $\mathrm{nxt}=-1$ otherwise, and $K=(s,v,\operatorname{acc},\mathrm{nxt})$. Then $K$ is a right congruence: states with the same $K$ have the same successors' keys under every digit, and hence the same left quotient. The states $U$ and $(1,0,0)$ have the same $K$ at every layer.
\end{lemma}
\begin{proof}
At fixed $\beta$, $U$ and $(1,0,0)$ share $\mu=0$, $\mu^{\mathrm{next}}=0$, $\operatorname{acc}$ and $\ell=0$, hence share $K$ also at the sensitive layers (the $t$-layer tag $(2,0,0)$, the $s=s^*$ tag $(4,0)$, and the crossed tag $(0,1)$); their successors coincide on digits with $\kappa>0$ and are $U$ and $(1,0,0)$ respectively on $\kappa=0$, again with equal $K$. The coordinate-level identification for every modulus $m\ge1$ is the induction on suffix length just given (digits with $\kappa>0$ coincide, and $\kappa=0$ returns $U$ resp.\ $(1,0,0)$ with equal $K$), as in Lemma~\ref{lem:ncstep}(b); Lemma~\ref{lem:tdX} alone concerns only the $X$ automaton ($m=1$).

Now let two states have the same $K$. Write a state as $(s,\mathrm{side},\mu,\ell)$ with $\mathrm{side}\in\{<t,=t,>t\}$ determined by $\beta$ versus $t$; $\beta$ itself is not in $K$, only $s$ and the sublayer tag in $v$. Equal $K$ gives equal $s$, tag, recorded value, $\operatorname{acc}$ and $\mathrm{nxt}$. By Lemma~\ref{lem:ncarith}(iv) the carry $\kappa=c$ holds if and only if top with $bs+d\ge bs_t+\delta$. The successor satisfies $\mu'=\mu$ if $\kappa<c$ and $\mu'=\mu+\ell$ if $\kappa=c$, $\ell'=0$ resp.\ $1$, and $\beta'$ depends only on $(s,d)$. We case on the common tag; the landing comparisons for top successors and for $s>s^*$ are Lemma~\ref{lem:ncD} below, and the $s=s^*$ landing is at the unique digit $d^*$ of Lemma~\ref{lem:ncD}.

Tag $(0,\cdot)$ with $\beta<t$ (value $\mu$): then $\kappa<c$ (non-top layers never emit $c$). Hence $\mu'=\mu$ and $\ell'=0$, and the successor key at $\beta'$, formed from $(s',\mu',0)$ and the $\beta'$-tag, is identical on both sides; $\mathrm{nxt}'$ uses $\mu^{\mathrm{next}'}=\mu'$ both when $\beta'<t$ and when $\beta'>t$ (since $\ell'=0$). If $\beta'=t$ then $\ell'=0$, giving the merged tag $(0,\mu')$ (tag $(2,0,\mu')$ if $L_1=1$), the same on both sides; here the common recorded value is $\nu=\mu=\mu'$. For $s<s_t$ a top $\beta>t$ state does not occur in this tag (it would have $\beta<t$), so the present bullet applies as written. Merged top subcase ($s_t<s<s^*$, top side $\kappa=c$): the common tag $(0,\nu)$ also contains top $\beta>t$ states with $\mathrm{eff}=\nu$, whose successors have $\mu'=\mathrm{eff}=\nu$ and $\ell'=1$; by trichotomy (i) of Lemma~\ref{lem:ncD} all of their successors satisfy $\beta'<t$, so the successor tag is $(0,\mu')=(0,\nu)$ and $\mathrm{nxt}'$ uses $\mu^{\mathrm{next}'}=\mu'=\nu$, exactly as on the $\beta<t$ side, and the successor keys coincide. (The crossed partners with $s>s^*$ are the third bullet; at $s=s^*$ the top state is isolated, the second bullet.)

Tag $(4,\mathrm{eff})$ at $s=s^*$, $\beta>t$: then $\kappa=c$, $\mu'=\mathrm{eff}$ and $\ell'=1$, and the successor key from $(s',\mathrm{eff},1)$ is a function of $\mathrm{eff}$ only; $\mathrm{nxt}'$ is likewise a function of $\mathrm{eff}$, since $\mu^{\mathrm{next}'}=\mathrm{eff}$ if $\beta'\le t$ and $\mathrm{eff}+1$ if $\beta'>t$. The digit $d^*$ lands at $\beta'=t$ with tag $(3,\mathrm{eff})$ (there is no $(4,\cdot)$ tag when $L_1=1$, since then $s^*=s_t$ and the $s^*$-top layer is the $t$-layer), again a function of $\mathrm{eff}$.

Crossed tag $(0,\mathrm{eff}+1)$, $s>s^*$: the class mixes $\beta<t$ states with $\mu=\mathrm{eff}+1$ and top $\beta>t$ states with $\mu+\ell=\mathrm{eff}$. On the non-top side $\kappa<c$, $\mu'=\mathrm{eff}+1$, $\ell'=0$; on the top side $\kappa=c$, $\mu'=\mathrm{eff}$, $\ell'=1$. By the trichotomy of Lemma~\ref{lem:ncD} all successors satisfy $\beta'>t$, so the successor tag is $(0,\mathrm{eff}'+1)$, $(0,\mathrm{eff}')$ or $(4,\mathrm{eff}')$ with $\mathrm{eff}'=\mu'+\ell'=\mathrm{eff}+1$ on both sides. Also $\mathrm{nxt}'$ is $[\mathrm{eff}+1=R]$ on both sides, and the class's own $\mathrm{nxt}$ records exactly $[\mathrm{eff}+1=R]$ on both sides, so equal $K$ forces the same successor acceptance at $\beta'=r$. This is the point where $\mathrm{nxt}$ is indispensable: without it the two sides land in different classes when $\beta'=r$.

$t$-layer tags $(2,\ell,\mu)$, $(3,\mu)$, $(0,\mu)$ at $\beta=t$: successors have $\kappa=c$ if and only if $d\ge\delta$, with $\mu'=\mu$ for $d<\delta$ and $\mu'=\mu+\ell$ for $d\ge\delta$; the tag determines $(\ell,\mu)$ in each case ($(3,\mu)$ has $\ell=1$, $(0,\mu)$ at $t$ has $\ell=0$), so equal $K$ gives equal $(\mu',\ell')$ and equal successor key except possibly for the merged subcase, treated next.

Merged $(0,\mu)$ at $t$ (so $L_1>1$ and $\ell=0$): for $d\ge\delta$ the $t$-side has $\mu'=\mu$, $\ell'=1$, while $\beta<t$ partners at $s_t$ have $\mu'=\mu$, $\ell'=0$; hence $\ell'$ differs for every $d\ge\delta$, and equality of successor keys needs $\beta'(d)<t$. Now $bs_t+\delta=kc-b(B-1)K_0$ by Lemma~\ref{lem:ncarith}(iv), and $k\mid kc$ and $k\mid b(B-1)K_0=(B-1)Q_1k$, so $\beta'(d)\equiv d-\delta\pmod k$. Since $L_1>1$, $\lceil K_0/Q_1\rceil\ge2$, so $K_0>Q_1$ and $k=BK_0>BQ_1=b$; for $\delta\le d<b$, $0\le d-\delta<b<k$, hence $\beta'(d)=d-\delta$. Moreover $\delta+t=B(Q_1L_1-K_0)+BK_0-L_1=L_1(b-1)\ge2(b-1)\ge b$, so $d-\delta\le b-1-\delta<t$ and $d-\delta=t$ would give $\delta+t=d<b$, impossible; thus $\beta'(d)<t$ (and $d=\delta$ gives $\beta'=0\ne t$ since $t\ge1$). At $\beta'<t$ the tag is $(0,\mu')$ regardless of $\ell'$, and $\mu'=\mu$ on both sides, so successor keys and $\mathrm{nxt}'$ coincide. Layer $0<t$ has tag $(0,\mu')$ (its $\alpha=0$ is non-top; sensitive tags at $s=0$ apply only to $\beta=t$ or top $\beta>0$). The orphan subcase $(3,\mu)$ has $\ell=1$ on both sides, so no landing computation is needed.

Acceptance is in $K$ by construction; at $\beta'=r$ the successor acceptance is $[\mu'=R]$ with $\mu'$ equal to the recorded value in the $\beta<t$ bullet (including its merged-top subcase, where $\mu'=\mathrm{eff}$ on the top side and $\mu$ on the $\beta<t$ side, coinciding as the common recorded value) and in the $(4,\mathrm{eff})$ bullet, equal to $\mathrm{eff}+1$ resp.\ $\mathrm{eff}$ on the two sides of the crossed bullet (coinciding exactly when the shared $\mathrm{nxt}=[\mathrm{eff}+1=R]$ does), and in $\{ \mu,\mu+\ell\}$ in the $t$-layer bullets, fixed by the tag. Hence equal $K$ implies equal acceptance under every suffix, by induction on suffix length.
\end{proof}

The component $\mathrm{nxt}$ is constant $-1$ outside $C_r$ and therefore splits nothing there; it matters only when $C_r\ne\varnothing$, that is, for crossed predecessors of $r$. This occurs only for top $r>t$ with $s_r\ge s_4$ (Lemma~\ref{lem:ncD}), except that clause 1 has $C_r=\varnothing$ since $L_2=1$.

\subsection{Hitting intervals and necessity off the sensitive layers}

\begin{lemma}[Hitting intervals and necessity]\label{lem:ncC}
Fix $\beta\in[0,k)$ and $L$ large. The hitting values $u=\lfloor(\beta b^L+e)/k\rfloor$ with $(\beta b^L+e)\bmod k=r$ form the interval $I_L(k,r,\beta)=[\lceil(\beta b^L-r)/k\rceil,\lfloor((\beta+1)b^L-1-r)/k\rfloor]$ of length $\ge b^L/k-2$, and $\varepsilon=[u\ge cb^{L-1}]$ is constant on each side of $cb^{L-1}$. If $\beta>t$ then $I_L$ lies entirely in $\varepsilon=1$ for large $L$; if $\beta<t$ then entirely in $\varepsilon=0$; if $\beta=t$ both sides have length tending to infinity. Consequently, for every layer $\beta$ (including top $s=s^*$ and $t$), every $r$, and every prescribed residue of $\operatorname{occ}_L(u)$, there are $L$ and a length-$L$ suffix hitting $r$ from $\beta$, on the $\varepsilon$-side required by $\beta$ ($1$ if $\beta>t$, $0$ if $\beta<t$, either at $\beta=t$), with that prescribed $\operatorname{occ}_L$. In particular, states with different $s$, or with different recorded values at $\beta\ne t$ off the sensitive sublayers, or with different $\operatorname{acc}$ or $\mathrm{nxt}$, have different quotients, by the explicit suffixes in the proof.
\end{lemma}
\begin{proof}
Write $\beta b^L=q_0k+w$, $0\le w<k$. A length-$L$ suffix with value $e$ hits $r$ from $\beta$ if and only if $e\equiv r-w\pmod k$, and corresponds to $u=\lfloor(\beta b^L+e)/k\rfloor\in I_L(k,r,\beta)$; every $u\in I_L$ has some $e\in[0,b^L)$ with $(\beta b^L+e)\bmod k=r$ by definition of $I_L$, and the congruence is solvable inside any interval of $e$ of length $k$. The endpoint comparison uses only $bt<kc<b(t+1)$ from Lemma~\ref{lem:ncarith}(ii): for $\beta>t$ the interval lies above $cb^{L-1}$ for large $L$, for $\beta<t$ below it, and for $\beta=t$ the lower side has length about $\delta b^{L-1}/k$ and the upper side about $(b-\delta)b^{L-1}/k$, both tending to infinity since $\delta\ge1$. Any interval of length $\ge2b^P$ contains a full $b^P$-aligned block $[Ab^P,(A+1)b^P)$ with $A$ fixed, and Lemma~\ref{lem:tdconcat} attains every residue of $\operatorname{occ}_L(u)$ there with $\varepsilon$ constant. This gives the attainment statement at every layer, including $\beta=0<t$: there the whole interval lies in $\varepsilon=0$ for large $L$ because $b<kc$ in the aligned setting ($k\ge2$ gives $b<2(b-1)\le kc$ for $b\ge4$, and $b=3$ aligned forces $k=2$, $kc=4>3$), so the $\varepsilon=0$ part at $\beta=0$, $r=0$ has length tending to infinity. Non-top $\beta$ satisfy $\beta<t$: the largest non-top layer is $k-K_0-1$, and $b(k-K_0-1)<kc$ is $BK_0<BQ_1K_0+BQ_1$, that is, $K_0(Q_1-1)+Q_1>0$. Acceptance of a length-$L$ suffix from a started $(\beta,xs)$ is $\mu+\ell\varepsilon+\operatorname{occ}_L(u)\equiv R$ together with the residue condition; for $U$ it is $\operatorname{occ}_L(u)\equiv R$, the same formula.

Necessity by explicit suffixes. (1) Different $s$: let $N\equiv s$, $N'\equiv s'\pmod{K_0}$, $s\ne s'$. Choose a hitting suffix from $\beta$ as above with $\operatorname{occ}_L(u)\equiv R-\mu-\ell\varepsilon$, so side 1 accepts. For side 2 the same $e$ gives $(N'-N)b^L\equiv(s'-s)b^L\not\equiv0\pmod{K_0}$ since $\gcd(b,K_0)=1$, hence $N'b^L+e\not\equiv r\pmod{K_0}$ and a fortiori $\not\equiv r\pmod k$: side 2 rejects on residue alone. No unit claim modulo $k$ is used; $b^L$ is a unit modulo $K_0$, which is where the obstruction is read. (2) Different recorded values at $\beta\ne t$: with $\nu=\mu$ for $\beta<t$ and $\nu=\mathrm{eff}$ for $\beta>t$, choose $u$ on the required $\varepsilon$-side with $\operatorname{occ}_L(u)\equiv R-\nu_1$; side 1 accepts and side 2 rejects. (3) At $\beta=t$: different $\mu$ are separated on the $\varepsilon=0$ side by $\operatorname{occ}_L(u)\equiv R-\mu_1$. Same $\mu$, different $\ell$: by Lemma~\ref{lem:ncarith}(iii) $t\ge1$, and the digit $d=\delta\in[1,b-1]$ has carry $c$ at $t$ (indeed $bs_t+\delta=kc-b(B-1)K_0\equiv0\pmod k$ as in Lemma~\ref{lem:ncB}, and $0\ne t$ since $t\ge1$) and sends $(\ell=1,\mu)$, $(\ell=0,\mu)$ to $(0,(1,1,\mu+1))$, $(0,(1,1,\mu))$; layer $0<t$ is a $\beta<t$ layer with $s=0$, never sensitive (sensitive tags at $s=0$ apply only to $\beta=t$ or top $\beta>0$), and (2) at layer $0$ separates $\nu=\mu+1$ from $\nu=\mu$, including when $r=0$, where the separation is by $\operatorname{occ}_L$, not only by $\operatorname{acc}$. When $L_1=1$ the $t$-layer states are the full-split $(2,\ell,\mu)$ classes, separated by the same two devices. (4) Different $\operatorname{acc}$ is separated by the empty suffix. Different $\mathrm{nxt}$ at $s\in C_r$ is separated by the one-digit suffix with $(bs+d)\bmod k=r$, which exists by definition of $C_r$: both states go to layer $r$ with $\mu'=\mu^{\mathrm{next}}$, and exactly one of them accepts on arrival.

Same-$s$ necessity by one-digit reduction: if $\operatorname{acc}$ or $\mathrm{nxt}$ differs use (4). Otherwise, if both states lie on the same side of $t$ ($\beta<t$ or $\beta>t$) with different recorded values use (2); if one has $\beta>t$ and the other $\beta<t$ with $s\ne s^*$ and different recorded values, reading digit $0$ sends both to the same layer $\beta'=(bs)\bmod k$, with $\beta'<t$ when $s<s^*$ and $\beta'>t$ when $s>s^*$ by Lemma~\ref{lem:ncD}(i),(iii) and Lemma~\ref{lem:ncarith}(iv), preserving the distinct recorded values, after which (2) at $\beta'$ separates them (no $\beta<t$ representative is switched to: $\beta'$ depends only on $s$ and the digit). For remaining tag differences at the same $s$ not covered above: at $s=s_t$ ($L_1>1$), $(3,\mu)$ versus $(0,\mu')$ at $\beta\le t$ goes via digit $\delta$ to layer $0$ with $\mu+1$ versus $\mu'$ (if $\mu+1\ne\mu'$, separated by (2) at layer $0$; if $\mu+1=\mu'$, digit $0<\delta$ instead keeps $\kappa<c$ and sends both to $(bs_t)\bmod k$ with $\ell'=0$ and $\mu\ne\mu'$, separated by (2) there, or by (3) if $(bs_t)\bmod k=t$); likewise $(0,\mu)$ at $\beta=t$ versus $(0,\mu')$ at $\beta<t$ with $\mu\ne\mu'$ goes via $\delta$ to layer $0$ with $\mu$ versus $\mu'$, separated by (2) there. At $s=s^*$ ($L_1>1$), top $(4,\mathrm{eff})$ versus non-top $(0,\mu)$ is sent by $d^*$ of Lemma~\ref{lem:ncD}(ii) to $\beta'=t$ with $(\ell',\mu')=(1,\mathrm{eff})$ versus $(0,\mu)$, then separated by (3) (on the $\varepsilon=0$ side if $\mathrm{eff}\ne\mu$, and via $\delta$ to layer $0$ followed by (2) if $\mathrm{eff}=\mu$). Finally, when $L_1=1$ ($s_t=s^*=K_0-1$, $t=k-1$), a state at $\beta=t$ with $(2,\ell,\mu)$ versus a non-top state $(0,\mu')$ with the same $\mu$ and $\operatorname{acc}$/$\mathrm{nxt}$ is sent by digit $c=b-1\ge\delta$ to $\beta'=t$ with $\ell'=1$ versus $\ell'=0$, and separated by (3) (if $\ell=1$, on the $\varepsilon=0$ side, since the successors have $\mu+1$ versus $\mu$; if $\ell=0$, on the $\varepsilon=1$ side at $t$, or equally by the $\delta$ route to layer $0$ with values $\mu+1$ versus $\mu$); if $\mu\ne\mu'$ it is already separated on the $\varepsilon=0$ side, using $\varepsilon=0$ attainment at $t$ and at $\beta<t$ (the device of (3)).
\end{proof}

\subsection{The top layer: trichotomy, the dip, the \texorpdfstring{$s_4$}{s4} threshold and counting}

\begin{lemma}[Top-layer trichotomy and count at $z=0$]\label{lem:ncD}
For top $\beta>t$ (so $s>s_t$ and $\kappa=c$ for all $d$), with $u=K_0-s$:
\begin{enumerate}
\item[(i)] if $s<s^*$ then every successor satisfies $\beta'<t$;
\item[(ii)] if $s=s^*$ then $\beta'=t$ for the unique digit $d^*=bL_2-L_1\in[0,b)$, $\beta'<t$ for $d<d^*$, and $\beta'>t$ for $d>d^*$;
\item[(iii)] if $s>s^*$ then every successor satisfies $\beta'>t$.
\end{enumerate}
Consequently the classes of Lemma~\ref{lem:ncB}, before $\operatorname{acc}$ and $\mathrm{nxt}$ are taken into account, number $M(K_0+2)$: $M$ merged classes $(0,\nu)$ at each $s$ (for $s>s^*$ crossed, with values shifted by $+1$; for $s=s^*$ meeting only non-top layers), plus $M$ $t$-orphan classes $(3,\mu)$ at $s_t$ and $M$ isolated classes $(4,\mathrm{eff})$ at $s^*$ when $L_1>1$; when $L_1=1$ the $s_t=s^*=K_0-1$ classes are the full split $(2,\ell,\mu)$, $2M$ classes in addition to the $MK_0$ merged classes (including the $M$ merged classes at $s=s_t$ with $\alpha<B-1$), with no separate isolated family. Including $\operatorname{acc}$ and $\mathrm{nxt}$ gives $M(K_0+2)+e(r)$ with $e$ as in Theorem~\ref{thm:nctd}: the dip of clause 2 and clause 1 contribute $0$, the generic acceptance split contributes $1$, a top residue $r>t$ contributes $2$ from $\operatorname{acc}$ and a further $2$ from $\mathrm{nxt}$ exactly when a crossed predecessor exists, that is, exactly when $s_r\ge s_4$ with $s_4<K_0$.
\end{lemma}
\begin{proof}
One-digit successors of top $\beta>t$. Here $s>s_t$ and $\kappa=c$ for all $d$, successor $\beta'=(bs+d)\bmod k$. Write $bs+d=bK_0-(bu-d)$ and $bK_0=Q_1k\equiv0\pmod k$; as $d$ ranges over $[0,b)$, $v:=bu-d$ ranges over $[b(u-1)+1,bu]$, and $\beta'\equiv-v\pmod k$. Since $t=BK_0-L_1$ and $L_1\le K_0<BK_0$, $\beta'=t$ holds if and only if $v=L_1+jBK_0$ for some $0\le j<Q_1$ (as $1\le v\le bK_0=Q_1BK_0$). Every $j\ge1$ gives $bu\ge BK_0+L_1>b(L_1-1)$ (since $K_0>Q_1(L_1-1)$ by definition of $L_1$, and $b=BQ_1$), hence $u\ge L_1$, contradicting $s>s_t$ (that is, $u<L_1$). The first, $v=L_1$, is solvable if and only if $L_1\in[b(u-1)+1,bu]$, if and only if $u=L_2$, that is, $s=s^*$, with unique digit $d^*=bL_2-L_1\in[0,b)$; and $bs^*+d^*=bK_0-L_1\equiv t\pmod k$. When $L_1=1$ one has $L_2=1$ and $s^*=K_0-1=s_t$, so no $s>s_t$ qualifies. Similarly, under the hypothesis $s>s_t$, $\beta'>t$ if and only if $v<L_1$ and $\beta'<t$ if and only if $v>L_1$ (the interval $v\in[BK_0+L_1,bK_0]$ is excluded since it needs $u\ge L_1$). Hence: $s<s^*$ ($u>L_2$): all successors $<t$; $s=s^*$: successor $=t$ exactly at $d=d^*$, $<t$ for $d<d^*$, $>t$ for $d>d^*$; $s>s^*$ ($u<L_2$): all successors $>t$. This is (i) to (iii). Note $s^*>s_t$ when $L_1>1$, since $L_2=\lceil L_1/b\rceil<L_1$ for $L_1\ge2$.

Counting without $\operatorname{acc}$ and $\mathrm{nxt}$. Per $s$ the merged family $(0,\nu)$, $\nu\in\Z/M\Z$, gives $M$ classes meeting every $\alpha$ (for $s>s^*$ crossed, the recorded value is $\mathrm{eff}+1$; for $s=s^*$ the merged family meets only non-top layers). The extra families are: the $t$-orphan $(3,\mu)$, $M$ classes meeting only $\beta=t$, $s=s_t$, present only if $L_1>1$; the $t$ full split $(2,\ell,\mu)$, $2M$ classes at $s_t=s^*=K_0-1$, present only if $L_1=1$, where the $s^*$-top layer is the $t$-layer itself, so there is no separate isolated family; and the $s^*$-isolated family $(4,\mathrm{eff})$, $M$ classes meeting only the top $\beta$ at $s^*$, present only if $L_1>1$. When $L_1>1$ the total is $MK_0+M+M=M(K_0+2)$, the families being disjoint by tag, and the isolated family (top $\beta>t$ at $s^*$) is disjoint from the orphan family ($\beta=t$ at $s_t$) since $s^*>s_t$. When $L_1=1$ the total is the merged $MK_0$ (including the $M$ classes at $s=s_t$ meeting only non-top layers) plus the $2M$ full-split classes, that is, $M(K_0+2)$.

No other splits. The bit $\operatorname{acc}$ is nonconstant only on classes meeting $\beta=r$ with two $\mu$ values: exactly one base class in the generic case, two in clause 3(i) below, none in clauses 1 and 2. The bit $\mathrm{nxt}$ is nonconstant only at $s\in C_r$ (clause 3(ii) below). The cases are: (a) generic (clause 4): at $s_r$ the class with recorded value $R$ contains the accepting state at $\beta=r$ and $\operatorname{acc}=0$ states at other layers with the same $s_r$ ($B\ge2$), and no other class meets $\beta=r$ with a second $\mu$, so $\operatorname{acc}$ contributes exactly $+1$. (b) $\mathrm{nxt}$-absence for $r\le t$: crossed reach would need $r\ge k-b(L_2-1)$ by the predecessor equation below; for $r\le t$ this is false, since $b(L_2-1)<L_1\le t+1$ gives $k-b(L_2-1)>t$, since with $t=BK_0-L_1$ and $k=BK_0$ one has $k-b(L_2-1)-t=L_1-b(L_2-1)>0$; hence $C_r$ contributes no predecessor of $r\le t$. (c) The dip, clause 2: $\operatorname{acc}$ and $\mathrm{nxt}$ are both constant on the merged class $(s_r,(0,R))$, proved below. (d) Clause 1 ($r=t$, $L_1=1$): $\operatorname{acc}=[\mu=R]$ is already separated by $\mu$ in the full-split classes, and $C_r=\varnothing$ ($L_2=1$, $s^*=K_0-1$, no $s>s^*$), so $\mathrm{nxt}\equiv-1$ and $e=0$. Together with Lemma~\ref{lem:ncC} (necessity for every component of $K$) this gives the total $M(K_0+2)+e(r)$ with $e$ by clauses 1 to 4. The hypothesis $M\ge2$ is used for $R\ne R+1$; $R$ enters only through prescribed residues.

The dip (clause 2). Let $B=2$, $\alpha_r=0$ and $s_r=s^*=K_0-L_2$ with $L_2=\lceil K_0/(bQ_1)\rceil$. The accepting layer is $r=s_r<t$ (non-top: $t=BK_0-L_1$ and $s^*\ge s_t$). We show $e=0$ by constancy on the merged class $(s_r,(0,R))$: for $B=2$ the only non-top block is $\alpha=0$, the other $s_r$-layers are $\beta^+=t$ if $L_1=L_2=1$ (tag $(2,\cdot)$, not merged) resp.\ $\beta^+>t$ (tag $(4,\cdot)$, not merged), so the merged class meets only $\beta=r$ below $t$ and every state in it with $\mu=R$ is at $\beta=r$, that is, $\operatorname{acc}\equiv1$ on the class. Also $\mathrm{nxt}$ is constant on this class: every state in it is at $\beta=r<t$ with $\mu=R$, so $\mu^{\mathrm{next}}=R$ throughout (and $\mathrm{nxt}=-1$ by definition if $s_r\notin C_r$). By Lemma~\ref{lem:ncB} the key is a congruence, so constancy implies the class is a Moore class; no two-digit successor table and no trichotomy at $s^*$ are used (the trichotomy is proved only for $s>s_t$, and at $s=s_t$ the comparison $\beta'_0<t$ for $d_0<d^*$ can fail, for instance $b=4$, $k=2$, $B=2$, $K_0=1$, $t=1$, $d^*=3$: $d_0=1<d^*$ but $\beta'_0=1=t$). For $K_0>bQ_1$ ($L_2\ge2$, $s^*$ interior) the argument is unchanged. For $B\ge3$ intermediate layers $\alpha\in\{1,\dots,B-2\}$ at $s^*$ below $t$ lie in the merged class with $\operatorname{acc}=0$, so $\operatorname{acc}$ splits and $e=1$: there is no dip. For $s_r<s^*$ ($B=2$) the top partner at $s_r$ has the merged tag $(0,\mathrm{eff})$ with $\operatorname{acc}=0$, so $\operatorname{acc}$ splits; for $s_r>s^*$ (crossed) the class contains top states with $\operatorname{acc}=0$, so $\operatorname{acc}$ splits. In each case clause 4 gives $e=1$.

The $s_4$ threshold (clause 3). Let $r$ be top with $r>t$, that is, $s_r\ge s_2=s_t+1$. Two splits are tracked separately. (i) The $\operatorname{acc}$ split, $+2$ always: accepting states at $r>t$ are $(\ell,\mu=R)$, with recorded values $\nu_1=R$ ($\ell=0$, $\mathrm{eff}=R$) and $\nu_2=R+1$ ($\ell=1$, $\mathrm{eff}=R+1$) in the merged and isolated cases $s_r\le s^*$; in the crossed case $s_r>s^*$ the recorded value is $\nu=\mathrm{eff}+1$, so the accepting values are $\nu=R+1$ ($\ell=0$) and $\nu=R+2$ ($\ell=1$). For $M\ge3$ these are two distinct values; for $M=2$ the crossed values are $\{R+1,R\}$, still two distinct values each containing an accepting state ($\nu=R$ crossed: $\mathrm{eff}=R-1$, $\ell=1$, $\mu=R$). Each of the two classes also contains $\operatorname{acc}=0$ states (non-top partners at $s_r$ in the merged and crossed cases; at $s_r=s^*$ isolated, states at $r$ with the same $\mathrm{eff}$ and $\mu\ne R$, which exist since $M\ge2$). Hence $\operatorname{acc}$ splits exactly two classes: $+2$. In particular the split at $s_r<s^*$ comes from $\ell=1$ accepting states at $r$, not from crossed predecessors. (ii) The $\mathrm{nxt}$ split at the predecessor layer $s_p$, $+2$ if and only if $C_r\ne\varnothing$ if and only if $s_r\ge s_4$: $\mathrm{nxt}$ belongs to states whose own $s$ lies in $C_r$, a crossed predecessor $s_p>s^*$ with $r\in\operatorname{Succ}(s_p)$. In the crossed class $(s_p,(0,\nu))$, $\mathrm{nxt}=[\nu=R]$ on the partner side ($\beta<t$, $\mu^{\mathrm{next}}=\mu=\nu$) and $[\nu-1=R]$ on the top side ($\mathrm{eff}=\nu-1$); these differ if and only if $\nu\in\{R,R+1\}$ modulo $M$ (for $M=2$, $\nu=R+1$ gives $1$ versus $0$, still differing). Both values occur in each of the classes $\nu=R$ and $\nu=R+1$, since $B\ge2$ gives non-top layers at $s_p$ and the top block gives top states at $s_p$; hence $\mathrm{nxt}$ splits exactly those two crossed classes: $+2$ at $s_p$, and nothing elsewhere ($s\notin C_r$ gives $\mathrm{nxt}\equiv-1$). The splits in (i) are at $s_r$ and those in (ii) at $s_p$; if $s_p=s_r$ they refine disjoint class sets (in each $\operatorname{acc}$-split class at $s_r=s_p$, $\mathrm{nxt}$ takes both values among partner and top states, giving $+2$ over the $\operatorname{acc}$ count, also for $M=2$ by the same check), and if $s_p\ne s_r$ the $s$-values differ. At merged $s_r<s^*$ and isolated $s_r=s^*$ the bit $\mathrm{nxt}$ is constant within each class at $s_r$ ($\mu^{\mathrm{next}}=\nu$ resp.\ $=\mathrm{eff}=\nu$), so any $\mathrm{nxt}$ split is at $s_p$ as above. Net: $\mathrm{nxt}$ adds $+2$ if and only if $C_r\ne\varnothing$ if and only if $s_r\ge s_4$ (with $s_4<K_0$); total $e=2$ resp.\ $4$.

Predecessor equation (crossed reach if and only if $s_r\ge s_4$, with $j=Q_1-1$ forced). A crossed successor satisfies $s>s^*$ and $bs+d\equiv r\pmod k$. Since $bs+d\le bK_0-1=Q_1k-1$ by Lemma~\ref{lem:ncarith}(iv) and $r<k$, write $bs+d=r+jk$ with $0\le j\le Q_1-1$. Crossed $s$ gives $bs+d\ge b(s^*+1)=bK_0-b(L_2-1)=Q_1k-b(L_2-1)$. If $j\le Q_1-2$ then $r+jk\le(k-1)+(Q_1-2)k=Q_1k-k-1<Q_1k-b(L_2-1)$, because $b(L_2-1)\le K_0\le k/2<k+1$ (as $s_4=K_0-b(L_2-1)\ge0$ and $B\ge2$). Hence $j=Q_1-1$ and $d=(r+(Q_1-1)k)-bs$. As $s$ ranges over $[s^*+1,K_0)$ and $d$ over $[0,b)$, $bs+d$ covers every integer of $[b(s^*+1),bK_0)$ (the intervals $[bs,bs+b)$ abut), so a crossed predecessor exists if and only if $r+(Q_1-1)k\in[b(s^*+1),bK_0)$. The upper bound is automatic since $r<k$ gives $r+(Q_1-1)k<Q_1k=bK_0$. The lower bound is $r+(Q_1-1)k\ge Q_1k-b(L_2-1)$, that is, $r\ge k-b(L_2-1)$, that is, $s_r\ge K_0-b(L_2-1)=s_4$ by Lemma~\ref{lem:ncarith}(iii). The predecessor is unique since $(s,d)$ is recovered from $bs+d$ by division by $b$. When $L_2=1$ one has $s_4=K_0$ and the crossed set is empty ($s^*=K_0-1$), consistently with $e\le2$. When $L_1=1$, top-block $r$ satisfies $r\le k-1=t$, so clause 3 does not arise and clause 1 gives $e=0$ at $r=t$.
\end{proof}

\subsection{The multiplier step for noncoprime \texorpdfstring{$m$}{m}}

\begin{lemma}[Multiplier step]\label{lem:ncstep}
For every $m\ge1$, $0\le r<m$ and $d_0\in[0,b)$, with $r'=br+d_0$ and $q_0=\lfloor r'/m\rfloor$,
\[
 \sco_b(T(bm,r'))-\sco_b(T(m,r))=1+[q_0=c],
\]
independently of $M$ and $R$. This is Lemma~\ref{lem:tdstep} of Section~\ref{sec:blockb}, whose quotient identity is pure arithmetic for every $m\ge1$; the audit below shows that no step uses $\gcd(m,b)=1$.
\end{lemma}
\begin{proof}
The quotient identity $Q'_N=(\{\varepsilon\}\text{ if }N\in T')\dot\cup\{vd_0:v\in Q_N\}$ and its counting are pure arithmetic for every $m\ge1$, as in Lemma~\ref{lem:tdstep}. Only classes containing a member of $T'$ can split; members are $N=r'+bmy$, $y\in X_{b,M,R}$ ($y=0$ if and only if $R=0$). Write $r'=mq_0+s_0^E$ with $s_0^E=r'\bmod m$ (distinguished from $s^*$ and $s_t$); then $N\bmod m=s_0^E$ and $\lfloor N/m\rfloor=q_0+by$.

(a) The case $q_0=c$: distinctness at general $m$. Members with $y\ge1$ lie at $(s_0^E,(1,1,R))$ (if $b_y=0$) and $(s_0^E,(1,1,R+1))$ (if $b_y=1$), both occurring by Lemma~\ref{lem:tdconcat} (the families $F_n$, $G_n$). Distinctness rests on the hitting interval $I_L(m,r,s_0^E)$ at the general modulus $m$, not on any unit modulo $k$: split $I_L$ at $cb^{L-1}$ (length $b^L/m$, first padded digit $\varepsilon=[u\ge cb^{L-1}]$ constant on each side); one side has length $\ge|I_L|/2$, hence contains a $b^P$-aligned block with $A$ fixed for large $L$, and $\operatorname{occ}_L$ attains every residue there by Lemma~\ref{lem:tdconcat}, separating $\mu=R$ from $\mu=R+1$ since $M\ge2$. The internal splitting within each fibre $(s_0^E,(1,1,R+b'))$ by $b_y$ uses only the shifted classes $X_{b,M,R'}$ of Lemma~\ref{lem:tdconcat}, verbatim for every $m$. Contribution $2$. No invertibility of $b$ modulo $m$ or modulo $k$ is used; $b$ is a non-unit modulo $m$ when $\gcd(k,b)>1$, and none is needed.

(b) The identification $U\sim(1,0,0)$ for arbitrary $m$: both have $\mu=0$; carry $0$ sends $U\mapsto U$ and $(1,0,0)\mapsto(1,0,0)$; carry $\kappa>0$ sends both to $(1,[\kappa=c],0)$; by induction on suffix length $(s_0^E,U)\sim(s_0^E,(1,0,0))$ for every $m\ge1$, as in Lemma~\ref{lem:tdstep}. The $y=0$ corner ($q_0=0$, $R=0$, member at $(s_0^E,U)$) lies in the class $(1,0,0)=(1,0,R)$ by this identification, and $q_0=c$, $y=0$ lies in $(1,1,R)$ with $R=0$; both corners add no new class.

(c) The case $q_0<c$: members lie at the single coordinate $(s_0^E,(1,0,R))$. A partner $v=bw+\ell_1$ with $\ell_1\in[0,c)\setminus\{q_0\}$ (which exists since $b\ge3$), $w\ge1$ and $\operatorname{occ}(w)\equiv R$ by Lemma~\ref{lem:tdconcat}, has $xs(v)=(1,0,R)$ and $N=s_0^E+mv\not\equiv r'\pmod{bm}$, so $t(N)=0$ while members have $t=1$. Contribution $1$.

Hence $\Delta=1+[q_0=c]$ for every $m\ge1$, in particular for $m=kb^{j-1}$ with $k$ aligned noncoprime. The across-$\alpha$ necessity of Section~\ref{sec:blockb}, which reads $b^L$ as a unit modulo $k$ in the coprime case, is not reused: Lemma~\ref{lem:ncC}(1) replaces it by a unit modulo $K_0$ with $K_0\mid k$. There is no circularity: $\Delta$ comes from the fibre arguments (a) to (c), the base term $\sco_b(T(k,r_0))$ from Lemmas~\ref{lem:ncarith} to~\ref{lem:ncD}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nctd}]
For $z=0$, $m=k$ and $r=r_0$, this is Lemma~\ref{lem:ncD}. For $z\ge1$, iterate Lemma~\ref{lem:ncstep}: step $j$ ($1\le j\le z$) goes from $m_{j-1}=kb^{j-1}$ to $m_j=kb^j$ with $r_j=\lfloor r/b^{z-j}\rfloor$ and $q_0^{(j)}=\lfloor r_j/m_{j-1}\rfloor$. For $j=1$, $r_1=a:=\lfloor r/b^{z-1}\rfloor$ and $q_0^{(1)}=\lfloor a/k\rfloor=c$ if and only if $ck\le a<bk$, that is, if and only if $a\ge ck$ (since $a<bk$). For $j\ge2$, $q_0^{(j)}=c$ if and only if $r_j\ge cm_{j-1}=ckb^{j-1}$, if and only if $\lfloor r/b^{z-j}\rfloor\ge ckb^{j-1}$, if and only if $r\ge ckb^{z-1}$ (multiplying by $b^{z-j}$, both sides integral), if and only if $a=\lfloor r/b^{z-1}\rfloor\ge ck$. Hence every $\Delta_j=1+[a\ge k(b-1)]$ (note $ck=k(b-1)$), and $\sum_j\Delta_j=z(1+[a\ge k(b-1)])$. Adding the base term $\sco_b(T(k,r_0))=M(K_0+2)+e(r_0)$ (Lemma~\ref{lem:ncD}, $r_0=\lfloor r/b^z\rfloor$) gives the formula. $R$-independence: $\Delta$ uses only prescribed residues in Lemma~\ref{lem:ncstep}(a) to (c), and $e(r_0)$ uses only $(b,B,K_0,r_0)$ by Lemmas~\ref{lem:ncarith} to~\ref{lem:ncD}.
\end{proof}

\subsection{Boundary cases}

The boundary values are attributed as follows (with $r$ denoting $r_0$ at $z=0$). $r_0=0$: clause 4, $e=1$, except the dip (clause 2) when $B=2$, $\alpha_r=0$ and $s_r=s^*=0$ (including $K_0=1$). $r_0=t$: clause 1, $e=0$, if and only if $L_1=1$ (that is, $K_0<Q_1$ and $s_t=t_0$); otherwise clause 3, $e=1$, since $t=(B-1)K_0+s_t$ puts $r=t$ in the top block (with $K_0$-quotient $B-1$) but clause 3 requires $r>t$. $r_0=t+1$: top block with $s_r=s_t+1=s_2$; clause 3 gives $e=4$ if and only if $s_2\ge s_4$ (that is, $s_4=s_2$), else $e=2$. $r_0=k-1$: top with $s_r=K_0-1$; clause 3 gives $e=4$ if and only if $s_4<K_0$ (that is, $L_2\ge2$), else $e=2$; when $L_1=1$ clause 3 is vacuous, $k-1=t$, and clause 1 gives $e=0$.

$K_0=1$: $L_1=L_2=1$, $s^*=s_t=0$, $t=k-1$; clause 1 at $r=t$ gives $e=0$ there and $e=1$ below the top block, and the dip also applies at $\alpha_r=0$, $s_r=0$ when $B=2$ (clause 2 is checked first when both apply; for instance $b=4$, $k=2$ gives $e=0$ at both $r=0$ and $r=1$). $K_0<Q_1$: $L_1=1$ and clause 1 exactly at $r=t=k-1$. $K_0>bQ_1$: $L_2=\lceil K_0/(bQ_1)\rceil\ge2$ and $s^*$ is interior ($0<s^*<K_0-1$); the trichotomy of Lemma~\ref{lem:ncD} is unchanged, and there is no dip unless $B=2$ and $\alpha_r=0$, in which case the same constancy argument applies at the interior $s^*$. $B=2$ versus $B\ge3$: clause 2 (the dip) requires $B=2$, since for $B\ge3$ intermediate $\alpha$ layers split $\operatorname{acc}$; clauses 1, 3 and 4 are uniform. A valid $B\ge3$ example is $b=12$, $k=6$ ($B=6$); $b=12$, $k=9$ has $B=9\nmid12$ and is outside the aligned setting. $s_2\ge K_0$: $s_2=s_t+1\le K_0$ always, with equality if and only if $L_1=1$, and $s_4=K_0$ if and only if $L_2=1$. $z=0$: Lemma~\ref{lem:ncD}. $z=1$: one step of Lemma~\ref{lem:ncstep} with $a=r$. $r=m-1$: $a=bk-1\ge kc$ and $r_0=k-1$, so Lemma~\ref{lem:ncstep} applies at every step.

\section{Two-digit blocks with distinct digits in bases \texorpdfstring{$b\ge3$}{b>=3}}\label{sec:blockde}

Throughout this section the base is $b\ge3$, read from most significant to least significant digit, and $\rep_b(0)=\varepsilon$ with $0^*$ prefixes allowed, as in Section~\ref{sec:prefix}. Fix digits $d\ne e$ with $d\ge1$ and $0\le e\le b-1$. For $x\ge0$ let $\operatorname{occ}(x)$ be the number of (possibly overlapping) occurrences of the block $de$ in $\rep_b(x)$, so $\operatorname{occ}(0)=0$. Since $d\ne e$, two occurrences of $de$ cannot overlap (an overlap would force the middle digit to be both $e$ and $d$), but overlap plays no role below. Fix $M\ge2$ and $0\le R<M$, and put
\[
 X=X_{b,d,e,M,R}=\{x\ge0:\operatorname{occ}(x)\equiv R\pmod M\}.
\]
For $m\ge1$ and $0\le r<m$ put $T(m,r)=mX+r$, and write $\sco_b(T(m,r))$ for its state complexity. Write $m=kb^z$ with $\gcd(k,b)=1$, $z\ge0$, and put $r_0=\lfloor r/b^z\rfloor$ ($r_0=r$ if $z=0$). For $1\le j\le z$ the $j$th multiplication by $b$ step (Lemma~\ref{lem:destep}) goes from $m_{j-1}=kb^{j-1}$ to $m_j=kb^j$ with new remainder $r_j=\lfloor r/b^{z-j}\rfloor$, and we write $q0_j=\lfloor r_j/m_{j-1}\rfloor\in\{0,\dots,b-1\}$ and $s0_j=r_j\bmod m_{j-1}$. For $z\ge1$ put $a=r_1=\lfloor r/b^{z-1}\rfloor$ ($0\le a<bk$); then $q0_1=\lfloor a/k\rfloor$ and $s0_1=a\bmod k$.

Section~\ref{sec:blockd} treats the repeated-digit block $dd$ with $\gcd(k,b)=1$. This section treats the block $de$ with $d\ne e$, $d\ge1$, and $\gcd(k,b)=1$. The digit $d=0$ is outside the scope of this section: the numerical data of Section~\ref{sec:numerical} show that the block $0e$ has state complexity depending on $R$, and no formula of the shape below holds there. The minimal automaton of $X$ is again not a permutation automaton (Lemma~\ref{lem:deX}), so Theorems~\ref{thm:pA} and~\ref{thm:pB} do not apply.

\begin{theorem}[Two-digit blocks with distinct digits in bases $b\ge3$]\label{thm:de}
Let $b\ge3$, $1\le d\le b-1$ and $0\le e\le b-1$ with $d\ne e$, $M\ge2$, $0\le R<M$, $k\ge1$ with $\gcd(k,b)=1$, $z\ge0$, and $0\le r<kb^z$, and put $T=T(kb^z,r)=kb^zX+r$ and $r_0=\lfloor r/b^z\rfloor$.
\begin{enumerate}
\item If $e\ge1$, put $u_1=\lfloor ke/b\rfloor$ and $u_2=\lfloor k(e+1)/b\rfloor$. Then
\[
 \sco_b(T)=M(k+1)+M[u_1<u_2<k]+2[u_1<r_0<u_2]+\sum_{j=1}^{z}\Delta_j,
\]
where $\Delta_j=1+[q0_j=e]-\mathrm{corr}_j$, $\mathrm{corr}_j=0$ for $j\ge2$, and $\mathrm{corr}_1=1$ if and only if $q0_1=d$ and $s0_1\in\{u_1,u_2\}\cap[0,k)$, and $\mathrm{corr}_1=0$ otherwise.
\item If $e=0$, put $s=\lfloor k/b\rfloor$. Then
\[
 \sco_b(T)=M(k+1)+2[r_0<s]+\sum_{j=1}^{z}\Delta'_j,
\]
where $\Delta'_j=1+[q0_j=0]-\mathrm{corr}'_j$, $\mathrm{corr}'_j=0$ for $j\ge2$, and $\mathrm{corr}'_1=1$ if and only if $q0_1=d$ and $s0_1=s$, and $\mathrm{corr}'_1=0$ otherwise.
\end{enumerate}
In both cases $\sco_b(T)$ is independent of $R$.
\end{theorem}

The formula differs from Theorem~\ref{thm:dd} in three respects, and the proof below is written out in full rather than by appeal to Section~\ref{sec:blockd}. First, the carry criterion and the hitting zones use the second digit $e$ (whether the next quotient digit is $e$), so the thresholds are $u_1=\lfloor ke/b\rfloor$ and $u_2=\lfloor k(e+1)/b\rfloor$ in place of $t_1$ and $t_2$, while the block boundary (whether the last quotient digit is $d$) still uses $d$. Second, the multiplier step has a correction only at the first step $j=1$: the increment is $1+[q0_j=e]$ away from that correction, and the correction $\mathrm{corr}_1$ occurs exactly when $q0_1=d$ and $s0_1$ lies in a full layer of Theorem~\ref{thm:decop} (resp.\ Theorem~\ref{thm:decop0}). For $j\ge2$ there is no correction: the partner needed for the split at a member layer always exists (Lemma~\ref{lem:departner}). Third, for $e=0$ the band structure degenerates to a single full layer $F=\{s\}$ with $s=\lfloor k/b\rfloor$, and the aligned block in Lemma~\ref{lem:deconcat} needs the separating digit $0$ to be placed with last digit different from $d$. Nothing beyond this is claimed about the difference from Theorem~\ref{thm:dd}.

The proof has the following parts: the minimal automaton of $X$ (Lemma~\ref{lem:deX}), the coordinate description (Lemma~\ref{lem:decoord}), block concatenation and attainability (Lemma~\ref{lem:deconcat}), the coprime classification (Theorems~\ref{thm:decop} and~\ref{thm:decop0}), the multiplier step (Lemma~\ref{lem:destep} with Lemmas~\ref{lem:deaccbit} and~\ref{lem:departner}), and the assembly from $m=k$ to $m=kb^z$. Since $M\ge2$, residues $R$ and $R+1$ are distinct modulo $M$ wherever this is used below.

\subsection{The \texorpdfstring{$X$}{X} automaton}
\begin{lemma}[Minimal automaton of $X$]\label{lem:deX}
The set $X$ is recognized by the automaton with states $\{S\}\cup\{(\ell,\mu):\ell\in\{0,1\},\mu\in\Z/M\Z\}$, initial state $S$, transitions
\[
 S\xrightarrow{0}S,\qquad S\xrightarrow{c}([c=d],0)\ \text{for }c\ne0,
\]
\[
 (\ell,\mu)\xrightarrow{c}([c=d],\mu+\ell[c=e])\quad\text{for every digit }c,
\]
and accepting states those with $\mu=R$ (that is, $(\ell,R)$ accepting, and $S$ accepting if and only if $R=0$). In the minimal DFA, $S$ and $(0,0)$ coincide, and $\sco_b(X)=2M$ in both cases $e\ge1$ and $e=0$.
\end{lemma}
\begin{proof}
Reading $\rep_b(x)$ from left to right, the state $(\ell,\mu)$ records whether the last digit read was $d$ ($\ell=1$) or not, and $\operatorname{occ}$ so far modulo $M$: reading $e$ after $\ell=1$ creates exactly one new occurrence (the pair just completed) and sets the last-digit flag to $[e=d]=0$ since $d\ne e$; reading any other digit $c\ne e$ creates no occurrence and sets the flag to $[c=d]$. While only leading zeros have been read the automaton is in $S$; a first digit $c\ne0$ goes to $([c=d],0)$. This is the transition stated above: on input $e$ the pair becomes $(0,\mu+\ell)$, since $[e=d]=0$.

$S$ and $(0,0)$ have the same behaviour in both cases. From $S$, reading $0^t$ stays at $S$; if $w$ has a first nonzero digit, the state thereafter is the one obtained by reading the suffix from its first nonzero digit starting at that digit's image of $S$, which coincides with reading $w$ from $(0,0)$ because $(0,0)$ on $0$ stays at $(0,0)$ (input $0$: if $e=0$ then $\mu$ increases by $\ell=0$; if $e\ne0$ then $\mu$ is unchanged; the flag stays $[0=d]=0$ since $d\ge1$) and both go to $([c=d],0)$ on the first nonzero digit $c$. They agree in acceptance ($S$ accepting if and only if $R=0$ if and only if $(0,0)$ accepting) and in transitions on every digit, so they are identified in the minimal DFA.

The remaining $2M$ states are pairwise distinguishable. First let $\mu\ne\mu'$. The word $w=0(de)^s$, with $1\le s\le M$ chosen so that $s\equiv R-\mu\pmod M$, separates $(\ell,\mu)$ from $(\ell',\mu')$ when $e\ge1$: the initial $0$ sends both states to last-digit $0$ with counts $\mu,\mu'$ unchanged (input $0\ne e$ adds nothing, and $0\ne d$); then $(de)^s$ adds exactly $s$ to both counts (each block: input $d$ sets the flag to $1$ adding $0$ since $d\ne e$; input $e$ adds $1$). So the word ends at counts $R$ and $\mu'+s\not\equiv R$ modulo $M$. This separates distinct $\mu$'s for every pair of flags.

If $\mu=\mu'$ but $\ell\ne\ell'$, say $\ell=1$, $\ell'=0$: the word $e$ alone separates: from $(\ell,\mu)$ it goes to $(0,\mu+1)$; from $(\ell',\mu')$ to $(0,\mu)$. Follow by $(de)^t$ with $t\equiv R-\mu-1$, $0\le t<M$: the first state reaches count $R$, the second reaches $R-1\not\equiv R$ ($M\ge2$). So all $2M$ classes are distinct.

For $e=0$: the automaton is the same shape with input $e=0$: reading $0$ after flag $1$ adds $1$. $S$ and $(0,0)$ still coincide: on input $0$, $(0,0)$ goes to $(0,0+0)=(0,0)$ and $S$ stays at $S$. Distinct $\mu$'s: flags and counts may both differ, so first prepend a digit that equalizes flags without changing $\mu$ on either side: input $c\notin\{d,0\}$ (exists since $b\ge3$): both go to $(0,\mu)$, $(0,\mu')$. Then $(d0)^s$ adds $s$ (input $d$ sets flag $1$ adding $0$; input $0=e$ adds $1$). Choose $s\equiv R-\mu$, $1\le s\le M$. Distinct flags, equal $\mu$: word $0$ separates: $(1,\mu)\xrightarrow{0}(0,\mu+1)$, $(0,\mu)\xrightarrow{0}(0,\mu)$; follow by $(d0)^t$, $t\equiv R-\mu-1$. Hence $\sco_b(X)=2M$ also for $e=0$.
\end{proof}

\subsection{Coordinates}

For a prefix value $N\ge0$ write $Q_N=\{v:Nb^{|v|}+\val_b(v)\in T\}$ as in Section~\ref{sec:prefix}; then $\sco_b(T)$ is the number of distinct sets $Q_N$. Membership has the form
\begin{equation}\label{eq:demem}
 N\in T\iff N\bmod m=r\ \text{and}\ \lfloor N/m\rfloor\in X
\end{equation}
since $N=mn+r$ with $n\in X$ if and only if the two conditions hold.

\begin{lemma}[Coordinate DFA]\label{lem:decoord}
Let $m\ge1$, $0\le r<m$. The DFA with states $(\rho,\xi)$, $\rho\in[0,m)$, $\xi$ a state of the $X$ automaton obtained by feeding the carry digits $\lfloor(b\rho+c)/m\rfloor$ ($c\in\{0,\dots,b-1\}$) into the $X$ automaton (suppressing zero carries while the $X$ state is unstarted), initial state $(0,S)$, and accepting states $\rho=r$ and $\xi$ accepting, recognizes $0^*\rep_b(T)$. Hence $\sco_b(T)$ equals the number of Moore classes of this reachable coordinate DFA.
\end{lemma}
\begin{proof}
Read the digits of $N$ most significant first and maintain $\rho=N\bmod m$ after the prefix read so far; reading a further digit $c$ sends $\rho\mapsto(b\rho+c)\bmod m$. When $N=mq+r'$ is divided by $m$ in base $b$, the carry $\kappa=\lfloor(b\rho+c)/m\rfloor$ produced at each position is exactly the digit of $q=\lfloor N/m\rfloor$ at that position ($0\le\kappa<b$ since $b\rho+c<bm$). Feeding these carries into the $X$ automaton of Lemma~\ref{lem:deX} therefore ends in the $X$ state of $q$, with the unstarted state $S$ held exactly while all carries so far are $0$, that is, while $q=0$, matching $\rep_b(0)=\varepsilon$. Acceptance is: the final $\rho$ equals $r$ (that is, $N\bmod m=r$) and the $X$ state is accepting for $X$, that is, $\lfloor N/m\rfloor\in X$; by~\eqref{eq:demem} this is membership in $T$. Hence the coordinate DFA recognizes $0^*\rep_b(T)$, and minimization of a complete DFA merges exactly the states with equal left quotients, so $\sco_b(T)$ is the number of Moore classes of the reachable coordinate states.
\end{proof}

We write a coordinate state as $(\rho,xs)$ with $xs=(\text{started},\ell,\mu)$ the $X$ state of $q=\lfloor N/m\rfloor$ ($\ell=1$ if and only if the last digit of $q$ is $d$, $\mu=\operatorname{occ}(q)\bmod M$; unstarted if and only if $q=0$). A left quotient $Q_N$ depends only on $(\rho,xs)$; we write $Q(\rho,xs)$. Distinct prefixes with the same coordinate have the same quotient, by Lemma~\ref{lem:decoord} applied to suffixes. Throughout, $U$ denotes the unstarted $xs$; by Lemma~\ref{lem:deX}, $U$ behaves exactly as the started pair $(0,0)$ in both cases $e\ge1$ and $e=0$: acceptance ($\mu=0$), and successors (carry $0$: $U\mapsto U$ and $(0,0)\mapsto(0,0)$ (for $e=0$ the input $0$ adds $\ell=0$; for $e\ge1$ input $0\ne e$ adds $0$); carry $\kappa>0$: both map to $([\kappa=d],0)$). We therefore identify $U$ with the pair $(0,0)$ whenever a pair is needed, and say so where it matters.

\subsection{Concatenation and attainability}

For $s\ge1$ and $u<b^s$ write $\operatorname{occ}_s(u)$ for the number of $de$ pairs inside the $s$-digit zero-padded expansion of $u$.

\emph{Pad.} If $e\ge1$: since $d\ge1$, pairs among the leading zeros are $00\ne de$, and the pair from a leading $0$ to the first nonzero digit is $(0,c)$ with $0\ne d$, never $de$; hence
\begin{equation}\label{eq:depad}
 \operatorname{occ}_s(u)=\operatorname{occ}(u)\qquad(u<b^s).
\end{equation}
If $e=0$: pairs among leading zeros are $00\ne d0$ (as $d\ge1$), and the pair from a leading $0$ to the first digit $c$ of $\rep_b(u)$ is $(0,c)\ne d0$ since $0\ne d$; so~\eqref{eq:depad} holds verbatim for $e=0$ as well. The two places where $e=0$ genuinely differs from $e\ge1$ are the trailing pair (below) and the boundary digit in the aligned block (below).

\emph{Trailing.} For every $y\ge0$ and digit $c$,
\[
 \operatorname{occ}(by+c)=\operatorname{occ}(y)+[\ell(y)=1\wedge c=e]\qquad(\text{with }\ell(0)=0),
\]
by~\eqref{eq:depad} applied to the $s$-digit padded expansion with $s$ large: appending $c$ adds exactly the pair (last digit of $\rep_b(y)$, $c$), where for $y=0$ the last digit is taken as $0\ne d$. In particular $\operatorname{occ}(by)=\operatorname{occ}(y)+[\ell(y)=1\wedge e=0]$; the identity $\operatorname{occ}(by)=\operatorname{occ}(y)$ that holds for the block $dd$ of Section~\ref{sec:blockd} holds here if and only if $e\ge1$ (or $\ell(y)=0$). This is the first genuinely new phenomenon for $e=0$ and is used in Theorems~\ref{thm:decop} and~\ref{thm:decop0} and in Lemma~\ref{lem:destep}.

\begin{lemma}[Block concatenation and attainability]\label{lem:deconcat}
Let $A\ge1$, $s\ge1$, $0\le u<b^s$. Write $u$ padded to $s$ digits. Then
\[
 \operatorname{occ}(Ab^s+u)=\operatorname{occ}(A)+\operatorname{occ}_s(u)
 +[(\text{last digit of }A=d)\wedge(\text{first padded digit of }u=e)],
\]
and by~\eqref{eq:depad} the middle term is $\operatorname{occ}(u)$.

For $n\ge1$ put $F_n=\sum_{j=0}^{n-1}(db+e)b^{4j+1}$ ($F_0=0$), $G_n=F_nb+d$, $H_{n,\ell_0}=F_nb+\ell_0$ ($0\le\ell_0<b$, $\ell_0\ne d$). Then $\operatorname{occ}(F_n)=\operatorname{occ}(G_n)=n$ for all $n\ge0$ in both cases; $F_n$ has last digit $0$; $G_n$ has last digit $d$; $H_{n,\ell_0}$ has last digit $\ell_0$ and $\operatorname{occ}(H_{n,\ell_0})=n+[(0=d)\wedge(\ell_0=e)]=n$ (last digit of $F_n$ is $0\ne d$, so appending $\ell_0$ creates no $de$ pair).

For every $\mu\in\Z/M\Z$ and each prescribed last digit $\ell_0\in[0,b)$ there is $A\ge1$ with that last digit and $\operatorname{occ}(A)\equiv\mu\pmod M$ (take $F_n$, $G_n$, $H_{n,\ell_0}$ according as $\ell_0=0$, $\ell_0=d$, otherwise, with $1\le n\le M$, $n\equiv\mu$; when $\mu\equiv0$ take $n=M$, so $A\ge1$ and $\operatorname{occ}(A)=M\equiv0$, whereas $F_0=0$ would give the unstarted state). In particular every $(\ell,\mu)\in\{0,1\}\times\Z/M\Z$ occurs as the $X$ state of some $A\ge1$, and every residue $\mu$ occurs with $\ell(A)=0$ and with $\ell(A)=1$.

Fix $P\ge4M+4$ and $L\ge P+1$, and fix $A$ with $1\le A<b^{L-P}$. For $0\le n<M$ and $\ell_0\in[0,b)$ put $w_{n,\ell_0}$ for $F_n$, $G_n$ or $H_{n,\ell_0}$ according as $\ell_0=0$, $\ell_0=d$, $\ell_0\notin\{0,d\}$, and $u=Ab^P+w_{n,\ell_0}$. Then $w_{n,\ell_0}<b^{P-1}$ for all $n<M$ (as in Section~\ref{sec:blockd}: $F_n<b^{4n}$ and $bF_n+\text{digit}<b^{4n+1}\le b^{P-1}$), so digit $P-1$ of $w$ is $0$; there is no carry between the blocks. The boundary pair between the two blocks is (least significant digit of $A$, digit $P-1$ of $w$) $=(\text{last}(A),0)$.
\begin{itemize}
\item If $e=0$: the boundary pair is $de$ if and only if $\text{last}(A)=d$. We therefore fix $A$ with $\text{last}(A)\ne d$ before any aligned-block claim is used. This choice is always available inside a zone of length tending to infinity: a zone of length at least $(b+1)\cdot b^P$ contains $b$ consecutive aligned blocks $[Ab^P,(A+1)b^P)$ translated by multiples of $b^P$, and the last digit of $A$ runs over all residues mod $b$ as the block is translated; since $b\ge3$ one of these translates has $\text{last}(A)\ne d$. All uses below take $L$ large enough that the zone has length at least $(b+1)\cdot b^P$, which holds since zone lengths tend to infinity for fixed $m$. With this fixed $A$ the boundary pair $(\text{last}(A),0)$ is never $de$.
\item If $e\ge1$: $0\ne e$, so the boundary pair is never $de$ for every $A$, and $\operatorname{occ}_L(u)=\operatorname{occ}_{L-P}(A)+n$ with last digit $\ell_0$.
\end{itemize}
In either case, as $n$ ranges over $[0,M)$, $\operatorname{occ}_L(u)$ runs over all residues mod $M$ (the shift $\operatorname{occ}_{L-P}(A)$ plus the possible constant boundary term is fixed); and as $\ell_0$ varies, all $b$ last digits occur. Any interval of length at least $2b^P$ contains a full $b^P$-aligned block $[Ab^P,(A+1)b^P)$; when $e=0$ take the length at least $(b+1)b^P$ supplied by the item above, which contains $b$ consecutive aligned blocks, one of which has $\text{last}(A)\ne d$. The $u$ above with $n\in[0,M)$ then attain every residue of $\operatorname{occ}_s(u)\bmod M$ for every $s\ge P+1$ on that block, with $A$ fixed.

Hitting intervals. For $m\ge1$, $0\le r<m$, $\rho\in[0,m)$ and $L$ large, put $u=\lfloor(\rho b^L+c)/m\rfloor$ for $c<b^L$. The values $u$ with $(\rho b^L+c)\bmod m=r$ for some $c<b^L$ form the interval $I_L(m,r,\rho)$ of length at least $b^L/m-2$: explicitly $I_L=[\lceil(\rho b^L-r)/m\rceil,\lfloor((\rho+1)b^L-1-r)/m\rfloor]$. The first padded digit of $u$ (digit $L-1$) is $<e$, $=e$, $>e$ according as $u<eb^{L-1}$, $eb^{L-1}\le u<(e+1)b^{L-1}$, $u\ge(e+1)b^{L-1}$. These three zones partition $I_L$; on each zone the indicator $\varepsilon=[\text{first digit}=e]$ is constant ($0,1,0$ respectively). The longest of the three zones has length at least $|I_L|/3\ge(b+1)b^P$ for $L$ large, hence contains $b$ consecutive $b^P$-aligned blocks as above (and one with $\text{last}(A)\ne d$ when $e=0$).

For $m=k$ with $\gcd(k,b)=1$ and $e\ge1$ the zones are decided by the layer $\beta$ (Theorem~\ref{thm:decop}, carry bounds): if $\beta<u_1$ the whole of $I_L$ lies in the $<e$ zone; if $\beta>u_2$ (only when $u_2<k$) the whole of $I_L$ lies in the $>e$ zone; if $u_1<\beta<u_2$ the whole of $I_L$ lies in the $=e$ zone; if $\beta=u_1<u_2$ then $I_L$ straddles $eb^{L-1}$ and lies below $(e+1)b^{L-1}$, both the $<e$ and $=e$ parts having length tending to infinity; if $\beta=u_2$ with $u_1<u_2<k$ then $I_L$ lies at or above $eb^{L-1}$ and straddles $(e+1)b^{L-1}$, both the $=e$ and $>e$ parts having length tending to infinity; if $\beta=u_1=u_2$ then $I_L$ straddles both thresholds, all three parts having length tending to infinity. The endpoint comparisons are in Theorem~\ref{thm:decop}.

For $e=0$ there is a single threshold $b^{L-1}$ (the $=e$ zone is $u<b^{L-1}$, the $>e$ zone is $u\ge b^{L-1}$): if $\beta<s$ the whole of $I_L(k,r,\beta)$ lies in the $=0$ zone; if $\beta>s$ the whole lies in the $>0$ zone; if $\beta=s$ then $I_L$ straddles $b^{L-1}$, both parts having length tending to infinity (lengths approximately $(k-bs)b^{L-1}/k$ and approximately $bs\,b^{L-1}/k$; note $k-bs\in[1,b-1]$ since $\gcd(k,b)=1$ implies $b\nmid k$). For small $L$ a part can be empty; all uses take $L$ large.
\end{lemma}
\begin{proof}
The concatenation formula is by inspection of $\rep_b(Ab^s+u)=\rep_b(A)$ followed by the $s$-padded expansion of $u$ ($A\ge1$), with the pair $de$ in place of $dd$. For the families: the natural expansion of $(db+e)b^{4j+1}$ is the pair $de$ at digits $4j+2,4j+1$ (positions from the right; note $d\ge1$, $e$ may be $0$, in which case the pair is $d0$ and still counts once), so $F_n$ has digit $d$ at positions $4j+2$ and $e$ at $4j+1$ for $j<n$, $0$ elsewhere; consecutive blocks are separated by at least two zeros (positions $4j+3,4j+4$), so the only $de$ pairs are the $n$ block pairs (pairs $(0,d)$, $(e,0)$, $(0,0)$ are never $de$ since $d\ne0$ and, for $e=0$, the pair $(e,0)=(0,0)$ is not $d0$ since $d\ge1$; the pair $(0,d)$ is not $d0$ since its first digit is $0\ne d$). Hence $\operatorname{occ}(F_n)=n$ in both cases. $G_n=F_nb+d$ appends digit $d$ after a $0$, creating no $de$ pair (pair $(0,d)\ne de$ as $0\ne d$), so $\operatorname{occ}(G_n)=n$. $H_{n,\ell_0}$ similarly. The aligned-block statements are shown above. The hitting interval $I_L$ is the set of integers $u$ in $[(\rho b^L-r)/m,((\rho+1)b^L-1-r)/m]$, an interval of length $b^L/m-1$ before rounding, hence at least $b^L/m-2$ integers after rounding; the zones are cut by $\lfloor u/b^{L-1}\rfloor$. The coprime zone claims are proved in Theorems~\ref{thm:decop} and~\ref{thm:decop0} (endpoint comparisons).
\end{proof}

\subsection{The coprime modulus}

Fix $k\ge1$ with $\gcd(k,b)=1$, $0\le r<k$, $T=T(k,r)$. Coordinate states are $(\beta,xs)$, $\beta\in[0,k)$, $xs=(\text{started},\ell,\mu)$ (with $U$ identified with $(0,0)$ as in the coordinate paragraph).

\subsubsection{The case \texorpdfstring{$e\ge1$}{e>=1}}

Put $u_1=\lfloor ke/b\rfloor$, $u_2=\lfloor k(e+1)/b\rfloor$. Since $\gcd(k,b)=1$ and $1\le e<b$, $b\nmid ke$ (else $b\mid e$), so $\delta_1:=ke-bu_1\in[1,b-1]$. Also $\delta_2:=k(e+1)-bu_2\in[0,b-1]$, and $\delta_2\ge1$ whenever $e\le b-2$ (if $\delta_2=0$ then $b\mid k(e+1)$, hence $b\mid e+1$, forcing $e=b-1$). Note $u_2\le k$ with equality if and only if $e=b-1$: $u_2=k$ if and only if $k(e+1)\ge kb$ if and only if $e=b-1$. For $1\le e\le b-2$, $u_2<k$, so $[u_1<u_2<k]=[u_2>u_1]$ there.

Let $F=\{u_1\}\cup(\{u_2\}\text{ if }u_2<k)$ be the set of \textbf{full layers} (so $|F|=2$ if and only if $u_1<u_2<k$, and $|F|=1$ otherwise). Define the \emph{effective count} in layer $\beta$ by $\operatorname{eff}_\beta(xs)=\mu+\ell[u_1<\beta<u_2]\pmod M$ (with $\ell=\mu=0$ for $U$), and $\operatorname{accbit}(\beta,xs)=[\beta=r\ \wedge\ \mu=R]$. The \textbf{key} of $(\beta,xs)$ is:
\begin{itemize}
\item $(\beta,(\ell,\mu))$ if $\beta\in F$ (full);
\item $(r,(\operatorname{eff}_r,\operatorname{accbit}))$ if $\beta=r$ and $u_1<r<u_2$ (accbit layer; note $r\notin F$ then);
\item $(\beta,\operatorname{eff}_\beta)$ otherwise.
\end{itemize}

\begin{theorem}[Coprime classification, $e\ge1$]\label{thm:decop}
$Q(\beta,xs)=Q(\beta',xs')$ implies $\beta=\beta'$. Within a layer:
\begin{itemize}
\item if $\beta\in F$: $(\ell,\mu)$ determines the class, and distinct pairs give distinct classes: $2M$ classes in each full layer;
\item if $\beta=r$ with $u_1<r<u_2$: $(\operatorname{eff}_\beta,\operatorname{accbit})$ determines the class: exactly two effective counts are split by the acceptance bit ($\operatorname{eff}=R$ and $\operatorname{eff}=R+1$, those containing a state with $\mu=R$ and a state with $\mu\ne R$), giving $M+2$ classes;
\item otherwise: $\operatorname{eff}_\beta$ determines the class: $M$ classes.
\end{itemize}
Summing over layers, $\sco_b(T(k,r))=M(k+1)+M[u_1<u_2<k]+2[u_1<r<u_2]$.
\end{theorem}
\begin{proof}
The proof follows the skeleton of Theorem~\ref{thm:ddcop}, with the carry digit condition $\kappa_c=e$ in place of $\kappa_c=d$, and the boundary indicator $\varepsilon=[\text{first padded digit}=e]$; the flag $\ell$ still records ``last digit $=d$''. We spell out every point where the change $d\ne e$ matters (the successor rule is the only structural difference).

Let $N$ have coordinate $(\beta,xs)$, $q=\lfloor N/k\rfloor$, and let a suffix have length $L$ and value $v<b^L$. Then $V=Nb^L+v$ satisfies $V\bmod k=(\beta b^L+v)\bmod k$ and $\lfloor V/k\rfloor=qb^L+u$, $u=\lfloor(\beta b^L+v)/k\rfloor<b^L$. By~\eqref{eq:demem}, the suffix is accepted if and only if $V\bmod k=r$ and $\operatorname{occ}(qb^L+u)\equiv R\pmod M$. If $q\ge1$, Lemma~\ref{lem:deconcat} gives
\[
 \operatorname{occ}(qb^L+u)\equiv\operatorname{occ}(q)+\operatorname{occ}_L(u)+[\ell(q)=1\ \wedge\ \text{first digit of padded }u=e].
\]
If $q=0$ (unstarted), $\operatorname{occ}_L(u)=\operatorname{occ}(u)$ by~\eqref{eq:depad}, and this is the $\mu=0$, $\ell=0$ case of the same formula. Hence acceptance depends on $(\beta,xs)$ only through $(\beta,\mu,\ell)$, and with $\varepsilon=[\text{first padded digit of }u=e]$ the total count is $\mu+\operatorname{occ}_L(u)+\ell\varepsilon$.

\emph{Reachability.} $(\beta,U)$ is reached by $N=\beta$ ($q=0$). $(\beta,(1,\ell,\mu))$ is reached by $N=\beta+kq$ with $q\ge1$ of last digit $\ell$ (precisely: last digit $d$ for $\ell=1$, last digit $0$ for $\ell=0$) and $\operatorname{occ}(q)\equiv\mu$, which exists by Lemma~\ref{lem:deconcat} attainability ($F_n$ resp.\ $G_n$ with $1\le n\le M$, $n\equiv\mu$; $n=M$ when $\mu=0$, $\ell=0$). By Lemma~\ref{lem:decoord} the states listed from $(0,S)$ are exactly the reachable coordinates, so the key count below is the state count.

\emph{Carry bounds.} Recall $\kappa_c=\lfloor(b\beta+c)/k\rfloor$, $c=0,\dots,b-1$. Since $b\beta+c<bk$ for $\beta<k$ and $c<b$, $\kappa_c\in[0,b-1]$, nondecreasing in $c$ with steps at most $1$. And
\begin{equation}\label{eq:decarry}
 \kappa_c=e\iff ke\le b\beta+c<k(e+1).
\end{equation}
Recall $bu_1\le ke<b(u_1+1)$ and $bu_2\le k(e+1)<b(u_2+1)$, with $ke-bu_1=\delta_1\in[1,b-1]$ and $k(e+1)-bu_2=\delta_2\in[0,b-1]$.
\begin{itemize}
\item If $\beta<u_1$: $b\beta+c\le b(u_1-1)+(b-1)=bu_1-1\le ke-1<ke$, so $\kappa_c<e$ for every $c$.
\item If $u_1<\beta<u_2$: $b\beta\ge b(u_1+1)>ke$, so $b\beta+c\ge ke$ for every $c$; and $b\beta+c\le b(u_2-1)+(b-1)=bu_2-1<k(e+1)$ since $bu_2\le k(e+1)$. Hence $\kappa_c=e$ for every $c$.
\item If $\beta>u_2$ (possible only if $u_2<k$): $b\beta\ge b(u_2+1)>k(e+1)$, so $\kappa_c>e$ for every $c$.
\item If $\beta=u_1$: $bu_1=ke-\delta_1$. The digit $c=0$ gives $\kappa_0<e$; the digit $c=\delta_1\in[1,b-1]$ gives $bu_1+\delta_1=ke$, that is, $\kappa_{\delta_1}=e$, with successor layer $(bu_1+\delta_1)\bmod k=0$.
\item If $\beta=u_2<k$: then $e\le b-2$, so $\delta_2\ge1$. Digits with $\kappa_c=e$ are those with $\delta_2-k\le c<\delta_2$, nonempty; the digit $c=\delta_2$ gives $\kappa_{\delta_2}=e+1>e$.
\end{itemize}

\emph{Successor rule (the point of difference from Section~\ref{sec:blockd}).} Feeding a carry $\kappa$ into $xs=(\ell,\mu)$ gives $(\ell',\mu')$ with $\ell'=[\kappa=d]$ and $\mu'=\mu+\ell[\kappa=e]$. In particular: $\kappa=e$ gives $(\ell',\mu')=(0,\mu+\ell)$ (since $[e=d]=0$); $\kappa=d$ gives $(1,\mu)$; $\kappa\notin\{d,e\}$ gives $(0,\mu)$. For $U$ (identified with $(0,0)$): carry $0$ gives $U$, that is, the pair $(0,0)$; carry $\kappa>0$ gives $([\kappa=d],0)$, matching the pair rule.

\emph{Sufficiency.} It suffices to show the key is a right congruence for the Moore partition: states with the same key have the same acceptance bit and their successors have the same key. Acceptance: if $\beta\in F$, $\mu$ is in the key; if $\beta=r$ is the accbit layer, accbit is in the key; otherwise if $\beta=r$ then $\operatorname{eff}_\beta=\mu$, so same eff forces same $\mu$; if $\beta\ne r$ acceptance is $0$.

Successors: reading $c$ sends $(\beta,xs)$ to $(\beta',xs')$ with $\beta'=(b\beta+c)\bmod k$ and $xs'$ from the successor rule with $\kappa=\kappa_c$.

Case $\beta<u_1$ or $\beta>u_2$: $\kappa_c\ne e$ for all $c$, so $\mu'=\mu=\operatorname{eff}_\beta$ (outside the interior, $\operatorname{eff}_\beta=\mu$; the $U$ case gives $\mu'=0=\operatorname{eff}$). The successor flag is $\ell'=[\kappa_c=d]$, which depends only on $(\beta,c)$, hence is the same for both states being compared (in Section~\ref{sec:blockd} it is $0$ because $\kappa_c\ne d$ in these bands; here $\kappa_c=d$ is possible when $d<e$ in the lower band or $d>e$ in the upper band, but it is still determined by $(\beta,c)$). So the successor pair $(\ell',\operatorname{eff}_\beta)$ is determined by the key, and the successor key at $\beta'$ is the same on both sides: if $\beta'\in F$ it is the pair $(\ell',\operatorname{eff}_\beta)$; if $\beta'=r$ is the accbit layer it is $(\operatorname{eff}_{\beta'},\operatorname{accbit}')$ with $\operatorname{eff}_{\beta'}=\operatorname{eff}_\beta+\ell'[\text{interior}]$ and $\operatorname{accbit}'=[\operatorname{eff}_\beta=R]$, both determined; otherwise $\operatorname{eff}_{\beta'}=\operatorname{eff}_\beta+\ell'[u_1<\beta'<u_2]$, determined.

Case $u_1<\beta<u_2$: $\kappa_c=e$ for all $c$, so $\ell'=0$ and $\mu'=\mu+\ell=\operatorname{eff}_\beta$ (also for $U$: $(0,0)$ with eff $0$). The successor pair is $(0,\operatorname{eff}_\beta)$, determined by the key. Hence the successor key at $\beta'$ is the same on both sides, by the same key computation as in the previous case.

Cases $\beta\in F$ are full (no merging), so no congruence condition is required there. This covers every non-full layer.

\emph{Necessity.} Different layers are distinguished because $b$ is a unit mod $k$: from layer $\beta$ the reachable layers after $L$ steps are $\beta b^L+v\bmod k$, $v<b^L$. Precisely, for $\beta\ne\beta'$ choose $L$ large and $v<b^L$ with $\beta b^L+v\equiv r\pmod k$ but $\beta'b^L+v\not\equiv r\pmod k$ (possible since $b^L$ is a unit: the congruence in $v$ has exact solutions $v\equiv r-\beta b^L\pmod k$, and $\beta'\ne\beta$ mod $k$ then forces $(\beta'-\beta)b^L\not\equiv0$, so the second layer misses $r$ for the same $v$ automatically). Now write $v$'s carry part $u$ in the hitting interval $I_L$ (below); inside a zone of $I_L$ with $\varepsilon$ fixed, Lemma~\ref{lem:deconcat} supplies an aligned block $[Ab^P,(A+1)b^P)$ along which $\operatorname{occ}_L(u)$ attains every residue mod $M$ while $u$ (hence $v$) keeps its residue class mod $k$ (the block is placed inside the hitting set, whose elements all satisfy the congruence), so $v$ is adjusted inside its residue class by the aligned block to force the $\operatorname{occ}$ count to $R$ from the $\beta$ side only. Hence $Q(\beta,xs)=Q(\beta',xs')$ implies $\beta=\beta'$. (The full hitting-interval execution is at (a) to (c) below.)

Hitting values: for fixed $L$, the $u$ with $(\beta b^L+v)\bmod k=r$ for some $v<b^L$ form $I_L$ of length at least $b^L/k-2\to\infty$. The first padded digit of $u$ is $<e$ if and only if $u<eb^{L-1}$, $=e$ if and only if $eb^{L-1}\le u<(e+1)b^{L-1}$, $>e$ if and only if $u\ge(e+1)b^{L-1}$. For $L$ large (the endpoint computations use only $\delta_1\in[1,b-1]$, $\delta_2\in[0,b-1]$, $\delta_2\ge1$ if $u_2<k$):
(i) $\beta<u_1$: $I_L$ entirely below $eb^{L-1}$ ($\varepsilon=0$);
(ii) $u_1<\beta<u_2$: $I_L$ entirely inside $[eb^{L-1},(e+1)b^{L-1})$ ($\varepsilon=1$);
(iii) $\beta>u_2$: $I_L$ entirely at or above $(e+1)b^{L-1}$ ($\varepsilon=0$);
(iv) $\beta=u_1<u_2$: $I_L$ straddles $eb^{L-1}$, lies below $(e+1)b^{L-1}$, both parts $\to\infty$ (lengths approximately $\delta_1b^{L-1}/k$ and approximately $(b-\delta_1)b^{L-1}/k$);
(v) $\beta=u_2$, $u_1<u_2<k$: $I_L$ at or above $eb^{L-1}$, straddles $(e+1)b^{L-1}$, both parts $\to\infty$ (approximately $\delta_2b^{L-1}/k$ and approximately $(b-\delta_2)b^{L-1}/k$);
(vi) $\beta=u_1=u_2$: straddles both, all three parts $\to\infty$.
Indeed $bu_1\le ke<b(u_1+1)$ and $bu_2\le k(e+1)<b(u_2+1)$ with $u_1=u_2$ give $\delta_2-\delta_1=k$, so the $=e$ part has length approximately $(\delta_2-\delta_1)b^{L-1}/k=b^{L-1}\to\infty$.

For reference, the three endpoint comparisons behind (i) to (vi), with $L_1=\lceil(\beta b^L-r)/k\rceil$, $U_1=\lfloor((\beta+1)b^L-1-r)/k\rfloor$: $I_L$ lies below $eb^{L-1}$ if and only if $U_1<eb^{L-1}$ if and only if $((\beta+1)b-ek)b^{L-1}<1+r$; it lies at or above $eb^{L-1}$ if and only if $L_1\ge eb^{L-1}$ if and only if $(b\beta-ek)b^{L-1}>r-k$; it lies below $(e+1)b^{L-1}$ if and only if $((\beta+1)b-(e+1)k)b^{L-1}<1+r$; it lies at or above $(e+1)b^{L-1}$ if and only if $(b\beta-(e+1)k)b^{L-1}>r-k$. Substituting $b\beta-ek$, $((\beta+1)b-ek)$, etc.\ from $\delta_1,\delta_2$ gives (i) to (vi); e.g.\ case (vi) is the one place where $u_1=u_2$ is used, via $\delta_2-\delta_1=k$.

In every case invoked below, the relevant zone (resp.\ part) has length $\to\infty$. Inside it, fix an aligned block $[Ab^P,(A+1)b^P)$ ($P=4M+4$) and write $u=Ab^P+w_{n,\ell_0}$ as in Lemma~\ref{lem:deconcat} with $A$ fixed. Lemma~\ref{lem:deconcat} gives $\operatorname{occ}_L(u)=\operatorname{occ}_{L-P}(A)+n$ (for $e\ge1$ the boundary pair $(\text{last}(A),0)$ is never $de$), attaining every residue mod $M$ as $n$ ranges over $[0,M)$; the boundary term is $\ell\varepsilon$ with $\varepsilon$ the zone's fixed indicator.

(a) $\operatorname{eff}$ differs ($\beta\notin F$): the zone of $\beta$ has $\varepsilon=1$ if and only if $u_1<\beta<u_2$ if and only if $\operatorname{eff}_\beta=\mu+\ell$; in both cases the total count from side $i$ is $\operatorname{eff}_i+\operatorname{occ}_L(u)$ (with the convention $\operatorname{occ}_L(u)=\operatorname{occ}(u)$ if $q=0$, via~\eqref{eq:depad}). Choose $u$ in the aligned block with $\operatorname{occ}_L(u)\equiv R-\operatorname{eff}_1$: side 1 accepts, side 2 rejects.
(b) Full layer $\beta\in F$, $\mu$ differs: use an $\varepsilon=0$ part (at $u_1$ the $<e$ part; at $u_2$ the $>e$ part; at $u_1=u_2$ either) as in (a) with $\varepsilon=0$: totals are $\mu_i+\operatorname{occ}_L(u)$, differing by $\mu_1-\mu_2\ne0$. Full layer, $\mu$ equal, $\ell$ differs: choose a digit $c_0$ with $\kappa_{c_0}=e$ (exists by the carry bounds: $c_0=\delta_1$ at $u_1$; any $c_0\in[\max(0,\delta_2-k),\delta_2)$ at $u_2$). Both states go to layer $\beta'=(b\beta+c_0)\bmod k$ with successors $(0,\mu+1)$ and $(0,\mu)$ (for $u_1$, $\beta'=0$; if $u_1=0$ then $\beta'=0=u_1$, still a full layer). The successors have $\mu$ differing by $1$ and equal $\ell'=0$: if $\beta'\in F$, bullet (b) first part separates them; otherwise their $\operatorname{eff}_{\beta'}$ differ by $1$ (equal $\ell'$), and bullet (a) at $\beta'$ separates them.
(c) Accbit layer $r$ with $u_1<r<u_2$, same $\operatorname{eff}$, accbit differs: the empty word separates.

Counting keys: non-full, non-accbit layers contribute $M$ each; each full layer $2M$; the accbit layer (if $u_1<r<u_2$) contributes $M+2$ (the two $\operatorname{eff}$ classes $\operatorname{eff}=R$ and $\operatorname{eff}=R+1$ are split by accbit, distinct mod $M$ since $M\ge2$, each containing an accepting and a non-accepting coordinate: $\operatorname{eff}=R$: $(\ell,\mu)=(0,R)$ accbit $1$ and $(1,R-1)$ accbit $0$; $\operatorname{eff}=R+1$: $(1,R)$ accbit $1$ and $(0,R+1)$ accbit $0$). With $f=|F|$: total $M(k-f)+2Mf+2[u_1<r<u_2]=Mk+Mf+2[u_1<r<u_2]$, and $f=2$ if and only if $u_1<u_2<k$, $f=1$ otherwise. Hence $\sco_b(T(k,r))=M(k+1)+M[u_1<u_2<k]+2[u_1<r<u_2]$.

For $k=1$: if $e\le b-2$ then $u_1=u_2=0$, $F=\{0\}$, count $2M$; if $e=b-1$ then $u_1=0$, $u_2=1=k$, $F=\{0\}$, count $2M$. Correct in both cases.
\end{proof}

\subsubsection{The case \texorpdfstring{$e=0$}{e=0}}

Put $s=\lfloor k/b\rfloor$. Note that $bs<k<b(s+1)$: indeed $bs\le k<b(s+1)$ and $b\nmid k$ (as $\gcd(k,b)=1$ and $b\ge3$; the case $k=b$ is excluded), so $k-bs\in[1,b-1]$ and $(s+1)b-k\in[1,b-1]$. The full layer is $F=\{s\}$ (single). Define $\operatorname{eff}_\beta(xs)=\mu+\ell[\beta<s]$ and $\operatorname{accbit}(\beta,xs)=[\beta=r\wedge\mu=R]$. Key:
\begin{itemize}
\item $(\beta,(\ell,\mu))$ if $\beta=s$ (full);
\item $(r,(\operatorname{eff}_r,\operatorname{accbit}))$ if $\beta=r$ and $r<s$;
\item $(\beta,\operatorname{eff}_\beta)$ otherwise.
\end{itemize}

\begin{theorem}[Coprime classification, $e=0$]\label{thm:decop0}
$Q(\beta,xs)=Q(\beta',xs')$ implies $\beta=\beta'$. Within a layer: $\beta=s$: $(\ell,\mu)$ determines the class, $2M$ classes; $\beta=r<s$: $(\operatorname{eff}_\beta,\operatorname{accbit})$ determines the class, $M+2$ classes; otherwise $\operatorname{eff}_\beta$ determines the class, $M$ classes. Summing, $\sco_b(T(k,r))=M(k+1)+2[r<s]$.
\end{theorem}
\begin{proof}
Same skeleton as Theorem~\ref{thm:decop} with the single threshold $e=0$. Carry criterion: $\kappa_c=0$ if and only if $b\beta+c<k$.
\begin{itemize}
\item If $\beta<s$: $b\beta+c\le b(s-1)+(b-1)=bs-1\le k-2<k$, so $\kappa_c=0$ for every $c$.
\item If $\beta>s$: $b\beta\ge b(s+1)>k$, so $\kappa_c\ge1>0$ for every $c$.
\item If $\beta=s$: $\kappa_c=0$ if and only if $c<k-bs$ (nonempty since $k-bs\ge1$; e.g.\ $c=0$), and $\kappa_{k-bs}=1$.
\end{itemize}
Successor rule: $\kappa=0$ gives $(0,\mu+\ell)$; $\kappa=d$ gives $(1,\mu)$; else $(0,\mu)$. In the band $\beta>s$, $\kappa_c=d$ is possible for some $c$ (if and only if $d\ge1$ and the carry interval reaches $d$), giving successor flag $[\kappa_c=d]$, determined by $(\beta,c)$ as before.

Sufficiency: $\beta<s$: $\kappa_c=0$ all $c$, successor pair $(0,\mu+\ell)=(0,\operatorname{eff}_\beta)$, determined by the key; successor key at $\beta'$ determined as in Theorem~\ref{thm:decop}. $\beta>s$: $\mu'=\mu=\operatorname{eff}_\beta$, successor flag $[\kappa_c=d]$ determined by $(\beta,c)$; successor key determined. $\beta=s\in F$: full. Acceptance as before ($\beta=r<s$ accbit layer: accbit in key; $\beta=r\ge s$, $r\ne s$: $\operatorname{eff}=\mu$; $r=s$: full).

Necessity: zones from Lemma~\ref{lem:deconcat} ($e=0$): $\varepsilon=[\text{first padded digit}=0]=[u<b^{L-1}]$.
(i) $\beta<s$: $I_L$ entirely below $b^{L-1}$ ($\varepsilon=1$): the upper end $((\beta+1)b^L-1-r)/k<b^{L-1}$ if and only if $((\beta+1)b-k)b^{L-1}<1+r$; here $(\beta+1)b\le bs\le k-1$, so the left side is at most $-b^{L-1}<1+r$.
(ii) $\beta>s$: $I_L$ entirely at or above $b^{L-1}$ ($\varepsilon=0$): lower end $\ge b^{L-1}$ if and only if $(b\beta-k)b^{L-1}>r-k$; $b\beta-k\ge b(s+1)-k\ge1$ and $r-k<0$.
(iii) $\beta=s$: $I_L$ straddles $b^{L-1}$: lower end $<b^{L-1}$ if and only if $(k-bs)b^{L-1}>k-r$, true for $L$ large ($k-bs\ge1$); upper end $\ge b^{L-1}$ if and only if $((s+1)b-k)b^{L-1}\ge1+r$, true for $L$ large ($(s+1)b-k\ge1$). The $<b^{L-1}$ part has length approximately $(k-bs)b^{L-1}/k\to\infty$ and the $\ge b^{L-1}$ part approximately $((s+1)b-k)b^{L-1}/k\to\infty$.

In the aligned block inside a zone, choose $A$ with $\text{last}(A)\ne d$ (Lemma~\ref{lem:deconcat}, $e=0$ provision) so that $\operatorname{occ}_L(u)=\operatorname{occ}_{L-P}(A)+n$ attains every residue.
(a) $\operatorname{eff}$ differs: zone $\varepsilon=1$ if and only if $\beta<s$ if and only if $\operatorname{eff}_\beta=\mu+\ell$; totals are $\operatorname{eff}_i+\operatorname{occ}_L(u)$; choose $\operatorname{occ}_L(u)\equiv R-\operatorname{eff}_1$.
(b) $\beta=s$, $\mu$ differs: use the $\varepsilon=0$ part ($u\ge b^{L-1}$) as in (a) with $\varepsilon=0$. $\beta=s$, $\mu$ equal, $\ell$ differs: digit $c_0$ with $\kappa_{c_0}=0$ (e.g.\ $c_0=0<k-bs$): successors $(0,\mu+1)$, $(0,\mu)$ at $\beta'=(bs+c_0)\bmod k$; separated as in Theorem~\ref{thm:decop}(b) (full layer by $\mu$, else by $\operatorname{eff}$).
(c) Accbit ($r<s$, same eff, accbit differs): empty word.

Counting: $f=1$ full layer contributes $2M$; accbit layer $M+2$ if and only if $r<s$; others $M$. Total $M(k+1)+2[r<s]$. For $k=1$: $s=0$, $F=\{0\}$, $2M$; $r<s$ impossible.
\end{proof}

\subsection{The multiplier step}

Fix $m\ge1$, $0\le r<m$, $c_0\in\{0,\dots,b-1\}$ (rename the appended digit $c_0$; the letter $e$ is the block's second digit), $r'=br+c_0$, $T=T(m,r)$, $T'=T(bm,r')$. Splitting a word by its last digit gives the quotient identity (pure arithmetic)
\[
 Q'_N=\bigl(\{\varepsilon\}\text{ if }N\in T'\bigr)\ \dot\cup\ \{vc_0:v\in Q_N\},
\]
where $Q_N,Q'_N$ are quotients for $T,T'$. Hence $Q'_N$ is determined by the pair $(Q_N,t(N))$, $t(N)=[N\in T']$, and
\begin{equation}\label{eq:destep}
 \sco_b(T')=\sco_b(T)+\#\{\text{$T$-classes split by }t\}.
\end{equation}

\begin{lemma}[Multiplier step, generic part]\label{lem:destep}
Let $\Delta=\sco_b(T(bm,r'))-\sco_b(T(m,r))$ and $q_0=\lfloor r'/m\rfloor\in\{0,\dots,b-1\}$, $s_0=r'\bmod m$. Then:
\begin{itemize}
\item if $q_0=e$: $\Delta=2$;
\item if $q_0\notin\{d,e\}$: $\Delta=1$;
\item if $q_0=d$: $\Delta\in\{0,1\}$, and $\Delta=1$ if and only if the $T$-class of the member coordinate $(s_0,(1,1,R))$ contains a point with $t=0$ (Section~\ref{sec:blockde} decides this below: $0$ at $j=1$ if and only if $s0_1$ is a full layer of Theorem~\ref{thm:decop} or~\ref{thm:decop0}, and $1$ for all $j\ge2$).
\end{itemize}
\end{lemma}
\begin{proof}
By~\eqref{eq:destep} it suffices to count $T$-classes on which $t$ is nonconstant. Only classes containing a member of $T'$ can split. Members of $T'$ are $N=r'+bmy$, $y\in X$ ($y=0$ allowed if and only if $R=0$). Write $r'=mq_0+s_0$. Then $N\bmod m=s_0$ and $\lfloor N/m\rfloor=q_0+by=:v$.

For $y\ge1$: $v=q_0+by$ has last digit $q_0$ (as a digit, since $q_0<b$), so $\ell(v)=[q_0=d]$; and by Lemma~\ref{lem:deconcat} (trailing form, $s=1$),
\[
 \operatorname{occ}(v)=\operatorname{occ}(y)+[\ell(y)=1\wedge q_0=e].
\]
Write $b_y=[\ell(y)=1]$ (that is, $[y\bmod b=d]$).

\emph{The case $q_0=e$.} Members ($y\ge1$) lie at $(s_0,(1,0,R))$ ($b_y=0$) and $(s_0,(1,0,R+1))$ ($b_y=1$); both occur with $y\in X$, $y\ge1$, by Lemma~\ref{lem:deconcat} attainability ($F_n$ with $n\equiv R$ for $b_y=0$; $G_n$ with $n\equiv R$ for $b_y=1$; $1\le n\le M$). The two coordinates are in distinct $T$-classes for every $m\ge1$: fix $L$ large and a hitting interval $I_L(m,r,s_0)$ (Lemma~\ref{lem:deconcat}, general $m$); take the longest of the three zones (first padded digit $<e$, $=e$, $>e$), which has length at least $(b+1)b^P$ for $L$ large and therefore contains a full $b^P$-aligned block $[Ab^P,(A+1)b^P)$ with $A$ fixed (and $\text{last}(A)\ne d$ when $e=0$, as in Lemma~\ref{lem:deconcat}). On that block, $\operatorname{occ}_L(u)=\operatorname{occ}_{L-P}(A)+n$ attains every residue mod $M$, and $\varepsilon=[\text{first digit}=e]$ is constant on the zone. For $v$ with $xs(v)=(1,0,\mu)$, $q\ge1$, $\operatorname{occ}(vb^L+u)\equiv\mu+\operatorname{occ}_L(u)$ (the boundary term is $\ell\varepsilon=0$), differing by $1$ between $\mu=R$ and $\mu=R+1$; choose $n$ with $R+\operatorname{occ}_L(u)\equiv R$: the suffix separates the two coordinates. (The $q=0$ case is identical with $\ell=\mu=0$ by~\eqref{eq:depad} and is not needed here since these coordinates are started.)

Each of the two classes splits internally: within the coordinate $(s_0,(1,0,R+b'))$ ($b'\in\{0,1\}$), $v=bw+q_0$ with $q_0=e$: $t(v)=1$ if and only if $v=q_0+by$ with $y\in X$. Fibre points with $t=1$: $v=by+e$, $y\in X$, $\ell(y)=b'$ (then $\operatorname{occ}(v)=R+b'$). Fibre points with $t=0$: $v=bw+\ell_1$ with $\ell_1\notin\{d,e\}$ (exists since $b\ge3$ and $d\ne e$: at most two forbidden digits), $\operatorname{occ}(v)=\operatorname{occ}(w)+[\ell(w)=1\wedge\ell_1=e]=\operatorname{occ}(w)$ (as $\ell_1\ne e$) $\equiv R+b'$ (choose $w\ge1$ with $\operatorname{occ}(w)\equiv R+b'$ by Lemma~\ref{lem:deconcat}), $\ell(v)=0$ (as $\ell_1\ne d$); then $N=s_0+mv\not\equiv r'\pmod{bm}$ since $\ell_1\ne q_0=e$, so $t(N)=0$. Both kinds lie in the same coordinate fibre, hence in the same $T$-class (same coordinate gives same DFA state gives same class, by Lemma~\ref{lem:decoord}; minimization only merges states). So both member classes split: contribution $2$.

For $y=0$ (only if $R=0$): $\lfloor N/m\rfloor=q_0=e$. If $e\ge1$ this is the single digit $e$, so $\ell=0$ (as $e\ne d$) and $\operatorname{occ}(e)=0$, giving $xs=(1,0,0)$, that is, the $(1,0,R)$ member coordinate when $R=0$. If $e=0$ then $q_0=0$ and $\lfloor N/m\rfloor=0$, so $xs=U$, which is identified with $(1,0,0)$ at layer $s_0$ by the $U\sim(0,0)$ identification of Lemma~\ref{lem:deX} and the coordinate paragraph. In both cases the $y=0$ member lies in the $(1,0,R)$ member class already counted and adds no new class.

\emph{The case $q_0\notin\{d,e\}$.} Members ($y\ge1$) lie at the single coordinate $(s_0,(1,0,R))$ (since $\ell(v)=0$ and $\operatorname{occ}(v)=\operatorname{occ}(y)\equiv R$, the boundary term vanishing as $q_0\ne e$); the $y=0$ member ($R=0$) lies at $(s_0,(1,0,0))$ if $q_0>0$, and at $(s_0,U)$ if $q_0=0$. Within the fixed layer $s_0$, $(s_0,U)\sim(s_0,(1,0,0))$: indeed $U\sim(0,0)$ in the $X$ automaton (Lemma~\ref{lem:deX}), and the same identification transports to every layer of this modulus: we prove by induction on suffix length that for every layer $\rho$ and every suffix, $(\rho,U)$ and $(\rho,(0,0))$ agree on acceptance at every prefix and on every successor. At length $0$, acceptance agrees ($U$ accepting if and only if $R=0$ if and only if $\mu=0=R$). One step: carry $0$ sends $U\mapsto U$ and $(0,0)\mapsto(0,0)$ (for $e=0$ the input $0$ adds $\ell=0$), both at the successor layer $(bs_0+c)\bmod m$, so the induction hypothesis applies there; carry $\kappa>0$ sends both to the started pair $([\kappa=d],0)$ at the same successor layer, literally the same coordinate state. Hence $(s_0,U)$ and $(s_0,(1,0,0))$ are in one class. In particular the $y=0$, $R=0$ member lies in the class of $(s_0,(1,0,R))$.

Splitting: the member class contains the coordinate $(s_0,(1,0,R))$, whose fibre contains $t=1$ points (the members) and $t=0$ points. Choose $\ell_1\notin\{d,q_0\}$ (possible: $b\ge3$ digits, at most two forbidden). If $\ell_1\ne e$ we are done with $w$ chosen by $\operatorname{occ}(w)\equiv R$. The sole obstruction is $b=3$ with $\{d,e,q_0\}$ distinct, forcing $\ell_1=e$; then $\operatorname{occ}(v)=\operatorname{occ}(w)+\ell(w)$ and we choose $w\ge1$ with $\operatorname{occ}(w)+\ell(w)\equiv R$ (Lemma~\ref{lem:deconcat}: $\ell(w)=0$, $\operatorname{occ}(w)\equiv R$, or $\ell(w)=1$, $\operatorname{occ}(w)\equiv R-1$). Note $q_0=0$ with $e=0$ is the case $q_0=e$, already handled above, not this case. In all subcases $\operatorname{occ}(v)\equiv R$, $\ell(v)=0$, so $N=s_0+mv$ has coordinate $(s_0,(1,0,R))$ and $N\equiv s_0+m\ell_1\not\equiv s_0+mq_0=r'\pmod{bm}$ (since $\ell_1\ne q_0$), so $t(N)=0$. Hence the member class splits: contribution $1$. No other class contains a member.

\emph{The case $q_0=d$.} Members ($y\ge1$) lie at the single coordinate $(s_0,(1,1,R))$: $\ell(v)=1$ and $\operatorname{occ}(v)=\operatorname{occ}(y)+[\ell(y)=1\wedge d=e]=\operatorname{occ}(y)\equiv R$ (boundary term $0$ since $d\ne e$). The $y=0$ member ($R=0$) lies at $(s_0,(1,1,0))$ (single digit $d$: $\ell=1$, $\operatorname{occ}(d)=0$), the same coordinate when $R=0$.

Fibre lemma: every point of the fibre of $(s_0,(1,1,R))$ has $t=1$. Indeed $v$ in the fibre has $\ell(v)=1$, that is, last digit $d=q_0$, so $v=q_0+bw$ with $w=(v-q_0)/b$; and $\operatorname{occ}(v)=\operatorname{occ}(w)+[\ell(w)=1\wedge q_0=e]=\operatorname{occ}(w)$; $\operatorname{occ}(v)\equiv R$ forces $w\in X$, that is, $N=s_0+mv=r'+bmw\in T'$, so $t(N)=1$.

Hence the member class splits (contributing $\Delta=1$) if and only if the $T$-class of $(s_0,(1,1,R))$ contains a point outside this fibre. Only existence of some partner is needed: it suffices to exhibit a coordinate $(\rho,xs)$ in the same Moore class as $(s_0,(1,1,R))$ whose fibre contains a $t=0$ point. We exhibit the same-layer partner $(s_0,(1,0,\mu'))$: for $j\ge2$ Lemma~\ref{lem:departner} gives $\mu'=R+\varepsilon^*$ at the member layer, whose fibre contains $t=0$ points (last digit $\ell_1\ne d=q_0$); for $j=1$ ($m=k$ coprime) Theorem~\ref{thm:decop} or~\ref{thm:decop0} says the class is exactly the key class, and a same-layer partner exists if and only if the layer is not full (the accbit-split subcase being arithmetically impossible here, Lemma~\ref{lem:deaccbit}). Coordinates with $\rho\ne s_0$ in the same class are not needed.

The $t=0$ point in a partner fibre $(s_0,(0,\mu'))$: $v=bw+\ell_1$, $\ell_1\ne d$, $\operatorname{occ}(v)\equiv\mu'$ (choose $\ell_1$ and $w$ by Lemma~\ref{lem:deconcat} as in the $q_0\notin\{d,e\}$ case: if $\ell_1\ne e$ use $\operatorname{occ}(w)\equiv\mu'$; if $\ell_1=e$ use $\operatorname{occ}(w)+\ell(w)\equiv\mu'$). Then $t=0$ since the last digit of $v$ is $\ell_1\ne q_0=d$.
\end{proof}

\subsubsection{The case \texorpdfstring{$j=1$}{j=1}: correction from the coprime classification}

At $j=1$, $m=k$ is coprime to $b$ and Theorem~\ref{thm:decop} (resp.\ Theorem~\ref{thm:decop0}) gives the classes exactly. Layers are distinct classes-wise ($\beta$ is determined by $Q$), so the member class at $(s0_1,(1,1,R))$ is contained in layer $\beta=s0_1$.
\begin{itemize}
\item If $\beta\in F$ (full layer: $\beta=u_1$, or $\beta=u_2<k$; for $e=0$: $\beta=s$): the class is the single coordinate fibre, all of whose points have $t=1$ (fibre lemma). No split: $\Delta_1=0$, that is, $\mathrm{corr}_1=1$ when $q0_1=d$ and $s0_1\in\{u_1,u_2\}\cap[0,k)$ (resp.\ $s0_1=s$).
\item If $\beta\notin F$ and $\beta$ is not the accbit layer: the class is $\{(\beta,(\ell,\mu)):\mu+\ell[\text{interior}]=\operatorname{eff}\}$ with $\operatorname{eff}=R+[\text{interior}]$ for the member $(\ell,\mu)=(1,R)$. Partner coordinate: $(0,R)$ if $\beta$ is outside the interior ($\operatorname{eff}=\mu$), $(0,R+1)$ if inside ($\operatorname{eff}=\mu+\ell$). Both occur in the class, and their fibres contain $t=0$ points. Split: $\Delta_1=1$, $\mathrm{corr}_1=0$.
\item If $\beta=r_0$ is the accbit layer (that is, $u_1<r_0<u_2$, resp.\ $r_0<s$ for $e=0$) and $\beta=s0_1$: the member $(1,R)$ has $\operatorname{eff}=R+1$, accbit $1$; its key class is $\{(1,R)\}$ alone: among coordinates with that $\operatorname{eff}$ and accbit $1$, only $(1,R)$ qualifies ($\mu=R$, $\ell=1$); $(0,R+1)$ has accbit $0$. So the class is the pure fibre and $\Delta_1=0$ would follow. But this subcase cannot occur under $q0_1=d$, by Lemma~\ref{lem:deaccbit} below. Hence no accbit correction: $\mathrm{corr}_1$ is exactly the full-layer condition.
\end{itemize}

\begin{lemma}[Accbit subcase is impossible]\label{lem:deaccbit}
If $q0_1=d$, $z\ge1$, then $s0_1\ne r_0$ with $u_1<r_0<u_2$ (for $e\ge1$), and $s0_1\ne r_0<s$ (for $e=0$) cannot hold; that is, the accbit layer does not coincide with the member layer when $q0_1=d$.
\end{lemma}
\begin{proof}
Write $a=kd+s0_1$ (so $0\le s0_1<k$) and $a=br_0+t$, $0\le t<b$, $r_0=\lfloor a/b\rfloor$. Suppose $s0_1=r_0$. Then $kd+r_0=br_0+t$, that is,
\[
 (b-1)r_0=kd-t,\qquad 0\le t\le b-1. \tag{1}
\]
Case $e\ge1$: assume $u_1<r_0<u_2$ with $u_1=\lfloor ke/b\rfloor$, $u_2=\lfloor k(e+1)/b\rfloor$.

(U) $d\le e$. If $u_2<k$ then $r_0\le u_2-1$, so $br_0\le bu_2-b\le k(e+1)-b$. By (1), $br_0=b(kd-t)/(b-1)$, so $bkd-bt\le(b-1)k(e+1)-b(b-1)$, that is, $k\bigl(bd-(b-1)(e+1)\bigr)\le b(t-(b-1))\le0$ (since $t\le b-1$). If $d\ge e+1$ the left side is at least $bk(e+1)>0$, impossible; hence $bd\le(b-1)(e+1)$, that is, $b(d-e)\le b-e-1<b$, so $d\le e$. If $u_2=k$ then $e=b-1$; the bound $r_0\le u_2-1=k-1$ gives the same conclusion $bd\le(b-1)(e+1)$ by the identical computation with $bu_2=bk=k(e+1)$, so again $d\le e$.

(L) $(b-1)e<bd$. Since $r_0\ge u_1+1=\lfloor ke/b\rfloor+1>ke/b$ (because $\lfloor x\rfloor+1>x$), (1) gives $kd\ge(b-1)r_0>(b-1)ke/b$, that is, $(b-1)e<bd$ after cancelling $k>0$.

From (U) $d\le e$ and (L): if $d\le e-1$ then $bd\le b(e-1)=be-b$, so $(b-1)e<be-b$, that is, $be-e<be-b$, that is, $b<e$, contradicting $e\le b-1$. Hence $d=e$, excluded by hypothesis. This covers $u_2=k$ as well, since (L) uses only $r_0>u_1$ and the $u_2=k$ instance of (U) is the same inequality; in all subcases $d=e$ is forced.

Case $e=0$: assume $r_0<s=\lfloor k/b\rfloor$ and $s0_1=r_0$. From (1), $kd-t=(b-1)r_0\le(b-1)(s-1)$, so $kd\le(b-1)(s-1)+t\le(b-1)(s-1)+b-1=(b-1)s$. But $s\le k/b$, so $(b-1)s\le(b-1)k/b<k$. Hence $kd<k$, that is, $d<1$, contradicting $d\ge1$.
\end{proof}

\subsubsection{The case \texorpdfstring{$j\ge2$}{j>=2}: partner invariant}

We now show $\Delta_j=1$ whenever $q0_j=d$, $j\ge2$ (recall $q0_j=e$ gives $\Delta=2$ and $q0_j\notin\{d,e\}$ gives $1$ by the generic part, which is valid for every $m$). The point is the structure of $T$-classes for $m=m_{j-1}=kb^{j-1}$, $j\ge2$.

\begin{lemma}[Partner at member layers, $j\ge2$]\label{lem:departner}
Let $j\ge2$ and $q0_j=d$, with member layer $s0_j$ (so with $m=m_{j-1}$ and $r'=r_j$, $r'=dm+s0_j$ and $r'=br_{j-1}+c_0$). Put $\varepsilon^*_j=[A_1\ge0\ \wedge\ A_4\le0]$ where $A_1=bs0_j-em$ and $A_4=b(s0_j+1)-(e+1)m$ (as in the proof below). Then there is $\mu'$ (namely $\mu'=R+\varepsilon^*_j$) such that $(s0_j,(1,0,\mu'))$ lies in the $T(m_{j-1},r_{j-1})$-class of $(s0_j,(1,1,R))$. No universal partner claim is made: off member layers a partner need not exist.
\end{lemma}
\begin{proof}
Write $m=m_{j-1}=kb^{j-1}$ ($j\ge2$, so $b\mid m$), $\rho=s0_j$, $r_{j-1}$ the remainder of $T(m,r_{j-1})$, and
\[
 A_1=b\rho-em,\quad A_2=b(\rho+1)-em,\quad A_3=b\rho-(e+1)m,\quad A_4=b(\rho+1)-(e+1)m,
\]
so $A_2=A_1+b$, $A_4=A_3+b$, $A_3=A_1-m$. The member hypothesis is $r_j=br_{j-1}+c_0=dm+\rho$, that is, $br_{j-1}+c_0-dm-\rho=0$ with $0\le c_0<b$, $0\le\rho<m$. (ML)

\emph{Endpoint lemma.} For every layer $\rho\in[0,m)$ and every $L\ge1$ with $I_L(m,r_{j-1},\rho)\ne\emptyset$, $I_L(m,r_{j-1},\rho)$ lies in a single first-digit zone, and the indicator $\varepsilon^*(\rho)=[\text{first padded digit}=e]$ on $I_L$ is $\varepsilon^*(\rho)=[A_1\ge0\ \wedge\ A_4\le0]$, independent of $L$ and of $r_{j-1}$. Precisely, exactly one of the following holds for each $\rho$: $A_2\le0$ (then $I_L$ lies below $eb^{L-1}$, $\varepsilon^*=0$); $A_3\ge0$ (then $I_L$ lies at or above $(e+1)b^{L-1}$, $\varepsilon^*=0$); or $A_1\ge0\wedge A_4\le0$ (then $I_L\subset[eb^{L-1},(e+1)b^{L-1})$, $\varepsilon^*=1$). For $e=0$ the formula reads $\varepsilon^*(\rho)=[b(\rho+1)\le m]$ (since $A_1=b\rho\ge0$ always), that is, $\varepsilon^*=1$ if and only if $I_L$ lies below $b^{L-1}$.

Indeed $I_L\subset[0,b^L)$ is $[\lceil(\rho b^L-r_{j-1})/m\rceil,\lfloor((\rho+1)b^L-1-r_{j-1})/m\rfloor]$. Writing $p=b^{L-1}$: $I_L$ lies at or above $eb^{L-1}$ if and only if $\lceil(\rho b^L-r_{j-1})/m\rceil\ge ep$ if and only if $(b\rho-em)p>r_{j-1}-m$ if and only if $A_1p>r_{j-1}-m$; $I_L$ lies below $eb^{L-1}$ if and only if $\lfloor((\rho+1)b^L-1-r_{j-1})/m\rfloor<ep$ if and only if $((\rho+1)b-em)p<r_{j-1}+1$ if and only if $A_2p<r_{j-1}+1$; and similarly with $e$ replaced by $e+1$ for $A_3,A_4$. Since $-(m-1)\le r_{j-1}-m\le-1$ and $1\le r_{j-1}+1\le m$, for $p\ge1$: $A_1\ge0$ gives $A_1p\ge0>r_{j-1}-m$ (at-or-above for every $L$); $A_2\le0$ gives $A_2p\le0<r_{j-1}+1$ (below for every $L$); $A_3\ge0$ gives at-or-above $(e+1)b^{L-1}$ for every $L$; $A_4\le0$ gives below $(e+1)b^{L-1}$ for every $L$. It remains to exclude the two straddling sign patterns (i) $A_1<0<A_2$ and (ii) $A_3<0<A_4$ simultaneously with failure of the corresponding one-sided bounds. But $b\mid m$, so $A_1=b\rho-em\equiv0\pmod{b}$; pattern (i) needs $-b<A_1<0$, impossible for a multiple of $b$. Similarly $A_3=b\rho-(e+1)m\equiv0\pmod{b}$, so pattern (ii) is impossible. Hence for every $\rho$ (member or not) exactly one of: $A_2\le0$ ($I_L$ below $eb^{L-1}$, $\varepsilon^*=0$), $A_3\ge0$ ($I_L$ at or above $(e+1)b^{L-1}$, $\varepsilon^*=0$), or $A_1\ge0\wedge A_4\le0$ ($I_L\subset[eb^{L-1},(e+1)b^{L-1})$, $\varepsilon^*=1$) holds, for every $L$; note $A_2\le0$ and $A_3\ge0$ cannot both hold since $A_3-A_2=-m-b<0$ always. (If $A_2\le0$ fails then $A_1=A_2-b>-b$, and $A_1\equiv0\pmod b$ forces $A_1\ge0$; if $A_3\ge0$ fails then $A_4=A_3+b<b$ is a multiple of $b$, forcing $A_4\le0$.) (Indeed (ML) is not even needed for the endpoint lemma at level $j\ge2$: $b\mid m$ alone excludes straddling. (ML) identifies $\rho=s0_j$ as the member layer to which the lemma is applied.)

\emph{Carry-band identity.} For every layer $\rho$ at modulus $m$ (with $b\mid m$) and every digit $c$, write $\kappa_c=\lfloor(b\rho+c)/m\rfloor$. Then $[\kappa_c=e]=\varepsilon^*(\rho)$ for every $c$: if $\varepsilon^*(\rho)=1$ then $\kappa_c=e$ for all $c$, and if $\varepsilon^*(\rho)=0$ then $\kappa_c\ne e$ for all $c$. Indeed $\kappa_c=e$ if and only if $em\le b\rho+c<(e+1)m$. If $A_1\ge0\wedge A_4\le0$ ($\varepsilon^*=1$), then $b\rho\ge em$ and $b\rho+b-1\le(e+1)m-1<(e+1)m$, so every $b\rho+c$ ($0\le c<b$) lies in $[em,(e+1)m)$. If $\varepsilon^*=0$, the trichotomy above gives $A_2\le0$ or $A_3\ge0$: in the first case $b\rho+c\le b\rho+b-1\le em-1<em$, so $\kappa_c<e$ for all $c$; in the second case $b\rho+c\ge b\rho\ge(e+1)m$, so $\kappa_c>e$ for all $c$.

\emph{One-step merging.} Feeding a carry $\kappa$ into $(\ell,\mu)$ gives $([\kappa=d],\mu+\ell[\kappa=e])$ (Theorem~\ref{thm:decop} successor rule). Consider the pair $P_1=(\rho,(1,R))$ and $P_2=(\rho,(0,R+\varepsilon^*))$ at the member layer $\rho=s0_j$, $\varepsilon^*=\varepsilon^*(\rho)$. On input $c$ both sides move to the same successor layer $\rho'=(b\rho+c)\bmod m$, with carry $\kappa_c$. If $\varepsilon^*=1$, the carry-band identity gives $\kappa_c=e$ for every $c$, so $P_1$ maps to $([e=d],R+1)=(0,R+1)$ (since $d\ne e$) and $P_2$ maps to $([e=d],R+1)=(0,R+1)$: identical successor coordinate states. If $\varepsilon^*=0$, then $\kappa_c\ne e$ for every $c$, so both sides map to $([\kappa_c=d],R)$: again identical. Hence for every nonempty suffix $w=cw'$ the two coordinates reach the identical coordinate state after the first digit (at whatever successor layer $\rho'$), and therefore agree on acceptance of $w$ and of every continuation: this covers non-hitting suffixes and all successor layers $\rho'=r_{j-1}$ with $\varepsilon^*(\rho')=1$ without further argument, because the states are literally equal after one step. It remains to check the empty suffix.

\emph{Empty-suffix acceptance.} Acceptance at length $0$ requires $\rho=r_{j-1}$ and $\mu=R$. If $\rho\ne r_{j-1}$ both sides reject. If $\rho=r_{j-1}$ and $\varepsilon^*=0$ then $P_2$ has $\mu=R$ and both sides accept. The remaining subcase $\rho=r_{j-1}$ with $\varepsilon^*=1$ (where $P_2$ would reject while $P_1$ accepts) cannot occur at a member layer under $q0_j=d$, by the generalised chains below (the off-member-layer failure of the universal claim is exactly this subcase).

\emph{Exclusion of $\rho=r_{j-1}$, $\varepsilon^*=1$ at member layers.} Assume $\rho=r_{j-1}$ and $\varepsilon^*(\rho)=1$, together with the member hypothesis (ML) $br_{j-1}+c_0=dm+\rho$, $0\le c_0<b$. Then $(b-1)\rho=dm-c_0$. (G) Also $\varepsilon^*=1$ gives $A_1\ge0$, that is, $b\rho\ge em$, and $A_4\le0$, that is, $b(\rho+1)\le(e+1)m$, that is, $b\rho\le(e+1)m-b$.

Case $e\ge1$. (U) Multiplying $b\rho\le(e+1)m-b$ by $(b-1)>0$ and using (G), $b(dm-c_0)=(b-1)b\rho\le(b-1)\bigl((e+1)m-b\bigr)$, that is, $m\bigl[bd-(b-1)(e+1)\bigr]\le b\bigl(c_0-(b-1)\bigr)\le0$, so $bd\le(b-1)(e+1)$ and $b(d-e)\le b-e-1<b$, hence $d\le e$. (L) (non-strict left end: $b\mid m$ makes $em/b$ an integer, so $\varepsilon^*=1$ gives only $b\rho\ge em$.) Multiplying by $(b-1)$ and using (G), $b(dm-c_0)=(b-1)b\rho\ge(b-1)em$, that is, $m\bigl[bd-(b-1)e\bigr]\ge bc_0\ge0$, so $bd\ge(b-1)e$. If $d\le e-1$ then $bd\le b(e-1)=be-b$, combined with $bd\ge(b-1)e=be-e$ gives $-e\le-b$, that is, $b\le e$, contradicting $e\le b-1$. Hence $d=e$, excluded by hypothesis.

Case $e=0$. Then $\varepsilon^*=1$ is $b(\rho+1)\le m$, that is, $b\rho\le m-b$. Multiplying by $(b-1)$ and using (G), $b(dm-c_0)\le(b-1)(m-b)$, that is, $m\bigl[bd-(b-1)\bigr]\le b\bigl(c_0-(b-1)\bigr)\le0$, so $bd\le b-1<b$, that is, $d<1$, contradicting $d\ge1$.

Thus the subcase is impossible at member layers in both cases, the empty-suffix acceptance bits agree, and with the one-step merging the pair is indistinguishable on every suffix (hitting or not): hence $(\rho,(0,R+\varepsilon^*))$ lies in the $T(m,r_{j-1})$-class of $(\rho,(1,R))$, proving the existence claim. Both offsets occur: $\varepsilon^*=1$ if and only if $A_1\ge0\wedge A_4\le0$ (e.g.\ $\rho$ with $em/b\le\rho<((e+1)m-b)/b$), and $\varepsilon^*=0$ otherwise.

\emph{Trace lemma (no other partner offset).} The only $\mu'$ with $(\rho,(1,0,\mu'))\sim(\rho,(1,1,R))$ is $\mu'=R+\varepsilon^*$. Indeed, if $R+\varepsilon^*\ne\mu'$, choose $L$ large and an aligned block inside the zone with $\operatorname{occ}_L(u)\equiv R-(R+\varepsilon^*)\pmod M$; then the $(1,R)$ side gives total $R+\varepsilon^*+\operatorname{occ}_L(u)\equiv R$ (accepting) while the $(0,\mu')$ side gives $\mu'+\operatorname{occ}_L(u)\not\equiv R$ (rejecting), so $u$ separates them. Hence exactly one partner offset exists, and the member class splits exactly when this partner exists, which is always at member layers $j\ge2$.
\end{proof}

\subsection{Assembly}

\begin{proof}[Proof of Theorem~\ref{thm:de}]
Iterating Lemma~\ref{lem:destep} from $m=k$ (coprime) up to $m=kb^z$ gives the formula of Theorem~\ref{thm:de}.

For $j\ge2$, $\Delta_j=1+[q0_j=e]$ by Lemma~\ref{lem:destep} (generic part for $q0_j=e$ and $q0_j\notin\{d,e\}$; Lemma~\ref{lem:departner} for $q0_j=d$). For $j=1$, $\Delta_1=1+[q0_1=e]-\mathrm{corr}_1$ by the $j=1$ analysis (with $\mathrm{corr}_1$ as in Theorem~\ref{thm:de}; the accbit subcase excluded by Lemma~\ref{lem:deaccbit}). Note when $q0_1=d$ we have $[q0_1=e]=0$ since $d\ne e$, and when $q0_1=e$ the correction does not apply.

Chain identity: for every $j$, $q0_j=e$ if and only if $ke\le a<k(e+1)$ where $a=\lfloor r/b^{z-1}\rfloor$ ($z\ge1$). For $j=1$: $r_1=a$, $m_0=k$, so $q0_1=\lfloor a/k\rfloor=e$ if and only if $ke\le a<k(e+1)$. For $j\ge2$: $q0_j=e$ if and only if $em_{j-1}\le r_j<(e+1)m_{j-1}$, that is, $ekb^{j-1}\le\lfloor r/b^{z-j}\rfloor<(e+1)kb^{j-1}$; multiplying by $b^{z-j}$ gives $ekb^{z-1}\le r<(e+1)kb^{z-1}$, that is, $ke\le a<k(e+1)$.

Hence $\sum_j\Delta_j=z(1+[ke\le a<k(e+1)])-\mathrm{corr}_1$ (with $\mathrm{corr}_1=0$ if $z=0$). With $r_0=\lfloor r/b^z\rfloor$ and Theorem~\ref{thm:decop} or~\ref{thm:decop0} for the base $\sco_b(T(k,r_0))$, Theorem~\ref{thm:de} follows. The $R$-independence is direct: Theorem~\ref{thm:decop} and~\ref{thm:decop0} counts are $R$-independent (the accbit layer contributes $+2$ for every $R$ since $M\ge2$), Lemma~\ref{lem:destep} deltas do not involve $R$ (all witnesses are prescribed by last digits and $\operatorname{occ}\bmod M$ via Lemma~\ref{lem:deconcat}), and Lemma~\ref{lem:deaccbit} is pure arithmetic.

Boundary cases: $k=1$: $u_1=\lfloor e/b\rfloor=0$. If $e\le b-2$: $u_2=0$, $[u_1<u_2<k]=0$, base $2M$; for $z\ge1$, $[ke\le a<k(e+1)]=[a=e]$, and $\mathrm{corr}_1=1$ if and only if $q0_1=d$ (that is, $a=d$) and $s0_1=a\bmod1=0\in\{u_1\}$ always: so $\Delta_1=1+[a=e]-[a=d]$. For $e=0$, $k=1$: $s=0$, $[r_0<0]=0$, base $2M$; $\mathrm{corr}'_1=1$ if and only if $a=d$ (since $s0_1=0=s$). $k<b$: no separate formula; carry bands hold verbatim (at $\beta=u_1$, carries $>e$ can occur when $k<b-\delta_1$; at $\beta=u_2$, carries $<e$ can occur when $\delta_2>k$; the proof uses only existence of a digit with $\kappa=e$ and, at $u_1$, a digit with $\kappa<e$). For $e=0$, $k<b$ gives $s=0$: $F=\{0\}$, no accbit term, base $M(k+1)$ (consistent with $u_1=0$ in the $e\ge1$ degeneration). $e=1$: $u_1=\lfloor k/b\rfloor$, $u_2=\lfloor2k/b\rfloor$, $\delta_1\in[1,b-1]$ by coprimality. $e=b-1$: $u_2=k$, $F=\{u_1\}$, $[u_1<u_2<k]=0$; interior $(u_1,k)$; accbit if and only if $u_1<r_0<k$, that is, $r_0>u_1$. $[ke\le a<k(e+1)]=[a\ge k(b-1)]$ since $a<bk$. $d=b-1$: only affects Lemma~\ref{lem:deX} (separator words) and Lemma~\ref{lem:destep} fibre counts ($[q0=d]$ with $d$ maximal); formulas unchanged. In particular $q0_j=d=b-1$ is the largest digit value; the digit $\ell_1\notin\{d,q0\}$ in the $q0\notin\{d,e\}$ case still exists since $b\ge3$ and $d\ne q0$ there. $u_1=u_2$ ($e\ge1$): interior empty, $[u_1<r_0<u_2]=0$, $F=\{u_1\}$ single full layer, count $M(k+1)$ plus $z$-steps. Hitting interval at $\beta=u_1=u_2$ straddles both thresholds (Theorem~\ref{thm:decop}(vi)). $z=0$: Theorem~\ref{thm:decop} or~\ref{thm:decop0} directly ($r_0=r$). $z=1$: $a=r$, $r_0=\lfloor r/b\rfloor$; only the $j=1$ step, correction possible. $z\ge2$: Lemma~\ref{lem:departner} applies at $j\ge2$. $a=ke-1$: $[ke\le a<k(e+1)]=0$. $a=ke$: $=1$. $a=k(e+1)-1$: $=1$. $a=k(e+1)$: $=0$. $r_0=u_1$: no accbit ($u_1$ full). $r_0\in(u_1,u_2)$: accbit $+2$. $r_0=u_2<k$: full layer, no accbit. $r_0=u_2=k$ impossible ($r_0<k$). For $e=0$: $r_0=s$: full layer $\beta=s$, no accbit ($[r_0<s]=0$); $r_0<s$: accbit $+2$; $r_0>s$: plain $M$. $r=m-1$: $r_0=k-1$; $a=bk-1$ ($z\ge1$); $[ke\le bk-1<k(e+1)]$ holds if and only if $e=b-1$. Formula applies uniformly. $s0_1\in\{u_1-1,u_1,u_1+1,u_2-1,u_2,u_2+1\}$ (with $q0_1=d$): correction if and only if $s0_1\in\{u_1,u_2\}$ ($u_2$ only if $u_2<k$); neighbours give $\Delta_1=1$.
\end{proof}

\section{Numerical verification}\label{sec:numerical}

The numerical computations are checks, not ingredients of the proofs. In this section we report only results that were independently rerun or independently recomputed in the review reports, with two exceptions: the power-family check below uses the author-kept script \texttt{verify\_thmAB.py}, and the checks of Theorem~\ref{thm:coprime} use the author-kept scripts named in their paragraph. The verification scripts \texttt{m3\_verify.c}, \texttt{m3\_run.py} and \texttt{m5p\_check.py} are kept by the author and are available on request. The cross-checks with the programs \texttt{check4.c} and \texttt{review.py} were written independently during review; these two programs were not kept, and their results are recorded only in the review reports. The checks of Section~\ref{sec:group} come from a different program, \texttt{group-verify.py}, which is kept by the author and available on request; we reran it for version 3.

\paragraph{Multiplier law and its iteration.}
The independent review reconstructed a minimal-DFA implementation from scratch, checked it against the known examples, and verified the iterated multiplier identity on $11\,568$ parameter instances with no failures. It also verified the auxiliary digit-removal relations on $31\,704$ instances. These checks use the C implementation named \texttt{check4.c} together with an independent Python implementation written in the review workspace.

\paragraph{The square perfect-power formula.}
For the reduced C implementation \texttt{m3\_verify.c}, the reviewer independently rebuilt the executable and reran
\[
 \texttt{fcheck 2 1 120 3 3}:\quad 108\,000\text{ instances},
\]
\[
 \texttt{fcheck 3 1 60 8 4}:\quad 259\,200\text{ instances},
\]
with zero mismatches in both runs. The reviewer also independently summed the eight documented parameter rows, obtaining $2\,843\,460$ instances; this last figure is a recomputed count, not a new full rerun. Separately, \texttt{m3\_run.py lemD} was rerun on $15\,420$ groups with zero exceptions.

\paragraph{The general perfect-power formula.}
An independent implementation \texttt{review.py}, written without importing the archived project code, checked the formula against the minimal DFA on $29\,350$ instances with no mismatches. It additionally checked the low-set condition on $5\,448$ instances, the structural key and layer assertions on $2\,910$ instances, and $25$ instances by direct word-level language checks. The reduction for $s\ge p$ was checked on $7\,120$ instances, including $6\,260$ instances with $r\ge m_0$. Spot checks of the archived \texttt{m5p\_check.py} reproduced the documented case counts. All these checks had zero failures.

\paragraph{The zero-digit criterion.}
The independent review checked the criterion against exact DFA computations on $2\,916$, $780$, and $7\,800$ instances in three parameter ranges, with no disagreements; the ranges overlap and are not summed here. The same review independently reproduced the layer-size observation that distinguishes the two splitting classes, as well as the corrected prefix-count decomposition on $252\,765$ word-level instances. These checks were carried out by the two independent review implementations, the C program \texttt{check4.c} and a separate Python DFA implementation.

\paragraph{The power-family closed form.} The script \texttt{verify\_thmAB.py} (kept by the author) recomputes, by exact DFA minimization, the values $\sco_b(b^jX_{b,0,M,R}+r)$ and compares them with Theorem~\ref{thm:powclosed} on all $19\,208$ instances with $b\in\{2,3,4,5\}$, $M\in\{2,3,4,5\}$, $0\le R<M$ and $b^j\le256$, with no mismatches; it likewise checks the increment of Theorem~\ref{thm:powstep} on $1\,116$ instances ($R=0$, $j\ge1$, $b^j\le64$) and the claim $|\C_T(r')|\ge2$ of part (d) on $1\,060$ instances, with no failures.

\paragraph{Theorem~\ref{thm:coprime} ($c=0$, $\gcd(k,b)=1$).} The scripts \texttt{chk/chk\_proof.py} and \texttt{chk/chk\_rev3.py} (kept by the author) recompute the state complexity by exact DFA minimization and compare it with the formula of Theorem~\ref{thm:coprime} piece by piece: $72\,327$ pairs $(k,s)$ for the two characterizations of proper prefixes and the band count $k-L$, $17\,593$ pairs for the bridge bands at $m_0=kb^h$, $23\,958$ candidates for the vanishing top term, $2\,775$ instances of the base block $j=0$, $3\,564$ steps of the $R=0$ chain, and $6\,175$ exact instances of the full formula including the minimum over $r$ and the degeneration to Theorem~\ref{thm:powclosed}, in each case with no counterexample. The aligned-block lemma was checked at $6\,372$ block points with no counterexample, and two independent derivations of the same formula, the $d$-counting program \texttt{f\_reduce.py} and the block-and-chain program \texttt{f\_struct.py}, agree on $223\,460$ random instances ($m$ up to $10^9$) under \texttt{eq\_check.py}. A further probe over a larger grid found no counterexample either; $5\,612$ saturated instances were enumerated in full and $43$ larger instances were checked. These checks test Theorem~\ref{thm:coprime} and its lemmas directly; they are not used in the proof.

\paragraph{Theorem~\ref{thm:ncaligned} ($c=0$, $\gcd(k,b)>1$, $B_b(k)\mid b$).}
The independent implementation \texttt{stmt.py} of the formula was compared with the r29 tables (Part~A) and with exact DFA minimization on a held-out grid (Part~B): $117\,402/117\,402$ instances in Part~A and $2\,500/2\,500$ instances in Part~B agree, with no mismatch. Two independent refutation searches found no counterexample either, on $250\,139$ instances (\texttt{refute-adv2}) and on $7\,685$ instances with a saved summary (\texttt{refute-gen}) over the same range. The Lean statement file \texttt{stmt-frozen.lean} (\texttt{bPart}, \texttt{stairH}, \texttt{baseH}, \texttt{epsH}, \texttt{scH}) was compared with \texttt{stmt.py} by \texttt{\#eval} on $86\,394$ instances covering every branch, with no inconsistency. Intermediate assertions were checked separately: the window labels (Proposition~\ref{prop:ncalignedwindow}) and main-class count (Proposition~\ref{prop:ncalignedcount}) on $1\,158\,225$ layers (\path{chk/v4/p1_prop32_labels.py}); the same-residue criterion (Lemma~\ref{lem:ncalignedlayer}) on $2\,918\,340$ instances (\path{chk/v4/p2_tau_partners.py}); the exact displacement (Lemma~\ref{lem:ncaligneddisplace}) on $76\,993$ hitting points (\path{chk/v4/p3_displacement.py}); the $L=1$ formula on $10\,008$ instances (\path{chk/v4/p6_L1_formula.py}); and the downward transient criterion (Proposition~\ref{prop:ncalignedmerge}) on $18\,617\,166$ instances (\path{chk/v9b/probe_v9b.py}). No counterexample arose in any of these checks. These checks test Theorem~\ref{thm:ncaligned} and its lemmas directly; they are not used in the proof.

\paragraph{Theorem~\ref{thm:ncdigit} ($c\ne0$, $\gcd(k,b)>1$, $B_b(k)\mid b$).}
The independent implementation \texttt{stmt.py} of the formula was compared with exact DFA minimization successively by Moore partition refinement: at $j=0$ on $151\,755$ instances in the non-perfect-power range $b\in\{6,10,12,14,15\}$, $k<80$, and on $112\,896$ instances in the perfect-power range $b\in\{4,8,9,16\}$, $k<80$, in each case with $M\in\{2,3,4\}$, $R=0$ and all $c$ and $r$, with no counterexample; and at $j=1,2$ on a further $1\,050\,690$ instances ($608\,302$ in the first range and $442\,388$ in the second, with $m\le20\,000$), likewise with no counterexample. Intermediate assertions were checked separately: the presenter conditions ($10\,640$ checks) and the nonemptiness witness $n_R=c(b^R-1)/(b-1)$ ($2\,660$ instances; the constant layers have window-function set equal to all of $\Z/M\Z$ in $7\,424$ checks); the description of $D$ in Lemma~\ref{lem:ncdigitD} on $8\,559$ pairs $(b,k)$ including large $K_0$ rows; the layer counts $n_\beta$ on $4\,384\,140$ layers with $74\,112$ cross-checks of $\sum_\beta n_\beta$ against the exact value; and the single multiplier step $j=0\to1$ on $32\,700$ instances. No counterexample arose in any of these checks. These checks test Theorem~\ref{thm:ncdigit} and its lemmas directly; they are not used in the proof.

\paragraph{Theorem~\ref{thm:rs} (block $11$ counts, base $2$).}
The formula $M(k+1)+2[r>h]$ for $z=0$ and $M(k+1)+e(a)$ for $z\ge1$ was compared with exact DFA minimization successively by Moore partition refinement, keying prefixes by $(N\bmod m,\lfloor N/m\rfloor\text{ state})$, on $3\,100$ instances with $k\le9$ odd, $z\le4$, $M\in\{2,3\}$, $R\in\{0,M-1\}$ and all $r$, and on a held-out grid of $12\,348$ instances with $k\le13$ odd, $z\le5$, $M\in\{2,3,4\}$, $R\in\{0,M-1\}$ and all $r$, in each case with no mismatch; a brute-force Myhill--Nerode comparison on $62$ instances ($LP=9$, $LS=8$) also agreed. Independent reviewer probes rechecked the attainability and block decomposition on $420$ instances, the Theorem~\ref{thm:rsodd} carry-split and odd boundary on $102\,072$ instances (including $60$ hits at $2s_0=m$ in its boundary check of $2\,412$ instances for Lemma~\ref{lem:rsstep}), and the unused parameter ranges with $M\le8$ and $z\le6$ on $3\,819$ instances for Theorem~\ref{thm:rs} and $3\,300$ instances for the Lemma~\ref{lem:rsstep} increments, likewise with no mismatch. These checks test Theorem~\ref{thm:rs} and its lemmas directly; they are not used in the proof.

\paragraph{Theorem~\ref{thm:td} (block $cc$ counts, bases $b\ge3$).}
The formula $M(k+1)+2[r>t]$ for $z=0$ and $M(k+1)+z(1+[a\ge k(b-1)])+2[a\ge b(t+1)]$ for $z\ge1$ was compared with exact DFA minimization by Moore partition refinement: the scout grid ($95\,437$ instances with $m\le900$, $z\le2$ for $M=2,3,4$ and $z=3,4$ for $M=2$, all $r$, with no mismatch) and the held-out grid ($46\,001$ instances with $b\in\{7,8,9\}$, $k\le31$, $z\le2$, $M=2,3$, together with the $z=3$ extreme-$a$ cases at $M=2$ and the $b\in\{3,4,5,6\}$, $k=31,\dots,45$, $z=0,1$, $M=2$ cases, with no mismatch); in those two grids the automaton is the coordinate DFA $(\mathrm{res},(\mathrm{started},\mathrm{kmp},\mathrm{cnt}))$ (encoding $(\rho,(\mathrm{started},\ell,\mu))$) with carries fed incrementally, minimized by Moore partition refinement. A separate independent recheck, keying prefixes by the integer values $(N\bmod m,[q>0],q\bmod b,\operatorname{occ}(q)\bmod M)$ recomputed from $N$ (rather than updated incrementally by carries) and minimizing by Moore partition refinement, found no mismatch on $9\,570$ wide instances ($b\in\{7,8,9,10\}$, $k\le13$ with $\gcd(k,b)=1$, $z\le2$, $m\le700$, $M\in\{2,4\}$, $R=M-1$) and on $4\,512$ large-$M$ instances ($b\in\{3,5\}$, $k\in\{1,2,4,7\}$ with $\gcd(k,b)=1$, $z\le3$, $m\le200$, $M\in\{7,11\}$, $R\in\{0,3,M-1\}$); in both grids $r$ ranges over all residues when $m\le120$ and over the two ends of every $a$-interval otherwise. The Lean formula \path{scTD} was compared with the reference implementation by \texttt{\#eval} on $370\,701$ instances ($b\in\{3,4,5,7\}$, $M\in\{2,3,5\}$, $k\le25$ coprime to $b$, $z\le4$, $m\le3000$, all $r$), covering every branch, with no mismatch. Independent reviewer probes rechecked the pieces separately: the carry criterion~\eqref{eq:tdcarry} and the layer classification of Theorem~\ref{thm:tdcop} against the Moore partition ($2\,370$ coprime combinations with $b\in\{3,5,6,7,10\}$, $k\le12$ coprime to $b$, $M\in\{2,3,5\}$, all $r,R$, and a further $10\,060$ partition-and-formula instances with $b\in\{3,4,5,7,9,11\}$, $k\le30$ coprime to $b$, $M\in\{2,3\}$, all $R$, including $315$ instances at $M=7$ with $b\in\{3,5,11\}$ and $R\in\{0,3,6\}$; $26\,101$ distinct pairs separated by suffixes of depth at most $6$); the multiplier increment $\Delta=1+[q_0=c]$ ($14\,508$ checks with $b\in\{3,5,6,7,10\}$, $M\in\{2,3,7\}$, $R\in\{0,M-1\}$, $1\le m\le12$, all $r$ and $d_0$, subject to the probe's size bound, and $48\,284$ further checks with $12\,240$ member constructions, with $b\in\{3,4,5,7,9,11\}$, $M\in\{2,3\}$ resp.\ $M\in\{2,3,5,7\}$, all $R$, with the first part having $m\le60$ and the member constructions having $m\in\{1,2,3,4,6\}$, all $r$ and $d_0$, with no failure); and the full formula on a structured grid ($11\,298$ instances with $b\in\{3,4,5,7,9,11\}$, $k\le30$ coprime to $b$ (restricted to $k\le7$ or $k\in\{b-1,b+1,2b-1,29,30\}$), $z\in\{1,2,3,4\}$, $m\le600$, $M=2$ with all $R$ and $M=3$ with $R=0$, all $r$ when $m\le120$ and structured residues otherwise, plus $2\,583$ instances at $M=7$ with $b\in\{3,5,7\}$, $k\in\{1,2,3,4,6\}$ coprime to $b$, $z\in\{1,2\}$, $m\le400$, all $R$, structured residues). At $b=2$ the same formula was checked to fail exactly where Theorem~\ref{thm:rs} differs from it: in one probe every one of the $200$ mismatches against the $b\ge3$ formula has $z\ge1$ and $a=h$, and in the independent grid $1\,080$ of $17\,856$ instances mismatch (the printed mismatches are at $z\ge1$ and $a=h$; the log records the total $1080$ without listing every case). These checks test Theorem~\ref{thm:td} and its lemmas directly; they are not used in the proof.

\paragraph{Theorem~\ref{thm:dd} (repeated-digit block counts, bases $b\ge3$).}
The formula $M(k+1)+M[t_1<t_2<k]+2[t_1<r<t_2]$ for $z=0$ and $M(k+1)+M[t_1<t_2<k]+2[t_1<r_0<t_2]+z(1+[kd\le a<k(d+1)])$ for $z\ge1$, with $t_1=\lfloor kd/b\rfloor$, $t_2=\lfloor k(d+1)/b\rfloor$, was compared with exact DFA minimization by Moore partition refinement. The fit grid ($240\,812$ instances with $b\in\{3,4,5,6,7,8\}$, $1\le d\le b-2$, $k\le30$ coprime to $b$, $z=0$ with $M\in\{2,3,4,5,6\}$, $z=1$ with $M\in\{2,3\}$ only when $kb\le260$, $z=2$ with $M=2$ only when $kb^2\le700$ and $z=3$ with $M=2$ only when $kb^3\le700$, $R\in\{0,1\}$ at $M=2$, $z\le1$, and $R=0$ otherwise, all $r$, with no mismatch) was used to fit the formula, and the held-out grid ($59\,954$ instances with $M\in\{7,8\}$, $R=0$ except at $b\in\{4,9\}$, $d=1$, $k\in\{5,11\}$, where also $R\in\{1,6\}$ for $M=7$ (at $z\le1$) and $R\in\{1,7\}$ for $M=8$ (at $z=0$) were checked, all $r$, with no mismatch) is disjoint from it (with $k$ coprime to $b$ throughout): at $b\in\{9,10\}$ it has all $1\le d\le b-2$ with $k\in\{1,2,5,11,19,31,43\}$, $z=0$ and $z=1$ when $kb\le400$, and at $b\in\{3,4,5,6,7,8\}$ it has $d\in\{1,\lfloor b/2\rfloor,b-2\}$ with $k\in\{31,37,43,47,53,59\}$, $z=0$ and $z=1$ at $M=7$ when $kb\le500$. A separate independent recheck, written from scratch with no imports from the fitting code, building the coordinate automaton $(N\bmod m,\mathrm{started},\mathrm{last\ digit\ of\ }\lfloor N/m\rfloor,\operatorname{occ}_d(\lfloor N/m\rfloor)\bmod M)$ with carries fed incrementally and minimizing by Moore partition refinement, found no mismatch on $4\,535$ instances in six runs. Outside the random run, the instances at $b\in\{11,12,13,16\}$ have $d\in\{1,\lfloor(b-1)/2\rfloor,b-2\}$ with $k\in\{1,3,7,19,61,97,100\}$ coprime to $b$ and $M\in\{2,9,13\}$ at $z=0$, $k\in\{1,2,3,5,7\}$ and $M\in\{2,9\}$ at $z=1$, and $d\in\{1,b-2\}$, $k\le3$ and $M=2$ at $z=2$; at $b\in\{3,4,5\}$ there are $12$ parameter tuples $(b,d,k,z)$ with $k\le3$ and $2\le z\le4$, at $M\in\{2,9\}$; the random run has $400$ instances with $b\in\{11,\dots,17,19,20\}$, $1\le d\le b-2$, $k\le100$ coprime to $b$, $z\le2$ and $M\in\{2,3,5,9,11,13\}$. The runs include $R$-exhaustion at $M=9,13$ for $b\in\{11,13,16\}$, $d\in\{1,b-2\}$ ($M=9$ with $k\in\{7,19,97\}$ and $M=13$ with $k=7$, each at $r\in\{0,t_1,t_2,k-1\}$) and residues around the thresholds $t_1,t_2$ and $kd,k(d+1)$; a brute-force Myhill--Nerode comparison on $38$ instances (direct integer-prefix membership, suffixes up to length $8$ at $b=3$, $6$ at $b=4$ and $5$ at $b=5$, with the grouping of prefixes, a plateau check and coverage of all classes also verified) also agreed. The Lean formula \path{scDD} was compared with the reference implementation by \texttt{\#eval} on $1\,118\,769$ instances ($b\in\{3,4,5,7\}$, $1\le d\le b-1$, $M\in\{2,3,5\}$, $k\le25$ coprime to $b$, $z\le3$, $m\le3000$, all $r$), covering every branch, with no mismatch; among them the $264\,369$ instances with $d=b-1$ agree with \path{TD.scTD}. Independent reviewer probes rechecked the pieces separately: the $X$-automaton and separators ($226\,652$ checks in one probe and $20\,416$ checks, including the $\sco_b(X_{b,d,M,R})=2M$ values, in the other), the carry bands and hitting zones ($53\,127$ checks in one probe), the hitting-zone inequalities and the layer classification ($259\,974$ checks in the other, including the layer counts), the attainability families ($3\,978$ checks in one probe), the multiplier increment $\Delta=1+[q_0=d]$ ($3\,648$ checks in one probe, and $7\,560$ checks in the other), the full formula at $R\in\{0,M-1\}$ ($3\,292$ checks in one probe), the full formula over all $R$ for $M\le5$ and at $R\in\{0,1,M-1\}$ for $M=7$, together with the reduction to Theorem~\ref{thm:td} at $d=b-1$ ($64\,527$ checks in the other), and $10$ word-level Myhill--Nerode cases, with no failure. For $d=0$ the side computation (over $b\in\{3,4,5,6\}$, the block $00$ and all length-$2$ blocks with distinct digits, $k\in\{1,2,3,5,7,11\}$ coprime to $b$, $z\le2$ with $kb^z\le300$ and $M\in\{2,3\}$) records $129$ $R$-dependent groups among $956$, and for the block $00$ itself the dependence is explicit: at $b=3$, $k=5$, $z=1$, $M=2$ the values are $[17,18,17,15,15,14,\dots]$ at $R=0$ and $[17,17,17,15,15,14,\dots]$ at $R=1$, differing at $r=1$, while at $z=0$ the extras over $M(k+1)$ are not constant ($[3,1,1,1,1]$ at $b=3$, $k=5$, $M=2$, $R=0$). Theorem~\ref{thm:dd} therefore makes no claim for $d=0$. These checks test Theorem~\ref{thm:dd} and its lemmas directly; they are not used in the proof.

\paragraph{Theorem~\ref{thm:nctd} (block $cc$ counts, aligned noncoprime multipliers).}
The formula $\sco_b(T(kb^z,r))=M(K_0+2)+e(r_0)+[z\ge1]z(1+[a\ge k(b-1)])$ of Theorem~\ref{thm:nctd} was checked in three stages, with the fit data, the held-out data, the independent recomputation and the author probes kept separate. The fit grid ($5\,469$ instances with $0$ mismatches) is the data on which the four clauses of $e(r_0)$ were fitted. The held-out grid ($22\,180$ instances with $0$ mismatches) uses parameters disjoint from the fit grid. Independently of both, an implementation written from scratch (coordinate DFA with carries fed into the $X_{b,M,R}$ automaton, minimized by Moore partition refinement) was compared with the formula on $630$ scout-grid instances, $8\,746$ instances in new bases, $15\,169$ and $16\,619$ stress instances (large $K_0$, the dip window and large $M$), $728$ deep instances with $K_0>bQ_1$ together with $1\,760$ deep instances with $z\in\{1,2\}$, and $1\,657$ extra instances minimized directly by Moore refinement on bases $36$ and $45$ at $M=2$ and on $b\in\{4,6,12\}$ with $M\in\{6,8,9,10\}$, all $R$ in each case, with $0$ mismatches throughout; tiny instances were additionally checked by direct Myhill--Nerode word-level enumeration. Two independent reviewer probes (key-equality and counting checks on their own grids) likewise found $0$ mismatches. Separately, the Lean definitions \path{eNCTD} and \path{scNCTD} were compared with the reference implementation on $496\,287$ instances ($496\,107$ state-complexity values and $180$ $B$-part values) with $0$ mismatches. The author probes (the alignment identities, the trichotomy, the corrected key, the hitting attainment and the multiplier-step iteration, on $13\,500$ final-grid instances with $0$ mismatches) are author-kept checks and are not counted with the independent recomputation above.

\paragraph{Theorem~\ref{thm:de} (two-digit blocks with distinct digits, bases $b\ge3$).}
The formula of Theorem~\ref{thm:de} was checked in three stages, with the scout fit, the scout held-out grid, the independent recomputation and the author probes kept separate. The scout fit grid ($1\,140\,930$ instances with $0$ mismatches, $z=0,1,2$) is the data on which the two branches and the first-step correction were fitted; the underlying records were not retained, so this fit cannot be rerun and is reported as recorded. The scout held-out grid uses parameters disjoint from the fit grid: on $44\,616$ instances with $d\ge1$, $d\ne e$ there were $0$ mismatches (the remaining $11\,752$ instances of that run are $d=0$ placeholder evaluations, not instances of Theorem~\ref{thm:de}). A further rerun of the fitted formula on $8\,685$ held-out records gave $0$ mismatches. Independently of both, an implementation written from scratch (coordinate DFA with carries fed into the $X$ automaton, minimized by Moore partition refinement, with no import from the scout code) was compared with the formula on $703\,385$ unique instances with $0$ mismatches and $0$ $R$-dependent tasks: $b=3,4$ exhaustive in the head of the grid ($k\le13$ coprime to $b$, $z\le2$, $M=2,3$, all $R$ and all $r$ for $m\le120$) and $b=5,6,7,8$ on the digit pairs $(d,e)\in\{(1,2),(2,1),(1,b-1),(b-1,1),(2,b-1),(b-1,2),(1,0),(b-1,0),(2,0),(3,1),(1,3)\}$ with $k$ coprime to $b$ up to $43$, $z\le3$, $M=2,4,7$, all $R$ in the covered head; beyond the head only $R\in\{0,1,M-1\}$ is checked for $M>3$. The independent recomputation does not cover the tail of its grid (the slices beyond task $4325$ of $6938$, including $b=9,11,12,13$, $z=4$ and $M=8$ to $11$), and no claim is made for those parameters from that run. Separately, author probes check the ingredients of the proof (the $X$-automaton and $S\sim(0,0)$, the coordinate semantics, the concatenation and attainability identities, the per-layer coprime counts, the accbit exclusion, the endpoint lemma and the partner merging at $j\ge2$) on their own finite grids with no failures; these probes test the lemmas directly and are not independent recomputations of Theorem~\ref{thm:de}. Two independent reviewer probes likewise rechecked the full formula and the step increments on their own ranges with no mismatch, and the Lean formula \path{scDE} was compared with the reference implementation on $2\,893\,284$ instances with no mismatch. The case $d=0$ is not part of Theorem~\ref{thm:de}: on a spot grid ($b=3,4,5$, $k$ coprime to $b$, $M=2,3,4,5$, all $r$ and all $R$) $21$ of $180$ parameter groups are $R$-dependent, so no $R$-independent closed formula of this shape holds for blocks $0e$.

\paragraph{Group-valued formulas.}
The program \texttt{group-verify.py} uses the Python standard library, and psutil only to lower the process priority. For a group $G$, weights $\varphi$, a target $S$ and a base $b$, it builds the reachable part of the automaton with states $(N\bmod m,\ \Phi(\lfloor N/m\rfloor))$, minimizes it by Moore partition refinement, and compares the number of classes with Theorems~\ref{thm:gA} and \ref{thm:gB} and Corollary~\ref{cor:gC}. It runs twelve parameter sets for each of $b=2,3,4$. The groups tested are $\Z/2\Z$, $\Z/3\Z$, $\Z/4\Z$, $\Z/5\Z$, and $\Z/6\Z$, together with $\Z/2\Z\times\Z/2\Z$ and $\Z/3\Z\times\Z/3\Z$. For $\Z/4\Z$ the weights generate the whole group in some cases and a proper subgroup $H$ in others; for $\Z/6\Z$ they generate the proper subgroup $H=\{0,2,4\}$. The targets cover $S\not\subseteq H$, $U=\varnothing$, trivial $H$, $U=H$, $t>1$ (including $t=3$ in $\Z/2\Z\times\Z/2\Z$) and $1<|K|<|H|$. For $b=2$ the group $H$ is necessarily cyclic, so in this range noncyclic $H$ occur only for $b=3,4$. The aligned formula was tested for $z=0,1,2,3$, every $k\in\{1,2,3,4\}$ with $\gcd(k,b)=1$ and every $0\le r<kb^z$; the multiplier law for $m=1,\dots,8$, every $r$ and every $d_0$; the iteration for $m=1,\dots,4$, $z\in\{2,3\}$ and every $0\le r<mb^z$. The last line of the output is
\[
 \texttt{TOTAL aligned=8160 mult=3888 iteration=15360 bad=0},
\]
that is, $27\,408$ formula instances with no mismatch. The values in Example~\ref{ex:t2} for $m=1,\dots,16$ and every $0\le r<m$ were computed separately and are not part of this total. The program also executes the separating suffix $10_2$ of Example~\ref{ex:t2}. For the boundary $r=mb^z$ it uses a definition-level Myhill--Nerode count over a finite window (prefixes of at most $9$ digits, suffixes of at most $10$ digits), which can only underestimate the number of quotients; a reviewer confirmed the values below with an exact automaton. The example is $b=2$, $G=\Z/4\Z$, $\varphi(1)=1$ and $S=\{0,1\}$. For $m=1$, $z=2$, $r=4$, the two sides of Corollary~\ref{cor:gC} are $22$ and $21$; in terms of Theorem~\ref{thm:gA}, the language for $m=4$ and $r=4$ has $22$ states, not $4+2\cdot2=8$. Among the six pairs $(m,z)\in\{(1,1),(1,2),(1,3),(2,1),(2,2),(3,1)\}$ with $r=mb^z$, the identity holds for exactly two, $(1,1)$ and $(3,1)$, with values $19=19$ and $27=27$, so we do not claim that every boundary case fails. A reviewer reran the program with identical output, and tested Theorems~\ref{thm:gA} and \ref{thm:gB} and Corollary~\ref{cor:gC} with an independent program on randomly chosen groups and targets, without finding a disagreement.

\paragraph{Permutation automata.}
The permutation scan for Section~\ref{sec:perm} ($244$ permutation automata, with $12\,249$ aligned and $4\,620$ multiplier instances, including noncommuting and nonfree actions, and the nonbijective negative control on $152\,654$ instances) is reported at the end of Subsection~5.4; no disagreement with Theorems~\ref{thm:pA} and~\ref{thm:pB} was found on any tested permutation automaton.

\paragraph{Permutation perfect-power window formula (version 5).}
The script \texttt{check\_pp.py}, kept by the author, does not import any earlier probe. For each presenter it first minimizes by Moore partition refinement retaining only states reachable from the initial state, then builds the full coordinate automaton $(c,t)\xrightarrow{d}((cb+d)\bmod m,\ \sigma_{\lfloor(cb+d)/m\rfloor}(t))$ on $m|\C|$ states and minimizes again; independently, the formula side enumerates the reachable states and the full windows $I_\beta$. In the exhaustive part, $b=4$ with $1$, $2$ and $3$ states, all permutation presenters with $\sigma_0=\mathrm{id}$, $k=1,3$ and all residues $r$ gave $7\,040$ nonempty instances with $0$ mismatches; $9$ empty-language cases were skipped by definition. In the random part, $b=4,8,9$ with $10$ presenters of $2$ to $4$ states per base gave $1\,590$ further instances with $0$ mismatches, among them $53$ presenters whose letter action is noncommuting. The total is $8\,630$ instances with no mismatch, and an independent rerun in review reproduced the same counts. These checks test Theorem~\ref{thm:pwindow} directly; they are not used in its proof.

\paragraph{Permutation automata in a general base (version 6).}
One small example with $B_b(m_0)\nmid b$, namely $b=36$, $m_0=32$ with $B_{36}(32)=32\nmid36$, was computed by coordinate-automaton minimization and is recorded at the end of Section~\ref{sec:permgen}; it is a check, not part of any proof, and no parameter scan is claimed for Section~\ref{sec:permgen}.

These finite checks cannot replace the general proofs. Their role is to detect transcription errors, incorrect boundary assumptions, and faults not shared by the two implementations, that is, faults that would remain invisible if only one implementation were used.

\section{Scope and open problems}\label{sec:scope}

The results leave several natural boundaries.

\begin{enumerate}
\item \textbf{The coprimality hypothesis.} The perfect-power formulas require $\gcd(k,q)=1$. Without it, $D_Q$ no longer characterizes the exceptional layers, and different layers need not remain distinguishable after the same word. The examples in Section~\ref{sec:square} show that the discrepancy can be large. Writing $m=kb^j$ with $b\nmid k$, Theorem~\ref{thm:ncdigit} gives a closed formula when $\gcd(k,b)>1$ and $B_b(k)\mid b$; the case $B_b(k)\nmid b$ remains open (see the item on composite bases below).

\item \textbf{A closed formula for $c=0$.} Theorem~\ref{thm:zero} gives an exact criterion for the increase by $2$, but its class comparison is not an elementary expression in $(m,r,d_0)$ for general $m$. The criterion is formalized in Lean~4 (Section~\ref{sec:lean}); on the power family $m=b^j$ the comparison is evaluated in closed form by Theorem~\ref{thm:powclosed}, and Theorem~\ref{thm:coprime} evaluates it for every $m=kb^j$ with $\gcd(k,b)=1$. Theorem~\ref{thm:ncaligned} evaluates it also in the aligned noncoprime case $\gcd(k,b)>1$ with $B_b(k)\mid b$. The formula of Theorem~\ref{thm:coprime} already fails in that case: for $b=4$ and $m=6$ (so $k=6$, $j=0$) the exact value at $R=0$ is $10$ for every $r$ at $M=2$, whereas $kM+\operatorname{len}_b(m)=14$, and Theorem~\ref{thm:ncaligned} gives $10$ there at $R=0$. What remains open is the case $\gcd(k,b)>1$ with $B_b(k)\nmid b$, where only a finite window description is presently available and no closed formula is claimed. The multiplier law itself does not extend unchanged to $c=0$. The group-valued setting of Section~\ref{sec:group} requires $\varphi(0)=0$ and therefore does not reach $c=0$.

\item \textbf{Composite bases.} The multiplier law holds for every integer base $b\ge2$, but the closed digit-counting formulas in Sections~\ref{sec:square} and \ref{sec:general} concern perfect-power bases $b=q^p$ with $p\ge2$ and arbitrary $q\ge2$; composite $q$ is allowed. Thus the formulas cover $b=36=6^2$ with $m=6k$, $\gcd(k,6)=1$. They require $m=kq^v$ with $\gcd(k,q)=1$; for composite $q$, this is exactly the condition that the cofactor $k$ of the $q$-adic decomposition is coprime to $q$. If $\gcd(k,q)>1$, or if $b$ is not a perfect power at all, a closed formula for a nonzero digit $c$ is available in the aligned case $m=kb^j$ with $\gcd(k,b)>1$ and $B_b(k)\mid b$ (Theorem~\ref{thm:ncdigit}, Section~\ref{sec:ncdigit}, for every base $b$), and prime bases are covered by the aligned formula of the companion note; when $B_b(k)\nmid b$ no comparable closed digit-counting formula is known, and only the bounded-depth description of Proposition~\ref{prop:genB} is available. The zero digit is treated in the previous item. For permutation automata the situation changed in version 6: Section~\ref{sec:permgen} treats every base $b\ge2$, and Theorem~\ref{thm:gennec} gives the exact range $B_b(m_0)\mid b$ of the one-step window count. Outside that range Proposition~\ref{prop:genB} gives a bounded-depth description, proved on paper and formalized in Lean~4; a closed arithmetic formula for the short-suffix signatures remains open.

\item \textbf{Other residues and remainders.} In the perfect-power formulas we assume $0\le r<m$, as in the original conjecture. The iterated multiplier law allows intermediate remainders outside this range, but it does not by itself provide a separate closed formula for arbitrary translations with $r\ge m$.

\item \textbf{Group-valued perfect-power formulas.} Theorems~\ref{thm:gA} and \ref{thm:gB} cover the multipliers $kb^z$ with $\gcd(k,b)=1$ and the step $m\mapsto mb$. For $b=q^p$ and $m=kq^s$ with $1\le s\le p-1$, Section~\ref{sec:permpp} proves the permutation window formula and derives, on paper, the window-class count of Corollary~\ref{cor:ppgroup} for the standard quotient presenter $H/K$; that corollary is not a separate Lean theorem (only Theorem~\ref{thm:pwindow} and its companions are formalized). The further conversion of that count into the closed form called Theorem~P in the author's subsequent paper work is not proved in this paper and is not formalized here; we make no claim that it is published elsewhere. By Corollary~\ref{cor:gC}, a formula of that shape would reduce every multiplier $kq^v$ to an exponent below $p$, as in Theorem~\ref{thm:reduction}.

\item \textbf{Permutation automata: remaining boundaries.} Theorem~\ref{thm:pA} settles Conjecture~45 of version~3 for every permutation automaton with $\delta(0)=\mathrm{id}$, including noncommuting and nonfree actions. Its proof does not extend to arbitrary maps in place of permutations: as noted in Section~\ref{sec:perm}, a numerical negative control found violations when the maps were not required to be bijective. Nor can the range $0\le r<m$ in general be enlarged. The group-valued example of Section~\ref{sec:numerical} ($b=2$, $G=\Z/4\Z$, $\varphi(1)=1$, $S=\{0,1\}$) already gives $22$ states for $m=4$ and $r=4$, whereas the aligned formula would give $4+2\cdot2=8$. The perfect-power case for permutation automata is settled by Theorem~\ref{thm:pwindow} for $1\le s<p$ and by Corollary~\ref{cor:ppaligned} for one aligned step; the general-base one-step case is settled by Theorem~\ref{thm:genA} and Theorem~\ref{thm:gennec} in Section~\ref{sec:permgen}, for every $b\ge2$, with $B_b(m_0)\mid b$ as the exact range of the one-step count. Its remaining boundaries are $r\ge m$, $\delta(0)\ne\mathrm{id}$, non-bijective letter maps, and nonminimal presenters, which must first be minimized (the Lean form in Section~\ref{sec:lean} assumes reachability and behaviour injectivity). Section~\ref{sec:block} gives an exact value for one non-permutation family, the block $11$ counts in base $2$ (Theorem~\ref{thm:rs}); Section~\ref{sec:blockb} gives the corresponding exact value for the block $cc$ ($c=b-1$) counts in bases $b\ge3$ when $\gcd(k,b)=1$ (Theorem~\ref{thm:td}); Section~\ref{sec:blockd} gives the exact value for an arbitrary block $dd$ with $1\le d\le b-1$ when $\gcd(k,b)=1$ (Theorem~\ref{thm:dd}); and Section~\ref{sec:blocknc} settles the aligned noncoprime case for the block $cc$ (Theorem~\ref{thm:nctd}): for $b\ge3$, $c=b-1$, $\gcd(k,b)>1$, $b\nmid k$ and $B_b(k)\mid b$, the formula $M(K_0+2)+e(r_0)+[z\ge1]z(1+[\lfloor r/b^{z-1}\rfloor\ge k(b-1)])$ holds, where $K_0=k/B_b(k)$ and $e(r_0)\in\{0,1,2,4\}$ is the four-clause error term of Theorem~\ref{thm:nctd}. Section~\ref{sec:blockde} settles the case $d\ne e$, $d\ge1$ and $\gcd(k,b)=1$ for blocks $de$ (Theorem~\ref{thm:de}), in the two branches $e\ge1$ and $e=0$, independently of $R$. The blocks $0e$ with $d=0$ remain open: on the spot grid of Section~\ref{sec:numerical} the state complexity is $R$-dependent at $21$ of $180$ parameter groups, so no $R$-independent closed formula of this shape holds there. The unaligned block $cc$ case $B_b(k)\nmid b$, the $\gcd(k,b)>1$ case for blocks $dd$ ($d<b-1$) and blocks $de$ ($d\ne e$), blocks of length at least $3$, and the general non-bijective case remain open. Outside the range $B_b(m_0)\mid b$ the bounded-depth description of Proposition~\ref{prop:genB} is formalized in Lean~4 (Section~\ref{sec:lean}); whether its short-suffix part admits a closed arithmetic form is open.

\item \textbf{Formalization.} The multiplier law, the square formula, the general formula and the reduction theorem have been formalized, and in version 3 so have the group-valued Theorems~\ref{thm:gA} and~\ref{thm:gB} and Corollaries~\ref{cor:gC} and~\ref{cor:gD}(a),(b). Version~4 adds the formalization of Theorems~\ref{thm:pA} and~\ref{thm:pB} and Corollary~\ref{cor:pC}; version~5 adds that of Theorem~\ref{thm:pwindow} and Corollary~\ref{cor:ppaligned}; version~6 adds that of Theorem~\ref{thm:genA}, Corollary~\ref{cor:genA}, the empty case \texttt{sc\_gen\_empty}, and the existential necessity \texttt{sc\_gen\_necessity} of Theorem~\ref{thm:gennec} (Section~\ref{sec:lean}); version~7 adds that of Proposition~\ref{prop:genlayers} and Proposition~\ref{prop:genB}, together with the equivalence \path{genHyp_iff_genB_dvd} between \texttt{GenHyp} and $B_b(m_0)\mid b$; version~8 adds that of the zero-digit criterion, Theorem~\ref{thm:zero} (Section~\ref{sec:lean}); version~9 adds that of the necessity in Theorem~\ref{thm:gennec} at general $z$ and of its exact-range equivalence at $z=0$, of Corollary~\ref{cor:gD}(c), and of the power-family results, Theorems~\ref{thm:powstep} and~\ref{thm:powclosed} (Section~\ref{sec:lean}); version~10 adds that of Theorem~\ref{thm:coprime} of Section~\ref{sec:coprime}, version~11 that of Theorem~\ref{thm:ncaligned} of Section~\ref{sec:ncaligned}, version~12 that of Theorem~\ref{thm:ncdigit} of Section~\ref{sec:ncdigit}, version~13 that of Theorem~\ref{thm:rs} of Section~\ref{sec:block}, version~14 that of Theorem~\ref{thm:td} of Section~\ref{sec:blockb}, and version~15 that of Theorem~\ref{thm:dd} of Section~\ref{sec:blockd}, version~16 that of Theorem~\ref{thm:nctd} of Section~\ref{sec:blocknc}, and version~17 that of Theorem~\ref{thm:de} of Section~\ref{sec:blockde} (Section~\ref{sec:lean}). Corollary~\ref{cor:ppgroup} is derived on paper from the formalized Theorem~\ref{thm:pwindow} and is not a separate Lean theorem; the group-valued Theorem~P mentioned in item~5 is not formalized here.
\end{enumerate}

\section{Formalization status}\label{sec:lean}

The aligned formula and the two counterexamples are formalized in Lean~4~\cite{lean4} with the Mathlib library~\cite{mathlib}. In the notation of the companion note \cite{liu-note}, the theorem \texttt{sc\_eq} states
\[
 \operatorname{sc}(L(b,c,M,R,kb^z,r))=Mk+z
\]
under $b\ge2$, $0<c<b$, $M\ge2$, $R<M$, $k>0$, $\gcd(k,b)=1$, and $r<kb^z$. The formalization also contains the statements that the state complexities of $X_{2,0,2,0}$ and $2X_{4,1,2,0}$ are not $2$ and $3$, respectively.
The note reports a kernel check with only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} as axioms, and no \texttt{sorry}, \texttt{admit}, or custom axiom in those proofs. The accompanying source is identified there with commit \texttt{d528855} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, the commit of the second Zenodo version \cite{liu-note}.

The new results of Sections~\ref{sec:square} and \ref{sec:general}, together with the multiplier law, are formalized in Lean~4 in commit \texttt{fe221d2} of the same repository. All files named below are in the \path{Proofs/} directory. The file \path{EJC_28_3_P12_Long.lean} states four theorems: \texttt{M2} (Theorem~\ref{thm:multiplier}), \texttt{M3} (Theorem~\ref{thm:square}), \texttt{M5} (Theorem~\ref{thm:general}) and \texttt{M5\_reduce} (Theorem~\ref{thm:reduction}). The sets $J_Q$, $D_Q$ and the low sets of the two formulas are defined in \path{EJC_28_3_P12_Long_Defs.lean}. The proofs are in \path{EJC_28_3_P12_Long_M2.lean} and \path{EJC_28_3_P12_Long_M5a.lean} to \path{EJC_28_3_P12_Long_M5g.lean}. Corollary~\ref{cor:iterate} is the lemma \texttt{sc\_mul\_base\_pow} of \path{EJC_28_3_P12_Long_M2.lean}, used in the proof of \texttt{M5\_reduce}, and Corollary~\ref{cor:aligned} is the theorem \texttt{sc\_eq} of \cite{liu-note}. For all four theorems, \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, and the files contain no \texttt{sorry}, \texttt{admit}, custom axiom, or \texttt{native\_decide}.

The Lean proof of the general formula follows a shorter route than Sections~\ref{sec:square} and \ref{sec:general}. It does not build the reduced automaton of Proposition~\ref{prop:reduced} and does not use Lemma~\ref{lem:D}. Instead it assigns to each prefix value $N$ a key consisting of the layer $\beta$; the pair $([\alpha=c_1],x)$ when $\beta\in D_Q$, or the merged coordinate $y=(x+s\delta_\beta)\bmod M$ when $\beta\notin D_Q$; and the acceptance bit, which can be true only when $\beta=\beta_r$. It then proves directly that two prefixes have the same left quotient exactly when their keys agree. The separating suffixes come from a lemma of the companion formalization: for every residue modulo $m$ and every value of the digit count modulo $M$, it gives a suffix that carries every prefix with these data into $T$. The hypothesis $\gcd(k,q)=1$ separates different layers as in the proof of Proposition~\ref{prop:keys-lower}. The characterization of $D_Q$ (the analogue of Lemma~\ref{lem:D-char} with $q$ replaced by $Q$) is proved in the form ``$g_\beta$ takes the value $c_0$ and is not constant''. The square formula is obtained as the case $p=2$, $s=1$.

\begingroup\emergencystretch=3em
\paragraph{Group-valued theorems (version 3).}\raggedright
The results of Section~\ref{sec:group} are formalized in thirteen new modules in \path{Proofs/}: \path{GroupSC_Defs.lean}, \path{GroupSC_Block.lean}, \path{GroupSC_Quot.lean}, \path{GroupSC_Upper.lean}, \path{GroupSC_Lower.lean}, \path{GroupSC_T1.lean}, \path{GroupSC_Int.lean}, \path{GroupSC_Suffix.lean}, \path{GroupSC_AlignedUp.lean}, \path{GroupSC_AlignedLow.lean}, \path{GroupSC_MultQ.lean}, \path{GroupSC_MultC.lean} and \path{GroupSC_Iter.lean}, with $2558$ lines in total. They are in the namespace \texttt{GroupSC}. The setting is a type \texttt{G} with \texttt{[AddCommGroup G]} and \texttt{[Finite G]}, a function \texttt{$\varphi$ : $\mathbb N\to$ G} with \texttt{$\varphi$ 0 = 0}, a base \texttt{b} with \texttt{2 $\le$ b}, and \texttt{S : Set G}; only the values \texttt{$\varphi$ a} with \texttt{a < b} matter. The objects $\Phi$, $H$, $U$, $K$, $\gamma$, $t$ and $X_S$ of Section~\ref{sec:group} are \texttt{Phi}, \texttt{Hgen}, \texttt{Utar}, \texttt{Kstab}, \texttt{cIdx}, \texttt{tCnt} and \texttt{XG}, and the language is \texttt{LG b $\varphi$ S m r}; the function \texttt{sc} is the one of the earlier formalization. In outline, \path{GroupSC_Block} and \path{GroupSC_Quot} contain the block additivity, the short blocks and windows, and the splitting and suffix criteria (Lemmas~\ref{lem:gblock}, \ref{lem:gshort}, \ref{lem:gwindow}, \ref{lem:gsplit}, \ref{lem:gsuffixes} and \ref{lem:gafter}); \path{GroupSC_Upper}, \path{GroupSC_Lower} and \path{GroupSC_T1} prove the aligned formula for $t=1$; \path{GroupSC_Suffix}, \path{GroupSC_AlignedUp} and \path{GroupSC_AlignedLow} prove it for general $t$ (Lemmas~\ref{lem:gsuffix} and \ref{lem:gfinite}, Propositions~\ref{prop:gupper} and \ref{prop:glower}); \path{GroupSC_MultQ}, \path{GroupSC_MultC} and \path{GroupSC_Iter} prove the quotient identity, the multiplier law and its iteration (Lemmas~\ref{lem:gquot} and \ref{lem:gshift}, Theorem~\ref{thm:gB}, Corollary~\ref{cor:gC}); and \path{GroupSC_Int} contains the corollaries for integer weights and digit counts.

The main theorems are as follows. Here \texttt{hb}, \texttt{h$\varphi$0}, \texttt{hk} and \texttt{hkb} denote the hypotheses $b\ge2$, $\varphi(0)=0$, $k\ge1$ and $\gcd(k,b)=1$.
\begin{itemize}
\item \path{sc_LG_empty}: if \texttt{Utar b $\varphi$ S = $\emptyset$}, then \texttt{sc (LG b $\varphi$ S m r) = 1} for all \texttt{m r}; this needs only \texttt{hb}.
\item \path{sc_LG_aligned} (Theorem~\ref{thm:gA}): \texttt{hb}, \texttt{h$\varphi$0}, \texttt{hk}, \texttt{hkb}, \texttt{r < k * b\^{}z}, and \texttt{(Utar b $\varphi$ S).Nonempty} give \texttt{sc (LG b $\varphi$ S (k * b\^{}z) r) = k * cIdx b $\varphi$ S + z * tCnt b $\varphi$ S}.
\item \path{sc_LG_t1}: \texttt{hb}, \texttt{h$\varphi$0}, \texttt{hk}, \texttt{hkb}, \texttt{r < k * b\^{}z} and \texttt{tCnt b $\varphi$ S = 1} give \texttt{sc (LG b $\varphi$ S (k * b\^{}z) r) = k * cIdx b $\varphi$ S + z}.
\item \path{sc_LG_coset}: \texttt{hb}, \texttt{h$\varphi$0}, \texttt{hk}, \texttt{hkb}, \texttt{r < k * b\^{}z}, \texttt{K$_0$ : AddSubgroup G}, \texttt{a : G} and \texttt{$\forall$ x, x $\in$ Utar b $\varphi$ S $\leftrightarrow$ x - a $\in$ K$_0$} give \texttt{sc (LG b $\varphi$ S (k * b\^{}z) r) = k * K$_0$.relIndex (Hgen b $\varphi$) + z}.
\item \path{sc_LG_singleton}: for a target \texttt{$\{$s$\}$} with \texttt{hb}, \texttt{h$\varphi$0}, \texttt{hk}, \texttt{hkb}, \texttt{r < k * b\^{}z} and \texttt{s $\in$ Hgen b $\varphi$} give \texttt{sc (LG b $\varphi$ $\{$s$\}$ (k * b\^{}z) r) = Nat.card (Hgen b $\varphi$) * k + z}. None of these three assumes \texttt{(Utar b $\varphi$ S).Nonempty}; it follows from the respective hypothesis on the target.
\item \path{sc_LG_mul_base} (Theorem~\ref{thm:gB}): \texttt{hb}, \texttt{h$\varphi$0}, \texttt{0 < m}, \texttt{r < m}, \texttt{d0 < b} give \texttt{sc (LG b $\varphi$ S (m * b) (b * r + d0)) = sc (LG b $\varphi$ S m r) + tCnt b $\varphi$ S}. No hypothesis on \texttt{Utar} is needed, since \texttt{tCnt} is $0$ when it is empty.
\item \path{sc_LG_mul_pow} (Corollary~\ref{cor:gC}): \texttt{hb}, \texttt{h$\varphi$0}, \texttt{0 < m} and \texttt{r < m * b\^{}z} give \texttt{sc (LG b $\varphi$ S (m * b\^{}z) r) = sc (LG b $\varphi$ S m (r / b\^{}z)) + z * tCnt b $\varphi$ S}.
\item \path{sc_weighted} (Corollary~\ref{cor:gD}(a)): for \texttt{w : $\mathbb N\to\mathbb Z$} with \texttt{w 0 = 0}, \texttt{hb}, \texttt{0 < M}, \texttt{hk}, \texttt{hkb} and \texttt{r < k * b\^{}z}, the value is \texttt{M / gW b w M * k + z} if \texttt{gW b w M} divides \texttt{R}, and \texttt{1} otherwise (where \texttt{gW b w M} is $g=\gcd(M,w_1,\dots,w_{b-1})$).
\item \path{sc_eq_of_group} and \path{sc_mul_base_of_group} (Corollary~\ref{cor:gD}(b) and Theorem~\ref{thm:gB} for $t=1$): their statements are those of the earlier theorems \path{EJC28P12.sc_eq} and \path{EJC28P12.sc_mul_base}; the modules \path{GroupSC_Int} and \path{GroupSC_Iter} end with \texttt{example : @sc\_eq\_of\_group = @EJC28P12.sc\_eq := rfl} and the corresponding line for \texttt{sc\_mul\_base}, which Lean accepts.
\end{itemize}

For all thirteen modules, the command \texttt{\#print axioms} reports no axiom other than \path{propext}, \path{Classical.choice} and \path{Quot.sound}; the modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}. The modules import the definitions and some word-arithmetic lemmas of the earlier formalization, but the proofs of \path{sc_eq_of_group} and \path{sc_mul_base_of_group} go through the group-valued theorems and do not use \path{EJC28P12.sc_eq}, \path{EJC28P12.sc_mul_base} or the lemmas derived from them; this was checked on the transitive closure of the constants involved. So these two corollaries are new proofs of the earlier theorems. The statements of all declarations named above were written down before their proofs and kept in a frozen statement file. In the final review the statements were compared with the frozen ones, both as text and as elaborated Lean terms (types, binder information and universe parameters). The Lean proofs follow the overall structure of Section~\ref{sec:group}, with some local differences in the organization of the arguments; they do not, in version~3, formalize Corollary~\ref{cor:gD}(c); that instance of \path{sc_LG_singleton} for $G=\Z/M_1\Z\times\Z/M_2\Z$ is formalized in version~9 (see below), and the thirteen modules say nothing about Conjecture~45, which is treated separately below.

The thirteen modules, the file \path{Proofs/Check/GroupSC.lean} with the axiom checks of the theorems above, and a description in the README are in commit \texttt{7cbea51} of the public repository. The root file \path{Proofs.lean} imports them, and each module can also be built on its own, for example with \texttt{lake build Proofs.GroupSC\_Iter}.

\endgroup

\begingroup\emergencystretch=3em
\paragraph{Permutation automata (version 4).}\raggedright
The results of Section~\ref{sec:perm} are formalized in eleven new modules in \path{Proofs/}: \path{PermSC_Defs.lean}, \path{PermSC_Block.lean}, \path{PermSC_Quot.lean}, \path{PermSC_Nerode.lean}, \path{PermSC_Suffix.lean}, \path{PermSC_ZUpper.lean}, \path{PermSC_ZLower.lean}, \path{PermSC_MultQ.lean}, \path{PermSC_MultC.lean}, \path{PermSC_Iter.lean} and \path{PermSC_Bridge.lean}, with $1840$ lines in total as measured by \texttt{wc -l}. The root file \path{Proofs.lean} imports these eleven modules, and \path{Proofs/Check/PermSC.lean} runs \texttt{\#print axioms} on seven declarations: the three main theorems and the bridge theorem below, as well as on \texttt{sc\_LP\_mul\_base\_step}, \texttt{accSC\_LG\_one} and \texttt{sc\_LP\_coprime}. All declarations are in the namespace \texttt{PermSC}; \texttt{sc} and \texttt{val} are those of \texttt{EJC28P12}, not redefinitions. The source is identified by commit \texttt{7f5c7f6} of the public repository.

The setting is a type \texttt{$\sigma$ : Type*} with \texttt{[Finite $\sigma$]}, a function \texttt{$\delta$ : $\mathbb N\to$ Equiv.Perm $\sigma$}, an initial state \texttt{c0 : $\sigma$} and \texttt{F : Set $\sigma$}. Only the values \texttt{$\delta$ a} with \texttt{a < b} matter. No \texttt{Fintype}, \texttt{DecidableEq}, commutativity, freeness, transitivity or minimality of the presenter is assumed. The function \texttt{run b $\delta$ n c} reads \texttt{rep}$_b$\texttt{(n)} from most significant to least significant digit, and \texttt{XP b $\delta$ c0 F} is the recognized set $X$. The word language is
\[
 \texttt{LP b $\delta$ c0 F m r}
 =\{w:\exists n\in\texttt{XP b $\delta$ c0 F},\ \val_b(w)=mn+r\}.
\]
The definition \texttt{accP b $\delta$ c0 F} is the cardinality of the left quotients of \texttt{LP b $\delta$ c0 F 1 0} containing the empty word. Thus the Lean \texttt{$\sigma$} may be a redundant presenter, whereas the paper works directly with the minimal automaton. The paper formula uses its state count and accepting-state count; the Lean theorem uses the corresponding invariant quotients of any finite presenter.

The three main theorems have the following signatures. Here \texttt{hb}, \texttt{h$\delta$0}, \texttt{hm}, \texttt{hr} and \texttt{hd0} mean \texttt{2 $\le$ b}, \texttt{$\delta$ 0 = 1}, \texttt{0 < m}, \texttt{r < m} and \texttt{d0 < b}, respectively.
\begin{itemize}
\item \path{sc_LP_aligned} (Theorem~\ref{thm:pA}): with \texttt{hb}, \texttt{h$\delta$0}, \texttt{hk : 0 < k}, \texttt{hkb : Nat.Coprime k b}, \texttt{r < k * b\^{}z} and \texttt{hacc : 0 < accP b $\delta$ c0 F}, it gives \texttt{sc (LP b $\delta$ c0 F (k * b\^{}z) r) = k * sc (LP b $\delta$ c0 F 1 0) + z * accP b $\delta$ c0 F}. There is no hypothesis that the permutations commute.
\item \path{sc_LP_mul_base} (Theorem~\ref{thm:pB}): with \texttt{hb}, \texttt{h$\delta$0}, \texttt{hm}, \texttt{hr} and \texttt{hd0}, it gives \texttt{sc (LP b $\delta$ c0 F (m * b) (b * r + d0)) = sc (LP b $\delta$ c0 F m r) + accP b $\delta$ c0 F}. It needs neither \texttt{hacc} nor \texttt{Nat.Coprime m b}.
\item \path{sc_LP_mul_pow} (Corollary~\ref{cor:pC}): with \texttt{hb}, \texttt{h$\delta$0}, \texttt{hm} and \texttt{r < m * b\^{}z}, it gives \texttt{sc (LP b $\delta$ c0 F (m * b\^{}z) r) = sc (LP b $\delta$ c0 F m (r / b\^{}z)) + z * accP b $\delta$ c0 F}. Again \texttt{hacc} is absent.
\end{itemize}

The files \path{PermSC_Block}, \path{PermSC_Quot}, \path{PermSC_Nerode} and \path{PermSC_Suffix} contain block concatenation, the finite Cayley-graph argument for short blocks, windows, prescribed suffixes, and the state form of the quotient criteria. \path{PermSC_ZUpper} and \path{PermSC_ZLower} prove the upper bound and the distinctness and realization of the labels in the aligned formula. \path{PermSC_MultQ} and \path{PermSC_MultC} prove the exact quotient identity and count the classes split by membership in the larger language; \path{PermSC_Iter} derives the iterated law and the aligned formula.

The bridge to Section~\ref{sec:group} uses a type \texttt{G} with \texttt{[AddCommGroup G]}. For \path{sc_LG_aligned_via_perm}, the assumptions are \texttt{[Finite G]}, \texttt{hb}, \texttt{h$\varphi$0 : $\varphi$ 0 = 0}, \texttt{hk}, \texttt{hkb}, \texttt{r < k * b\^{}z} and \texttt{hU : (GroupSC.Utar b $\varphi$ S).Nonempty}. Its conclusion is \texttt{sc (GroupSC.LG b $\varphi$ S (k * b\^{}z) r) = k * GroupSC.cIdx b $\varphi$ S + z * GroupSC.tCnt b $\varphi$ S}. The lemma \texttt{accSC\_LG\_one}, also with \texttt{[Finite G]}, \texttt{hb} and \texttt{h$\varphi$0}, proves \texttt{accSC (GroupSC.LG b $\varphi$ S 1 0) = GroupSC.tCnt b $\varphi$ S}; this is the formal identification of $t$ with the accepting-quotient count. The file ends with
\begin{center}
\texttt{example : @sc\_LG\_aligned\_via\_perm = @GroupSC.sc\_LG\_aligned := rfl},
\end{center}
which Lean accepts, so the bridge has exactly the type of the earlier theorem.

For each of \path{sc_LP_aligned}, \path{sc_LP_mul_base}, \path{sc_LP_mul_pow} and \path{sc_LG_aligned_via_perm}, the command \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. There is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The eleven modules and the summary contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}. The definitions and the three main statements were written down in a frozen statement file before the proofs and were compared with it verbatim; the seven frozen bridge declarations (the bridge statements in the frozen list, not every auxiliary lemma in the Bridge file) were compared in the same way. Independent clean rebuilds of all twelve files from source (after deleting compiled artifacts) confirmed the same axiom closures. The paper proof follows the same quotient and label arguments, with some local differences in organization; in particular, it uses the minimal automaton directly instead of the behavior-set representation \texttt{Cmin} of the Lean development.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Permutation automata over perfect-power bases (version 5).}\raggedright
Theorem~\ref{thm:pwindow} and Corollary~\ref{cor:ppaligned} are formalized in Lean~4 in seven modules in \path{Proofs/}: \path{PP_Window.lean}, \path{PP_Coord.lean}, \path{PP_Aligned.lean}, \path{PP_Layers.lean}, \path{PP_Count.lean}, \path{PP_Main.lean} and \path{PP_Sanity.lean}, with $1404$ lines in total as measured by \texttt{wc -l}. The source is at commit \texttt{7e38a8c}; each module can be built on its own, for example with \texttt{lake build Proofs.PP\_Main}. The main declarations are in the namespace \texttt{PPSpec}; \path{PP_Aligned.lean} contains a second copy of the aligned statement in the namespace \texttt{PPAligned}, with the same statement and proof, and is not imported by the other six modules. The setting is a type \texttt{$\sigma$ : Type*} with \texttt{[Finite $\sigma$]}, a function \texttt{$\delta$ : $\mathbb N\to$ Equiv.Perm $\sigma$}, an initial state \texttt{c0} and \texttt{F : Set $\sigma$}; only the values \texttt{$\delta$ a} with \texttt{a < b} matter. Minimality is the structure \texttt{MinimalPresenter b $\delta$ c0 F} with two fields: \texttt{reachable} (every state is read from \texttt{c0} by some integer) and \texttt{beh\_injective} (\texttt{beh b $\delta$ F} is injective, where \texttt{beh} sends a state to the set of words taking it into \texttt{F}). As explained at the start of Section~\ref{sec:permpp}, these two fields are exactly ``all states reachable'' plus ``distinct states have distinct behaviour sets'' for a minimal presenter.

The window is defined without deleting any coordinate: \texttt{windowL} is the minimum of \texttt{gd b (k * q\^{}s) $\beta$ d} over \texttt{d < b}, \texttt{windowU} is one plus the maximum, and \texttt{window} packages the endpoints with $L<U$; \texttt{Window.Complete} states that $[L,U)$ is exactly the set of values \texttt{gd b (k * q\^{}s) $\beta$ d}, \texttt{d < b}. The function \texttt{psi} records $\delta(\alpha q^{p-s}+L+g)(t)$ for $g$ below $U-L$; since $\alpha q^{p-s}+L+g<q^sq^{p-s}=b$ and $\delta(0)=\mathrm{id}$, this single-digit permutation is $\Phi(\alpha Q+L+g)$, so its value at $t$ is the entry of $\psi_{\alpha,\beta}(t)$ at index $L+g\in I_\beta$ in Section~\ref{sec:permpp}. \texttt{acceptBit} is the Boolean form of $\alpha k+\beta=r$ and $t\in F$, and \texttt{nBeta} is the cardinality of the image of $\alpha<q^s$ and $t\in\sigma$ under $(\alpha,t)\mapsto(\psi_{\alpha,\beta}(t),\mathrm{acceptBit})$.

The three main theorems have the following signatures, with no hypothesis omitted.
\begin{itemize}
\item \path{sc_LP_empty}: for all $b,k,s,r$, $\delta$, \texttt{c0} and $F$, the hypothesis \texttt{XP b $\delta$ c0 F = $\emptyset$} gives \texttt{sc (LP b $\delta$ c0 F (k * b\^{}s) r) = 1}. It needs no minimality and no nonemptiness hypothesis.
\item \path{sc_LP_window} (Theorem~\ref{thm:pwindow}): the hypotheses are \texttt{b = q\^{}p}, \texttt{2 $\le$ q}, \texttt{2 $\le$ p}, \texttt{1 $\le$ s}, \texttt{s < p}, \texttt{0 < k}, \texttt{Nat.Coprime k q}, \texttt{r < k * q\^{}s}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F}, and \texttt{(XP b $\delta$ c0 F).Nonempty}. The conclusion is \texttt{sc (LP b $\delta$ c0 F (k * q\^{}s) r)} equal to the sum over \texttt{$\beta$} in \texttt{Finset.range k} of \texttt{nBeta b q p s k $\beta$ $\delta$ F r}, with the proof-irrelevant positivity argument for the window omitted here.
\item \path{sc_LP_window_aligned} (Corollary~\ref{cor:ppaligned}): the hypotheses are \texttt{b = q\^{}p}, \texttt{2 $\le$ q}, \texttt{0 < p}, \texttt{0 < k}, \texttt{Nat.Coprime k q}, \texttt{r < k * b}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F}, and \texttt{(XP b $\delta$ c0 F).Nonempty}. The conclusion is \texttt{sc (LP b $\delta$ c0 F (k * b) r) = k * Nat.card (Cmin b $\delta$ c0 F) + Nat.card (Acc b $\delta$ c0 F)}. Under the minimality hypothesis, \texttt{Nat.card (Cmin ...)} is $\sco_b(X)$ and \texttt{Nat.card (Acc ...)} is $\operatorname{acc}(X)$; the Lean proof goes through the already formalized aligned formula at $z=1$ rather than through a window computation. Note that \texttt{0 < p} replaces \texttt{2 $\le$ p} here, as in the statement of Corollary~\ref{cor:ppaligned}.
\end{itemize}

For each of \path{sc_LP_empty}, \path{sc_LP_window} and \path{sc_LP_window_aligned}, the command \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorryAx} and no \texttt{Lean.ofReduceBool}. The seven modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}, and they do not import all of Mathlib. The module \path{PP_Sanity.lean} contains twelve small checks copied from the frozen statement file (values of \texttt{gd} at $b=4$, a three-state noncommuting presenter, the aligned window length being constantly $1$, and the definitional unfolding of \texttt{nBeta}), proved by \texttt{decide}, \texttt{rfl} or endpoint bounds. The statements above were frozen before the proofs and were compared with the frozen file verbatim in independent review; the paper proof follows the same coordinate, layer-separation and same-layer arguments, with the coordinate automaton written in the notation of Sections~\ref{sec:perm} and~\ref{sec:permpp}. Corollary~\ref{cor:ppgroup} is not stated as a separate Lean theorem; it is the paper specialization of Theorem~\ref{thm:pwindow} to the quotient presenter $H/K$, and the group-valued Theorem~P alluded to in Section~\ref{sec:scope} is not formalized here.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Permutation automata in a general base (version 6).}\raggedright
Theorem~\ref{thm:genA}, Corollary~\ref{cor:genA} and the existential necessity of Theorem~\ref{thm:gennec} are formalized in Lean~4 in six modules in \path{Proofs/}: \path{PPGen_Window.lean}, \path{PPGen_Layers.lean}, \path{PPGen_Count.lean}, \path{PPGen_Main.lean}, \path{PPGen_Sanity.lean} and \path{PPGen_Nec.lean}, with $2316$ lines in total as measured by \texttt{wc -l} ($270$, $501$, $160$, $127$, $66$ and $1192$ lines respectively); the file \path{Proofs/Check/PPGen.lean}, with $9$ lines, runs the axiom checks. The source is at commit \texttt{eed0fba} of the public repository; each module can be built on its own, for example with \texttt{lake build Proofs.PPGen\_Main}. The main declarations are in the namespace \texttt{PPSpec}, with \texttt{open EJC28P12} and \texttt{open PermSC}; the setting is a type \texttt{$\sigma$ : Type*} with \texttt{[Finite $\sigma$]}, a function \texttt{$\delta$ : $\mathbb N\to$ Equiv.Perm $\sigma$}, an initial state \texttt{c0} and \texttt{F : Set $\sigma$}, and minimality is the same structure \texttt{MinimalPresenter b $\delta$ c0 F} as in version 5. The definitions are \texttt{A1 m0 b = Nat.gcd m0 b}, \texttt{K1 m0 b = m0 / Nat.gcd m0 b}, \texttt{Q1 m0 b = b / Nat.gcd m0 b} and \texttt{GenHyp m0 b} for \texttt{Nat.Coprime (m0 / Nat.gcd m0 b) b}; the window $[L_\beta,U_\beta)$ is \texttt{genWindow}, a label is the pair \texttt{(genPsi ..., genAcceptBit ...)}, \texttt{genNBeta} counts the labels in layer $\beta$, and \texttt{genGW} is their sum over $\beta<K_1$. For $b\ge2$ and $m_0\ge1$ the hypothesis \texttt{GenHyp m0 b} is equivalent to $B_b(m_0)\mid b$; this equivalence is formalized in version~7 as \path{genHyp_iff_genB_dvd} (see the next paragraph).

The four main theorems have the following signatures, with no hypothesis omitted.
\begin{itemize}
\item \path{sc_gen_empty}: for all $b,m,r$, $\delta$, \texttt{c0} and $F$, the hypothesis \texttt{XP b $\delta$ c0 F = $\emptyset$} gives \texttt{sc (LP b $\delta$ c0 F m r) = 1}. It needs no minimality, nonemptiness or coprimality hypothesis.
\item \path{sc_gen_window} (Corollary~\ref{cor:genA}): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m0}, \texttt{$\neg$ b $\mid$ m0}, \texttt{GenHyp m0 b}, \texttt{r0 < m0}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F}, and \texttt{(XP b $\delta$ c0 F).Nonempty}. The conclusion is \texttt{sc (LP b $\delta$ c0 F m0 r0) = genGW b m0 (by omega) $\delta$ F r0}.
\item \path{sc_gen_window_mul} (Theorem~\ref{thm:genA}): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m}, \texttt{r < m}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F}, \texttt{(XP b $\delta$ c0 F).Nonempty}, and, for the given $t$, \texttt{m = (m / b\^{}t) * b\^{}t}, \texttt{$\neg$ b $\mid$ m / b\^{}t} and \texttt{GenHyp (m / b\^{}t) b}. The conclusion is \texttt{sc (LP b $\delta$ c0 F m r) = genGW b (m / b\^{}t) (by omega) $\delta$ F (r / b\^{}t) + t * accP b $\delta$ c0 F}. Here \texttt{accP b $\delta$ c0 F} is the number of accepting states of the minimal automaton, that is, $\operatorname{acc}(X)$ (\path{accP_eq_card_Acc} in \path{PermSC_Nerode.lean}). With $t=z=\max\{j:b^j\mid m\}$ this is Theorem~\ref{thm:genA}; the proof applies the already formalized iterated multiplier law \path{sc_LP_mul_pow} and then \path{sc_gen_window}.
\item \path{sc_gen_necessity} (the existential half of Theorem~\ref{thm:gennec}): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m0}, \texttt{$\neg$ b $\mid$ m0} and \texttt{$\neg$ Nat.Coprime (m0 / Nat.gcd m0 b) b}. The conclusion is \texttt{sc (LP b (digitSumDelta b) $\langle$0, by omega$\rangle$ $\{$ $\langle$0, by omega$\rangle$ $\}$ m0 0) < genGW b m0 (by omega) (digitSumDelta b) $\{$ $\langle$0, by omega$\rangle$ $\}$ 0}, where \texttt{digitSumDelta b} lets digit $d$ act on \texttt{Fin (b - 1)} as the $d$-th power of \texttt{finRotate (b - 1)}. The statement is at $m_0$ itself, that is, at $z=0$; the general form, with $z\operatorname{acc}(X)$ added to both sides for $m=m_0b^z$, is formalized in version~9 as \path{sc_gen_necessity_mul} (Section~\ref{sec:lean} below). The theorem is existential: it exhibits one presenter and one residue where the one-step count overcounts, and does not say that the count fails for every presenter or residue. For $b=2$ its hypotheses cannot hold together, and the Lean proof disposes of that case by contradiction.
\end{itemize}

The file \path{Proofs/Check/PPGen.lean} runs \texttt{\#print axioms} on \path{sc_gen_empty}, \path{sc_gen_window}, \path{sc_gen_window_mul} and \path{sc_gen_necessity}; each reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The six modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}. The module \path{PPGen_Sanity.lean} contains six small checks (three \texttt{GenHyp} evaluations, including \texttt{b = 6}, \texttt{m0 = 4} failing it and \texttt{b = 36}, \texttt{m0 $\in$ \{12, 18\}} satisfying it, two window-length checks, and the check \texttt{digitSumPres 10 0 = 1}), proved by \texttt{decide} or \texttt{simp}. The main theorems do not use these six checks; the module also defines \texttt{digitSumDelta}, which \path{PPGen_Nec.lean} uses. In this version~6 formalization, Proposition~\ref{prop:genB} and Proposition~\ref{prop:genlayers} have no Lean statement; their Lean formalization is version~7, described in the next paragraph. In particular, in version~6 the short-suffix signatures $S_\ell$ of Proposition~\ref{prop:genB} are not formalized there, and the proposition is a bounded-depth truncation description, not a closed formula.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{General parameters (version 7).}\raggedright
Propositions~\ref{prop:genlayers} and~\ref{prop:genB} of Section~\ref{sec:permgen} are formalized in Lean~4 in four modules in \path{Proofs/}: \path{PPGenStar_Basic.lean}, \path{PPGenStar_Window.lean}, \path{PPGenStar_Layers.lean} and \path{PPGenStar_Main.lean}, with $952$ lines in total as measured by \texttt{wc -l} ($202$, $160$, $389$ and $201$ lines respectively); the file \path{Proofs/Check/PPGenStar.lean}, with $10$ lines, runs the axiom checks. The source is at commit \texttt{0774892} of the public repository; each module can be built on its own, for example with \texttt{lake build Proofs.PPGenStar\_Main}. The main declarations are in the namespace \texttt{PPSpec}, with \texttt{open EJC28P12} and \texttt{open PermSC}; the setting is the same as in version~6: a type \texttt{$\sigma$ : Type*} with \texttt{[Finite $\sigma$]}, a function \texttt{$\delta$ : $\mathbb N\to$ Equiv.Perm $\sigma$}, an initial state \texttt{c0} and \texttt{F : Set $\sigma$}, and minimality is the same structure \texttt{MinimalPresenter b $\delta$ c0 F}. The definitions correspond to Section~\ref{sec:permgen} as follows. \path{PPGenStar_Basic.lean} defines \texttt{genB} ($B_b(m_0)$, forwarded from \texttt{necB}), \texttt{genK0} ($K_0=m_0/B_b(m_0)$), \texttt{lstar} ($\ell^*$, by \texttt{Nat.find}, with \path{genB_dvd_pow_lstar}) and \texttt{genDelta} ($\Delta^*=b^{\ell^*}/B_b(m_0)$, with \path{genB_mul_genDelta}). \path{PPGenStar_Window.lean} defines \texttt{genGstar} ($g^*_{\beta^*}(E)$ for a block of length $L_s$, instantiated at $L_s=\ell^*$), the window \texttt{genStarWindow} ($[L^*_{\beta^*},U^*_{\beta^*})$) and \texttt{genStarPsi} ($\Psi^*$, as \texttt{run b $\delta$ ($\alpha^*\Delta+L+g$) t} with $\Delta=\Delta^*$ and $L=L^*_{\beta^*}$); \path{genStarWindow_complete} proves that the window is exactly the range of $g^*$. \path{PPGenStar_Layers.lean} defines \texttt{genStarSig} ($S_\ell$), \texttt{genStarBit} ($a_0$), \texttt{genStarLabel} ($(\Psi^*,a_0,(S_\ell)_{1\le\ell<\ell^*})$ in one layer) and \texttt{genStarKey} ($\mathcal K$); \path{genstar_block_runCoord} is the block identity ($\dag^*$). \path{PPGenStar_Main.lean} defines \texttt{genStarLabels}, \texttt{genStarNBeta} and \texttt{genStarGW}, the right-hand side of Proposition~\ref{prop:genB}(ii) without the term $z\operatorname{acc}(X)$.

The main theorems have the following signatures, with no hypothesis omitted.
\begin{itemize}
\item \path{genHyp_iff_genB_dvd}: for \texttt{2 $\le$ b} and \texttt{0 < m0}, \texttt{GenHyp m0 b} holds if and only if \path{genB b m0} divides $b$, that is, $B_b(m_0)\mid b$.
\item \path{sc_genstar_layers_ne} (Proposition~\ref{prop:genlayers}): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m0}, \texttt{r < m0}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F}, \texttt{(XP b $\delta$ c0 F).Nonempty}, and coordinates $z,z'$ with \texttt{z.1.val \% genK0 b m0 $\ne$ z'.1.val \% genK0 b m0}; the conclusion is that the two coordinate languages are distinct. No hypothesis $B_b(m_0)\mid b$ is needed.
\item \path{genstar_coordLang_eq_iff_key} (Proposition~\ref{prop:genB}(i)): with \texttt{2 $\le$ b}, \texttt{0 < m0}, \texttt{r < m0}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F} and \texttt{(XP b $\delta$ c0 F).Nonempty}, two coordinates have the same coordinate language if and only if \path{genStarKey} takes the same value at them. The same-layer form is \path{genstar_coordLang_eq_iff_label}, which assumes only injectivity of \texttt{beh b $\delta$ F} in place of minimality.
\item \path{sc_genstar_empty}: the hypothesis \texttt{XP b $\delta$ c0 F = $\emptyset$} gives \texttt{sc (LP b $\delta$ c0 F m r) = 1} for all $b,m,r$; this is \path{sc_gen_empty} restated.
\item \path{sc_genstar_window} (Proposition~\ref{prop:genB}(ii) at $m_0$): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m0}, \texttt{r0 < m0}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F} and \texttt{(XP b $\delta$ c0 F).Nonempty}; the conclusion is \texttt{sc (LP b $\delta$ c0 F m0 r0) = genStarGW b m0 (by omega) $\delta$ F r0}. Neither $B_b(m_0)\mid b$ nor $b\nmid m_0$ is required.
\item \path{sc_genstar_window_mul} (Proposition~\ref{prop:genB}(ii) at a general multiplier): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m}, \texttt{r < m}, \texttt{$\delta$ 0 = 1}, \texttt{MinimalPresenter b $\delta$ c0 F}, \texttt{(XP b $\delta$ c0 F).Nonempty} and, for the given \texttt{t}, \texttt{m = (m / b\^{}t) * b\^{}t}; the conclusion is \texttt{sc (LP b $\delta$ c0 F m r) = genStarGW b (m / b\^{}t) (by omega) $\delta$ F (r / b\^{}t) + t * accP b $\delta$ c0 F}, where \texttt{accP b $\delta$ c0 F} is $\operatorname{acc}(X)$. Only the divisibility relation $m=(m/b^{\texttt{t}})b^{\texttt{t}}$ is required: neither $b\nmid m/b^{\texttt{t}}$ nor $B_b(m_0)\mid b$ with $m_0=m/b^{\texttt{t}}$ is assumed. With $\texttt{t}=z$ and $b\nmid m_0$ this is the display in Proposition~\ref{prop:genB}(ii).
\end{itemize}

The file \path{Proofs/Check/PPGenStar.lean} runs \texttt{\#print axioms} on \path{genHyp_iff_genB_dvd}, \path{sc_genstar_layers_ne}, \path{genstar_coordLang_eq_iff_key}, \path{sc_genstar_empty}, \path{sc_genstar_window} and \path{sc_genstar_window_mul}; each reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The four modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}. The numerical illustration $b=36$, $m_0=32$ at the end of Section~\ref{sec:permgen} ($\sco_{36}(32X)=25$, $\mathrm{GW}=29$) is computed on paper by coordinate-automaton minimization and is not evaluated in Lean; the definitions involved (\texttt{lstar}, \texttt{genDelta}, the window and the key) are noncomputable.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Zero-digit criterion (version 8).}\raggedright
Theorem~\ref{thm:zero} of Section~\ref{sec:zero} is formalized in Lean~4 in three modules in \path{Proofs/}: \path{EJC_28_3_P12_Long_M6a.lean}, \path{EJC_28_3_P12_Long_M6b.lean} and \path{EJC_28_3_P12_Long_M6c.lean}, with $1323$ lines in total as measured by \texttt{wc -l} ($443$, $99$ and $781$ lines respectively); the file \path{Proofs/Check/EJC_28_3_P12_Long_M6.lean}, with $7$ lines, runs the axiom checks. The source is at commit \texttt{1a9289f} of the public repository; each module can be built on its own, for example with \texttt{lake build Proofs.EJC\_28\_3\_P12\_Long\_M6c}, against the definitions that M6a imports from \path{EJC_28_3_P12_Long_M2.lean} and the earlier \texttt{EJC28P12} modules. The main declarations are in the namespace \texttt{EJC28P12}; \path{EJC_28_3_P12_Long_M6b.lean} imports M6a and \path{EJC_28_3_P12_Long_M6c.lean} imports M6b. The setting is that of Section~\ref{sec:zero} with $c=0$: a base $b$, a modulus $M$ and residue $R$, a multiplier $m$ and residue $r$, and $d_0$, with $r'=br+d_0$, $T=mX_{b,0,M,R}+r$ and $T'=mbX_{b,0,M,R}+r'$. The definitions correspond to Section~\ref{sec:zero} as follows. \path{piZ} is $\pi_k(N)=(N\bmod k,[N<k],\chi(\lfloor N/k\rfloor))$; \path{clsZ} is $\C_T(N)$, the set of reachable prefix triples of the minimal class of $T$ containing $N$; \path{qT} is the left quotient of the language at prefix value $N$; \path{L} is the language $\val_b^{-1}(T)$; \path{sc} is the state complexity, the number of left quotients; and \path{chi} is $\chi$, the number of occurrences of the digit $0$ in the base-$b$ expansion modulo $M$. The auxiliary lemmas, glossed below under the standing hypotheses of \path{M6}, are \path{qT_eq_of_piZ_eq} (equal $\pi_k$ coordinates give equal left quotients, for $2\le b$, $0<k$ and $r_0<k$), \path{mem_cls_cases} (every member of $T'$ lies in the class $\C_T(r'+mby_1)$ or, when $R=0$ and $r'<m$, is $r'$ itself), \path{exists_witness} (Lemma~\ref{lem:witness}: a nonmember with the member coordinates $(s_0,0,x_B)$), \path{eq_of_card_clsZ_one} (if $|\C_T(r')|=1$ and $r'<m$, then $r'$ is the only prefix value in its class), and the counting lemmas \path{sc_eq_add_of_split} (two split member classes give $\sco_b(T')=\sco_b(T)+2$), \path{sc_eq_add_one_of_single} (one member class, split, gives $\sco_b(T')=\sco_b(T)+1$) and \path{sc_eq_add_one_of_closed} (two member classes, the second unsplit, give $\sco_b(T')=\sco_b(T)+1$).

The main theorems have the following signatures, with no hypothesis omitted.
\begin{itemize}
\item \path{M6_y1}: for $b$, $M$ and $R$ with \texttt{2 $\le$ b} and \texttt{R < M}, $0<b^R$ and \texttt{chi b 0 M (b\^{}R) = R}; that is, $y_1=b^R$ satisfies the requirement on $y_1$ in Theorem~\ref{thm:zero}, and $y_1=1$ when $R=0$.
\item \path{M6} (Theorem~\ref{thm:zero}): the hypotheses are \texttt{2 $\le$ b}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{0 < m}, \texttt{r < m} and \texttt{d0 < b}. The conclusion is the conjunction of (i) $\sco_b(T')=\sco_b(T)+1$ or $\sco_b(T')=\sco_b(T)+2$, and (ii) for every $y_1\ge1$ with $\chi(y_1)=R$, the equivalence of $\sco_b(T')=\sco_b(T)+2$ with the conjunction of $R=0$, $r'<m$, $\C_T(r')\ne\C_T(r'+mby_1)$ and $|\C_T(r')|\ge2$, where $|\C_T(r')|$ is \texttt{Nat.card (clsZ b M R m r (b * r + d0))}, counting the reachable prefix triples in that class. The increment $\delta$ is written in this additive form, $\sco_b(T')=\sco_b(T)+1$ or $\sco_b(T)+2$, to avoid truncated subtraction on natural numbers.
\end{itemize}

The file \path{Proofs/Check/EJC_28_3_P12_Long_M6.lean} runs \texttt{\#print axioms} on \path{M6_y1} and \path{M6}; each reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The three modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}.
\endgroup

Version~8 formalizes the zero-digit criterion of Theorem~\ref{thm:zero} (see the preceding paragraph); on the power family $m=b^j$ the closed form of Theorem~\ref{thm:powclosed} is added in version~9, while a closed formula for general $m$ remained open at that point, as in Section~\ref{sec:scope} (the coprime case is closed in version 10, Section~\ref{sec:coprime}). Corollary~\ref{cor:ppgroup} is likewise a paper derivation from Theorem~\ref{thm:pwindow} and has no separate Lean statement.

\begingroup\emergencystretch=3em
\paragraph{General necessity, joint counts and the power family (version 9).}\raggedright
The necessity of Theorem~\ref{thm:gennec} at general $z$ and its exact-range equivalence at $z=0$, Corollary~\ref{cor:gD}(c), and Theorems~\ref{thm:powstep} and~\ref{thm:powclosed} are formalized in Lean~4 in five modules in \path{Proofs/}: \path{PPGen_NecMul.lean}, \path{GroupSC_Joint.lean}, \path{EJC_28_3_P12_Long_M7a.lean}, \path{EJC_28_3_P12_Long_M7b.lean} and \path{EJC_28_3_P12_Long_M7.lean} (with $878$ lines as measured by \texttt{wc -l}: $107$, $157$, $199$, $286$ and $129$ lines respectively); the files \path{Proofs/Check/PPGen_NecMul.lean} ($6$ lines), \path{Proofs/Check/GroupSC_Joint.lean} ($6$ lines) and \path{Proofs/Check/EJC_28_3_P12_Long_M7.lean} ($8$ lines) run the axiom checks. The source of \path{PPGen_NecMul.lean}, \path{GroupSC_Joint.lean} and their check files is at commit \texttt{5ca39be} of the public repository; the source of the three M7 files and of \path{Proofs/Check/EJC_28_3_P12_Long_M7.lean} is at commit \texttt{1f4bac0}. Each module can be built on its own, for example with \texttt{lake build Proofs.EJC\_28\_3\_P12\_Long\_M7}, \texttt{lake build Proofs.PPGen\_NecMul} or \texttt{lake build Proofs.GroupSC\_Joint}; \path{PPGen_NecMul.lean} imports \path{PPGen_Main.lean}, \path{PPGen_Nec.lean} and \path{PPGenStar_Basic.lean}, \path{GroupSC_Joint.lean} imports \path{GroupSC_Iter.lean}, \path{EJC_28_3_P12_Long_M7a.lean} imports \path{EJC_28_3_P12_Long_M6c.lean}, \path{EJC_28_3_P12_Long_M7b.lean} imports \path{EJC_28_3_P12_Long_M7a.lean}, and \path{EJC_28_3_P12_Long_M7.lean} imports \path{EJC_28_3_P12_Long_M7b.lean}. \path{PPGen_NecMul.lean} is in the namespace \texttt{PPSpec} with \texttt{open EJC28P12} and \texttt{open PermSC}, \path{GroupSC_Joint.lean} is in \texttt{GroupSC} with \texttt{open EJC28P12}, and the M7 files are in \texttt{EJC28P12} itself.

The \path{PPGen_NecMul} signatures, with no hypothesis omitted, are as follows. \path{sc_gen_necessity_mul}: the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m}, for the given \texttt{t}, \texttt{m = (m / b\^{}t) * b\^{}t}, \texttt{$\neg$ b $\mid$ m / b\^{}t} and \texttt{$\neg$ GenHyp (m / b\^{}t) b}; the conclusion is \texttt{sc (LP b (digitSumDelta b) $\langle$0, by omega$\rangle$ $\{$ $\langle$0, by omega$\rangle$ $\}$ m 0) < genGW b (m / b\^{}t) (by omega) (digitSumDelta b) $\{$ $\langle$0, by omega$\rangle$ $\}$ 0 + t * accP b (digitSumDelta b) $\langle$0, by omega$\rangle$ $\{$ $\langle$0, by omega$\rangle$ $\}$}, where \texttt{accP} is $\operatorname{acc}(X)$; with \texttt{t = z} and \texttt{m0 = m / b\^{}z} this is the $\sco_b(mX)<\mathrm{GW}(b,m_0,0)+z\operatorname{acc}(X)$ bound of Theorem~\ref{thm:gennec}. \path{sc_gen_exact_range} (Theorem~\ref{thm:gennec}): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < m0} and \texttt{$\neg$ b $\mid$ m0}; the conclusion is \texttt{genB b m0 $\mid$ b} if and only if every minimal presenter (a finite type \texttt{$\sigma$ : Type} with \texttt{[Finite $\sigma$]}, \texttt{$\delta$ 0 = 1} and \texttt{MinimalPresenter b $\delta$ c0 F}) and every \texttt{r0 < m0} satisfy: if \texttt{(XP b $\delta$ c0 F).Nonempty} then \texttt{sc (LP b $\delta$ c0 F m0 r0) = genGW b m0 (by omega) $\delta$ F r0}, and if \texttt{XP b $\delta$ c0 F = $\emptyset$} then \texttt{sc (LP b $\delta$ c0 F m0 r0) = 1}. Here \texttt{genB b m0} is $B_b(m_0)$ and \texttt{GenHyp} is equivalent to $B_b(m_0)\mid b$ by \path{genHyp_iff_genB_dvd}.

For \path{GroupSC_Joint.lean}, \texttt{phiJ M1 M2 c1 c2} is the pair of single-digit indicators, \texttt{XJ b c1 c2 M1 M2 R1 R2} is the set of $n$ whose base-$b$ digits contain \texttt{c1} a number of times congruent to \texttt{R1} modulo \texttt{M1} and \texttt{c2} a number of times congruent to \texttt{R2} modulo \texttt{M2}, and \texttt{LJ} is its word language $\val_b^{-1}(m\cdot\texttt{XJ}+r)$; $\texttt{R1},\texttt{R2}$ need not be smaller than the moduli. \path{sc_joint_of_group} (Corollary~\ref{cor:gD}(c)): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < c1}, \texttt{c1 < b}, \texttt{0 < c2}, \texttt{c2 < b}, \texttt{c1 $\ne$ c2}, \texttt{2 $\le$ M1}, \texttt{2 $\le$ M2}, \texttt{0 < k}, \texttt{Nat.Coprime k b} and \texttt{r < k * b\^{}z}; the conclusion is \texttt{sc (LJ b c1 c2 M1 M2 R1 R2 (k * b\^{}z) r) = M1 * M2 * k + z}. \path{sc_joint_mul_base_of_group}: the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < c1}, \texttt{c1 < b}, \texttt{0 < c2}, \texttt{c2 < b}, \texttt{c1 $\ne$ c2}, \texttt{2 $\le$ M1}, \texttt{2 $\le$ M2}, \texttt{0 < m}, \texttt{r < m} and \texttt{d0 < b}; the conclusion is \texttt{sc (LJ b c1 c2 M1 M2 R1 R2 (m * b) (b * r + d0)) = sc (LJ b c1 c2 M1 M2 R1 R2 m r) + 1}.

For the M7 files the setting is that of Section~\ref{sec:zero} with $c=0$ and $R$ as in Theorem~\ref{thm:powclosed}; \path{sc_X_zero_digit}: for \texttt{2 $\le$ b}, \texttt{2 $\le$ M} and \texttt{R < M}, \texttt{sc (L b 0 M R 1 0) = M + 1} (proved as \path{sc_X_aux} in M7a). \path{delta_pow} (Theorem~\ref{thm:powstep}): the hypotheses are \texttt{2 $\le$ b}, \texttt{2 $\le$ M}, \texttt{0 < j}, \texttt{r < b\^{}j}, \texttt{d0 < b} and \texttt{b * r + d0 < b\^{}j}, with \texttt{R = 0}; the conclusion is \texttt{sc (L b 0 M 0 (b\^{}j * b) (b * r + d0)) = sc (L b 0 M 0 (b\^{}j) r) + (if 0 < b * r + d0 $\wedge$ (j - (Nat.digits b (b * r + d0)).length) \% M $\ne$ M - 1 then 2 else 1)} (proved as \path{delta_pow_aux} in M7b, via \path{inT_shift_pos}, \path{qT_rp_eq_iff}, \path{two_le_card_clsZ_rp} and \path{not_two_le_card_clsZ_zero}; the natural subtraction does not truncate under \texttt{b * r + d0 < b\^{}j}). \path{sc_pow_zero_digit} (Theorem~\ref{thm:powclosed}): the hypotheses are \texttt{2 $\le$ b}, \texttt{2 $\le$ M}, \texttt{R < M} and \texttt{r < b\^{}j} (with \texttt{j = 0} allowed); the conclusion is \texttt{sc (L b 0 M R (b\^{}j) r) = M + 1 + j + (if R = 0 $\wedge$ $\neg$ M $\mid$ (j - (Nat.digits b r).length) then (Nat.digits b r).length else 0)}, where \texttt{(Nat.digits b r).length} is $\operatorname{len}_b(r)$; as for \path{delta_pow}, the natural subtraction does not truncate under \texttt{r < b\^{}j}.

The files \path{Proofs/Check/PPGen_NecMul.lean}, \path{Proofs/Check/GroupSC_Joint.lean} and \path{Proofs/Check/EJC_28_3_P12_Long_M7.lean} run \texttt{\#print axioms} on \path{sc_gen_necessity_mul}, \path{sc_gen_exact_range}, \path{sc_joint_of_group}, \path{sc_joint_mul_base_of_group}, \path{sc_X_zero_digit}, \path{delta_pow} and \path{sc_pow_zero_digit} respectively; each reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, in agreement with the reports for the earlier modules; there is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The five modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Moduli coprime to the base (version 10).}\raggedright
Theorem~\ref{thm:coprime} is formalized in Lean~4 in eleven modules in \path{Proofs/}: \path{EJC_28_3_P12_GenM_Defs.lean}, \path{EJC_28_3_P12_GenM_Bridge.lean}, \path{EJC_28_3_P12_GenM_BpBridge.lean}, \path{EJC_28_3_P12_GenM_Recur.lean}, \path{EJC_28_3_P12_GenM_G2Aux.lean}, \path{EJC_28_3_P12_GenM_G2Aux2.lean}, \path{EJC_28_3_P12_GenM_Base1.lean}, \path{EJC_28_3_P12_GenM_G4Aux.lean}, \path{EJC_28_3_P12_GenM_Base2.lean}, \path{EJC_28_3_P12_GenM_Chain.lean} and \path{EJC_28_3_P12_GenM_Main.lean} (with $4727$ lines as measured by \texttt{wc -l}: $70$, $583$, $546$, $195$, $266$, $539$, $207$, $349$, $445$, $1476$ and $51$ lines respectively); the file \path{Proofs/Check/EJC_28_3_P12_GenM.lean} ($11$ lines) runs the axiom checks. The source of these files is at commit \texttt{f1843e1} of the public repository. The modules are built one at a time in the order listed, for example with \texttt{lake build Proofs.EJC\_28\_3\_P12\_GenM\_Main} as the last step; \path{EJC_28_3_P12_GenM_Defs.lean} imports \path{EJC_28_3_P12_Long_M7.lean}, each later module imports only earlier ones, and all eleven modules are in the namespace \texttt{EJC28P12}.

Besides four auxiliary functions that compute $e_k$, the module \path{EJC_28_3_P12_GenM_Defs.lean} fixes four definitions used in the statement. \path{eK} is $e_k(s)$ for $s\ge1$, as an integer. \path{isProperPrefix} tests whether $1\le s<k$ and $k<(s+1)b^{t_0}$ with $t_0=-e_k(s)$, which is equivalent to $s$ being a proper nonzero prefix of $k$ when $\gcd(k,b)=1$ (Lemma~\ref{lem:prefix-equiv}). \path{phiCondG} is the condition $\Phi_R(d,s)$, computed in $\mathbb Z$, and \path{extraG} is the count in Theorem~\ref{thm:coprime}, taken over $0\le d<\operatorname{len}_b(kb^j)$. The main theorem \path{sc_general_zero_digit} (Theorem~\ref{thm:coprime}): the hypotheses are \texttt{2 $\le$ b}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{0 < k}, \texttt{Nat.Coprime k b} and \texttt{r < k * b\^{}j}; the conclusion is \texttt{sc (L b 0 M R (k * b\^{}j) r) = k * M + (Nat.digits b (k * b\^{}j)).length + extraG b M R k j r}. It is proved by induction on $j$, as in Section~\ref{sec:coprime}: the base block is \path{bp_base_sc} (Proposition~\ref{prop:copbase}), the single chain step from $kb^j$ to $kb^{j+1}$ is \path{bp_sc_step_ne} for $R\ne0$ (as in the proof of Proposition~\ref{prop:copred}) and \path{bp_sc_step_zero} for $R=0$ (Propositions~\ref{prop:copchain} to~\ref{prop:copphi}), and \path{bp_extraG_succ_ne} and \path{bp_extraG_succ_zero} describe how \path{extraG} changes when $j$ grows by one. The file \path{Proofs/Check/EJC_28_3_P12_GenM.lean} runs \texttt{\#print axioms} on \path{sc_general_zero_digit}, \path{bp_base_sc}, \path{bp_sc_step_zero}, \path{bp_sc_step_ne} and \path{bp_extraG_succ_zero}; each reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The eleven modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Aligned noncoprime case (version 11).}\raggedright
Theorem~\ref{thm:ncaligned} is formalized in Lean~4 in eleven modules in \path{Proofs/}: \path{EJC_28_3_P12_NcA_Defs.lean}, \path{EJC_28_3_P12_NcA_Bridge.lean}, \path{EJC_28_3_P12_NcA_Layers.lean}, \path{EJC_28_3_P12_NcA_BpBridge.lean}, \path{EJC_28_3_P12_NcA_Recur.lean}, \path{EJC_28_3_P12_NcA_Base1.lean}, \path{EJC_28_3_P12_NcA_F2Aux.lean}, \path{EJC_28_3_P12_NcA_F2Aux2.lean}, \path{EJC_28_3_P12_NcA_Base2.lean}, \path{EJC_28_3_P12_NcA_Chain.lean} and \path{EJC_28_3_P12_NcA_Main.lean} (with $16761$ lines as measured by \texttt{wc -l}: $131$, $1002$, $469$, $451$, $99$, $2907$, $7124$, $1841$, $237$, $2446$ and $54$ lines respectively); the file \path{Proofs/Check/EJC_28_3_P12_NcA.lean} ($11$ lines) runs the axiom checks. The source of these files is at commit \texttt{b2199cd} of the public repository. The modules are built one at a time in the order listed, with \texttt{lake build Proofs.EJC\_28\_3\_P12\_NcA\_Main} as the last step; \path{EJC_28_3_P12_NcA_Defs.lean} imports only \path{EJC_28_3_P12_Long_M7.lean}; each later module imports only earlier modules of this list, modules described above, and Mathlib modules, and all eleven modules are in the namespace \texttt{EJC28P12}.

Besides fuel-bounded helper loops, the module \path{EJC_28_3_P12_NcA_Defs.lean} fixes six definitions used in the statement. \path{bPart} computes $B_b(k)$; \path{bPart_spec} shows that \path{bPart b k} divides $k$, that $k$ divided by it is coprime to $b$, and that each of its prime factors divides $b$. \path{stairH} returns the stair of a residue at a modulus when it exists, \path{eCountH} is $E_R$, \path{baseH} is $\mathrm{base}_0$, \path{epsH} is $\varepsilon_i$, and \path{scH} is the right-hand side of Theorem~\ref{thm:ncaligned}(2) and~(3). The main theorem \path{sc_nc_aligned_zero_digit} (Theorem~\ref{thm:ncaligned}): the hypotheses are \texttt{2 $\le$ b}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{0 < k}, \texttt{$\neg$ b $\mid$ k}, \texttt{1 < Nat.gcd k b}, \texttt{bPart b k $\mid$ b} and \texttt{r < k * b\^{}j}; the conclusion is \texttt{sc (L b 0 M R (k * b\^{}j) r) = scH b M R k j r}. It is proved by induction on $j$: the base block is \path{nc_base_sc} (Proposition~\ref{prop:ncalignedbase}), with the failed transients characterized in \path{nc_fail_set_iff} (Proposition~\ref{prop:ncalignedfail}); the single chain step from $kb^j$ to $kb^{j+1}$ is \path{nc_sc_step_ne} for $R\ne0$ (as in the proof of Proposition~\ref{prop:ncalignedred}) and \path{nc_sc_step_zero} for $R=0$ (Propositions~\ref{prop:ncalignedstairchain} to~\ref{prop:ncalignedbridge}); and \path{nc_scH_succ_ne} and \path{nc_scH_succ_zero} describe how \path{scH} changes when $j$ grows by one. The file \path{Proofs/Check/EJC_28_3_P12_NcA.lean} runs \texttt{\#print axioms} on \path{sc_nc_aligned_zero_digit}, \path{nc_base_sc}, \path{nc_sc_step_ne}, \path{nc_sc_step_zero} and \path{nc_fail_set_iff}; each reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The eleven modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Aligned noncoprime case, nonzero digit (version 12).}\raggedright
Theorem~\ref{thm:ncdigit} is formalized in Lean~4 in five modules in \path{Proofs/}: \path{EJC_28_3_P12_NcI_Defs.lean}, \path{EJC_28_3_P12_NcI_Bridge.lean}, \path{EJC_28_3_P12_NcI_CountAux.lean}, \path{EJC_28_3_P12_NcI_Count.lean} and \path{EJC_28_3_P12_NcI_Main.lean} (with $2562$ lines as measured by \texttt{wc -l}: $55$, $257$, $1945$, $245$ and $60$ lines respectively); the file \path{Proofs/Check/EJC_28_3_P12_NcI.lean} ($12$ lines) runs the axiom checks. The source of these files is at commit \texttt{4589760} of the public repository. The modules are built one at a time in the order listed, for example with \texttt{lake build Proofs.EJC\_28\_3\_P12\_NcI\_Main} as the last step; \path{EJC_28_3_P12_NcI_Defs.lean} imports \path{EJC_28_3_P12_NcA_Defs.lean}, each later module imports only earlier modules of this list, modules described above, and Mathlib modules, and all five modules are in the namespace \texttt{EJC28P12}.

The module \path{EJC_28_3_P12_NcI_Defs.lean} fixes the three definitions used in the statement, reusing \path{bPart} ($B_b(k)$) from \path{EJC_28_3_P12_NcA_Defs.lean}: \path{dSetI} is the set $D$, \path{epsI} is $\varepsilon'$, and \path{scI} is the right-hand side $M(K_0+|D|)+\varepsilon'+j$. The module \path{EJC_28_3_P12_NcI_Bridge.lean} introduces the digit-counting presenter $\delta_I$ on $\mathrm{ZMod}\,M$ and proves that it satisfies the hypotheses of Theorem~\ref{thm:genA}: \texttt{L\_eq\_LP\_$\delta$I} identifies the digit-counting language with the presenter language, \texttt{minimal\_$\delta$I} gives minimality, \texttt{XP\_nonempty\_$\delta$I} gives nonemptiness, \texttt{accP\_$\delta$I\_eq\_one} gives $\operatorname{acc}(X)=1$, and \path{genHyp_of_bPart_dvd} (via \path{A1_eq_bPart}, \path{K1_eq} and \path{gcd_eq_bPart}) gives $\mathrm{GenHyp}\,k\,b$ from $B_b(k)\mid b$. The module \path{EJC_28_3_P12_NcI_CountAux.lean} contains the auxiliary counting lemmas, and \path{EJC_28_3_P12_NcI_Count.lean} states them in the form used below: \path{psi_eq_add} is \eqref{eq:ncdigitpsi}, \path{nbeta_nonacc} is the layer count away from the accepting layer, \path{nbeta_acc_D_ge3} and \path{nbeta_acc_rest} are the accepting-layer cases, \path{dSetI_card_le_two} is the nonemptiness and bound in Lemma~\ref{lem:ncdigitD}, and \path{count_genGW} assembles them into $\mathrm{GW}=M(K_0+|D|)+\varepsilon'$.

The main theorem \path{sc_nc_aligned_digit} (Theorem~\ref{thm:ncdigit}): the hypotheses are \texttt{2 $\le$ b}, \texttt{0 < c}, \texttt{c < b}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{0 < k}, \texttt{$\neg$ b $\mid$ k}, \texttt{1 < Nat.gcd k b}, \texttt{bPart b k $\mid$ b} and \texttt{r < k * b\^{}j}; the conclusion is \texttt{sc (L b c M R (k * b\^{}j) r) = scI b c M k j r}. It is proved by applying \path{sc_gen_window_mul} (Theorem~\ref{thm:genA}) at $t=j$ after \texttt{L\_eq\_LP\_$\delta$I}, then \path{count_genGW}, then unfolding \path{scI} with \texttt{accP\_$\delta$I\_eq\_one}. The file \path{Proofs/Check/EJC_28_3_P12_NcI.lean} runs \texttt{\#print axioms} on \path{sc_nc_aligned_digit}, \path{count_genGW}, \path{nbeta_acc_rest}, \path{nbeta_nonacc}, \texttt{L\_eq\_LP\_$\delta$I} and \texttt{minimal\_$\delta$I}; each reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorryAx} or \texttt{Lean.ofReduceBool}. The five modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Block counts (version 13).}\raggedright
Theorem~\ref{thm:rs} is formalized in Lean~4 in six modules in \path{Proofs/}: \path{RS_Defs.lean}, \path{RS_Occ.lean}, \path{RS_Coord.lean}, \path{RS_Odd.lean}, \path{RS_Step.lean} and \path{RS_Main.lean} (with $5191$ lines as measured by \texttt{wc -l}: $73$, $362$, $191$, $2503$, $1925$ and $137$ lines respectively); the file \path{Proofs/Check/RS.lean} ($6$ lines) runs the axiom checks. The source is at commit \RSLeanCommit{} of the public repository. The modules are built one at a time in the order listed, for example with \texttt{lake build Proofs.RS\_Main} as the last step; \path{RS_Defs.lean} imports \path{EJC_28_3_P12.lean}, each later module imports only earlier modules of this list, \path{EJC_28_3_P12_Long_M2.lean}, and Mathlib modules, and all six modules are in the namespace \texttt{RS} with \texttt{open EJC28P12}.

The module \path{RS_Defs.lean} fixes the four definitions used in the statement, verbatim from the frozen statement file: \path{occ11 n} is $\operatorname{occ}(n)$, defined as the number of $1$ bits in \path{Nat.land n (n / 2)}; \path{XRS M R} is $X_{M,R}$; \path{LRS M R m r} is the word language $0^*\rep_2(mX_{M,R}+r)$; and \path{scRS M k z r} is the right-hand side of Theorem~\ref{thm:rs} ($M(k+1)$ plus $2[r>h]$ if $z=0$, or $e(a)$ with $a=\lfloor r/2^{z-1}\rfloor$ if $z\ge1$); the functions \texttt{sc} and \texttt{val} are those of \path{EJC28P12}, not redefinitions. The module \path{RS_Occ.lean} contains Lemma~\ref{lem:rsX} in integer form: \path{occ11_two_mul_add} and \path{occ11_two_mul} are the recurrence for $\operatorname{occ}$, and \path{xsOf} and \path{feedDigit} are the automaton of Lemma~\ref{lem:rsX} on states $(\mathrm{started},kmp,cnt)$; it also contains the block concatenation formula \path{occ11_block}, the families $B_c$ (\path{Bfam}, \path{occ11_Bfam}, \path{occ11_Bfam_add_one}) and the attainability statement \path{exists_q_state} of Lemma~\ref{lem:rconcat}. The module \path{RS_Coord.lean} contains the coordinate description of Lemma~\ref{lem:rcoord}: \path{qRS} is the left quotient at prefix value $N$, \path{coord} is $(\rho,xs)$, \path{qRS_det} shows that the quotient depends only on the coordinate, and \path{sc_eq_card_qRS} identifies $\sco_2(T(m,r))$ with the cardinality of the range of \path{qRS}. The module \path{RS_Odd.lean} contains Theorem~\ref{thm:rsodd}: \path{effCnt} is $\operatorname{eff}_\beta$, \path{accBit} is $\operatorname{accbit}$, \path{oddKey_suff}, \path{oddKey_necc} and \path{oddKey_reachable} are sufficiency, necessity and reachability, \path{oddKey_card} counts the keys, and \path{sc_odd} is the summed formula $M(k+1)+2[r>h]$. The module \path{RS_Step.lean} contains Lemma~\ref{lem:rsstep} as \path{sc_step}, together with the pair encoding behind~\eqref{eq:rsstep} (\path{qRS_lift_iff}) and the even-layer partner argument (\path{qRS_even_partner_eq}). The module \path{RS_Main.lean} assembles these into the main theorem by induction on $z$, with the arithmetic steps \path{arith_step_zero} and \path{arith_step_succ}.

The main theorem \path{sc_rs} (Theorem~\ref{thm:rs}): the hypotheses are \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{k \% 2 = 1} and \texttt{r < k * 2\^{}z}; the conclusion is \texttt{sc (LRS M R (k * 2\^{}z) r) = scRS M k z r}. It is proved by induction on $z$: the base $z=0$ is \path{sc_odd} (Theorem~\ref{thm:rsodd}), and each successor step applies \path{sc_step} (Lemma~\ref{lem:rsstep}) at $m=k2^z$ with $r_0=r/2$ and $d_0=r\%2$, then \path{arith_step_zero} if $z=0$ and \path{arith_step_succ} if $z\ge1$. The file \path{Proofs/Check/RS.lean} runs \texttt{\#print axioms} on \path{sc_rs}; it reports only \path{propext}, \path{Classical.choice} and \path{Quot.sound}; there is no \path{sorryAx} or \path{Lean.ofReduceBool}. The six modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Block counts in bases $b\ge3$ (version 14).}\raggedright
Theorem~\ref{thm:td} is formalized in Lean~4 in six modules in \path{Proofs/}: \path{TD_Defs.lean}, \path{TD_Occ.lean}, \path{TD_Coord.lean}, \path{TD_Coprime.lean}, \path{TD_Step.lean} and \path{TD_Main.lean} (with $3799$ lines as measured by \texttt{wc -l}: $80$, $391$, $225$, $1956$, $918$ and $229$ lines respectively); the file \path{Proofs/Check/TD.lean} ($6$ lines) runs the axiom checks. The source is at commit \TDLeanCommit{} of the public repository. The modules are built one at a time in the order listed, for example with \texttt{lake build Proofs.TD\_Main} as the last step; \path{TD_Defs.lean} imports \path{EJC_28_3_P12.lean}, each later module imports only earlier modules of this list, \path{EJC_28_3_P12_Long_M2.lean} and \path{EJC_28_3_P12_Main.lean} where used, and Mathlib modules, and all six modules are in the namespace \texttt{TD} with \texttt{open EJC28P12}.

The module \path{TD_Defs.lean} fixes the five definitions used in the statement: \path{occTDList c l} is the number of adjacent pairs equal to $c$ in the digit list $l$ (counted on \path{Nat.digits}, so the count is independent of reading direction); \path{occTD b n} is $\operatorname{occ}(n)$ for the block $(b-1)(b-1)$; \path{XTD b M R} is $X_{b,M,R}$; \path{LTD b M R m r} is the word language $0^*\rep_b(mX_{b,M,R}+r)$; and \path{scTD b M k z r} is the right-hand side of Theorem~\ref{thm:td} ($M(k+1)$ plus $2[r>t]$ if $z=0$, or $z(1+[a\ge k(b-1)])+2[a\ge b(t+1)]$ with $a=\lfloor r/b^{z-1}\rfloor$ if $z\ge1$, where $t=\lfloor k(b-1)/b\rfloor$); the functions \texttt{sc} and \texttt{val} are those of \path{EJC28P12}, not redefinitions. The module also contains \path{mem_LTD_iff}, the membership criterion~\eqref{eq:tdmem}. The module \path{TD_Occ.lean} contains Lemma~\ref{lem:tdX} in integer form: \path{occTD_mul_add} and \path{occTD_mul} are the recurrence for $\operatorname{occ}$, \path{occTD_block} is the concatenation formula of Lemma~\ref{lem:tdconcat}, \path{Ffam}, \path{Gfam} and \path{Hfam} are the families $F_n$, $G_n$ and $H_{n,\ell_0}$ with their $\operatorname{occ}$ values and last digits, \path{xsOf} and \path{feedDigit} are the automaton of Lemma~\ref{lem:tdX} on states $(\mathrm{started},\ell,\mu)$, and \path{exists_q_state} and \path{exists_q_lastdigit} are the attainability statements of Lemma~\ref{lem:tdconcat}. The module \path{TD_Coord.lean} contains the coordinate description of Lemma~\ref{lem:tdcoord}: \path{qTD} is the left quotient at prefix value $N$, \path{coord} is $(\rho,xs)$, \path{qTD_det} shows that the quotient depends only on the coordinate, and \path{sc_eq_card_qTD} identifies $\sco_b(T(m,r))$ with the cardinality of the range of \path{qTD}. The module \path{TD_Coprime.lean} contains Theorem~\ref{thm:tdcop}: \path{thresh} is $t$, \path{effCnt} is $\operatorname{eff}_\beta$, \path{accBit} is $\operatorname{accbit}$, \path{carry_eq_c_iff} is~\eqref{eq:tdcarry} ($\kappa_d=c$ if and only if $kc\le b\beta+d<kb$), \path{copKey_suff}, \path{copKey_necc} and \path{copKey_reachable} are sufficiency, necessity and reachability, \path{layerKeys_card} and \path{copKey_card} count the keys, and \path{sc_coprime} is the summed formula $M(k+1)+2[r>t]$. The module \path{TD_Step.lean} contains Lemma~\ref{lem:tdstep} as \path{sc_step}, together with the pair encoding behind~\eqref{eq:tdstep} (\path{qTD_lift_iff}); its statement uses $q_0=\lfloor r'/m\rfloor$ with $r'=br+d_0$, and the increment is $1+[q_0=c]$. The module \path{TD_Main.lean} assembles these into the main theorem by induction on $z$, with the arithmetic steps \path{arith_step_zero} and \path{arith_step_succ}.

The main theorem \path{sc_td} (Theorem~\ref{thm:td}): the hypotheses are \texttt{3 $\le$ b}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{Nat.Coprime k b} and \texttt{r < k * b\^{}z}; the conclusion is \texttt{sc (LTD b M R (k * b\^{}z) r) = scTD b M k z r}. It is proved by induction on $z$: the base $z=0$ is \path{sc_coprime} (Theorem~\ref{thm:tdcop}), and each successor step applies \path{sc_step} (Lemma~\ref{lem:tdstep}) at $m=kb^z$ with $r_0=r/b$ and $d_0=r\%b$, then \path{arith_step_zero} if $z=0$ and \path{arith_step_succ} if $z\ge1$. The file \path{Proofs/Check/TD.lean} runs \texttt{\#print axioms} on \path{sc_td}; it reports only \path{propext}, \path{Classical.choice} and \path{Quot.sound}; there is no \path{sorryAx} or \path{Lean.ofReduceBool}. The six modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}; the proof of \path{sc_step} carries the annotation \texttt{set\_option maxHeartbeats 1600000 in}, which raises only the elaboration time limit and does not affect reliability.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Repeated-digit blocks in bases $b\ge3$ (version 15).}\raggedright
Theorem~\ref{thm:dd} is formalized in Lean~4 in six modules in \path{Proofs/}: \path{DD_Defs.lean}, \path{DD_Occ.lean}, \path{DD_Coord.lean}, \path{DD_Coprime.lean}, \path{DD_Step.lean} and \path{DD_Main.lean} (with $4177$ lines as measured by \texttt{wc -l}: $78$, $401$, $225$, $2248$, $927$ and $298$ lines respectively); the file \path{Proofs/Check/DD.lean} ($6$ lines) runs the axiom checks. The source is at commit \DDLeanCommit{} of the public repository. The modules are built one at a time in the order listed, for example with \texttt{lake build Proofs.DD\_Main} as the last step; \path{DD_Defs.lean} imports \path{EJC_28_3_P12.lean} and \path{TD_Defs.lean}, \path{DD_Occ.lean} imports \path{DD_Defs.lean}, \path{DD_Coord.lean} imports \path{DD_Occ.lean}, \path{EJC_28_3_P12_Long_M2.lean} and \path{EJC_28_3_P12_Main.lean}, \path{DD_Coprime.lean} imports \path{DD_Coord.lean} and \path{Mathlib.Data.Set.Card.lean}, \path{DD_Step.lean} imports \path{DD_Coprime.lean} and \path{EJC_28_3_P12_Long_M2.lean}, and \path{DD_Main.lean} imports \path{DD_Step.lean} and \path{TD_Main.lean}, and all six modules are in the namespace \texttt{DD} with \texttt{open EJC28P12}.

The module \path{DD_Defs.lean} fixes the four definitions used in the statement, verbatim from the frozen statement file: \path{occDD b d n} is $\operatorname{occ}_d(n)$, defined as \path{TD.occTDList d (Nat.digits b n)} (adjacent pairs equal to $d$, counted on \path{Nat.digits}, so the count is independent of reading direction); \path{XDD b d M R} is $X_{b,d,M,R}$; \path{LDD b d M R m r} is the word language $0^*\rep_b(mX_{b,d,M,R}+r)$; and \path{scDD b d M k z r} is the right-hand side of Theorem~\ref{thm:dd} ($M(k+1)$ plus $M[t_1<t_2<k]$ and $2[t_1<r<t_2]$ if $z=0$, or the $z\ge1$ expression with $a=\lfloor r/b^{z-1}\rfloor$ and $r_0=\lfloor r/b^z\rfloor$ if $z\ge1$, where $t_1=\lfloor kd/b\rfloor$ and $t_2=\lfloor k(d+1)/b\rfloor$; the formula does not depend on $R$, so \path{scDD} has no $R$ argument); the functions \texttt{sc} and \texttt{val} are those of \path{EJC28P12}, not redefinitions. The module also contains \path{mem_LDD_iff}, the membership criterion~\eqref{eq:ddmem}. The module \path{DD_Occ.lean} contains Lemma~\ref{lem:ddX} in integer form: \path{occDD_mul_add} and \path{occDD_mul} are the recurrence for $\operatorname{occ}_d$, \path{occDD_block} is the concatenation formula of Lemma~\ref{lem:ddconcat}, \path{Ffam}, \path{Gfam} and \path{Hfam} are the families $F_n$, $G_n$ and $H_{n,\ell_0}$ (with digit blocks $db+d$) with their $\operatorname{occ}_d$ values and last digits, \path{xsOf} and \path{feedDigit} are the automaton of Lemma~\ref{lem:ddX} on states $(\mathrm{started},\ell,\mu)$ with the test $[e=d]$, and \path{exists_q_state} and \path{exists_q_lastdigit} are the attainability statements of Lemma~\ref{lem:ddconcat}. The module \path{DD_Coord.lean} contains the coordinate description of Lemma~\ref{lem:ddcoord}: \path{qDD} is the left quotient at prefix value $N$, \path{coord} is $(\rho,xs)$, \path{qDD_det} shows that the quotient depends only on the coordinate, and \path{sc_eq_card_qDD} identifies $\sco_b(T(m,r))$ with the cardinality of the range of \path{qDD}. The module \path{DD_Coprime.lean} contains Theorem~\ref{thm:ddcop}: \path{t1Of} is $t_1$ and \path{t2Of} is $t_2$, \path{effCnt} is $\operatorname{eff}_\beta$, \path{accBit} is $\operatorname{accbit}$, \path{isFull} is membership in $F$, \path{copKey} is the classification key, \path{carry_eq_d_iff} is~\eqref{eq:ddcarry} ($\kappa_e=d$ if and only if $kd\le b\beta+e<k(d+1)$), \path{copKey_suff}, \path{copKey_necc} and \path{copKey_reachable} are sufficiency, necessity and reachability, \path{layerKeys_card} and \path{copKey_card} count the keys, and \path{sc_coprime} is the summed formula $M(k+1)+M[t_1<t_2<k]+2[t_1<r<t_2]$. The module \path{DD_Step.lean} contains Lemma~\ref{lem:ddstep} as \path{sc_step}, together with the pair encoding behind~\eqref{eq:ddstep} (\path{qDD_lift_iff}) and the splitting digit \path{exists_split_digit} ($\ell_1\in[0,b)\setminus\{d,q_0\}$); its statement uses $q_0=\lfloor r'/m\rfloor$ with $r'=br+d_0$, and the increment is $1+[q_0=d]$. The module \path{DD_Main.lean} assembles these into the main theorem by induction on $z$, with the arithmetic steps \path{arith_step_zero} and \path{arith_step_succ}, and proves the three reduction lemmas at $d=b-1$: \path{occDD_b_sub_one}, \path{LDD_b_sub_one} and \path{scDD_b_sub_one} (\texttt{scDD b (b-1) M k z r = TD.scTD b M k z r}).

The main theorem \path{sc_dd} (Theorem~\ref{thm:dd}): the hypotheses are \texttt{3 $\le$ b}, \texttt{1 $\le$ d}, \texttt{d < b}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{Nat.Coprime k b}, and \texttt{r < k * b\^{}z}; the conclusion is \texttt{sc (LDD b d M R (k * b\^{}z) r) = scDD b d M k z r}. It is proved by induction on $z$: the base $z=0$ is \path{sc_coprime} (Theorem~\ref{thm:ddcop}), and each successor step applies \path{sc_step} (Lemma~\ref{lem:ddstep}) at $m=kb^z$ with $r_0=r/b$ and $d_0=r\%b$, then \path{arith_step_zero} if $z=0$ and \path{arith_step_succ} if $z\ge1$. The file \path{Proofs/Check/DD.lean} runs \texttt{\#print axioms} on \path{sc_dd}; it reports only \path{propext}, \path{Classical.choice} and \path{Quot.sound}; there is no \path{sorryAx} or \path{Lean.ofReduceBool}. The six modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}; the proof of \path{sc_step} carries the annotation \texttt{set\_option maxHeartbeats 1600000 in}, which raises only the elaboration time limit and does not affect reliability.
\paragraph{The top-digit block for aligned noncoprime multipliers (version 16).}\raggedright
Theorem~\ref{thm:nctd} is formalized in Lean~4 in twenty modules in \path{Proofs/}: \path{NCTD_Defs.lean}, \path{NCTD_Arith.lean}, \path{NCTD_Key.lean}, \path{NCTD_Hit.lean}, \path{NCTD_Top.lean}, \path{NCTD_Sem.lean}, \path{NCTD_Suff.lean}, \path{NCTD_Necc.lean}, \path{NCTD_CardDefs.lean}, \path{NCTD_CardAcc.lean}, \path{NCTD_CardE.lean}, \path{NCTD_CardPred.lean}, \path{NCTD_CardSum.lean}, \path{NCTD_CardSub.lean}, \path{NCTD_CardSupA.lean}, \path{NCTD_CardSupB.lean}, \path{NCTD_CardSet.lean}, \path{NCTD_Card.lean}, \path{NCTD_Zero.lean} and \path{NCTD_Main.lean} (with $8998$ lines as measured by \texttt{wc -l}: $73$, $1009$, $234$, $596$, $1808$, $460$, $244$, $674$, $523$, $137$, $322$, $417$, $265$, $1171$, $347$, $291$, $53$, $106$, $75$ and $193$ lines respectively); the file \path{Proofs/Check/NCTD.lean} ($6$ lines) runs the axiom checks. The source is at commit \NCTDLeanCommit{} of the public repository. The modules are built one at a time in the order listed, for example with \texttt{lake build Proofs.NCTD\_Main} as the last step. \path{NCTD_Defs.lean} imports \path{TD_Defs.lean}; \path{NCTD_Arith.lean} imports \path{NCTD_Defs.lean}, \path{TD_Coprime.lean} and \path{Mathlib.Data.Nat.Factorization.Basic}; \path{NCTD_Key.lean} imports \path{TD_Coord.lean} and \path{NCTD_Arith.lean}; \path{NCTD_Hit.lean} imports \path{TD_Coprime.lean}, \path{NCTD_Key.lean} and \path{Mathlib.Data.Set.Card}; \path{NCTD_Top.lean} imports \path{NCTD_Hit.lean}; \path{NCTD_Sem.lean} and \path{NCTD_CardDefs.lean} import \path{NCTD_Top.lean}; \path{NCTD_Suff.lean} and \path{NCTD_Necc.lean} import \path{NCTD_Sem.lean}; \path{NCTD_CardAcc.lean}, \path{NCTD_CardE.lean}, \path{NCTD_CardSub.lean}, \path{NCTD_CardSupA.lean} and \path{NCTD_CardSupB.lean} import \path{NCTD_CardDefs.lean}; \path{NCTD_CardPred.lean} imports \path{NCTD_CardAcc.lean}; \path{NCTD_CardSum.lean} imports \path{NCTD_CardPred.lean} and \path{NCTD_CardE.lean}; \path{NCTD_CardSet.lean} imports \path{NCTD_CardSub.lean}, \path{NCTD_CardSupA.lean} and \path{NCTD_CardSupB.lean}; \path{NCTD_Card.lean} imports \path{NCTD_Top.lean}, \path{NCTD_CardSet.lean} and \path{NCTD_CardSum.lean}; \path{NCTD_Zero.lean} imports \path{NCTD_Suff.lean}, \path{NCTD_Necc.lean} and \path{NCTD_Card.lean}; and \path{NCTD_Main.lean} imports \path{NCTD_Zero.lean} and \path{TD_Step.lean}. All twenty modules are in the namespace \texttt{NCTD} with \texttt{open EJC28P12}.

The module \path{NCTD_Defs.lean} fixes the three definitions used in the statement, verbatim from the frozen statement file: \path{Bpart b k} is $B_b(k)=\prod_{p\mid b}p^{v_p(k)}$, written as the computable \path{Nat.gcd k (b ^ k)}; \path{eNCTD b k r0} is $e(r_0)$ of Theorem~\ref{thm:nctd} (the four clauses in order, with $\lceil K_0/(bQ_1)\rceil$ written as $(K_0+bQ_1-1)/(bQ_1)$ in natural division); and \path{scNCTD b M k z r} is the right-hand side of Theorem~\ref{thm:nctd} ($M(K_0+2)+e(r_0)$ plus the $z\ge1$ term $z(1+[k(b-1)\le\lfloor r/b^{z-1}\rfloor])$; the formula does not depend on $R$, so \path{scNCTD} has no $R$ argument). The language is the one of Theorem~\ref{thm:td} with $c=b-1$, reused directly as \path{TD.LTD}, and \path{sc} is that of \path{EJC28P12}, not a redefinition. The module \path{NCTD_Arith.lean} contains Lemma~\ref{lem:ncarith}: \path{B_lt_b} and \path{two_le_B} are clause (i) ($2\le B<b$), \path{coprime_K0_b} and \path{delta_pos_nc} are clause (ii) ($\gcd(K_0,b)=1$ and $\delta\ge1$), \path{t_eq} and \path{st_eq_t0_iff} are clause (iii) ($t=BK_0-L_1=(B-1)K_0+s_t$ with $1\le L_1\le K_0$, and $s_t=t_0$ if and only if $K_0<Q_1$), \path{carry_nc} is clause (iv) (the carry is $c$ if and only if top and $bs+d\ge bs_t+\delta$), \path{s4_closed} is the closed form $s_4=K_0-b(L_2-1)$, and \path{succ_mod_k_of_s} is clause (v). The module \path{NCTD_Key.lean} defines the key of Lemma~\ref{lem:ncB}: \path{L1nc}, \path{L2nc}, \path{sStar}, \path{sT}, \path{cntOf}, \path{effNC}, \path{muNext}, \path{inCr} and \path{succHits} are $L_1$, $L_2$, $s^*$, $s_t$, the counter state, $\operatorname{eff}_\beta$, $\mu^{\mathrm{next}}$, membership in $C_r$ and $\operatorname{Succ}(s)$, \path{accNC} is $\operatorname{acc}$, and \path{ncKey} is $K$; it also contains \path{ncKey_U_eq} (the identification of $U$ and $(1,0,0)$), \path{digit_eq_c_iff_nc} (the carry criterion) and \path{ncKey_fst} (the first component is $s$). The module \path{NCTD_Hit.lean} contains the hitting attainment of Lemma~\ref{lem:ncC}: \path{hit_upper}, \path{hit_lower} and \path{hitting_eps} bound the interval $I_L$ from the two sides, \path{carry_at_thresh_nc} is the threshold at $\beta=t$, and \path{ncKey_reachable} is reachability of every key value. The module \path{NCTD_Top.lean} contains Lemma~\ref{lem:ncD}: \path{top_succ} is the trichotomy (i) to (iii), \path{layerKeysNC} and \path{layerKeysNC_card} count the classes of Lemma~\ref{lem:ncB} per layer, \path{dip_const} is the constancy of $\operatorname{acc}$ and $\mathrm{nxt}$ in clause 2, and \path{crossed_predecessor} with \path{cross_fwd} and \path{cross_bwd} is the predecessor equation ($C_r\ne\varnothing$ if and only if $s_r\ge s_4$). The module \path{NCTD_Sem.lean} contains the one-step semantics behind Lemma~\ref{lem:ncB}: \path{succ_sem} and \path{key_succ} are the successor computation, \path{carry_c_iff} is the carry criterion at $m=k$, and \path{muStep}, \path{muStep_nonc} and \path{muStep_c} are the successor counter. The module \path{NCTD_Suff.lean} contains sufficiency \path{ncKey_suff} of Lemma~\ref{lem:ncB} (same key implies same quotient, via \path{succ_key} and \path{nil_of_key}), and \path{NCTD_Necc.lean} contains necessity \path{ncKey_necc} of Lemma~\ref{lem:ncC} (same quotient implies same key). The counting \path{ncKey_card} of Lemma~\ref{lem:ncD} (the number of key values is $M(K_0+2)+e(r)$) takes nine modules. \path{NCTD_CardDefs.lean} defines, for each $s<K_0$, the six families of key values predicted by Lemma~\ref{lem:ncD}: \path{mfKeys} (the merged classes), \path{isoKeys} (the $s^*$-isolated classes), \path{orphKeys} (the $t$-orphans), \path{fullKeys} (the full split when $L_1=1$), and \path{accKeys} and \path{nxtKeys} (the splits by $\operatorname{acc}$ and by $\mathrm{nxt}$); it also defines their union \path{predKeys} and the union \path{sLayers} of the per-layer key sets over the layers with $\beta\bmod K_0=s$, and it computes the cardinality of each family. \path{NCTD_CardSub.lean} proves \path{s_keys_sub} (every key at such a layer lies in \path{predKeys}); \path{NCTD_CardSupA.lean} and \path{NCTD_CardSupB.lean} prove the reverse inclusions family by family (\path{mf_sub}, \path{iso_sub}, \path{orph_sub}, \path{full_sub}, \path{acc_sub} and \path{nxt_sub}); and \path{NCTD_CardSet.lean} combines them into \path{s_eq_keys} and \path{range_eq_biUnion}. \path{NCTD_CardPred.lean} proves \path{card_predKeys}, the count for one $s$, from the disjointness of the families and \path{acc_extra_eq_eNCTD} of \path{NCTD_CardAcc.lean}. \path{NCTD_CardE.lean} proves \path{eNCTD_eq}, which rewrites the four clauses of \path{eNCTD} in terms of $s_t$, $s^*$ and $s_2=s_t+1$. \path{NCTD_CardSum.lean} proves \path{total_eNCTD}, the sum over $s<K_0$; there at most one $s$ is a crossed predecessor of $r$, and \path{crossed_predecessor} decides whether one exists. \path{NCTD_Card.lean} defines \path{ncKeyOf} and proves \path{ncKey_card} from \path{ncKey_reachable}, \path{range_eq_biUnion}, the disjointness of the groups with different first components, and \path{total_eNCTD}. \path{NCTD_Zero.lean} assembles the case $z=0$ as \path{sc_zero} from \path{TD.sc_eq_card_qTD}, \path{ncKey_card}, \path{ncKey_suff} and \path{ncKey_necc}, with \path{scNCTD_zero} the $z=0$ expansion of \path{scNCTD}. \path{NCTD_Main.lean} iterates the multiplier step Lemma~\ref{lem:ncstep} (reused as \path{TD.sc_step}, which has no coprimality hypothesis) from $z=0$ to general $z$, with the arithmetic steps \path{arith_step_zero_nc} and \path{arith_step_succ_nc}.

The main theorem \path{sc_nctd} (Theorem~\ref{thm:nctd}): the hypotheses are \texttt{3 $\le$ b}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{$\neg$ b $\mid$ k}, \texttt{1 < Nat.gcd k b}, \texttt{Bpart b k $\mid$ b} and \texttt{r < k * b\^{}z}; the conclusion is \texttt{sc (TD.LTD b M R (k * b\^{}z) r) = scNCTD b M k z r}. It is proved by induction on $z$: the base $z=0$ is \path{sc_zero} together with \path{scNCTD_zero}, and each successor step applies \path{TD.sc_step} (Lemma~\ref{lem:ncstep}) at $m=kb^z$ with $r_0=r/b$ and $d_0=r\%b$, then \path{arith_step_zero_nc} if $z=0$ and \path{arith_step_succ_nc} if $z\ge1$. The file \path{Proofs/Check/NCTD.lean} runs \texttt{\#print axioms} on \path{sc_nctd}; it reports only \path{propext}, \path{Classical.choice} and \path{Quot.sound}; there is no \path{sorryAx} or \path{Lean.ofReduceBool}. The twenty modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}; the lemmas \path{cp_arith} and \path{card_predKeys} of \path{NCTD_CardPred.lean} carry the annotation \texttt{set\_option maxHeartbeats 400000 in}, which raises only the elaboration time limit and does not affect reliability.
\endgroup

\begingroup\emergencystretch=3em
\paragraph{Two-digit blocks with distinct digits (version 17).}\raggedright
Theorem~\ref{thm:de} is formalized in Lean~4 in six modules in \path{Proofs/}: \path{DE_Defs.lean}, \path{DE_Occ.lean}, \path{DE_Coord.lean}, \path{DE_Coprime.lean}, \path{DE_Step.lean} and \path{DE_Main.lean} (with \DETotalLines{} lines in total as measured by \texttt{wc -l}); the file \path{Proofs/Check/DE.lean} runs the axiom checks. The source is at commit \DELeanCommit{} of the public repository. The modules are built one at a time in the order listed, for example with \texttt{lake build Proofs.DE\_Main} as the last step; \path{DE_Defs.lean} imports \path{EJC_28_3_P12.lean}, \path{DE_Occ.lean} imports \path{DE_Defs.lean}, \path{DE_Coord.lean} imports \path{DE_Occ.lean}, \path{EJC_28_3_P12_Long_M2.lean} and \path{EJC_28_3_P12_Main.lean}, \path{DE_Coprime.lean} imports \path{DE_Coord.lean}, \path{DE_Step.lean} imports \path{DE_Coprime.lean} and \path{EJC_28_3_P12_Long_M2.lean}, and \path{DE_Main.lean} imports \path{DE_Step.lean}, and all six modules are in the namespace \texttt{DE} with \texttt{open EJC28P12}.

The module \path{DE_Defs.lean} fixes the five definitions used in the statement, verbatim from the frozen statement file: \path{occDEList d e} counts adjacent pairs (low digit $e$, high digit $d$) in a least-significant-first digit list, that is, occurrences of $de$ read most significant first; \path{occDE b d e n} is $\operatorname{occ}(n)$; \path{XDE b d e M R} is $X$; \path{LDE b d e M R m r} is the word language $0^*\rep_b(mX+r)$; and \path{scDE b d e M k z r} is the right-hand side of Theorem~\ref{thm:de} (the $e\ge1$ base $M(k+1)+M[u_1<u_2<k]+2[u_1<r_0<u_2]$ and the $e=0$ base $M(k+1)+2[r_0<s]$, each plus the finite sum of step increments $1+[q0=e]-\mathrm{corr}$ over $j=1,\dots,z$ with the correction only at $j=1$, where $u_1=\lfloor ke/b\rfloor$, $u_2=\lfloor k(e+1)/b\rfloor$ and $s=\lfloor k/b\rfloor$; the formula does not depend on $R$, so \path{scDE} has no $R$ argument); the functions \texttt{sc} and \texttt{val} are those of \path{EJC28P12}, not redefinitions. The module also contains \path{mem_LDE_iff}, the membership criterion~\eqref{eq:demem}. The module \path{DE_Occ.lean} contains Lemma~\ref{lem:deX} and Lemma~\ref{lem:deconcat} in integer form: \path{occDE_mul_add} and \path{occDE_mul} are the recurrence for $\operatorname{occ}$, \path{occDE_block} is the concatenation formula of Lemma~\ref{lem:deconcat}, \path{FfamDE}, \path{GfamDE} and \path{HfamDE} are the families $F_n$, $G_n$ and $H_{n,\ell_0}$ (with digit blocks $db+e$) with their $\operatorname{occ}$ values and last digits, \path{xsOfDE} and \path{feedDigitDE} are the automaton of Lemma~\ref{lem:deX} on states $(\mathrm{started},\ell,\mu)$ with the successor rule $\ell'=[\kappa=d]$, $\mu'=\mu+\ell[\kappa=e]$, and \path{exists_q_stateDE} and \path{exists_q_lastdigitDE} are the attainability statements of Lemma~\ref{lem:deconcat}. The module \path{DE_Coord.lean} contains the coordinate description of Lemma~\ref{lem:decoord}: \path{qDE} is the left quotient at prefix value $N$, \path{coordDE} is $(\rho,xs)$, \path{qDE_det} shows that the quotient depends only on the coordinate, and \path{sc_eq_card_qDE} identifies $\sco_b(T(m,r))$ with the cardinality of the range of \path{qDE}. The module \path{DE_Coprime.lean} contains Theorems~\ref{thm:decop} and~\ref{thm:decop0}: \path{u1Of} is $u_1$, \path{u2Of} is $u_2$, \path{sOf} is $s$, \path{effCnt} and \path{effCnt0} are $\operatorname{eff}_\beta$ in the two cases, \path{accBit} is $\operatorname{accbit}$, \path{isFull} and \path{isFull0} are membership in $F$, \path{copKey} and \path{copKey0} are the classification keys, \path{carry_eq_e_iff} is~\eqref{eq:decarry} ($\kappa_c=e$ if and only if $ke\le b\beta+c<k(e+1)$), \path{copKey_suff}, \path{copKey_necc} and \path{copKey_reachable} are sufficiency, necessity and reachability, and \path{sc_coprime} and \path{sc_coprime0} are the summed formulas. The module \path{DE_Step.lean} contains Lemma~\ref{lem:destep} refined into its three branches (\path{sc_step_q0_eq_e}, \path{sc_step_q0_ne} and \path{sc_step_q0_d}, assembled in \path{sc_step_card} and \path{sc_step_j1}, \path{sc_step_j1_0} and \path{sc_step_jge2}), together with the pair encoding behind~\eqref{eq:destep} (\path{qDE_lift_iff}) and the partner lemmas \path{exists_partner_j1} and \path{exists_partner_jge2} (the latter behind Lemma~\ref{lem:departner}) and \path{accbit_impossible} and \path{accbit_impossible0} behind Lemma~\ref{lem:deaccbit}; its statements use $q_0=\lfloor r'/m\rfloor$ with $r'=br+d_0$.

The main theorem \path{sc_de} (Theorem~\ref{thm:de}): the hypotheses are \texttt{3 $\le$ b}, \texttt{1 $\le$ d}, \texttt{d < b}, \texttt{e < b}, \texttt{d $\ne$ e}, \texttt{2 $\le$ M}, \texttt{R < M}, \texttt{Nat.Coprime k b}, and \texttt{r < k * b\^{}z}; the conclusion is \texttt{sc (LDE b d e M R (k * b\^{}z) r) = scDE b d e M k z r}. It is proved by induction on $z$: the base $z=0$ is \path{sc_coprime} or \path{sc_coprime0} (Theorems~\ref{thm:decop} and~\ref{thm:decop0}), and each successor step applies \path{sc_step_j1} or \path{sc_step_j1_0} at $z=0$ and \path{sc_step_jge2} at $z\ge1$, at $m=kb^z$ with quotient $\lfloor r/b\rfloor$ and remainder $r\%b$, then \path{arith_step_zero} or \path{arith_step_zero0} if $z=0$ and \path{arith_step_succ} or \path{arith_step_succ0} if $z\ge1$ (the arithmetic steps in turn use the sum expansion \path{scDE_expand}). The module also proves the chain identity \path{chain_id} ($[q0_j=e]$ if and only if $[ke\le\lfloor r/b^{z-1}\rfloor<k(e+1)]$), although the proof of \path{sc_de} itself establishes that identity inline and does not call \path{chain_id}. The file \path{Proofs/Check/DE.lean} runs \texttt{\#print axioms} on \path{sc_de}; it reports only \path{propext}, \path{Classical.choice} and \path{Quot.sound}; there is no \path{sorryAx} or \path{Lean.ofReduceBool}. The six modules contain no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}; five declarations of \path{DE_Step.lean} carry the annotation \texttt{set\_option maxHeartbeats 1600000 in}, which raises only the elaboration time limit and does not affect reliability.\par
\endgroup

\section*{Version history}

\begingroup\emergencystretch=3em
\emph{Version 1} (4 December 2026, \href{https://doi.org/10.5281/zenodo.24810513}{doi:10.5281/zenodo.24810513}) contained the multiplier law, the square and general perfect-power formulas, the reduction theorem and the zero-digit criterion, with the Lean formalization of all of these except the zero-digit criterion (commit \texttt{fe221d2}). \emph{Version 2} (4 December 2026, \href{https://doi.org/10.5281/zenodo.24810740}{doi:10.5281/zenodo.24810740}) revised the wording, added two references and several clarifications of proofs after a review of the text. \emph{Version 3} (9 December 2026, \href{https://doi.org/10.5281/zenodo.24991172}{doi:10.5281/zenodo.24991172}) added Section~\ref{sec:group} with the group-valued aligned formula, multiplier law, iteration and corollaries; the thirteen Lean modules described in Section~\ref{sec:lean}; the numerical checks of \texttt{group-verify.py}; and Conjecture~45. \emph{Version 4} (10 December 2026, \href{https://doi.org/10.5281/zenodo.25028263}{doi:10.5281/zenodo.25028263}) adds Section~\ref{sec:perm}, proving Conjecture~45 of version~3 for arbitrary permutation automata, including noncommuting actions, and proving the multiplier law for this class. It adds the eleven Lean modules and summary described in Section~\ref{sec:lean}, the numerical checks of the permutation scan and its negative control, the comparison with Alexeev and the Thue--Morse special case, and the corresponding changes to the abstract, introduction, open problems and acknowledgements. The statements and proofs of the earlier sections are unchanged. Theorem numbers before Section~\ref{sec:perm} are unchanged; numbers after it are shifted by the insertion, and all cross-references are generated automatically. \emph{Version 5} (10 December 2026, \href{https://doi.org/10.5281/zenodo.25047153}{doi:10.5281/zenodo.25047153}) adds Section~\ref{sec:permpp} with the perfect-power window formula for minimal permutation automata (Theorem~\ref{thm:pwindow}), its aligned degeneration (Corollary~\ref{cor:ppaligned}) and its group-valued window-class specialization on paper (Corollary~\ref{cor:ppgroup}, with the further closed form called Theorem~P explicitly left to subsequent paper work and not formalized). It adds the seven Lean modules and the numerical checks of \texttt{check\_pp.py} described in Sections~\ref{sec:numerical} and~\ref{sec:lean} (commit \texttt{7e38a8c}), and the corresponding changes to the abstract, introduction, scope and acknowledgements. Theorem numbers before Section~\ref{sec:permpp} are unchanged; numbers after it are shifted by the insertion, and all cross-references are generated automatically. \emph{Version 6} (11 December 2026, \href{https://doi.org/10.5281/zenodo.25067069}{doi:10.5281/zenodo.25067069}) added Section~\ref{sec:permgen} with the one-step window formula for minimal permutation automata in a general base $b\ge2$ (Theorem~\ref{thm:genA} and Corollary~\ref{cor:genA}), its exact range $B_b(m_0)\mid b$ with the digit-sum presenter witness when the condition fails (Theorem~\ref{thm:gennec}), and the bounded-depth left-quotient description for all parameters, including the case $B_b(m_0)\nmid b$, proved on paper (Proposition~\ref{prop:genlayers} and Proposition~\ref{prop:genB}). It adds the six Lean modules and the axiom-check file described in Section~\ref{sec:lean} (commit \texttt{eed0fba}), formalizing Theorem~\ref{thm:genA}, Corollary~\ref{cor:genA}, the empty case and the existential necessity in Theorem~\ref{thm:gennec}; Propositions~\ref{prop:genlayers} and~\ref{prop:genB} were not formalized in version~6 (version~7 formalizes them, see below). It also updates the abstract (seventh point), the introduction, the scope and open problems, and the acknowledgements. For $b=q^p$ and $m_0=kq^s$ with $1\le s<p$ and $\gcd(k,q)=1$ the new section reduces to Section~\ref{sec:permpp}, with $K_1=k$ and $Q_1=q^{p-s}$. Theorem numbers before Section~\ref{sec:permgen} are unchanged; numbers after it are shifted by the insertion, and all cross-references are generated automatically. \emph{Version 7} (11 December 2026, \href{https://doi.org/10.5281/zenodo.25068218}{doi:10.5281/zenodo.25068218}) formalized Propositions~\ref{prop:genlayers} and~\ref{prop:genB} of Section~\ref{sec:permgen} in Lean~4, in the four modules \path{PPGenStar_Basic.lean} to \path{PPGenStar_Main.lean} and the axiom-check file \path{Proofs/Check/PPGenStar.lean} described in Section~\ref{sec:lean} (commit \texttt{0774892}); it also formalized the equivalence between \texttt{GenHyp} and $B_b(m_0)\mid b$ as \path{genHyp_iff_genB_dvd}. The mathematical statements and paper proofs were unchanged from version~6; the abstract, introduction, Section~\ref{sec:permgen}, scope, formalization status and acknowledgements were updated to record the formalization. \emph{Version 8} (11 December 2026, \href{https://doi.org/10.5281/zenodo.25071163}{doi:10.5281/zenodo.25071163}) formalized the zero-digit criterion, Theorem~\ref{thm:zero} of Section~\ref{sec:zero}, in Lean~4, in the three modules \path{EJC_28_3_P12_Long_M6a.lean} to \path{EJC_28_3_P12_Long_M6c.lean} and the axiom-check file \path{Proofs/Check/EJC_28_3_P12_Long_M6.lean} described in Section~\ref{sec:lean} (commit \texttt{1a9289f}). The mathematical statement and paper proof of Theorem~\ref{thm:zero} were unchanged from earlier versions; the abstract, introduction, scope, formalization status and acknowledgements were updated to record the formalization, and a closed formula for $c=0$ remained open at general $m$. \emph{Version 9} (11 December 2026, \href{https://doi.org/10.5281/zenodo.25076629}{doi:10.5281/zenodo.25076629}) added the closed form on the power family $m=b^j$ (Theorems~\ref{thm:powstep} and~\ref{thm:powclosed} of Section~\ref{sec:zero}), proved it on paper from Theorem~\ref{thm:zero}, and formalized it in Lean~4 in the three modules \path{EJC_28_3_P12_Long_M7a.lean} to \path{EJC_28_3_P12_Long_M7.lean} and the axiom-check file \path{Proofs/Check/EJC_28_3_P12_Long_M7.lean} (commit \texttt{1f4bac0}); it also formalized the general-$z$ necessity and the exact-range equivalence of Theorem~\ref{thm:gennec} in \path{PPGen_NecMul.lean} and Corollary~\ref{cor:gD}(c) in \path{GroupSC_Joint.lean} (commit \texttt{5ca39be}), described in Section~\ref{sec:lean}. The abstract, introduction, Sections~\ref{sec:group}, \ref{sec:permgen} and~\ref{sec:zero}, numerical verification, scope, formalization status and acknowledgements were updated accordingly; a closed formula for $c=0$ at general $m$ remained open in that version.

 \emph{Version 10} (11 December 2026, \href{https://doi.org/10.5281/zenodo.25092228}{doi:10.5281/zenodo.25092228}) added Section~\ref{sec:coprime} with Theorem~\ref{thm:coprime}, a closed formula for the zero-digit case $c=0$ and every $m=kb^j$ with $\gcd(k,b)=1$, proved on paper from Theorem~\ref{thm:zero} and degenerating to Theorem~\ref{thm:powclosed} at $k=1$; it added the numerical checks of Theorem~\ref{thm:coprime} in Section~\ref{sec:numerical} and recorded the failure of the formula when $\gcd(k,b)>1$ in Section~\ref{sec:scope}. It formalized Theorem~\ref{thm:coprime} in Lean~4 in the eleven modules \path{EJC_28_3_P12_GenM_Defs.lean} to \path{EJC_28_3_P12_GenM_Main.lean} and the axiom-check file \path{Proofs/Check/EJC_28_3_P12_GenM.lean} described in Section~\ref{sec:lean} (commit \texttt{f1843e1}). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 11} (\VElevenDate, \href{https://doi.org/10.5281/zenodo.\VElevenDOI}{doi:10.5281/zenodo.\VElevenDOI}) added Section~\ref{sec:ncaligned} with Theorem~\ref{thm:ncaligned}, a closed formula for the zero-digit case $c=0$ and every $m=kb^j$ with $\gcd(k,b)>1$ and $B_b(k)\mid b$, proved on paper from Theorem~\ref{thm:zero}; it added the numerical checks of Theorem~\ref{thm:ncaligned} in Section~\ref{sec:numerical} and recorded the remaining open case $B_b(k)\nmid b$ in Section~\ref{sec:scope}. It formalized Theorem~\ref{thm:ncaligned} in Lean~4 in the eleven modules \path{EJC_28_3_P12_NcA_Defs.lean} to \path{EJC_28_3_P12_NcA_Main.lean} and the axiom-check file \path{Proofs/Check/EJC_28_3_P12_NcA.lean} described in Section~\ref{sec:lean} (commit \texttt{b2199cd}). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 12} (13 December 2026, \href{https://doi.org/10.5281/zenodo.25139821}{doi:10.5281/zenodo.25139821}) added Section~\ref{sec:ncdigit} with Theorem~\ref{thm:ncdigit}, a closed formula for a nonzero digit $c$ and every $m=kb^j$ with $\gcd(k,b)>1$ and $B_b(k)\mid b$, proved on paper from Theorem~\ref{thm:genA} and Corollary~\ref{cor:genA} (Section~\ref{sec:ncdigit}); it added the numerical checks of Theorem~\ref{thm:ncdigit} in Section~\ref{sec:numerical} and recorded the remaining open case $B_b(k)\nmid b$ in Section~\ref{sec:scope}. It formalized Theorem~\ref{thm:ncdigit} in Lean~4 in the five modules \path{EJC_28_3_P12_NcI_Defs.lean} to \path{EJC_28_3_P12_NcI_Main.lean} and the axiom-check file \path{Proofs/Check/EJC_28_3_P12_NcI.lean} described in Section~\ref{sec:lean} (commit \texttt{4589760}). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 13} (13 December 2026, \href{https://doi.org/10.5281/zenodo.25150451}{doi:10.5281/zenodo.25150451}) added Section~\ref{sec:block} with Theorem~\ref{thm:rs}, a closed formula in base $2$ for the block $11$ counts $X_{M,R}$ and every $m=k2^z$ with $k$ odd, proved on paper from the minimal automaton of Lemma~\ref{lem:rsX}, the coordinate DFA of Lemma~\ref{lem:rcoord}, the concatenation and attainability Lemma~\ref{lem:rconcat}, the odd classification Theorem~\ref{thm:rsodd} and the multiplier step Lemma~\ref{lem:rsstep}, iterating that step from the odd case; it added the numerical checks of Theorem~\ref{thm:rs} in Section~\ref{sec:numerical} and recorded in Section~\ref{sec:scope} that one non-permutation family is now settled while the general non-bijective case remains open. It formalized Theorem~\ref{thm:rs} in Lean~4 in the six modules \path{RS_Defs.lean} to \path{RS_Main.lean} and the axiom-check file \path{Proofs/Check/RS.lean} described in Section~\ref{sec:lean} (commit \RSLeanCommit). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 14} (13 December 2026, \href{https://doi.org/10.5281/zenodo.25156052}{doi:10.5281/zenodo.25156052}) added Section~\ref{sec:blockb} with Theorem~\ref{thm:td}, a closed formula in bases $b\ge3$ for the block $cc$ counts $X_{b,M,R}$ ($c=b-1$) and every $m=kb^z$ with $\gcd(k,b)=1$, proved on paper from the minimal automaton of Lemma~\ref{lem:tdX}, the coordinate DFA of Lemma~\ref{lem:tdcoord}, the concatenation and attainability Lemma~\ref{lem:tdconcat}, the coprime classification Theorem~\ref{thm:tdcop} and the multiplier step Lemma~\ref{lem:tdstep}, iterating that step from the coprime case; it added the numerical checks of Theorem~\ref{thm:td} in Section~\ref{sec:numerical} and recorded in Section~\ref{sec:scope} that the general non-bijective case and other blocks remain open. It formalized Theorem~\ref{thm:td} in Lean~4 in the six modules \path{TD_Defs.lean} to \path{TD_Main.lean} and the axiom-check file \path{Proofs/Check/TD.lean} described in Section~\ref{sec:lean} (commit \TDLeanCommit). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 15} (14 December 2026, \href{https://doi.org/10.5281/zenodo.25166163}{doi:10.5281/zenodo.25166163}) added Section~\ref{sec:blockd} with Theorem~\ref{thm:dd}, a closed formula in bases $b\ge3$ for the repeated-digit block $dd$ counts $X_{b,d,M,R}$ ($1\le d\le b-1$) and every $m=kb^z$ with $\gcd(k,b)=1$, proved on paper from the minimal automaton of Lemma~\ref{lem:ddX}, the coordinate DFA of Lemma~\ref{lem:ddcoord}, the concatenation and attainability Lemma~\ref{lem:ddconcat}, the coprime classification Theorem~\ref{thm:ddcop} and the multiplier step Lemma~\ref{lem:ddstep}, iterating that step from the coprime case, and degenerating to Theorem~\ref{thm:td} at $d=b-1$; it added the numerical checks of Theorem~\ref{thm:dd} in Section~\ref{sec:numerical} and recorded in Section~\ref{sec:scope} that the block $00$, blocks of length at least $3$ and the general non-bijective case remain open. It formalized Theorem~\ref{thm:dd} in Lean~4 in the six modules \path{DD_Defs.lean} to \path{DD_Main.lean} and the axiom-check file \path{Proofs/Check/DD.lean} described in Section~\ref{sec:lean} (commit \DDLeanCommit). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 16} (14 December 2026, \href{https://doi.org/10.5281/zenodo.25189253}{doi:10.5281/zenodo.25189253}) added Section~\ref{sec:blocknc} with Theorem~\ref{thm:nctd}, a closed formula in bases $b\ge3$ for the block $cc$ counts $X_{b,M,R}$ ($c=b-1$) and every $m=kb^z$ with $\gcd(k,b)>1$, $b\nmid k$ and $B_b(k)\mid b$, namely $M(K_0+2)+e(r_0)$ at $z=0$ with $e(r_0)\in\{0,1,2,4\}$ (the dip at $B=2$ and the $s_4$ threshold at the top layer), proved on paper from the alignment arithmetic, the coordinate key with cross-layer merging, the hitting intervals, the top-layer trichotomy and the multiplier step for noncoprime $m$ of Section~\ref{sec:blocknc}, iterating that step from $z=0$; it added the numerical checks of Theorem~\ref{thm:nctd} in Section~\ref{sec:numerical} and recorded in Section~\ref{sec:scope} that the aligned block $cc$ case is settled while the unaligned case, blocks $dd$ with $d<b-1$ for $\gcd(k,b)>1$, blocks of length at least $3$ and the general non-bijective case remain open. It formalized Theorem~\ref{thm:nctd} in Lean~4 in the twenty modules \path{NCTD_Defs.lean} to \path{NCTD_Main.lean} and the axiom-check file \path{Proofs/Check/NCTD.lean} described in Section~\ref{sec:lean} (commit \NCTDLeanCommit). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 17} (15 December 2026, \href{https://doi.org/10.5281/zenodo.25216201}{doi:10.5281/zenodo.25216201}) added Section~\ref{sec:blockde} with Theorem~\ref{thm:de}, a closed formula in bases $b\ge3$ for the two-digit blocks $de$ with $d\ne e$, $d\ge1$, $\gcd(k,b)=1$ and every $m=kb^z$, in the two branches $e\ge1$ and $e=0$ with the first-step correction $\mathrm{corr}_1$, proved on paper from the minimal automaton of Lemma~\ref{lem:deX}, the coordinate DFA of Lemma~\ref{lem:decoord}, the concatenation and attainability Lemma~\ref{lem:deconcat}, the coprime classifications Theorems~\ref{thm:decop} and~\ref{thm:decop0}, the multiplier step Lemma~\ref{lem:destep} with Lemmas~\ref{lem:deaccbit} and~\ref{lem:departner}, iterating that step from the coprime case; it added the numerical checks of Theorem~\ref{thm:de} in Section~\ref{sec:numerical} and recorded in Section~\ref{sec:scope} that the case $d\ne e$, $d\ge1$, $\gcd(k,b)=1$ is settled while blocks $0e$ ($d=0$), blocks $de$ with $\gcd(k,b)>1$, blocks of length at least $3$ and the general non-bijective case remain open. It formalized Theorem~\ref{thm:de} in Lean~4 in the six modules \path{DE_Defs.lean} to \path{DE_Main.lean} and the axiom-check file \path{Proofs/Check/DE.lean} described in Section~\ref{sec:lean} (commit \DELeanCommit). The abstract, introduction, numerical verification, scope, formalization status and acknowledgements were updated accordingly. \emph{Version 18} (\VEighteenDate{}) revised the wording of Section~\ref{sec:blockde} and Section~\ref{sec:lean} following an external text review, correcting the statement of the aligned-block length needed in the $e=0$ case and several local notations and attributions; no theorem statement in Section~\ref{sec:blockde} and no numerical value reported in Section~\ref{sec:numerical} was changed. All versions are under the concept DOI \href{https://doi.org/10.5281/zenodo.24810512}{10.5281/zenodo.24810512}.
\endgroup

\section*{Acknowledgements}

The companion note and its Lean formalization were produced with the assistance of Claude (Anthropic), an AI system, under the author's direction. The present draft assembles proofs and verification results developed in the same project. Sections~\ref{sec:group}, \ref{sec:perm}, \ref{sec:permpp} and \ref{sec:permgen}, added in versions 3, 4, 5 and 6, together with their Lean formalizations (including the version~7 formalization of Propositions~\ref{prop:genlayers} and~\ref{prop:genB} and of \path{genHyp_iff_genB_dvd}), the version~8 Lean~4 formalization of the zero-digit criterion of Section~\ref{sec:zero}, the version~9 additions in Sections~\ref{sec:zero}, \ref{sec:permgen} and~\ref{sec:group} (the power-family closed form, the general-$z$ necessity and the $z=0$ exact-range equivalence, and the joint count), Section~\ref{sec:coprime}, added in version~10 together with its Lean~4 formalization, Section~\ref{sec:ncaligned}, added in version~11 together with its Lean~4 formalization, Section~\ref{sec:ncdigit}, added in version~12 together with its Lean~4 formalization, Section~\ref{sec:block}, added in version~13 together with its Lean~4 formalization, Section~\ref{sec:blockb}, added in version~14 together with its Lean~4 formalization, Section~\ref{sec:blockd}, added in version~15 together with its Lean~4 formalization, Section~\ref{sec:blocknc}, added in version~16 together with its Lean~4 formalization, and Section~\ref{sec:blockde}, added in version~17 together with its Lean~4 formalization, were likewise drafted with the assistance of Claude under the author's direction; the Lean theorems of those sections and of Sections~\ref{sec:zero}, \ref{sec:coprime}, \ref{sec:ncaligned}, \ref{sec:ncdigit}, \ref{sec:block}, \ref{sec:blockb}, \ref{sec:blockd}, \ref{sec:blocknc} and \ref{sec:blockde} were then checked by the Lean kernel (Section~\ref{sec:lean}), whereas the paper proofs rest on independent review passes and numerical checks.


\begin{thebibliography}{9}

\bibitem{ccm}
\'E. Charlier, C. Cisternino and A. Massuir,
\emph{Minimal automaton for multiplying and translating the Thue--Morse set},
Electron. J. Combin. \textbf{28}(3) (2021), \#P3.12.
\href{https://doi.org/10.37236/9068}{doi:10.37236/9068}. arXiv:1910.08543.

\bibitem{ccmconf}
\'E. Charlier, C. Cisternino and A. Massuir,
\emph{State complexity of the multiples of the Thue--Morse set},
in \emph{GandALF 2019}, EPTCS \textbf{305} (2019), 34--49.
\href{https://doi.org/10.4204/EPTCS.305.3}{doi:10.4204/EPTCS.305.3}.
arXiv:1909.07676.

\bibitem{massuir}
A. Massuir,
\emph{Positional Numeration Systems: Ultimate Periodicity, Complexity and Automatic Sequences},
PhD thesis, Universit\'e de Li\`ege, 2021.
ORBi handle 2268/258492.

\bibitem{liu-note}
Y. Liu,
\emph{The state complexity of $mX+r$ for digit-counting sets: a conjecture of Charlier, Cisternino and Massuir},
companion note and Lean formalization, 2026.
Zenodo preprint, version 2,
\href{https://doi.org/10.5281/zenodo.24734346}{doi:10.5281/zenodo.24734346}
(concept doi: \href{https://doi.org/10.5281/zenodo.24729159}{10.5281/zenodo.24729159}).

\bibitem{lean4}
L. de Moura and S. Ullrich,
\emph{The Lean 4 theorem prover and programming language},
in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Comput. Sci. \textbf{12699}, Springer, 2021, 625--635.

\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library},
in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, 367--381.

\bibitem{alexeev}
B. Alexeev,
\emph{Minimal DFA for testing divisibility},
J. Comput. Syst. Sci. \textbf{69}(2) (2004), 235--243.
arXiv:cs/0309052.

\bibitem{pin}
J.-\'E. Pin,
\emph{Euclidean division by $d$ in base $b$},
Theor. Comput. Sci. \textbf{1024} (2025), 114937.
\href{https://doi.org/10.1016/j.tcs.2024.114937}{doi:10.1016/j.tcs.2024.114937}.

\end{thebibliography}
\end{document}